\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[utf8]{inputenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,enumitem}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Counting Components and Isolating Witnesses in Algebraic Varieties},pdfauthor={Sebastian Ben Daniel}}
\allowdisplaybreaks
\newtheorem{geotheorem}{Theorem}[section]
\newtheorem{geolemma}[geotheorem]{Lemma}
\newtheorem{geocorollary}[geotheorem]{Corollary}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Zero}{Z}
\newcommand{\Sol}{\operatorname{Sol}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\NP}{\mathsf{NP}}
\newcommand{\Ppoly}{\mathsf{P}/\mathsf{poly}}
\newcommand{\QPpoly}{\mathsf{SIZE}\!\left(2^{(\log n)^{O(1)}}\right)}
\newcommand{\NCone}{\mathsf{NC}^1}
\newcommand{\coRP}{\mathsf{coRP}}
\newcommand{\ETR}{\exists\mathbb R}
\newcommand{\PIT}{\mathsf{PIT}}
\newcommand{\I}{\mathcal I}
\newcommand{\E}{\mathbb E}
\newcommand{\CS}{\mathcal S}
\newcommand{\ceil}[1]{\left\lceil#1\right\rceil}
\newcommand{\floor}[1]{\left\lfloor#1\right\rfloor}

\theoremstyle{plain}
\newtheorem{proposition}[geotheorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[geotheorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[geotheorem]{Remark}
\numberwithin{equation}{section}
\title{Counting Components and Isolating Witnesses in Algebraic Varieties}
\author{Sebastian Ben Daniel\\[2pt]
\small Department of Computer Science, Ben-Gurion University of the Negev\\
\small \texttt{sebastia@post.bgu.ac.il}}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Given division-free rational circuits for a complex variety, we compute its dimension and the number of its top-dimensional geometric irreducible components in randomized polynomial time with one batch of NP queries, provided the number of these components is polynomially bounded. Their degrees may be exponential. The algorithm recovers the cycle lengths of Frobenius from approximate point counts over extensions of one random finite field. On unions of rational lines defined by split quadrics, any inverse-polynomial additive improvement over blind list prediction of the component count implies $\mathrm{NP}=\mathrm{RP}$ in the uniform model.

We also study how equations can isolate finitely many points of an unknown affine space. Suppose sparse rational quadrics define a space in $N$ variables containing an undisclosed Boolean point. The $N$ equations $x_i^2=x_i$ always leave a nonempty finite set. A polynomial-size union of explicitly listed affine spaces can do so with worst-case success $\Omega(N^{-1+\varepsilon})$, for any fixed $0<\varepsilon\le1$, if and only if $\mathrm{NP}\subseteq\mathrm{P/poly}$. Over the reals the same equivalence holds for polynomial-size unions of projected hypersurfaces of degree at most three and projected intersections of a fixed number of quadrics. Without projection, one quadric and one cubic cannot leave a finite set containing the cube once $N\ge3$, and a finite intersection of this kind contains less than a $1.15\cdot2^{-0.024N}$ fraction of the cube. A single quartic leaves precisely the Boolean points with certainty. For complex circuit inputs, allowing bounded-degree nonlinear filters gives a different bound. For each fixed positive ambiguity bound, success $\Omega(N^{-\delta})$ for fixed $0\le\delta<1/3$ is equivalent to the same containment. For every positive success profile $p(N)$ on all nonempty affine parents, packing Boolean witnesses into integer coordinates gives $v$-variable $3$-SAT circuits of size $\operatorname{poly}(v)2^{O(1/p(v))}$. Thus any success $\omega(1/N)$ gives subexponential-size circuits. The polynomial-size conclusion extends to every $\delta<1/2$ if the successful equations restricted to the hidden space have nonlinear rank $O(N^{1/4})$, or if their row span recovers all coordinates from hidden Boolean affine forms of polylogarithmic coefficient bit length. With unbounded coefficients, recognizing this recovery property is equivalent to polynomial feasibility over the coefficient field, even for quadrics generating the maximal ideal of the origin.
\end{abstract}

\section{Introduction}

Let $t(V)$ be the number of geometric irreducible components of maximum dimension in the reduced support of $V$. The same integer describes three familiar objects. It is the number of distinct absolute factors for a hypersurface, the rank of the top Borel--Moore homology group of a nonempty complex variety, and the number of distinct points in a finite variety. A finite section of a variety gives another way to observe its components. When the equations hide even a single affine space, the form in which the section is specified can determine whether one can find it. We ask how hard it is to compute these invariants and to produce filters whose surviving points certify nonemptiness. All complexity bounds refer to the binary input model.

\textbf{Counting components.} Theorem~\ref{thm:few-components} computes $(\dim V,t(V))$ in $\mathrm{FBPP}^{\mathrm{NP}}_{\parallel}$ under the promise $t(V)\le B(L)$ for any fixed polynomial $B$ in the circuit bit-length $L$. Lower-dimensional components are unrestricted. Even one component may have exponential degree, as in the plane curve $y=x^{2^s}$ given by $s$ squarings. The algorithm samples one prime. As the extension degree $e$ runs from $1$ to $B$, the leading term of the point count reveals how many components are fixed by the $e$th power of Frobenius. Each orbit is visible at its own length. Under the promise, approximate counts suffice to recover all these integers exactly. For dimension alone, Corollary~\ref{cor:one-small-orbit} requires only one maximum-dimensional component with polynomially many Galois conjugates. At feasibility threshold zero, Arthur can send one prime and Merlin can answer with one extension-field point (Corollary~\ref{cor:one-prime-point}). Removing the count bound yields $\#\mathrm P$-hardness even for the distinct roots of a one-variable product of binomials (Theorem~\ref{thm:binomial-components}).

\textbf{Predicting the count.} On a union of $t$ distinct rational lines the component count and the reduced geometric degree are both $t$. For $1\le t\le N$, predicting $t$ with $k$ guesses and success $k/N+N^{-c}$ on every instance, for any fixed $c>0$, implies $\mathrm{NP}=\mathrm{RP}$. Polynomial-size predictors imply $\mathrm{NP}\subseteq\mathrm{P/poly}$. This holds for homogeneous split quadrics in $N$ variables even when the dimension is supplied as one. The proof in Section~\ref{sec:line-count} encodes a hash of a unique Boolean witness in the number of lines. The dimension of a single flat is encoded using products of witness sets.

A linear space given by its defining linear equations has a dimension that can be read off by Gaussian elimination. The same space can be presented by quadratic equations. Even when each equation is supplied as the product of two linear forms, choosing the correct linear equations from the factors can encode a Boolean witness. This raises a quantitative question. If computing the dimension is difficult, how much easier is it to include the answer on a short list with a small chance of success?

Suppose the input has $N$ ambient coordinates and is promised to define one linear space through the origin. Its dimension is an integer between zero and $N$. A uniformly random $k$-subset of those integers contains its dimension with probability $k/(N+1)$. An algorithm returning one guess that is correct with probability $N^{-0.99}$ would improve on blind guessing by a factor of about $N^{0.01}$. Our first theorem shows that an improvement of even that size on every promised input is equivalent to a Boolean complexity collapse. This holds although the origin is given and the reduced variety is smooth, irreducible and of degree one.

\textbf{Dimension and degree.} Fix $\beta,\delta\ge0$ with $\beta+\delta<1$. Over $\mathbb C$ with rational coefficients, or over any fixed finite field with the point-set convention below, the following are equivalent: SAT has polynomial-size Boolean circuits; exact dimension of a nonempty hidden affine space has polynomial-size circuits; and a randomized polynomial-size circuit can predict the dimension of a hidden homogeneous linear space with a list of $O(N^\beta)$ integers and success $\Omega(N^{-\delta})$. In the uniform model, existence of this predictor is equivalent to $\mathrm{NP}=\mathrm{RP}$. In particular the nonuniform predictor would collapse the polynomial hierarchy to its second level by Karp--Lipton. The quantitative hypothesis always refers to the pointwise probability of success on an input, including the inputs on which nearly all random tapes give incorrect guesses.

If the line directions must be independent, an additive improvement of $kN^{-2+\eta}$ suffices for every fixed $0<\eta<1$. A corresponding logarithmic-factor improvement for predicting the dimension of a single flat presented by explicit homogeneous quadrics remains open.

\textbf{Isolating a finite set.} Suppose sparse rational quadrics define an affine space in \(N\) variables containing an undisclosed Boolean point. Over the reals, the single quartic \(\sum_i x_i^2(x_i-1)^2=0\) retains precisely its Boolean points. If a single equation of degree at most three leaves a nonempty finite set with success \(\Omega(N^{-1+\varepsilon})\) on every promised input for any fixed \(0<\varepsilon\le1\), then SAT has polynomial-size circuits. The converse finds a Boolean point by prefix search and specifies it by a single quadric. This gives a sharp degree threshold for one real equation. The hardness proof uses a simple fact about a cubic on an affine face. If its degree stays three, every line parallel to a direction on which the leading cubic is nonzero contains a real root. In dimension at least two this gives infinitely many roots.

Theorem~\ref{thm:finite-witness} permits polynomial-size unions of projected cubic hypersurfaces, projected intersections of a fixed number of real quadrics, and projected rational polyhedra. At a successful restriction the surviving set can have polynomially many points. Component sampling for quadratic maps, together with a test for additional projected values, detects finite images in polynomial time. Lemma~\ref{lem:finite-private-flag} controls how often such a union can have a finite nonempty section along the random flag. Theorem~\ref{thm:realfin-many-quadrics} allows \(O(N^\gamma)\) quadrics per piece for \(\gamma<\varepsilon\), with SAT circuits of size \(2^{O(m^2\log N)}\). A fixed finite union containing the cube needs \(\Omega(N/\log N)\) quadrics per piece. With a fixed number of survivors, packing shows that real filters cannot beat the inverse-linear benchmark by an unbounded factor unless \(3\)-SAT has \(2^{o(v)}\)-size circuits (Corollary~\ref{cor:realfin-packed}). For \(N\ge3\), no unprojected pair of one cubic and one quadric leaves a finite set containing the cube (Proposition~\ref{prop:quadric-cubic-cube}). For such pairs the face test would have to decide a \(\mathsf{coNP}\)-hard finiteness question (Corollary~\ref{cor:unproj-32-obstruction}). A finite pair contains less than a \(1.15\cdot2^{-0.024N}\) fraction of the cube, so filters of this kind drawn independently of the input keep a single witness with exponentially small probability (Theorem~\ref{thm:unproj-32-exp}). Over \(\mathbb Q\) the result includes projected rational polyhedra, and over \(\mathbb C\) it includes unions of rational affine spaces. For Boolean singleton isolation, Corollary~\ref{cor:finite-boolean} removes the dependence of the success exponent on the number of explicitly listed pieces in the earlier affine union bound~\cite{BDaffine}.

\textbf{Isolating a bounded number of points.} A quadratic filter can leave exponentially many Boolean points. If only $k$ survivors are allowed, for a fixed $k$, Theorem~\ref{thm:complex-main} gives an inverse-polynomial success bound even for nonlinear filters on complex affine spaces. On a private $t$-dimensional face, the restrictions of all degree-$d$ equations span a vector space of dimension at most $\binom{t+d}{d}$. One fresh prime preserves a finite section, and an extension of bounded degree contains all its points. Row reduction over that field yields a smaller satisfiability instance. This links the finite-field witnesses used for the upper bound to the recursion used for isolation hardness. The prime itself sometimes needs linearly many bits. One Boolean equation system has just the origin over $\mathbb C$ and $1+\lfloor(2^j-1)/p\rfloor$ points over every extension of $\mathbb F_p$ (Theorem~\ref{thm:linear-prime-bits}). Theorem~\ref{thm:packed-complex} changes the number of variables in the parent by encoding a block of Boolean witness bits in one integer coordinate. Any success $\omega(1/N)$ on all nonempty affine parents yields subexponential-size $3$-SAT circuits. At success $\Omega(N^{-2/5})$ the size is $2^{O(v^{1/4})}$ for $v$ Boolean variables. Theorems~\ref{thm:nonlinear-span} and~\ref{thm:boolean-recovery} give polynomial-size conclusions when the restricted equations have few independent nonlinear parts or recover every coordinate from a Boolean seed. Theorem~\ref{thm:hidden-short-seeds} allows the seed directions themselves to be hidden. Without a coefficient bound, recognizing full recovery over \(K\) is equivalent to polynomial feasibility over \(K\), even when the equations generate the maximal ideal of the known origin (Theorem~\ref{thm:universal-recovery}).

\textbf{Encoding the answer.} A homogenized gate trace turns a Boolean circuit with no witnesses into the origin, and one with a unique witness into a line. In the dimension reduction, Cartesian products add the number of line factors. A privately selected integer determines where unique sources end and empty sources begin. When all factors are replaced by unique ones, the predictor loses all information about that integer. A hybrid and finite minimax argument gives a nonuniform decision circuit for the unique-versus-empty promise. For the uniform proof, weighted copies instead encode a random linear hash of a particular witness; list decoding and explicit verification then recover the assignment. These arguments build on Ben Daniel's minimax method for witness isolation \cite{BD} and on Boolean unique-satisfiability reductions. The proof gives the complete one-step transfer used here. See Valiant--Vazirani~\cite{VV} and Goldreich--Levin~\cite{GL}.

For degree, the number of accepting traces of a single verifier becomes the number of lines. We choose the verifier so that this count equals one plus a random hash of the witness. Its size leaves enough unused ambient coordinates to pad the ambient arity to the number of possible hash values exactly. This exact match allows the decoding argument to start from an additive advantage over blind guessing. Prior work established general counting hardness for geometric degree and studied enumerators that always include a count. Here the degree range is bounded in advance and a successful list can be rare. See Bürgisser--Cucker~\cite{BC} and Cai--Hemachandra~\cite{CaiHem}.

\textbf{Recovering the invariants.} A complementary affine slice of a reduced $d$-dimensional complex variety meets its top-dimensional part in as many generic points as its geometric top degree. We turn this fact into a Boolean upper bound for division-free rational circuits. If only the top degree is polynomially bounded, the dimension and top degree can be computed jointly by a randomized polynomial-time algorithm making one batch of NP queries. Feasibility and every dimension lower-threshold predicate admit public-coin AM protocols. A single good prime preserves the critical finite slice and the following empty one. Frobenius orbits then turn the geometric point count into an equal Boolean witness count, without an analytic hypothesis on primes splitting in number fields. Lower-dimensional components are accounted for even when their total degree is exponential. See Jeronimo--Krick--Sabia--Sombra~\cite{JKSS} and D'Andrea--Ostafe--Shparlinski--Sombra~\cite{DOSS}.

At a supplied point the relevant degree bound is local. A component away from the point can make the global top degree one while leaving the germ completely arbitrary. Our local algorithm instead requires a polynomial bound on the degree of the union of Galois conjugates of one incident component attaining the local dimension. Its public witness describes a curve through the mark after slicing. A resultant tests whether the same branch specializes to the marked point in every coordinate, even when the branch is ramified. General dimension and component computations have an extensive literature. In particular, recent counting-hierarchy results and developments concerning Koiran's AM bound make the witness-preservation property an important part of the comparison. See Koiran~\cite{Koiran}, Andrews--Garg--Schost~\cite{AGS} and Andrews--Garg--Oliveira--Schost~\cite{AGOS}.

\textbf{Recovering linear equations.} The complexity implications concern automatic prediction on every input. Two explicit constructions address a different question: what degree must a proof system reach on a single family before it can detect even one of the linear equations of the support? Over the reals, the input quadrics have the origin as their only complex zero. The unit-ball moment relaxation nevertheless admits a pseudoexpectation with strictly positive second moment in every nonzero linear direction through degree $cN$. Over $\mathbb F_2$, the native Boolean field equations make the input ideal exactly the maximal ideal of the origin. The least polynomial-calculus degree of a nonzero linear consequence and the solving degree are both $\Theta(N)$. The least total number of monomial occurrences needed to derive \emph{any particular} nonzero linear form is $2^{\Theta(N)}$. A proof with polynomially many lines of linear degree is possible because its lines can be dense. The underlying refutation lower bounds are classical. The new step uses the graph's circulation group to reach every linear consequence and a Boolean deduction argument to transfer the degree barrier to the size of each such derivation. See Buss--Grigoriev--Impagliazzo--Pitassi~\cite{BGIP} and Impagliazzo--Pudlák--Sgall~\cite{IPS}.

We use $L$ for binary description length and $N$ for the explicitly represented number of coordinates. Over $\mathbb C$, dimension and degree refer to the reduced affine support. Over $\mathbb F_q$, the hidden-flat prediction problem concerns the dimension of its set of $\mathbb F_q$-points as an affine space. The hard instances already have the stated geometric supports after extension to an algebraic closure. An exact randomized function algorithm must return the entire exact value with bounded error. All polynomial-time bounds for circuits and field encodings refer to the Turing bit model. For tropical-linear equations, ordinary convexity changes the complexity of dimension. From any supplied rational feasible point, the active terms determine the full affine hull of an unknown ordinary convex support in polynomial time. This covers a hidden affine cube and rules out a marked point-versus-segment reduction from unique satisfiability unless $\mathrm{NP}=\mathrm{RP}$. The tropical appendices give weak-prediction hardness on unions of cubes, the exact number of linear cuts needed on an explicit cube, and the arbitrary-degree sparse-cut obstruction for a single cube presented by tropical quadrics.

\paragraph{Organization.}
Section~\ref{sec:few-components} gives the component-counting algorithm and the one-prime feasibility protocol. Sections~\ref{sec:flat-dimension} and~\ref{sec:line-count} establish the prediction and filtering bounds. The subsequent sections study tropical linear supports, degree, and algebraic proof complexity. Appendices~\ref{sec:prelim}--\ref{sec:finite} develop the isolation proofs, including finite-field and bounded-width Boolean versions.

\clearpage
\tableofcontents
\clearpage

\section{Counting top-dimensional irreducible components}
\label{sec:few-components}

Components are always taken over the algebraic closure. We write $t(V)$ for the number of components of dimension $\dim V$, set $(\dim\varnothing,t(\varnothing))=(-1,0)$, and measure the input in the Turing bit model. Coordinates and circuit gates are explicitly represented.

\begin{geotheorem}[Few top components]\label{thm:few-components}
Fix a positive integer-valued polynomial bound $B$. Given division-free rational circuits of total bit-length $L$ defining an affine complex variety $V\subseteq\mathbb C^N$ with $t(V)\le B(L)$, the pair $(\dim V,t(V))$ belongs to $\mathrm{FBPP}^{\mathrm{NP}}_{\parallel}$. The bound concerns only the number of top components. Their degrees and the number and degrees of lower-dimensional components can be exponential.
\end{geotheorem}

For example, take $y^2+x^{2D}=0$, with $D=2^s$. Over $\mathbb C$ its two components have equations $y=\pm i x^D$. For $p\equiv3\pmod4$ the only $\mathbb F_p$-point is the origin, whereas the two graphs contain $2p^2-1$ points over $\mathbb F_{p^2}$. The second extension reveals the components that the first count misses. For many components the least extension defining them all can have superpolynomial degree. The algorithm uses each extension separately.

\begin{geocorollary}\label{cor:few-factors-betti}
For a nonconstant circuit polynomial $F\in\mathbb Q[X_1,\ldots,X_N]$ with polynomially many distinct absolute factors, their number, counted up to associates and without multiplicity, belongs to $\mathrm{FBPP}^{\mathrm{NP}}_{\parallel}$. For a nonempty variety satisfying Theorem~\ref{thm:few-components}, the same bound holds for $\operatorname{rank} H^{\mathrm{BM}}_{2\dim V}(V(\mathbb C);\mathbb Z)$.
\end{geocorollary}
\begin{proof}
Each distinct absolute factor defines one irreducible hypersurface, and every component has dimension $N-1$. For the homology statement, the fundamental classes of the top-dimensional irreducible components form an integral basis \cite[X.3, Theorem~3.4]{Iversen}.
\end{proof}

B\"urgisser and Scheiblechner studied general component counts using algebraic differential forms \cite{BScomp}. Scheiblechner explicitly formulates absolute-factor counting for straight-line programs \cite[Chapter~8]{ScheibThesis}. Kaltofen's factor-construction algorithm is polynomial in the circuit size, degree and coefficient size \cite{Kaltofen}. Here the number of factors controls the extension degrees used by the algorithm. Garg, Oliveira and Saxena use finite-field point counts in interactive protocols for primality of radical and equidimensional Cohen--Macaulay ideals under GRH \cite{GOS}. We count the reduced top components at a single prime by using short extensions. For computations involving equidimensional Chow forms and their degrees in the counting hierarchy, see \cite{AGOS}.

\subsection{A prime preserving the geometric top components}

Let $S$ be the product of the positive denominators of the rational input
constants. For $p\nmid S$ let $V_p$ be the reduced affine zero set of the
circuits over $\overline{\mathbb F}_p$.

\begin{geolemma}[Good reduction of the component count]\label{lem:components-good-prime}
There is an absolute polynomial $P$ such that for every circuit input of
bit-length $L$ there is an integer $A\ge1$ divisible by $S$ with
$\log A\le 2^{P(L)}$. For every prime $p\nmid A$, dimension is preserved. In each dimension,
the Chow forms give a bijection on geometric components after reduction at a common place,
and each rational Galois orbit specializes to a Frobenius-stable set of
the same cardinality. In particular $t(V_p)=t(V)$. The assertion holds
for any number of components.
\end{geolemma}

\begin{proof}
Introduce one variable for each gate, impose its gate equation, and set each
output to zero. For a constant $a/b$ use $bZ-a=0$. This gives an integral
presentation of the graph $W$ with $s=O(L)$ equations in $n=O(L)$ variables,
of degrees at most two and logarithmic coefficient heights at most
$h=O(L+1)$, with $h\ge1$. A dummy coordinate fixed to zero may be added to
ensure $n\ge1$. Projection onto the input coordinates is an isomorphism
over $\mathbb Q$ and over every $\mathbb F_p$ with $p\nmid S$, with inverse
given by gate evaluation. Hence dimension, component count, and
finite-extension point counts can all be computed on this graph. Its degree
in the lifted coordinates can differ from the original degree.

For each $j$, let $W_j$ be the union of the geometric components of $W$ of
dimension exactly $j$. The primitive integer Chow form of $W_j$ is the
squarefree product, up to scalar, of the distinct absolute Chow forms of
those components. The empty part has Chow form $1$.
Elliott--Schost's specialization theorem \cite[Theorem~1.1 and
Fact~3.2]{ES} gives an integer $A_0\ne0$,
$\log|A_0|=O(n^{14}sh\,2^{3n+4})$, outside whose prime divisors the
reduction of each primitive form is a Chow form of the corresponding part
of $W_p$. In particular dimension is preserved, including emptiness. If
$W$ is empty, $A=S|A_0|$ proves the claim.

Fix any $d$ for which $W_d$ is nonempty. Let $C$ be its primitive integer Chow form, in $M=(d+1)(n+1)$ variables. Its total degree is
$D=(d+1)\deg W_d\le(d+1)2^n$. We record a uniform coefficient bound.
Arithmetic B\'ezout gives $h(W_d)\le 2^n(nh+2n\log(n+1))$
in the height convention of \cite[Corollary~2.10]{KPS}, as applied in
\cite[proof of Lemma~5.5]{ES}. The primitive-form estimate in the proof of
\cite[Lemma~3.13, equation~(4)]{ES} gives
$\log\|C\|_\infty\le h(W_d)+(d+1)\deg(W_d)\log(n+2)$.
This estimate for the primitive form precedes the choice of any normalized
form in coordinates in normal position. Since the number of possible
monomials is at most $(D+1)^M$, we obtain
$\log\|C\|_1\le 2^{\mathrm{poly}(L)}$.

Fix a lexicographic monomial order. Write $C=c\prod_{i=1}^t G_i$, where
$c\in\mathbb Z\setminus\{0\}$ is its leading coefficient and the distinct
absolutely irreducible factors $G_i$ have leading coefficient one.
Let $K_i$ be the field generated by the coefficients of $G_i$. The normalized
conjugates of $G_i$ all belong to this same list of $t$ factors, so
$[K_i:\mathbb Q]\le t\le D$.
For each $i$ the absolute projective height of its coefficient vector satisfies
\[
 h_{\mathrm{coeff}}(G_i)\ \le\ \log\|C\|_1+MD\log 2 .
\]
Indeed, at each finite place the coefficient sup norm is multiplicative,
and the norm of a monic factor is at least one. Thus the sum of the
normalized finite-place contributions for $G_i$ is at most $\log|c|$.
At an archimedean embedding let $m$ denote logarithmic Mahler measure.
Iterated Jensen gives $m(G_j)\ge\log|\operatorname{lc}_{\rm lex}(G_j)|=0$
for each conjugate factor. Additivity gives
$m(G_i)\le m(C)-\log|c|\le\log\|C\|_1-\log|c|$.
The univariate coefficient bound by binomial coefficients times Mahler
measure, applied successively in the $M$ variables, gives
$\log\|G_i\|_\infty\le m(G_i)+
(\sum_j\deg_{U_j}G_i)\log 2$ at each embedding. These inequalities imply
the asserted height bound.

Each $G_i$ is homogeneous in the full set of Chow variables, since $C$ is homogeneous. Put $D_i=\deg G_i$ and apply
\cite[Proposition~4.1]{Liu} to the geometrically integral hypersurface
$G_i=0$ in $\mathbb P^{M-1}_{K_i}$. If $\mathcal E_i$ denotes the primes of
$K_i$ where the projective closure over the ring of integers has a
non-geometrically-integral fiber, then
\[
 \sum_{\mathfrak p\in\mathcal E_i}\log N\mathfrak p
 \le [K_i:\mathbb Q](D_i^2-1)
 \left(h_{\mathrm{coeff}}(G_i)+3\log D_i+D_i\log3+
              \log\binom{M-1+D_i}{D_i}\right).
\]
Linear factors have no exceptional primes after local primitive
normalization. For this stratum exclude the primes dividing $c$ and the rational primes below the $\mathcal E_i$. Let $A$ be $S|A_0|$ times the product of all excluded primes over the at most $n+1$ strata. Each $\log p$ is bounded by the
corresponding $\log N\mathfrak p$. The displayed estimates, $t\le D$,
and $[K_i:\mathbb Q]\le t$ give $\log A\le 2^{P(L)}$ for an absolute
polynomial $P$. Only degrees of the individual coefficient fields enter
this estimate.

For $p\nmid A$, fix a place above $p$ in a common field for the coefficients.
Since $p\nmid c$, multiplicativity of the Gauss norm and monicity show that
all the $G_i$ are integral and primitive there. Their reductions are
absolutely irreducible by the choice of $A$, and their leading monomials
survive. The product is the reduced Chow form of this stratum over
$\overline{\mathbb F}_p$ up to a nonzero scalar. Its squarefreeness makes
the reduced factors pairwise distinct, and its absolute factors correspond
to all its geometric components. The product of the monic factors in
any one rational Galois orbit has rational coefficients, integral at $p$.
Its reduction is defined over $\mathbb F_p$, so Frobenius permutes precisely
that set of surviving factors. Applying this in each dimension proves the
assertion on $W$ and hence on $V$ via the graph isomorphisms.
\end{proof}

\subsection{Counting components with short field extensions}

Fix a prime $p$ satisfying Lemma~\ref{lem:components-good-prime} and work on the reduced affine gate graph over $\overline{\mathbb F}_p$. Its points over each finite extension are in bijection with the solutions of the original circuits over that extension. Let $D\ge1$ be the uniform B\'ezout bound on the sum of the degrees of all geometric components. We may take $D=2^{O(L)}$ from the quadratic graph. Suppose first that the support is nonempty, of dimension $d$. Frobenius acts on its $t$ top components. For $e\ge1$, write $q=p^e$, let $f_e$ be the number of top components fixed by the $e$th Frobenius power, and put $M_e=\#V_p(\mathbb F_q)$.

\begin{geolemma}\label{lem:component-mass}
If $p>2(N+1)D^2$, then for every $e\ge1$,
\[
 \left|q^{-d}M_e-f_e\right|\le \frac{8(D+1)^5}{\sqrt q}.
\]
In dimension zero $M_e=f_e$ exactly.
\end{geolemma}
\begin{proof}
A fixed component of degree $u$ descends to an absolutely irreducible affine variety over $\mathbb F_q$. For $d\ge1$, the effective Lang--Weil estimate of Cafure and Matera \cite[Theorem~7.1]{CM} bounds the error in its point count from $q^d$ by
\[
 (u-1)(u-2)q^{d-1/2}+5u^{13/3}q^{d-1}.
\]
Here $d\le N$ even on the gate graph. Two distinct top components intersect in dimension at most $d-1$, and the sum of the degrees of their intersection components is bounded by the product of their degrees. An affine algebraic set of dimension at most $d-1$ and total degree $v$ contains at most $v q^{d-1}$ points of the $\mathbb F_q$ grid. For this grid bound one can treat each geometric component separately and induct on dimension: a nonconstant coordinate slices a positive-dimensional component into $q$ fibers of dimension at most one less and degree at most that of the component. The zero-dimensional case is the definition of geometric degree.

An $\mathbb F_q$-point on a nonfixed top component lies also on its distinct Frobenius conjugate. Thus the same pairwise intersections bound the contribution of such points and the overcount on intersections of fixed components. Lower-dimensional components contribute at most $Dq^{d-1}$. Summing the Lang--Weil errors, using $\sum u\le D$ and the pairwise degree bound, gives the displayed inequality. In dimension zero a geometric point is rational exactly when it is fixed.
\end{proof}

\paragraph{One batch of NP queries.}
We give the precision and nonadaptivity details of approximate counting \cite{Stockmeyer}. For a polynomial-time verifiable set $S\subseteq\{0,1\}^{m}$, let $v=128(B+1)$, where $B\ge1$ is the integer component bound. For each $0\le j\le mv$, choose independent uniformly random affine binary maps from $mv$ bits to $j$ bits and ask whether $S^v$ meets their zero buckets. Each query is in NP. For one map, the bucket count $Z$ has mean $\mu=|S|^v2^{-j}$ and second moment at most $\mu+\mu^2$ by pairwise independence. Hence the nonempty probability is at least $4/5$ if $\mu\ge4$, and at most $1/4$ if $\mu\le1/4$. Majority over independent maps enforces both bounds simultaneously at all relevant indices with probability at least $1-\eta$ using $O(\log((mv+1)/\eta))$ repetitions per index. The index $j=0$ detects emptiness exactly. For nonempty $S$, let $j_*$ be the largest index accepted by a majority. Then
\[
 2^{j_*-2}\le |S|^v\le 2^{j_*+3}.
\]
The lower bound uses acceptance at $j_*$. The upper bound uses rejection at $j_*+1$ or, at the last index, $|S|\le2^m$. The estimate $2^{j_*/v}$ is therefore within a factor $2^{3/v}<1+1/(16(B+1))$ of $|S|$. Comparisons to rational thresholds use integer powers of polynomial bit length.

\begin{proof}[Proof of Theorem~\ref{thm:few-components}]
Take a prime interval $[X,2X]$ large enough that $p\ge4(B+1)$, $p>2(N+1)D^2$ and $8(D+1)^5/\sqrt p\le1/16$ throughout. Lemma~\ref{lem:components-good-prime} permits $\log X=\mathrm{poly}(L)$ with failure probability at most $1/20$: if $A$ is its exceptional integer, the interval contains at most $\log|A|/\log X$ exceptional primes among $\Omega(X/\log X)$ primes. Take $X$ larger than a sufficiently large constant times the uniform upper bound on $\log|A|$. Uniform integer sampling, deterministic primality testing and a polynomial retry cap produce a uniform prime conditional on success, with timeout probability at most $1/20$.

For each $1\le e\le B$, sample a monic irreducible polynomial of degree $e$ over $\mathbb F_p$ by capped rejection and polynomial-time irreducibility testing. The success probability per trial is at least $1/(2e)$. Choose caps making the probability of any timeout at most $1/20$. Give the coefficients of every field element their unique binary representations, rejecting out-of-range encodings. The set of encoded solution tuples is verifiable in polynomial time and has cardinality $M_e$. Construct the approximate counts $\widehat M_e$ simultaneously, allocating total failure probability at most $1/20$ to the hash estimates. All field models and hash maps are sampled before making the single batch of NP queries.

Take the largest $r\in\{0,\ldots,N\}$ such that some $e\le B$ satisfies $\widehat M_e\ge (p^e)^r/2$. If there is no such $r$, return $(-1,0)$. On good randomness an empty support gives only zero counts. For a nonempty support some cycle has length $e\le t\le B$, so $f_e\ge1$ at that index and the test accepts $r=d$. For $r>d$ the normalized true mass satisfies $M_e/q^r\le (B+1/16)/p$ for every $e$ by Lemma~\ref{lem:component-mass}. Even after approximation this is less than $1/2$. Thus $r=d$. At this dimension, every $\widehat M_e/q^d$ differs from $f_e$ by at most
\[
 \frac1{16}+\frac{B+1/16}{16(B+1)}<\frac18.
\]
Round to recover all $f_e$. If $a_j$ denotes the number of cycles of length $j$, Frobenius gives $f_e=\sum_{j\mid e}j a_j$. Recover $a_e$ in increasing order by subtracting proper-divisor terms and dividing by $e$. Return $(d,\sum_{e\le B}e a_e)$. On exceptional tapes the machine may return a default value whenever rounding or inversion is inconsistent. The construction has polynomial bit complexity and bounded error. Independent repetitions and a majority of output pairs preserve nonadaptivity.
\end{proof}

\begin{geocorollary}\label{cor:few-coam}
On nonempty equidimensional supports of supplied dimension with at most $B(L)$ geometric components, testing geometric irreducibility is in promise-$\mathrm{coAM}$. In particular the statement applies to the reduced hypersurface of a nonconstant circuit polynomial of known arity under the same component bound.
\end{geocorollary}
\begin{proof}
On a good prime an irreducible support has $f_e=1$ for every $e$. If there are two distinct components, the least common multiple of their cycle lengths is some $e\le B^2$ at which $f_e\ge2$. Thus for these $e$ the irreducible case always gives $M_e\le (17/16)q^d$, whereas the reducible case gives $M_e\ge(31/16)q^d$ for at least one $e$. A public-coin lower-bound protocol certifies this larger count. Explicitly, apply the zero-bucket test above to the sixteenth Cartesian power of each candidate set, with $j=\lceil\log_2(4((17/16)q^d)^{16})\rceil$ output bits for its hash. In the small case the mean is at most $1/4$. In the large case it is at least $(31/17)^{16}/8>4$. Arthur samples the fields and hashes publicly. Merlin supplies one $e$ and nonempty-bucket witnesses on a majority of its trials. Repetition makes the probability of a false majority over all $e\le B^2$ small. This tests reducibility of the support. For a squarefree polynomial it tests reducibility of the polynomial itself. For protocols on primality of ideals see \cite{GOS}.
\end{proof}

\begin{geocorollary}[One component suffices for a dimension threshold]\label{cor:one-small-orbit}
Fix $B=B(L)\ge1$ polynomial. There is an unconditional promise-$\mathrm{AM}$ protocol whose yes case is that $V$ has a geometric component of dimension at least $k$ with at most $B$ Galois conjugates (including itself), and whose no case is $\dim V<k$. The degrees of all components are unrestricted. Consequently, if a maximum-dimensional component has at most $B$ conjugates, then the exact dimension is in $\mathrm{FBPP}^{\mathrm{NP}}_{\parallel}$, even with arbitrarily many other maximum-dimensional components.
\end{geocorollary}
\begin{proof}
At a good prime the specified orbit remains Frobenius-stable by Lemma~\ref{lem:components-good-prime}. Some $e\le B$ fixes one of its components, of dimension $r\ge k$. For the same large primes as above, that component alone supplies at least $(15/16)q^r$ points over $q=p^e$ by effective Lang--Weil (one point when $r=0$). On a no instance the total grid bound gives $M_e\le Dq^{k-1}\le q^k/4$ for $k\ge1$. For $k=0$ the no instance stays empty. To distinguish the two cases publicly, hash the sixteenth power of each point set to $j=\max\{0,\lceil\log_2(4(q^k/4)^{16})\rceil\}$ bits. The small case has bucket mean at most $1/4$ when $j>0$, and is empty when $j=0$; the large case has nonempty-bucket probability at least $4/5$ when $j>0$, and one when $j=0$. Merlin supplies an index and witnesses for a majority of repeated buckets there. Amplify before taking the union over indices. For the function conclusion, generate the same tests for every $k$ before querying NP and take the largest accepted threshold, or $-1$ if all reject. A single maximum-dimensional orbit witnesses every true threshold.
\end{proof}

\begin{geocorollary}[One prime and one point]\label{cor:one-prime-point}
Fix a polynomial $B(L)\ge1$. For circuit-defined complex varieties of input length $L$, distinguish the empty variety from one with a geometric irreducible component having at most $B(L)$ Galois conjugates, including itself. This promise problem admits an unconditional public-coin protocol with error $2^{-\Omega(L)}$. Arthur's challenge is one polynomial-bit prime $p$. Merlin exhibits a point over $\mathbb F_{p^e}$ for some $1\le e\le B(L)$. The distinguished component can have any dimension or degree.
\end{geocorollary}
\begin{proof}
Use the large-prime sampler of Theorem~\ref{thm:few-components}. On a good prime, Lemma~\ref{lem:components-good-prime} carries the specified Galois orbit to a Frobenius-stable set of at most $B(L)$ geometric components. A cycle of length $e$ supplies a geometrically irreducible component defined over $\mathbb F_{p^e}$. A zero-dimensional such component is a rational point over this field. In positive dimension the effective Lang--Weil estimate used in Corollary~\ref{cor:one-small-orbit} gives at least one point over the same field. Merlin sends a monic irreducible polynomial of degree $e$ over $\mathbb F_p$ and the coordinates of a point in the resulting field representation. Arthur checks irreducibility, the degree bound, and all input equations in polynomial time. On an empty input, good reduction preserves emptiness even over $\overline{\mathbb F}_p$. For the stated error, enlarge the lower endpoint $X$ of the prime interval by a factor $2^L$. The fraction of exceptional primes is $O(\log A/X)$ for the exceptional integer $A$ in Lemma~\ref{lem:components-good-prime}. Testing $O(L\log X)$ independent uniform integers in $[X,2X]$ makes the timeout probability exponentially small as well.
\end{proof}

\subsection{Unrestricted counting for products of binomials}

For univariate polynomials over $\mathbb C$, each distinct root is one geometric
component and one distinct absolute factor. Binary exponents alone suffice to
encode unrestricted Boolean counting.

\begin{geotheorem}\label{thm:binomial-components}
Given positive integers $m_1,\ldots,m_s$ in binary, computing the number of
distinct complex zeros of $\prod_{j=1}^s(X^{m_j}-1)$ is
$\#\mathrm P$-complete under deterministic polynomial-time metric reductions.
In particular, counting distinct absolute factors of a division-free rational
circuit polynomial is $\#\mathrm P$-hard even in one variable.
\end{geotheorem}

\begin{proof}
Set $T=\operatorname{lcm}(m_1,\ldots,m_s)$, with $T=1$ for the empty list.
The bit length of $T$ is polynomial in the input length. Fix a primitive
$T$-th root $\zeta$. A witness is the unique binary encoding of an integer
$0\le k<T$, using a fixed common width. Accept if $T\mid k m_j$ for some $j$.
This counts each root $\zeta^k$ once, proving membership in $\#\mathrm P$.

For hardness let $G$ be a simple graph on $n\ge1$ vertices. Put
\[
 b=n!,\qquad H=2^{n+1}b+1,\qquad
 a_i=2+(ib-1)H\quad(1\le i\le n),\qquad M=\prod_{i=1}^n a_i .
\]
The $a_i$ are pairwise coprime. Indeed $a_i\equiv1\pmod b$ and
$a_i\equiv2\pmod H$, with $H$ odd. A common prime factor of $a_i,a_j$
would divide $(i-j)bH$ and be coprime to $bH$, although $|i-j|$ divides $b$.
All the integers above have polynomial bit length. For every edge $ij$, output
the exponent $M/(a_i a_j)$. Let $Z$ be the number of distinct roots of the
resulting product, and let $\xi$ be a primitive $M$-th root of unity.
For $0\le k<M$, put $S(k)=\{i:a_i\nmid k\}$. The edge binomial vanishes at
$\xi^k$ exactly when $a_i\mid k$ and $a_j\mid k$. Thus $\xi^k$ avoids
all the roots exactly when $S(k)$ is a vertex cover. By the Chinese remainder
theorem each cover $S$ occurs for precisely $\prod_{i\in S}(a_i-1)$ values of
$k$. Every such weight is $1$ modulo $H$, giving
\[
 \#\mathrm{VertexCover}(G)=(M-Z)\bmod H ,
\]
where the right-hand side is the least nonnegative residue and $H>2^n$.

For completeness, the starting graph count admits a one-query metric reduction
from $\#\mathrm{SAT}$. Regard a Boolean formula as a bounded-fan-in circuit.
Use one local truth-table constraint per gate, a unary constraint pinning the
output to one, and a free unary Boolean constraint for each input. For each
of the $r$ constraints form a clique of its satisfying local tuples. Join
tuples from different cliques when they disagree on a shared wire. Independent
sets of size $r$ correspond bijectively to satisfying assignments, since the
gate values are uniquely determined and every input occurs. If the graph has
$v$ vertices and independence polynomial $I(z)=\sum_j c_jz^j$, replace each
vertex by $v+2$ independent copies and each edge by all edges between the
corresponding sets of copies. The number of independent sets in the enlarged
graph is $I(2^{v+2}-1)$. All coefficients are at most $2^v$, so its base-
$(2^{v+2}-1)$ digit in position $r$ is $c_r$. Complementation identifies
independent sets with vertex covers. Composing the two polynomial-time
encodings and their decoding maps uses a single root-count query. Finally,
repeated squaring converts the displayed product into a circuit of polynomial
size.
\end{proof}

Plaisted encoded Boolean formulas by divisors of $X^M-1$ and proved hardness
for the degree of a least common multiple of sparse polynomials~\cite{Plaisted}.
B\"urgisser and Jindal established counting hardness for the real roots of
univariate straight-line programs, using modular arithmetic to recover Boolean
counts~\cite{BJ}. Theorem~\ref{thm:binomial-components} gives a one-query
reduction for distinct complex roots of products of binary-encoded binomials.
This answers the $\#\mathrm P$-hardness question for straight-line-program factor counting posed in~\cite[Chapter~8, p.~106]{ScheibThesis}, under the stated metric reduction. Every nonempty binomial list has the root $1$. A parsimonious reduction from $\#\mathrm{SAT}$ to this family would therefore decide SAT by checking whether the list is empty.

\section{Dimension prediction and witness isolation on hidden affine spaces}\label{sec:flat-dimension}

\textbf{Theorem.} Fix $K=\mathbb C$ with binary rational coefficients, or a fixed finite field $K$. Fix $\beta,\delta\ge0$ with $\sigma=\beta+\delta<1$. The input is an explicit system of homogeneous quadrics in $N$ variables, promised to have a single linear space as its zero set. The origin is supplied. Over a finite field the promise concerns its $K$-points. Over $\mathbb C$ it concerns the reduced support. Suppose there exist constants $c,A>0$ and $N_0$ such that for every promised input of arity $N\ge N_0$, the predictor outputs at most $AN^\beta$ integers on every tape and includes the dimension with probability at least $cN^{-\delta}$. Complexity is polynomial in the binary input length. Such randomized circuit families exist exactly when $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$. Such randomized polynomial-time algorithms exist exactly when $\mathrm{NP}=\mathrm{RP}$. Both lower implications hold for positive-dimensional spaces presented by sparse products of two linear forms.

\textbf{Boolean cones.} Use a scale $h$ and one coordinate per wire of a Boolean circuit. Impose $X(X-h)=0$ on each wire. For an AND gate $Z=X\wedge Y$ use $Z(h-X)=X(Y-Z)=0$. For NOT use $h(Z+X-h)=0$, for constants use $hX=0$ or $h(X-h)=0$, and require $h(Z_{\rm out}-h)=0$. At zero scale every coordinate vanishes. Otherwise division by $h$ recovers the complete accepting trace. The normalized AND selector forces the output to zero or to the second input. Thus an empty circuit gives the origin and a uniquely accepting circuit gives one line, over every field extension. Padding uses $X^2=0$.

\textbf{Mixed cutoff and minimax.} At source length cap $\ell$, pad cones to width $m=\Theta(\ell)$. Choose $t=\lceil\ell^B\rceil$ with $B>\sigma/(1-\sigma)$ and $B>0$. The product of $t$ disjoint cones has arity $N=mt+b$, where $b=1$ adds a free coordinate for the positive-dimensional promise and $b=0$ otherwise. Fix arbitrary distributions on unique and empty sources. Draw a private uniform $J\in\{0,\ldots,t\}$. Sample the first $J$ sources independently from the unique distribution and the rest from the empty distribution. Test whether the list contains $J+b$. Its acceptance is at least $p=cN^{-\delta}$. In the reference experiment all sources are independent unique draws, independent of $J$, so acceptance is at most $AN^\beta/(t+1)$. Since $N^\sigma/t\to0$, the gap is at least $p/2$ for large $\ell$.

Replace the empty slots by unique slots one at a time, skipping the first $J$. Telescoping and averaging fix a slot, cutoff, other sources and tape giving a signed test $D$ with $\mathbb E D(y)-\mathbb E D(z)\ge\eta=p/(2t)$ for $y,z$ sampled from the respective distributions. The gap before averaging is a sum of at most $t$ signed replacement differences. The fixed context leaves only the replaced source as the test input. Complement the acceptance bit to obtain the required sign. Each test has polynomial size, including selection of the predictor for the actual description length. In the finite game with tests as rows and pairs $(y,z)$ as columns, the payoff $D(y)-D(z)$ depends in expectation only on the two marginals. The argument applies to every column distribution. Minimax supplies a row distribution whose mean on every unique input exceeds its mean on every empty input by at least $\eta$. Sampling $O((\ell+1)/\eta^2)$ rows preserves a gap simultaneously on all inputs at the cap by concentration. Hardwire the sample and a separating threshold. Valiant--Vazirani restrictions preserve emptiness and isolate a witness with inverse-polynomial probability. A polynomial list of trials covers all satisfiable inputs at each length by a union bound. Hardwiring the trials and taking the OR of the promise separators gives SAT circuits. This uses the isolation minimax argument \cite{BD}. See Valiant--Vazirani~\cite{VV}.

\textbf{Uniform witness recovery.} Let $C$ have unique witness $w\in\{0,1\}^n$. Draw a uniform binary $a\times n$ matrix $H$, with $a=\lceil B'\log_2(\ell+2)\rceil$ and $t=2^a$. For each bit $j$, take $2^j$ disjoint cone copies for $C(x)\wedge[(Hx)_j=1]$. The product dimension is the integer $Hw$, plus the optional public offset. Pad separately to a common width independent of $H$, so $N\le t\,\mathrm{poly}(\ell,\log t)$. Choose fixed $B'$ large enough that $t/N^\sigma\to\infty$. Subtract the offset, discard invalid entries and draw one surviving entry $Y$ uniformly, using zero for an empty list. Then $\Pr[Y=Hw]\ge(c/A)N^{-\sigma}>2/t$.

For independent uniform $\lambda\in\mathbb F_2^a\setminus\{0\}$, character orthogonality gives

\[
\mathbb E(-1)^{\lambda\cdot(Y-Hw)}
=\frac{t\Pr[Y=Hw]-1}{t-1}.
\]

This is inverse-polynomial correlation. To answer a parity query $r$, sample $\lambda\ne0$ and draw the columns of $H$ independently subject to $H^\top\lambda=r$. For uniform $r$ this restores the product distribution. Output $\lambda\cdot Y$. Fix the oracle's internal tape during a decoding run. An inverse-polynomial fraction of tapes retain at least half the correlation, so Goldreich--Levin list decoding and repetition recover $w$ with constant probability. Uniform choices from sets of non-power-of-two size can use capped rejection sampling with total variation error below $1/(100t)$ per oracle evaluation, preserving inverse-polynomial correlation. Verify every candidate and clock the subroutine on inputs outside its promise. On arbitrary SAT instances apply independent Valiant--Vazirani trials and repeat polynomially often. Verification gives one-sided error even on trials with several witnesses. See Goldreich--Levin~\cite{GL}.

\textbf{Converses.} The complex global-dimension reduction below applies with top degree one. For a linear space over a fixed finite field, dimension at least $j$ has an NP certificate of $j$ linearly independent solutions. The affine variant uses $j+1$ affinely independent solutions. Under $\mathrm{NP}=\mathrm{RP}$, amplified NP-query simulation computes exact dimension with bounded error. Under $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$, use SAT circuits, amplify, and fix the remaining coins simultaneously at each input length. The exact answer yields a singleton list.

\subsection{Finite witness isolation on affine spaces}\label{sec:finite-witness}

Suppose explicit rational quadrics present an affine space $A\subseteq K^N$ that contains a Boolean point. The point and a basis for $A$ are both unknown. An algorithm sees the equations, outputs a filter $U$, and succeeds when $A\cap U$ is finite and nonempty. Its size, including the binary descriptions of all output coefficients and pieces, is polynomial in the input length $L$. Success is measured in the ambient arity $N$ for every input length.

\begin{geotheorem}[Finite witness isolation]\label{thm:finite-witness}
Fix \(K\in\{\mathbb Q,\mathbb R,\mathbb C\}\) and \(0<\varepsilon\le1\). A randomized nonuniform polynomial-size circuit family can append a filter leaving a finite nonempty section with probability \(\Omega(N^{-1+\varepsilon})\) on every promised input if and only if \(\NP\subseteq\Ppoly\), for each of the following output classes.
\begin{enumerate}[label=(\roman*),nosep]
\item Over \(K\), a polynomial-size union of explicit rational affine spaces.
\item Over \(\mathbb Q\) or \(\mathbb R\), a polynomial-size union of projected rational polyhedra \(\{x:\exists y,\ Mx+Dy\le b\}\), with \(y\) ranging over the same field.
\item Over \(\mathbb R\), a polynomial-size union whose pieces may be projected rational polyhedra, projections of a single hypersurface of degree at most three, or projections of common zero sets of at most \(m\) quadrics, for any fixed \(m\ge1\). All polynomials have explicit rational coefficients. The auxiliary variables range over \(\mathbb R\) and count toward the description length.
\end{enumerate}
The same equivalences hold if success requires at most \(k\) points for any fixed \(k\ge1\). In (iii) they already hold for a single unprojected quadratic equation, or a single equation of degree at most three. Hardness holds for sparse input quadrics with coefficients in \(\{0,1,-1\}\).

On the same inputs the \(N\) fixed equations \(x_i(x_i-1)=0\) always leave a nonempty finite set. Over \(\mathbb R\), one fixed quartic achieves the same success by retaining \(A\cap\{0,1\}^N\).
\end{geotheorem}

In (iii) the union is taken after projecting each piece. Intersecting a quadric with the box already selects the full Boolean cube. On \([0,1]^N\), the equation \(\sum_i x_i(1-x_i)=0\) forces each coordinate to be Boolean. A projected intersection of one cubic and one quadric can also specify the cube (Proposition~\ref{realfin-cubic-ellipsoid}).

One affine filter already achieves success $\Omega(1/N)$. Guess $r\in\{0,\ldots,N\}$ uniformly and choose an $r$-by-$N$ integer matrix with entries sampled independently from a grid of size at least $2N+1$. If $r=\dim A$, the determinant on a basis of the direction space is a nonzero polynomial of degree $r$ in the matrix entries. With conditional probability at least $1/2$ the matrix restricts to an isomorphism onto $K^r$, so its kernel meets $A$ in exactly one point. Over the reals one quadratic equation, \(\sum_i(Mx)_i^2=0\), describes the same cut. Thus the lower bound concerns every improvement by a fixed polynomial factor.

\begin{geolemma}[A flag through random Boolean endpoints]\label{lem:finite-private-flag}
Let $K$ be any field, $T\subseteq K^t$, $k\ge1$, and $z$ uniform in $\{0,1\}^t$. Put $F_j(z)=\{u\in K^t:u_i=z_i\text{ for }i>j\}$. Then
\[
 \sum_{j=0}^t\Pr_z[\,1\le |T\cap F_j(z)|\le k\,]<\log_2 k+2.
\]
\end{geolemma}
\begin{proof}
Expose $z_t,\ldots,z_1$ and stop at the first stage with between one and $k$ points. Conditional on the bits exposed at that stage, the probability that some surviving point matches the next $r$ bits is at most $\min(1,k2^{-r})$. If no stage is reached, the contribution is zero. With $m=\lfloor\log_2 k\rfloor$, summing the finite tail gives a bound strictly below $m+1+k2^{-m}$. For $u=\log_2 k-m\in[0,1)$, the inequality $2^u\le1+u$ gives the claim.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:finite-witness}]
Under $\mathrm{NP}\subseteq\mathrm{P/poly}$, Boolean prefix-extension queries find a Boolean point $b$ of $A$ using polynomial-size circuits. Output the single affine space \(x=b\), represented over \(\mathbb R\) by \(\sum_i(x_i-b_i)^2=0\) if one equation is required. The fixed Boolean equations cut out \(A\cap\{0,1\}^N\), as does their sum of squares over \(\mathbb R\).

For the lower bound we first describe the test available on a supplied face, parametrized injectively as $x=a+Mu$ with rational entries. The inverse image of one affine piece is an affine system in $u$. Rational elimination decides whether it is empty, a singleton, or infinite. For a projected polyhedron, substitute $a+Mu$ into its extended formulation and test feasibility. On a nonempty piece, minimize and maximize each coordinate of $u$ by exact rational linear programming \cite{Schrijver}. The projection is a singleton exactly when all coordinate ranges are finite and have zero length. Two distinct points generate infinitely many points by convexity, also over $\mathbb Q$. For a real polynomial piece, substitute the face parameters into its visible coordinates and retain all auxiliary variables. Section~\ref{sec:real-face-tests} gives polynomial-time algorithms that classify the image as empty, finite nonempty, or infinite and list its distinct points when finite. A single projected cubic then contributes at most three points. For a projection of \(m\) quadrics in \(j+a\) variables the finite cardinality is at most \((2+j+a)^{O(m)}\), by component sampling for quadratic maps~\cite{GrPa05}.

The union is finite and nonempty exactly when every piece is finite and at least one is nonempty. On an accepting face its size is bounded by \(K_*\), the sum of the piece bounds, which is polynomial in the padded parent description and the number of face parameters. For the bounded-ambiguity version, enumerate and deduplicate the finite points of all pieces before testing the bound \(k\).

Take Boolean sources at a padded description length $\ell$, each having zero or one satisfying assignment. Pair two ordered sources using a selector $\lambda$. Introduce one scaled variable $W$ per input and gate wire for each source, with scale $h=1-\lambda$ on the left and $h=\lambda$ on the right. Impose $W(W-h)=0$ on every wire, $hZ=XY$ for AND, $Z=h-X$ for NOT, and $W_{\rm out}=h$. Pin unused positions to zero and scale constants by $h$. At zero scale all trace coordinates vanish. At nonzero scale division by $h$ gives a satisfying Boolean trace. Two unique sources with traces $a,b$ therefore define the line
\[
    \lambda\longmapsto(\lambda,(1-\lambda)a,\lambda b).
\]
One unique source paired with an empty source defines its corresponding endpoint. A product of $t$ pairs has fixed padded arity $N=O(t\ell)$, length polynomial in $t,\ell$, and a Boolean point whenever every pair has at least one unique member.

Fix arbitrary source distributions $\mu_Y,\mu_N$ on unique and empty sources, respectively. Choose a uniform $j\in\{0,\ldots,t\}$ and independent uniform $z\in\{0,1\}^t$. In the first $j$ pairs draw both sources independently from $\mu_Y$. For $i>j$, draw side $z_i$ from $\mu_Y$ and its partner from $\mu_N$, independently across pairs. The first $j$ lines and the designated endpoints of the remaining pairs specify a private face that equals the whole mixed zero set. The assumed procedure and the face test thus accept with probability at least $cN^{-1+\varepsilon}$ for a fixed $c>0$.

In the reference experiment all $2t$ sources are independent draws from $\mu_Y$. Condition on these ordered sources and the procedure's random tape. The product's injective affine parametrization $\Phi:K^t\to A$ and $T=\Phi^{-1}(U)$ are independent of $j,z$. The tested face is $\Phi(F_j(z))$. A successful test leaves between one and \(K_*\) points. Taking a uniform polynomial upper bound \(K_*\ge1\) over the allowed padded descriptions, Lemma~\ref{lem:finite-private-flag} bounds reference acceptance by \((\log_2 K_*+2)/(t+1)\). Under a fixed total ambiguity bound \(k\) the numerator is at most \(\log_2 k+2\).

Write $\delta=1-\varepsilon$ and set $t=\lceil\ell^B\rceil$ with $B>0$ and $B>\delta/(1-\delta)$. Then $tN^{-\delta}/\log(t\ell)\to\infty$, and mixed acceptance exceeds reference acceptance by at least $cN^{-\delta}/2$ for large $\ell$. Replace the empty partners one at a time. In each replacement the face uses the trace of the designated opposite partner and never uses a trace of the source being varied. Fixing the remaining sources, the face, and the tape gives a polynomial-size Boolean test. Telescoping and averaging yield a signed advantage $\Omega(N^{-\delta}/t)$ for some such test. The finite minimax and sampling argument for dimension prediction now gives a polynomial-size unique-versus-empty separator for each source length. Valiant--Vazirani restrictions and simultaneous hardwiring give $\mathrm{NP}\subseteq\mathrm{P/poly}$ \cite{BD,VV}.
\end{proof}

\begin{geocorollary}[Boolean unions with polynomially many survivors]\label{cor:finite-boolean}
Let $k(L)\ge1$ be polynomially bounded and polynomial-time computable. Suppose a randomized polynomial-size procedure on Boolean circuit inputs of length $L$ with nonempty affine satisfying sets outputs a union of explicitly listed binary affine filters. If it leaves between one and $k(L)$ witnesses with probability $\Omega(N^{-1+\varepsilon})$ for a fixed $0<\varepsilon\le1$ on every such input, then $\mathrm{NP}\subseteq\mathrm{P/poly}$. The converse gives deterministic singleton isolation. These statements also apply to explicit polynomial-size parity decision trees.
\end{geocorollary}
\begin{proof}
Use Boolean circuits verifying the paired quadratic systems over $\mathbb F_2$. On a supplied face, elimination gives the size $2^r$ of each nonempty affine piece. Reject if one exceeds $k(L)$. Otherwise enumerate its points and deduplicate across pieces to count the union in polynomial time. Lemma~\ref{lem:finite-private-flag} applies with a polynomial upper bound on $k(L)$ over the padded parent lengths. The mixed test uses the actual $k(L)$. The preceding hybrid and the Boolean prefix-search converse apply unchanged. Each accepting path in an explicit parity decision tree specifies one affine piece.
\end{proof}

For singleton isolation, Corollary~\ref{cor:finite-boolean} removes the $\beta$ term in the sufficient condition $\beta+\delta<1$ for at most $N^\beta$ affine pieces in \cite[Corollary~12.5]{BDaffine}. Applying the flag estimate to the entire union allows any number of pieces within the polynomial output budget.

\subsection{Bounded ambiguity for nonlinear cuts}\label{sec:complex-statement}
A nonlinear filter on a parent $H$ consists of additional explicitly represented rational polynomials $D$. The surviving support is $\Zero_{\C}(H)\cap\Zero_{\C}(D)$. Bounded ambiguity means that this support has between one and $k$ distinct points on a successful tape. Success is measured on every promised input, over the procedure's coins. Polynomial resource bounds refer to the binary description length, including every coefficient of the filter. The circuit inputs use formal degree zero for constants, degree one for input variables, maximum at addition, and sum at multiplication. In the explicit quadratic input model the parent equations can also be included verbatim in the output.

\begin{geotheorem}[Complex nonlinear isolation and $k$-bounded Galois-orbit pruning]\label{thm:complex-main}
Fix integers $d\ge 2$ and $k\ge 1$.
There exists a constant $c_1=c_1(d)\ge1$ with the following properties. A filter $D=\I(H;\rho)$ is an explicit list of rational polynomials of degree at most $d$. Write $S(H,D)=\Zero_\C(H)\cap\Zero_\C(D)$ for its surviving points.
\begin{enumerate}[label=(\roman*),nosep]
\item \textbf{Inverse-polynomial witness-length equivalence ($\delta<1/3$).}
  Fix $c>0$ and $0\le\delta<1/3$, with $c\le1$ if $\delta=0$.
  A pruner on division-free rational arithmetic circuits of unrestricted formal degree with nonempty affine complex zero sets achieving $\Pr_\rho[1\le|S(H,D)|\le k]\ge c n^{-\delta}$ uniformly in description length exists \emph{if and only if} $\NP\subseteq\Ppoly$.
\item \textbf{Cube-root boundary.}
  In the same model, there is $C_0=C_0(\I,d,k)$ such that $\Pr_\rho[1\le|S(H,D)|\le k]\ge C_0 n^{-1/3}$ gives $\NP$ circuits of size $2^{O(\log^2 m)}$, and $\omega(n^{-1/3})$ gives size $2^{o(\log^2 m)}$.
\item \textbf{Pure quadratic inputs and pure description-length guarantees ($\delta<1/(2d+3)$).}
  Fix $c>0$ and $0\le\delta<\frac{1}{2d+3}$, with $c\le1$ if $\delta=0$ (in particular, $\delta<1/7$ for pure quadratic inputs and outputs, $d=2$).
  A pruner on pure quadratic systems $H$ (coefficients in $\{0,1,-1\}$) with nonempty affine complex zero sets achieving $\Pr_\rho[1\le|S(H,D)|\le k]\ge c|H|^{-\delta}$ as a function of \emph{description length} $|H|$ alone exists \emph{if and only if} $\NP\subseteq\Ppoly$. This equivalence holds also for a standalone explicit degree-$\le d$ output defining all surviving points, since the output may include the original quadrics.
\item \textbf{Finite pruning with a Boolean vertex.}
   The hardness directions of (i)--(iii) already apply to parents containing a Boolean vertex whose location is not supplied. For (i) and (ii) the hard parent circuits use only $\{0,1,-1\}$ and have formal degree at most $|H|^{c_1}$. On this same subclass, $D=\{x_i(x_i-1):1\le i\le n\}$ gives $1\le |S(H,D)|\le2^n$ with certainty.
\end{enumerate}
In the converse direction, $\NP\subseteq\Ppoly$ unconditionally (without GRH) yields a \emph{deterministic} polynomial-size explicit affine filter (appending only coordinate equations $x_i=0$) isolating a unique point ($k=1$) of every nonempty affine complex zero set defined by division-free rational arithmetic circuits, with no bound on their formal degree.
\end{geotheorem}

The two success exponents use different parameters. In the circuit-input statement $N$ is the number of variables (denoted by $n$ in Theorem~\ref{thm:complex-main}); in the purely quadratic statement $|H|$ is the input length. Appendix~\ref{sec:complex} gives the reduction and the coordinate-zeroing converse. Its modular test uses the bound on the number of distinct points after restriction, together with the quantitative good-reduction theorem~\cite{DOSS}. For unrestricted bounded-degree cuts, $1/3$ is the boundary of this recurrence. Theorem~\ref{thm:linear-prime-bits} shows that every sufficiently short prime can fail on a singleton.
If, upon restriction to the hidden affine space, the coefficient vectors of the degree-two and higher terms of the successful equations span a space of dimension $O(N^\alpha)$, Theorem~\ref{thm:nonlinear-span} reaches every $\delta<\max\{1/3,1-2\alpha\}$. If the input contains an undisclosed rational point of polylogarithmic coordinate bit length and success must retain at least one such point among its at most $k$ survivors, Theorem~\ref{thm:short-rational-witness} reaches every $\delta<1/2$. Theorem~\ref{thm:packed-complex} gives an unrestricted subexponential-size consequence all the way to success $\omega(1/N)$ and a quasipolynomial-size consequence at $\Omega(N^{-1/3}/(\log N)^\lambda)$ for every fixed $\lambda\ge0$. The unrestricted polynomial-size consequence for a fixed $\delta>1/3$ remains open.

\paragraph{Short hidden forms and exact recognition.}
Theorem~\ref{thm:hidden-short-seeds} allows the initial Boolean coordinates
to be arbitrary hidden affine forms with polylogarithmic coefficient bit
length. The reduction searches for one form at a time and tolerates
arbitrary additional equations on successful tapes. With no height bound,
Theorem~\ref{thm:hidden-pencil} gives the same half-exponent range for a
full rational Boolean basis and any fixed number of arbitrary extra
independent quadratic directions. Theorem~\ref{thm:universal-recovery}
shows why removing the bound by an unrestricted search is difficult:
seed recognition and full recovery are each equivalent to polynomial
feasibility over the field of the coefficients sought, even when the
quadrics generate the maximal ideal of the known origin. For rational
forms this gives an equivalence with Hilbert's tenth problem over
\(\mathbb Q\).

\paragraph{Why the output representation matters.}
A circuit with $s$ squarings constructs $a=2^{2^s}$ as a constant, so $x_1-a,x_2,\ldots,x_s$ has a short description of formal degree one. Its support is a singleton. In a standalone explicit system on the same variables defining this point, some output polynomial has a nonzero restriction to the first coordinate axis. After clearing denominators and removing the largest power of $x_1$ dividing it, the resulting integer polynomial has nonzero constant term divisible by $a$. The binary length of such a coefficient is at least $2^s+1$. Clearing all binary rational denominators in a polynomial-length output could only give polynomially many bits. In the appended model the empty filter already preserves this singleton.

\section{Predicting degree and component count when dimension one is supplied}
\label{sec:line-count}

Suppose products of pairs of rational linear forms define a union of $\Delta$ distinct lines through the origin in $\mathbb C^N$, where $1\leq\Delta\leq N$. A general affine hyperplane meets each line in one point and gives different points on different lines, so the reduced geometric degree is $\Delta$. A uniformly random list of $k$ distinct degrees hits any fixed answer with probability $k/N$. Exact geometric degree and enumerative counting have established counting-complexity results. See Bürgisser--Cucker~\cite{BC} and Cai--Hemachandra~\cite{CaiHem}.

\textbf{Split quadratic trace cone.} For each Boolean circuit, use a scale $h$, one coordinate $X$ per wire and the equations $X(X-h)=0$. For an AND gate with inputs $X,Y$ and output $Z$, impose

\[
Z(h-X)=0,\qquad X(Y-Z)=0.
\]

At scale one, $X=0$ forces $Z=0$ and $X=1$ forces $Z=Y$. For NOT impose $XZ=0$ and $(h-X)(h-Z)=0$. Constants and output acceptance use $hX=0$ or $h(X-h)=0$. At scale zero all wires vanish. The support therefore contains the origin and exactly one line for each accepting trace. Every product uses at most three coordinates. Each factor is a coordinate or a coordinate difference up to sign. The construction works over every field and applies also to the products of cones in the dimension theorem.

\textbf{Theorem.} Let $1\leq k(N)\leq N$. Suppose that at every sufficiently large arity, on every input of the stated class, a randomized predictor lists at most $k(N)$ integers per tape and contains the correct degree with probability at least

\[
\frac{k(N)}{N}+N^{-c}
\]

for some fixed $c>0$. A polynomial-time predictor implies $\mathrm{NP}=\mathrm{RP}$. A polynomial-size predictor implies $\mathrm{NP}\subseteq\mathrm{P}/\mathrm{poly}$. The implications already hold for $O(N)$ split products as above and lines with directions in $\{0,1\}^N$.

\textbf{Proof.} Let $C$ have description length $\ell$ and unique witness $w\in\{0,1\}^n$. Take $a=\lceil3\log_2(\ell+2)\rceil$ and $t=2^a$. Given an $a$-by-$n$ binary matrix $H$, build a verifier on $(x,s)$ accepting if $C(x)=1$ and $\operatorname{int}(s)\leq\operatorname{int}(Hx)$. The matrix product uses $\mathbb F_2$, and $\operatorname{int}$ interprets $a$ bits as an integer between zero and $t-1$. A fixed layout for all $H$ uses $O(\ell+an)$ wires. The accepting inputs are $x=w$ and exactly $1+\operatorname{int}(Hw)$ possible seeds $s$. Their Boolean traces are distinct at scale one. Pad the resulting cone with coordinates pinned by squares to precisely $N=t$ variables. Its degree is $1+\operatorname{int}(Hw)$.

Discard invalid and repeated guesses, choose a remaining guess uniformly, and subtract one. Return zero on an empty list. For uniform $H$ the resulting $a$-bit string $Y$ has $\Pr[Y=Hw]\geq p/k$, where $p$ is the guaranteed success and $k=k(N)$. For an independent nonzero uniform $\lambda\in\mathbb F_2^a$, character orthogonality gives

\[
\mathbb E(-1)^{\lambda\cdot(Y-Hw)}
 =\frac{t\Pr[Y=Hw]-1}{t-1}
 \geq\frac{t}{t-1}\left(\frac pk-\frac1t\right).
\]

On an inner-product query $r\in\mathbb F_2^n$, draw $\lambda\ne0$ and sample $H$ uniformly subject to $H^\top\lambda=r$. In each column one bit with nonzero coefficient in $\lambda$ is determined by the others. Return $\lambda\cdot Y$. Uniform $r$ restores the displayed law, giving inverse-polynomial correlation with $r\cdot w$. Polynomial-time samplers with a timeout can make the statistical error less than a quarter of this lower bound. Fix the oracle tape during each Goldreich--Levin decoding run. With inverse-polynomial probability, its deterministic oracle retains at least half the average correlation. The decoder then lists $w$ with constant conditional probability. Verify every returned assignment and apply Valiant--Vazirani isolation to arbitrary SAT instances. Repeated trials give one-sided bounded error. With polynomial advice for the predictor, amplification and fixing the coins at each source length give polynomial-size SAT circuits. See Goldreich--Levin~\cite{GL} and Valiant--Vazirani~\cite{VV}.

\textbf{Exact computation on the promise.} Choosing one factor from each product gives a rational subspace contained in the input union. For each component line, choose a factor of every product vanishing identically on the line. Their intersection equals the line because a subspace of dimension at least two cannot lie in a finite union of lines. Normalizing the first nonzero coordinate to one yields a rational vector whose coordinates have polynomial bit length by Cramer's rule on $N-1$ independent rows. A verifier checks the uniquely encoded normalized vector and the original equations, giving exactly one Boolean witness per line. Asking in parallel for $j$ distinct witnesses, for $1\leq j\leq N$, recovers the exact degree. Thus $\mathrm{NP}\subseteq\mathrm{P}/\mathrm{poly}$ gives deterministic polynomial-size exact computation. Under $\mathrm{NP}=\mathrm{RP}$ the uniform exact-value algorithm attains error at most $2^{-q(L)}$ for any fixed polynomial $q$ in the description length $L$. This supplies a uniform converse for numerical targets at most $1-2^{-q(L)}$.

\textbf{Independent directions.} If the input lines must have linearly independent directions, the same collapse follows from

\[
p(N)\ \geq\ \frac{k(N)}N+k(N)N^{-2+\eta}
 \qquad(0<\eta<1\text{ fixed}).
\]

In particular a fixed relative improvement $(1+\varepsilon)k(N)/N$ suffices. Set $a=\lceil A\log_2(\ell+2)\rceil$ with fixed $A>2/\eta$. Append the squarefree monomials $m_J(s)=\prod_{j\in J}s_j$ to the trace. The scale and input bits give the empty and singleton monomials at scale one. Each of the other $t-a-1$ monomials needs one AND gate, using a smaller monomial and one bit. On a seed of support $S$, the row of values is $([J\subseteq S])_J$. The matrix of all $t$ seeds versus the $t$ monomials is unit triangular in subset-size order, with the same order for rows and columns. Every subset of rows is independent, including whichever seeds are accepted. The arity now satisfies $N=t+O(\ell+an)$, so $N-t=o(N^\eta)$. Discard guesses above $t$ and observe

\[
\frac pk-\frac1t
 \geq N^{-2+\eta}-\frac{N-t}{Nt}
 \geq \tfrac12N^{-2+\eta}.
\]

The same decoder therefore recovers a witness.

\textbf{Dimension of an affine flat with no point supplied.} Use the dehomogenized split equations for $C(x)=1$ and its computed bits $b=Hx$. Attach $2^j$ variables to bit $b_j$, imposing $(1-b_j)y_{ji}=0$ for each. On a unique input the trace is fixed and exactly $\operatorname{int}(Hw)$ variables are free. The result is one affine flat in $N=t-1+O(\ell+an)$ variables. The same choice of $A$ gives inverse-polynomial decoding correlation already for $p(N)\geq k(N)/(N+1)+k(N)N^{-2+\eta}$. In particular $(\log N)/N$ success on a single guess suffices. The construction works over $\mathbb C$ and over every fixed finite field. A supplied point would expose the witness in its wire coordinates. For explicit complex quadrics, dimension $N$ can be recognized by testing every input equation for the zero polynomial. On the other inputs a random $k$-subset of $\{0,\ldots,N-1\}$ succeeds with probability $k/N$ when $k\leq N$.

\section{Recovering the affine hull of a convex tropical linear support}

Let $P\subseteq\mathbb R^n$ be a nonempty, ordinarily convex support given by rational tropical affine linear bend equations in the finite chart $x_0=0$. At a supplied rational feasible point $p$, its ordinary dimension and affine hull are computable in deterministic polynomial time. This includes any unknown injective affine image of a cube having such a presentation.

For each row retain its indexed terms attaining the minimum at $p$. A direction $v$, with $v_0=0$, is feasible for all sufficiently small positive displacements precisely when the least direction label among the active terms is tied in every row. Thus the tangent cone $T$ is a union of faces of the braid arrangement $v_i=v_j$; inactive terms have positive slack. For each active term $a$ in a row $S$, make the Horn implication $S\setminus\{a\}\Rightarrow a$, replacing each term by its coordinate label after removing the indexed occurrence. This convention handles repeated labels and assigns constants label zero.

There is a tangent direction with $v_i<v_j$ exactly when $i\notin\operatorname{cl}(\{j\})$, where closure is Horn forward chaining. In one direction the high set $\{a:v_a>v_i\}$ contains $j$, excludes $i$, and is closed because a unique low term would violate a bend. Conversely, for a closed set $H$, the two-level vector $\mathbf1_H-\mathbf1_H(0)\mathbf1$ is tangent. Compute all singleton closures, and identify $i,j$ whenever each lies in the other's closure. These are exactly the coordinate equalities holding throughout $T$.

In fact these equalities define the entire linear span of $T$ for \textbf{every} such support. Singleton entailment is a preorder. On its $c$ equivalence classes the indicators of the principal closures form the incidence matrix of the quotient partial order. A linear extension orders this matrix unitriangularly, so the indicators span all class-constant vectors. Subtracting the anchor coordinate produces feasible directions spanning the $c-1$ dimensional chart subspace. For ordinarily convex $P$, the convex cone $T$ spans $\operatorname{aff}(P)-p$, so $\dim P=c-1$. Its affine hull is cut out by $x_i-x_j=p_i-p_j$ within each class. For a general support this computes the linear span of the local tangent; the dimension of the tangent itself can be smaller.

Without a supplied point, multiply all coordinates and constants by a common denominator. A nonempty active cell is defined by integer difference constraints, with absolute constants at most $2W$ if $W$ bounds the scaled coefficients. Shortest-path potentials, translated to anchor zero, give an integer solution in $[-2(n+1)(W+1),2(n+1)(W+1)]^n$. Impose this box and binary-search the least feasible integer upper bound for each coordinate in succession, pinning the recovered value. Every feasible system with these integer pins and bounds has an integral solution by coordinatewise flooring. Pins, bounds, and bends are tropical linear inequalities, whose finite-chart feasibility reduces to mean-payoff games. Rescaling the recovered point and applying the marked algorithm gives exact dimension and affine hull in $\mathrm{FP}^{\mathrm{MPG}}$. See Akian--Gaubert--Guterman~\cite{AGGut}.

In particular, on the nonempty ordinary-convex promise, the same short feasible point is an NP certificate for either answer to every dimension threshold: deterministic forward chaining recovers the unique correct value from any such point. These predicates belong to $\mathrm{promise}$-$(\mathrm{NP}\cap\mathrm{coNP})$. The geometry of tropical and ordinary convexity and earlier active-set descriptions of tropical tangent directions provide the background for this calculation. See Joswig--Kulas~\cite{JoswigKulas}, Grigoriev--Podolskii~\cite[Theorem~15]{GP} and Allamigeon--Gaubert--Goubault~\cite{AGGou}.

\textbf{A single isolating cut on compact supports.} For any nonempty compact support of rational tropical affine linear bends, ordinary convexity is unnecessary. Coordinate minima $m_i$ are attained and, after scaling, integral by flooring. Every closed cell obtained by choosing a tied minimizing pair in each row is bounded. Its vertices are given by tight difference constraints connecting every coordinate to the anchor, so the same box bounds all extrema. Compute each $m_i$ by a separate mean-payoff feasibility threshold search. Coordinatewise minimum preserves the bend equations: the minimum row value of the two input vectors comes from a row attaining it at least twice. Taking minima of the finitely many coordinate minimizers gives $m=(m_i)$ in the support. Since $x_i\ge m_i$ there, the binomial bend $\min\{\sum_i x_i,\sum_i m_i\}$ cuts out exactly $m$. In the original coordinates it has degree $n$ and two monomials for $n\ge1$.

\subsection{A point versus a positive-dimensional tropical linear prevariety}

Work with rational tropical linear equations, finite real coordinates and one shared projective anchor $x_0=0$. An affine constant uses the anchor. The solution set is a finite polyhedral complex and is tropically convex: tropical segments between its points stay feasible. Thus any nonsingleton nonempty solution set has positive dimension. The NP-completeness of testing a variable dimension threshold concerns a different decision problem. See Grigoriev--Podolskii~\cite[Section~2 and Theorem~19]{GP}.

At a supplied point, the local span formula above decides whether there is a nonconstant tangent, even for an ordinarily nonconvex support: the test is whether there are at least two closure classes. Tropical convexity gives a piecewise-linear path from that point to any second solution, hence a nonzero feasible tangent at its start. The single-point test therefore runs in deterministic polynomial time.

\textbf{Without a supplied point, polynomially many mean-payoff queries suffice.} Multiply coefficients and coordinates by a common denominator of polynomial bit length. Take two copies $x,y$ sharing the anchor. Choosing a tied pair in each row gives integral difference-constraint polyhedra. If $x_j-y_j$ is positive somewhere on a product cell, its supremum is an integer or $+\infty$, by total unimodularity. Thus it suffices to test feasibility with $x_j-y_j\ge1$ for each $j$, interchanging the copies as necessary. A bend row requires each term to be at least the minimum of its competitors, so these are finite-vector min-plus feasibility queries. See Akian--Gaubert--Guterman~\cite[Corollary~3.4]{AGGut}.

A polynomial-time gadget sending empty Boolean sources to points and unique sources to positive-dimensional sets would therefore put SAT in $\mathrm{RP}^{\mathrm{MPG}}$ by Valiant--Vazirani isolation. Empty inputs always reject. Mean-payoff games have NP certificates for both answers, so Merlin can certify every answer on Arthur's amplified random computation, including a rejecting transcript. This puts UNSAT in AM and gives $\mathrm{NP}\subseteq\mathrm{coAM}$. A gadget supplying the feasible point would give $\mathrm{NP}=\mathrm{RP}$. See Grigoriev--Podolskii~\cite[Section~2.1]{GP} and Valiant--Vazirani~\cite{VV}.

\section{Jacobian regularization and quadratic least squares}

\textbf{Regularization at a supplied point.} Let rational homogeneous quadrics define a complex linear space $S\subseteq\mathbb C^N$ of dimension $d$. Suppose a randomized procedure outputs a list of division-free rational arithmetic circuits $G$ in the original coordinates. Assume that on every promised input, with probability at least $cN^{-\delta}$, the complex zero set of $G$ equals $S$ and

\[
d\le \operatorname{nullity} J_G(0)\le d+A N^\beta
\]

for fixed $c,A>0$ and $\beta,\delta\ge0$ with $\beta+\delta<1$. A polynomial-size procedure implies $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$. A uniform polynomial-time procedure implies $\mathrm{NP}=\mathrm{RP}$.

Every output equation vanishing on $S$ has derivative zero along $S$ at the origin, giving the lower inequality. To compute the nullity, differentiate the output circuits gate by gate. Gaussian elimination on the resulting matrix uses polynomially many rational operations and pivot tests. Represent each rational as a pair of integer straight-line programs with shared gates, checking every pivot before division. The zero test for an integer straight-line program belongs to $\mathrm{coRP}$. With fresh amplified tests, conditional on any output $G$, all pivot decisions are correct with probability at least $9/10$. From the computed nullity $b$, list the integers from $\max(0,b-\lceil A N^\beta\rceil)$ to $b$. The list covers $d$ with probability at least $(9/10)cN^{-\delta}$. If needed for uniform computation, increase $\beta$ to a rational exponent below $1-\delta$. The dimension theorem applies. In particular, a regular presentation at the origin, for which the nullity equals $d$, suffices with success $N^{-1+\varepsilon}$ for any fixed $0<\varepsilon<1$. See Allender, Bürgisser, Kjeldgaard-Pedersen and Miltersen~\cite{ABKM}.

\textbf{Dimension of the minimizer space.} Given homogeneous rational quadrics $q_i$, define the real least-squares loss $F(x)=\sum_i q_i(x)^2$. Its minimum is zero, attained at the supplied origin. On the Boolean-cone products in the dimension theorem, each block over $\mathbb R$ is either the origin or a real line with a Boolean trace direction. The real minimizers therefore form a single linear space $S$ of the encoded dimension, also when a free coordinate is appended. The same list-size and success bounds for $\dim S$ imply the same uniform or nonuniform collapse. This conclusion holds even for residuals $q_i=\ell_i m_i$ given as products of two rational linear forms. Such a residual equals $((\ell_i+m_i)^2-(\ell_i-m_i)^2)/4$, a difference of two squared linear measurements.

Euler's identity $x^\top\nabla F(x)=4F(x)$ shows that every real stationary point is a global minimizer. Thus the conclusion also applies to the dimension of the equilibrium space of $\dot x=-\nabla F(x)$. The Hessian $\nabla^2F(0)$ is identically zero for every such homogeneous quartic, independent of $\dim S$. Earlier work used quartic forms to establish hardness of deciding asymptotic stability of cubic vector fields. See Ahmadi and Parrilo~\cite{AhmadiParrilo}.

For explicitly factored residuals there is an elementary converse on the real-linear-space promise. Choose one factor per row. The common real zero set is the finite union of the kernels specified by these choices. Some kernel equals $S$, because a finite union of proper linear subspaces cannot cover a real vector space. Thus $d\ge j$ has an NP certificate consisting of a factor choice whose rational coefficient matrix has rank at most $N-j$. Simulating these queries under either collapse gives the corresponding exact-dimension upper bound.

\section{Global dimension and geometric top degree}
\label{sec:top-degree}

Let $V\subseteq\mathbb C^N$ be the common zero set of division-free circuits with binary rational constants and total encoding length $L$. Take $N\le L$ explicitly represented coordinates. For nonempty $V$, write $d=\dim V$ and let $\Delta$ be the sum of the degrees of the $d$-dimensional irreducible components of its reduced support. Set $(d,\Delta)=(-1,0)$ for the empty set.

\textbf{Theorem.} If $\Delta\le B(L)$ for a fixed known polynomial $B$, one randomized polynomial-time algorithm recovers $(d,\Delta)$ with a nonadaptive batch of Boolean NP queries. The threshold $d\ge k$ has a public-coin AM protocol, including feasibility at $k=0$. Both statements are unconditional. The lower-dimensional components may have exponential total degree.

\subsection{The exceptional flags}

Write $Y_j$ for the reduced union of the projective closures of the $j$-dimensional affine components, and $D_j=\deg Y_j$, so $D_d=\Delta$. A nonempty $Y_j$ has a Chow form $C_j$, homogeneous of degree $D_j$ in each of $j+1$ hyperplane coefficient blocks. Its vanishing means that the hyperplanes have a common point on $Y_j$. Sample $N+1$ affine linear forms independently by sampling all their coefficients, including the constant terms. Regard the rows as projective forms in $X_0,\ldots,X_N$, with $X_0=0$ the hyperplane at infinity. For the proof put $U=(H_1,\ldots,H_d)$, $A=H_{d+1}$, and $P(t)=C_d(U,tX_0-A)$. The algorithm does not need $d$ or the Chow forms to sample the rows. See Jeronimo--Krick--Sabia--Sombra~\cite[Section~1.1]{JKSS}.

Define the polynomial

\[
G=C_d(U,X_0)\,P(0)\,\operatorname{Disc}_t(P)
       \prod_{j<d:\,D_j>0} C_j(H_1,\ldots,H_{j+1}).
\]

Use discriminant one in degree one. Over characteristic zero a general complementary plane meets $Y_d$ transversely in $\Delta$ distinct affine points. A further form takes distinct nonzero values on them, and the lower-dimensional closures are missed by their indicated prefixes. Thus $G\ne0$ as a polynomial. At any flag with $G\ne0$, the leading coefficient excludes intersection at infinity and therefore excludes a positive-dimensional projective intersection. The discriminant gives $\Delta$ distinct values of $A$, each realized by an affine intersection point. Bézout bounds the number of points by $\Delta$. The constant coefficient makes the next cut empty. This is the usual affine degree convention, including for mixed-dimensional sets. See Bürgisser--Cucker~\cite[Definition~5.1 and Lemma~5.6]{BC}.

The \textbf{exact total degree of this product} is

\[
(2d+1)\Delta^2+\sum_{j<d}(j+1)D_j.
\]

Indeed its discriminant has degree $2\Delta(\Delta-1)$ in each of the first $d$ blocks. In the final block it has degree $\Delta(\Delta-1)$, since replacing $A$ by $cA$ sends $P(t)$ to $c^\Delta P(t/c)$. The leading and constant coefficients contribute $d\Delta$ and $(d+1)\Delta$. These multihomogeneous degrees add in the nonzero product.

If $g$ graph equations have degree two, the entire quadratic gate graph with the output equations imposed has sum of component degrees at most $2^g$ by affine Bézout. Its coordinate projection onto the original variables is an isomorphism and, as a linear projection, cannot increase geometric degree componentwise. Thus $\sum_jD_j\le2^g$, with $g\le L$, and $\deg G\le(2N+1)4^g+N2^g=2^{O(L)}$. Sampling integer entries from a power-of-two grid larger than this last bound divided by $\varepsilon$ gives flag failure at most $\varepsilon$, using $O(L+\log(1/\varepsilon))$ bits per entry. Exponential dependence on gate count can occur even for $\Delta=1$: $y(y-1)=(y-1)(x^{2^g}-1)=0$ gives a line and $2^g$ isolated points. Passing through any one of these points generically makes the first cut contain two points. See Krick--Pardo--Sombra~\cite[Section~2.1]{KPS}.

\subsection{Closed points on a component of bounded degree}

\begin{geolemma}[Degree and height of a closed point]\label{lem:closed-point-orbit}
Let \(W\) be the union of one Galois orbit of geometric irreducible
components of \(V\), all of dimension \(r\), and put \(b=\deg W\) in the
original coordinates. There are \(r\) affine hyperplanes with integer
coefficients of \(O(L)\) bits whose intersection cuts \(W\) in \(b\)
distinct points, each isolated in the section of \(V\). For each such
point \(\xi\), let \(\widetilde{\xi}\) be its gate-graph lift,
\(K=\mathbb Q(\xi)\), and \(h\) the absolute logarithmic Weil height.
Then
\[
 [K:\mathbb Q]\le b,\qquad
 [K:\mathbb Q]\,h(1:\widetilde{\xi})\le 2^{O(L)}.
\]
The other components of \(V\) may have any dimension or degree.
\end{geolemma}
\begin{proof}
Apply the preceding Chow-form test to \(W\) in the original coordinates.
In addition, for every geometric component \(C\) outside \(W\) and every
irreducible component \(Y\) of \(W\cap C\), require the Chow form of
\(\overline Y\) to be nonzero on the first \(\dim Y+1\) rows. Since
\(\dim Y<r\), this excludes all such intersections from the section.
Write \(M\) for the sum of the degrees of the geometric components of
\(V\). Affine B\'ezout gives \(\sum_{C,Y}\deg Y\le bM\). Thus the
additional avoidance conditions have total degree at most \(rbM\).
Together with the degree bound \((2r+1)b^2\) for the test on \(W\),
this gives a nonzero test polynomial of degree \(2^{O(L)}\).
An integer grid larger than that degree contains a good flag.
For \(r=0\) the orbit already consists of isolated points.
The finite section of \(W\) is defined over \(\mathbb Q\), so it contains
every conjugate of each of its points. This proves the field-degree bound.
Rational gate evaluation gives \(\mathbb Q(\widetilde{\xi})=K\).

Adjoin the slice equations to the integer gate equations. The resulting
system has degree at most two in \(m=O(L)\) variables, with logarithmic
coefficient height \(H=O(L)\). Use the normalized canonical height of
\cite[\S2.3 and Lemma~2.8]{DOSS}, for which affine \(m\)-space has
height zero. Applied to affine space, their arithmetic B\'ezout estimate
bounds the sum of the heights of all components of the reduced sliced
graph by \(m2^{m-1}(H+2\log(m+1))\). Each component has nonnegative
height. The isolated orbit of \(\widetilde{\xi}\) contributes exactly
\([K:\mathbb Q]h(1:\widetilde{\xi})\). This argument allows
positive-dimensional components elsewhere in the slice and multiplicities
in the input equations. For example, a chain of \(s\) squarings defining
the rational point \(2^{2^s}\) has logarithmic height at least
\(2^s\log 2\) even when \(b=1\).
\end{proof}

When \(b\) is polynomially bounded, this point gives a direct arithmetic
proof of the one-prime feasibility protocol on that promise. Let
\(\mathfrak d\) be the common denominator ideal of all coordinates of
\(\widetilde{\xi}\) in \(K\). The finite-place terms in the Weil height
give \(\log {\rm N}_{K/\mathbb Q}\mathfrak d\le
[K:\mathbb Q]h(1:\widetilde{\xi})\). Away from the prime divisors of
this norm and the input denominators, reduction at any prime of \(K\)
above \(p\) supplies a point over \(\mathbb F_{p^e}\) with \(e\le b\).
The ensuing empty-system reduction bound gives soundness. This proof
uses the degree of the whole orbit; the protocol for an orbit of small
cardinality also covers components of exponential degree.

\subsection{One prime for the whole flag}

Impose each row on the \textbf{original coordinates}, then retain the gate variables to represent the resulting equations by an integer system of degree at most two. For a literal $a/q$, use $qz-a=0$ and exclude primes dividing the product $Q$ of literal denominators. Each solution has exactly one gate extension over every remaining field. Add a dummy $z=0$ if necessary to supply a variable and a positive-degree equation. The number $m$ of variables and maximum number $s$ of equations are $O(L)$. The maximum logarithmic coefficient height $h$ is $O(L+\log(1/\varepsilon))$.

For integer polynomials in $m\ge1$ variables having finitely many distinct complex affine zeros, D'Andrea--Ostafe--Shparlinski--Sombra bound the logarithm of a bad-prime integer, for degree at most two, by

\[
U=(11m+4)2^{3m+1}h+(55m+99)2^{3m+2}\log((2m+5)s).
\]

Outside its prime divisors the number of distinct affine zeros over $\overline{\mathbb F}_p$ is preserved. The theorem includes zero zeros and requires neither a radical ideal nor a square system. Conditional on a good flag, apply it only to the $d$-prefix and the empty $(d+1)$-prefix, or just to the zeroth prefix if $V$ is empty. The product of the relevant integers and $Q$ has logarithm at most $2U+\log Q$. In a dyadic interval $[R,2R)$ at most $(2U+\log Q)/\log R$ primes divide this product, among $\Omega(R/\log R)$ primes. Thus $O(L+\log(1/\varepsilon))$-bit primes suffice for error $\varepsilon$, uniformly over the sampled flag. Uniform sampling with primality testing and a polynomial retry cap adds arbitrarily small timeout error. See D'Andrea--Ostafe--Shparlinski--Sombra~\cite[Theorem~2.1]{DOSS}.

For $d=N$, the extra $(N+1)$-st row can be omitted from the modular test because no later prefix is queried. For $d=0$, the critical prefix is the original input without any rows. Nilpotent structure and multiplicities in the presented ideal have no effect on either the geometric point count or the unique extension to gate coordinates.

\subsection{Boolean witnesses and exact recovery}

For each $1\le e\le B$, publicly sample one monic irreducible over $\mathbb F_p$ of degree $e$ to present $K_e=\mathbb F_{p^e}$. Independent monic candidates have success probability at least $1/(2e)$, and Frobenius powering and gcds verify irreducibility in polynomial time. Cap retries to bound the total failure probability. For each prefix the Boolean verifier accepts a canonically encoded pair $(e,x)$ if $x\in K_e^N$ satisfies the equations and its Frobenius period is exactly $e$. For the period test require $x^{p^{e/r}}\ne x$ coordinatewise as vectors for every prime divisor $r$ of $e$; one differing coordinate suffices. Fix all padding to zero. Each geometric orbit of length $e$ contributes exactly $e$ strings in its unique field slot.

On good coins the critical prefix therefore has exactly $\Delta$ witnesses, since no orbit there exceeds $\Delta\le B$. All later prefixes are empty by nesting. Query in parallel, for each prefix $j\le N$ and $1\le b\le B$, whether its verifier has $b$ distinct accepting strings. The largest accepted $j$ gives $d$; the largest accepted $b$ there gives $\Delta$. If none accepts, return $(-1,0)$. The first $d$ sampled rows also give an explicit complementary affine slice with exactly $\Delta$ complex points. For $d\ge k$, Merlin supplies one witness for some prefix $j\ge k$. The same good event proves completeness and soundness, independently of the counts at earlier prefixes. Choosing the error budgets to sum to less than $1/3$ completes both bounds.

\subsection{Complementary slices and finite root counts}

For a nonempty affine $d$-flat over $\mathbb C$, the degree is one, and the computed complementary slice meets it in precisely one point. Over a fixed finite field, $d\ge j$ has a Boolean NP witness consisting of $j+1$ affinely independent solutions, including a base point. Search-to-decision recovers an affine basis using polynomially many such witness-prefix queries. Select $d$ standard coordinate projections independent on the direction space and set those coordinates to zero. Their restriction from the affine flat is an affine isomorphism onto $\mathbb F_q^d$, so the complementary slice meets the flat in one point. Amplification and ordinary hardwiring on each input length give deterministic polynomial-size dimension and complementary-slice circuits under $\mathrm{NP}\subseteq\mathrm{P/poly}$, while $\mathrm{NP}=\mathrm{RP}$ gives uniform exact answers with bounded error. Conversely a correct complementary slice reports its codimension, and hence determines the dimension of the flat.

For $d=0$ the orbit verifier gives a randomized reduction to Boolean circuits preserving the \emph{exact number} of geometric roots on its good tapes. Conversely Boolean gate equations without a free homogenizing scale give exactly one complex point for each accepting Boolean trace. In particular, under the promise of at most one complex point, the degree-one extension slot alone suffices. This gives an unconditional public-coin protocol for the unique-root question posed by Scheiblechner as Open Problem 10 in the ICERM report. See Grochow--Rusek~\cite{GrochowRusek} and Garg--Oliveira--Saxena~\cite{GOS}.

\section{Real moment relaxations can miss every linear equation}

\textbf{Theorem.} For infinitely many $N$, a deterministic construction gives $O(N)$ rational homogeneous quadrics on $N$ variables. Each is supplied as the product of two linear forms involving at most five variables in total. Their only complex zero is the origin. After adding the real unit-ball constraint, there is still a degree-$cN$ pseudoexpectation with order-one moment matrix $\operatorname{diag}(1,I_N/N)$, for an absolute $c>0$. Every nonzero homogeneous linear form has minimum real-radical certificate degree $\Theta(N)$. The same construction gives a constant additive gap for a scaled quartic optimization problem on the unit sphere.

Here a degree-$D$ pseudoexpectation is a linear functional on polynomials of degree at most $D$, equal to one at the constant one, nonnegative on squares, and zero on all multiples of the input equations within the degree bound. For a ball constraint it must also be nonnegative on every admissible square times $1-\|X\|^2$. The real-radical certificate for a polynomial $L$ is an identity $L^{2m}+\sum_j q_j^2=\sum_i b_i f_i$, with $m\ge1$. Its degree bounds every individual term on both sides. Maximum-rank moment kernels have been used to compute real radicals of finite real varieties. The theorem quantifies how long their order-one blocks can lack a kernel. See Lasserre, Laurent and Rostalski~\cite{LLR}.

\subsection{Split equations and their cut moments}

Use the explicit 4-regular graph family from the finite-field section. Its graphs have odd order $n$, edge expansion $|\partial U|\ge\eta|U|$ for $0<|U|\le n/2$, and no cut of one or two edges. Write $N=2n+1$ and $X=(h,(Y_e)_{e\in E})$. For each edge $e$ and vertex $v$, use

\[
f_e=(Y_e-h)(Y_e+h),\qquad
  f_v=(S_v-2h)(S_v+2h),\qquad
  S_v=\sum_{e\ni v}Y_e.
\]

If $h=0$, all edge coordinates vanish. Otherwise each $Y_e/h$ is a sign. Four signs sum to $2$ or $-2$ precisely when their product is $-1$. The product of the vertex conditions counts every edge twice and would give $1=(-1)^n$. Thus the origin is the only complex zero. The following functional is a direct form of the cut construction for graph Tseitin equations. See Grigoriev~\cite[Section~3, Corollary~1]{Grigoriev}.

Take an even $4\le D\le\eta n/8$. Reduce sign monomials by $y_e^2=1$ and write $y_F=\prod_{e\in F}y_e$. Define $P(y_F)=0$ for noncuts. If $F=\partial U$, take the smaller side and set $P(y_F)=(-1)^{|U|}$. For $|F|\le D$, this side is unique and has size at most $D/\eta\le n/8$. In the moment matrix on squarefree monomials of degree at most $D/2$, indices $A,B$ interact exactly when $A\triangle B$ is a cut. This partitions the matrix into blocks. Within each block $M_{AB}M_{BC}=M_{AC}$, since the symmetric difference of the first two smaller sides has size at most $n/4$ and gives the smaller side for the third cut. Each diagonal entry is one, so every block is a positive semidefinite rank-one sign matrix.

Let $s=N^{-1/2}$, independently sample a uniform sign $\sigma$, and substitute $h=s\sigma,\ Y_e=s\sigma y_e$. Averaging $P$ over $\sigma$ preserves positivity and degree. It satisfies all the edge equations. Modulo those equations $f_v=2\sum_{\{e,f\}\subseteq E(v)}Y_eY_f$. Group the six terms into three complementary pairs. After multiplication by any monomial of degree at most $D-2$, the reduced supports in each pair differ by $\partial\{v\}$. Either both are noncuts, or toggling $v$ takes one smaller side to the other and reverses its sign. Thus every admissible multiple of $f_v$ has expectation zero. Each pseudo-coordinate has square $s^2$ under all admissible multipliers. This gives $\|X\|^2=1$ through degree $D$ and ensures feasibility for the ball. All first moments vanish by the independent sign. No one- or two-edge set is a cut, so $\widetilde E[XX^\top]=I_N/N$.

The full moment matrix has forced relations in higher degree. The positive definite assertion concerns its principal block on $1,h,(Y_e)$. Every maximum-rank feasible moment matrix also has a positive definite order-one block. Indeed, the kernel of an average of two positive semidefinite matrices is the intersection of their kernels. Applying this to a maximum-rank matrix and the one just constructed proves the claim.

\subsection{The paired vertex equations}

The same functional works for the proposed binomial presentation. At a vertex with incident edges $a,b,c,d$, replace the split sum equation by $Y_aY_b+Y_cY_d=0$. At nonzero scale the four normalized signs have product $-1$. The parity contradiction and the zero-scale argument give the same singleton complex support. In the cut functional, the supports of the two terms in every admissible multiple differ by the star of the vertex. Toggling that vertex changes the chosen smaller side by one and reverses its charge. The two terms therefore cancel, with no loss of degree relative to the cut construction.

One can also transfer any degree-$D$ pseudoexpectation for the usual sign Tseitin equations directly. With $a,b,c,d$ denoting the four sign variables, the exact polynomial identity is

\[
\begin{aligned}
ab+cd={}&cd(abcd+1)\\
 &-ab\,d^2(c^2-1)-ab(d^2-1).
\end{aligned}
\]

Multipliers of degree at most $D-6$ remain admissible. This yields the paired quadratic at truncation $D-4$. Set $h=s,\ Y_e=sy_e$, with $s=N^{-1/2}$. Under this substitution the ball polynomial becomes $s^2\sum_e(1-y_e^2)$, whose admissible multiples are annihilated. Average over binary circulations, which change the signs of the edge coordinates, and then over $(h,Y)\mapsto(-h,-Y)$. Both terms of each paired vertex equation acquire the same sign, preserving its equation space. A one-edge or two-edge support is never a cut, so the edge characters are nontrivial and pairwise distinct. This gives the same normalized moment block. Taking $s=(2N)^{-1/2}$ instead gives positive slack for the ball under the pseudoexpectation. The ball polynomial takes value one at the true origin.

For every nonzero homogeneous linear $L$, either construction gives $\widetilde E[L^2]=s^2\|\operatorname{coeff}(L)\|_2^2$. If $a_j=\widetilde E[L^{2j}]$ then positivity and Cauchy-Schwarz give $a_{j-1}^2\le a_ja_{j-2}$ whenever $2j$ is within the truncation. Thus every such even moment is positive. On adjoining a free plane, the forms asserting a true linear equation are exactly those vanishing on that plane. The full-rank moment obstruction applies to each of them.

\subsection{What the normalized hierarchy sees}

The first-moment projection contains the centered ball of radius $s$ at degree $D-2$. For a unit vector $u$, reweight the functional by $(1+u^\top X/s)^2$ and normalize. The normalizing factor is two, and sign symmetry kills the third moments, giving the new mean $su$. Convexity fills the ball. Conversely the ball constraint and equal coordinate squares force $\widetilde E[X_i^2]\le 1/N$ for every feasible functional. Positive semidefiniteness gives $|\widetilde E[X_i]|\le s$, so the stated inradius is exact. Without the ball constraint the same construction works at every scale $s>0$. The first-moment projection is then all of $\mathbb R^N$.

At a still-linear degree the relaxation contains means a constant distance from the true variety. Choose $k=\lfloor D/4\rfloor$ edges outside a fixed spanning tree. No nonempty subset of these edges is a cut, as its deletion leaves the tree. Thus their normalized joint sign moments are uniform through the needed degrees. For each prescribed sign vector $b$, reweight by the square of $p_b=2^{-k}\prod_e(1+b_eY_e/s)$ over those edges. The identities $Y_e^2=s^2$ give $\widetilde E[p_b^2]=2^{-k}$. At degree $D-2k$ the reweighted means on the selected coordinates are $sb_e$. Convexity and the coordinate bounds show that the projection there is exactly $[-s,s]^k$. With $D$ proportional to $n$, its corners are at distance $\sqrt{k/N}=\Omega(1)$ from the true projection.

For a positive-dimensional example, append $m=N$ free coordinates. The true complex zero set is the coordinate $m$-plane, and its real intersection with the unit ball is the full ball inside that plane. In the functional, give the free coordinates independent uniform signs and use the common scale $1/\sqrt{N+m}$ on all coordinates. The extended order-one block is positive definite, and the same cube argument in the hidden coordinates gives a constant error in distance to the plane. Imposing sphere equality on this extended system leaves an actual sphere in the free plane. On the original singleton family, sphere equality instead removes the only genuine solution.

\subsection{Real-radical degree and exact SOS certificates}

Fix a nonzero homogeneous linear form $L$ and put $a=\widetilde E[L^2]>0$. For $2m\le D$, the nonnegative univariate polynomial $t^{2m}-ma^{m-1}t^2+(m-1)a^m$ is a sum of squares. Substitution gives $\widetilde E[L^{2m}]\ge a^m$. A degree-$D$ real-radical certificate would therefore have a positive left side and zero right side after applying the functional. This proves the lower bound for every $L$ at once.

The linear upper bound holds for every homogeneous quadratic system whose complex zero set is the origin. Choose $N$ generic real linear combinations of its generators, successively cutting every positive-dimensional complex component. They form a homogeneous system of parameters and hence a regular sequence in the polynomial ring. Its quotient has Hilbert series $(1+t)^N$, so every form of degree $N+1$ lies in the input ideal. Homogeneity gives a representation in that same degree. The least even exponent $2m\ge N+1$ therefore supplies a certificate $L^{2m}=\sum_i b_if_i$ of degree at most $N+2$. The assumption on complex zeros is used in selecting the parameters. For complete-intersection Hilbert series see Billey--Swanson~\cite[Lemma~6.9 and Theorem~6.10]{BilleySwanson}.

A direct SOS certificate of the valid inequality $-L^2\ge0$ behaves differently. It is impossible at every degree, even with the ball constraint. Evaluating an alleged identity at zero forces all square summands, including those multiplied by $1-\|X\|^2$, to vanish there. Its homogeneous quadratic part would express $-L^2$ as a sum of squares of linear forms plus a constant linear combination of the input quadrics. The isotropic degree-two functional contradicts that identity. Recovering the real radical through powers of $L$ is compatible with this failure of exact dual certification.

\subsection{A quartic optimization gap on the sphere}

Let $F=\sum_e f_e^2+\sum_v f_v^2$. On $\|X\|=1$ its true minimum lies between $1/(256N^2)$ and $144/N^2$. To prove the lower bound put $\rho=\max_i|f_i(X)|$. If $\rho<1/(16N)$, the edge equations and the normalization give $h^2\ge15/(16N)$. Hence each $Y_e/h$ is within $\rho/h^2<1/15$ of a sign. Some vertex has even rounded parity, and its rounded sum is $0$ or $\pm4$. Its actual sum divided by $h$ differs by at most $4/15$, so $|(S_v/h)^2-4|>3$. This gives $|f_v|>3h^2>\rho$, a contradiction. For the upper bound choose signs satisfying all vertex parities except one. Such signs exist because the modified charge pattern has even total parity and can be solved from the leaves of a spanning tree. Give $h$ and all edges magnitude $1/\sqrt{N}$. The edge terms vanish and the one exceptional vertex contributes at most $144/N^2$.

The degree-$D$ SOS relaxation for minimizing $F$ with only the sphere constraint has value zero. The constructed functional satisfies that constraint and annihilates every $f_i^2$, while every feasible functional is nonnegative on the sum of squares $F$. Scaling the objective by $N^2$ yields a constant additive gap with integer coefficients of $O(\log N)$ bits. This is a lower bound for the specified hierarchy and certificate degree. The graph family admits a direct parity proof of its true geometry, so the example gives no general running-time lower bound.

\subsection{Four variables per equation and eight occurrences per variable}

All of the preceding conclusions admit a bounded-occurrence version. Retain only the $m=2n$ edge coordinates. For each pair of edges $e,f$ that meet at a vertex impose $(Y_e-Y_f)(Y_e+Y_f)=0$. At each vertex choose one incident edge $a$ and impose $(S_v-2Y_a)(S_v+2Y_a)=0$. The edge adjacencies form a connected graph, so the squares agree at every complex solution. A nonzero common square would give precisely the contradictory sign conditions proved above. Each coordinate occurs in six square-difference equations and two vertex equations. The cut functional with $Y_e=m^{-1/2}\sigma y_e$ annihilates the square differences, and replacing the common square by $Y_a^2$ leaves the vertex calculation unchanged. This proves the same moment, cube and real-radical bounds in dimension $m$.

The quartic gap remains $\Theta(m^{-2})$. The line graph $H$ on the edges of $G$ is 6-regular with a uniform Laplacian spectral gap $\lambda>0$. Indeed the unsigned incidence matrix $B$ satisfies $BB^\top=4I+A_G$ and $B^\top B=2I+A_H$, and the nonzero spectra agree. In particular the spectral gap of $G$ transfers to $H$. On the unit sphere put $q_e=Y_e^2$, of mean $1/m$, and let $F$ be the sum of the squares of the new quadrics. The Poincaré inequality gives

\[
\max_e|q_e-1/m|^2
  \le \sum_e(q_e-1/m)^2
  \le \lambda^{-1}\sum_{\{e,f\}\in E(H)}(q_e-q_f)^2
  \le F/\lambda.
\]

If $F<\min(\lambda/256,1)/m^2$, every $\sqrt m\,Y_e$ lies within $1/16$ of a sign and $|mY_a^2-1|<1/16$. At an even-parity vertex the rounded sum is $0$ or $\pm4$, giving $|m S_v^2-4|>3$. Therefore $m|S_v^2-4Y_a^2|>3-4/16>1$, contradicting the bound on $F$. The previous one-vertex assignment gives the upper bound $144/m^2$. Thus the constant additive gap after scaling also holds for four-variable factors with bounded occurrences.

\section{Explicit sparse quadrics over every finite field}

\textbf{Theorem.} For every fixed finite field $F=\mathbb F_q$, a deterministic algorithm prints an infinite family of systems of $O(N)$ homogeneous quadrics in $N$ variables, in time polynomial in $N$. Each system has only the origin as a common zero, even over $\overline F$. With all native field equations $X^q-X=0$ available, every polynomial-calculus (PC) derivation of a nonzero affine-linear polynomial has degree at least $cN$, for an absolute $c>0$ and all sufficiently large family members. The quadrics have two monomials in odd characteristic and at most five in characteristic two. With absolute constants, the augmented systems have last fall degree and solving degree $\Theta(N+q)$ under every degree-compatible monomial order. This is linear in $N$ for each fixed field.

\subsection{Deterministic graphs}

For a prime $p\ge5$, form the Cayley graph of $\mathrm{SL}_2(\mathbb F_p)$ for $U=\left(\begin{smallmatrix}1&1\\0&1\end{smallmatrix}\right)$, $V=\left(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\right)$ and their inverses. This simple 4-regular graph has $s=p(p^2-1)$ vertices and uniform edge expansion. The precise generators appear as the first example in Bourgain and Gamburd. Each generator separately partitions the vertex set into cycles of length $p$. A two-edge cut would meet one family of cycles twice and the other zero times. The cut side would then contain exactly one partially occupied cycle in the first partition and would be a union of cycles in the second, giving inconsistent cardinalities modulo $p$. The graph is connected and its cuts have even size, so its edge connectivity is four. See Bourgain and Gamburd~\cite[p.~626 and Theorem~1]{BourgainGamburd}.

Delete two vertex-disjoint edges and join their four endpoints to one new vertex. The resulting simple 4-regular graph has $n=s+1\equiv1\pmod6$ vertices. Every old crossing edge still contributes a crossing along its replacement path. For an old minimum-side cardinality $t\ge1$, the new minimum-side cardinality is at most $t+1\le2t$. The cut separating only the new vertex has size four. This preserves constant edge expansion and edge connectivity four. Lexicographic matrix enumeration, edge selection and Euler-tour orientation are deterministic polynomial-time operations in the output size. This one insertion suffices for the theorem. To verify the neighborhood version of expansion as well, the Cayley graph for the squared generators is an expander by the same result. Each such step has length two in the original graph. Thus $N_G(N_G(S))\setminus S$ contains at least $\alpha |S|$ vertices for $|S|\le n/2$. By 4-regularity, the number of arcs from $N_G(S)$ to vertices outside $S$ equals $4(|N_G(S)|-|S|)$, so $|N_G(S)|\ge(1+\alpha/4)|S|$. The insertion changes at most four old neighbors and one vertex, which preserves this estimate with a smaller constant on sufficiently large sets. On bounded nonempty sets, connectedness and nonbipartiteness give the strict inequality $|N_G(S)|>|S|$ for proper $S$, by regularity and connectedness of the two-step graph. An intact odd generator cycle survives the insertion. Integrality handles these small sets.

\subsection{Odd characteristic}

Take variables $h$ and $Y_e$ for the $2n$ edges. At each vertex partition its incident edges into pairs $a,b$ and $c,d$. Impose $Y_e^2=h^2$ for each edge and $Y_aY_b+Y_cY_d=0$ for each vertex. If $h=0$ all coordinates vanish. Otherwise each $Y_e/h$ is a sign whose fourfold product at every vertex is $-1$. Multiplication over the odd number of vertices gives a contradiction.

A derivation of $h$ specializes at $h=1$ to a refutation of the sign Tseitin equations $y_e^2=1$, $y_ay_by_cy_d=-1$. Multiplication of the latter equation by $y_cy_d$ and cancellation of squares derive the specialized vertex equation in degree six. The native axiom $y_e^q-y_e$ follows in degree $q$ since $y^2-1$ divides $y^q-y$. The expander Tseitin degree lower bound applies in every odd characteristic. See Buss, Grigoriev, Impagliazzo and Pitassi~\cite[Theorem~10 and Proposition~11]{BGIP}.

\subsection{Characteristic two, including nonbinary fields}

Orient an Euler tour to give every vertex two incoming and two outgoing edges. Use variables $h,A_e,B_e$. In $K=F(\omega)$ take $\omega^2+\omega+1=0$ and write $Z_e=A_e+\omega B_e$, $W_e=A_e+\omega^2 B_e$. Impose the binary-coefficient quadrics

\[
A_e^2=hA_e,\qquad B_e^2=hB_e,\qquad A_e^2+A_eB_e+B_e^2=h^2.
\]

The third equation is $Z_eW_e=h^2$. For outgoing $a,b$ and incoming $c,d$ encode $Z_aZ_b=\omega Z_cZ_d$ by two binary quadrics. Writing the four spins as $P+\omega Q,R+\omega S,T+\omega U,V+\omega W$, use $PR+QS=TW+UV+UW$ and $PR+PS+QR=TV+UW$. These are the constant coefficient and the sum of the two coefficients in the formal basis $1,\omega$ over $\mathbb F_2$. This description defines the same two equations even if $\omega\in F$. If $h=0$ all coordinates vanish. Otherwise all spins are nonzero in an algebraic closure. Multiplication of the vertex equations gives $\omega^n=1$, impossible since $n\equiv1\bmod3$.

To simulate $h=1$ in the mod-three Tseitin system over $K$, write $x_e,x'_e$ for the two directed variables on each edge. Substitute $B_e=x_e+x'_e$ and $A_e=\omega^2x_e+\omega x'_e$. Thus $Z_e=x_e$ and $W_e=x'_e$. The source axioms $x^3=(x')^3=xx'=1$ imply $x^2=x'$ in degree four by subtracting $x^2(xx'-1)$ from $x'(x^3-1)$, and likewise $(x')^2=x$. These give $A_e^2=A_e$ and $B_e^2=B_e$, and the norm equation is $x_ex'_e=1$. For either substituted form $L=A_e,B_e$, divisibility of $L^q-L$ by $L^2-L$ gives the required native field equation in degree at most $\max(q,4)$. Polynomial multiplication by a linear form can be simulated by scalar combinations of the ordinary PC variable-multiplication rule.

Multiply the Tseitin vertex equation $x_ax_bx'_cx'_d=\omega$ by $x_cx_d$ and cancel reciprocal pairs to obtain $x_ax_b=\omega x_cx_d$. Multiplication instead by $x'_ax'_b$ gives $x'_ax'_b=\omega^2 x'_cx'_d$ after cancellation. These two residuals span the two binary vertex equations over $K$, since the matrix of coefficients associated with $\omega,\omega^2$ is invertible. Both derivations have degree at most six. BGIP's mod-three lower bound applies over $K$. Its expansion input is the edge-cut inequality, as seen in Propositions 11 and 16. See \cite[Theorem~15]{BGIP}.

\subsection{Every affine consequence}

A nonzero derived affine form has zero constant term. In odd characteristic the binary cycle space acts on $Y_e$ by the sign of its $e$-th coordinate. In characteristic two the ternary circulation space acts by $Z_e\mapsto\omega^{t_e}Z_e$, $W_e\mapsto\omega^{-t_e}W_e$. The latter is a binary-linear action on $(A_e,B_e)$ even when $F$ does not contain $\omega$. The vertex polynomials transform within their spans by the incidence condition, and the norms and bit equations are preserved within their spans. The native equations transform within their spans because the change of coordinates has prime-subfield coefficients. Both actions fix $h$.

The edge characters are distinct and nontrivial, including both signs of the edge index in the ternary circulation space. A collision would give a nonzero gradient supported on at most two edges. Deleting them leaves the graph connected, forcing its potential to be constant. The acting group has order invertible in the coefficient field. Character averaging thus isolates, from any derived nonzero affine form, a nonzero multiple of $h$ or of a single spin coordinate ($Y_e$, $Z_e$ or $W_e$), with the same proof degree. In characteristic two one may extend the proof scalars to $K$. The square or norm equation then yields $h^2$ with degree bounded by the maximum of two and the original proof degree, and $h^q-h$ yields $h$ by taking a multiple of $h^2$.

For precision on the parameter $q$, a proof of degree $D<q$ necessarily omits the field axioms, so the homogeneous quadratic generators alone cannot yield a nonzero affine polynomial. Otherwise $q\le D$. All the above extractions and substitutions then turn such a proof into a Tseitin refutation of degree at most $\max(D,6)$, proving the asserted absolute linear bound since $N=2n+1$ or $4n+1$. Adding $N$ free coordinates gives a linear zero set of dimension and codimension $N$ with the same linear-degree obstruction, by specializing those coordinates to zero.

\subsection{Last fall degree and solving degree}

Adjoin all $X_i^q-X_i$. The quotient by these field equations alone is the product of the copies of $F$ indexed by $u\in F^N$, so the augmented ideal is precisely the maximal ideal of the origin. The coordinate variables form its reduced Gröbner basis under every monomial order. The homogeneous maximal ideal has Castelnuovo--Mumford regularity one as an ideal, and its quotient has regularity zero. The previous argument gives degree $\Omega(N)$ for $h$. In addition, deriving $h$ requires degree at least $q$, since every proof omitting the native field equations stays in the homogeneous quadratic ideal. Thus $h$ requires degree $\Omega(N+q)$.

For the upper bound, first derive $h^{4n}$ from the quadrics alone. In odd characteristic, multiply the vertex binomial by $Y_cY_d$ and use the square equations to derive $M_v+h^4$, where $M_v$ is the product of the four incident variables. Telescoping the product across vertices gives $\prod_v M_v-(-1)^n h^{4n}$. Telescoping the edge square equations gives $\prod_eY_e^2-h^{4n}$. The two products agree, and $2$ is invertible, so one obtains $h^{4n}$. In characteristic two, telescope the vertex equations over $K$. Both sides multiply to $\prod_e Z_e$ up to the scalar $\omega^n\ne1$, so this product is derivable in degree $2n$. Multiply it by $\prod_e W_e$ and telescope the norm equations $Z_eW_e=h^2$ to get $h^{4n}$ in degree $4n$. These product manipulations expand into sums of polynomial multiples of input equations with the displayed degree bound. To descend a $K$-derivation of an $F$-polynomial, carry all coefficients of each line in a fixed $F$-basis of $K$ containing $1$. A scalar multiplication over $K$ becomes an $F$-linear combination of components. This preserves degree.

Choose the smallest $L\ge4n$ congruent to one modulo $q-1$. Then $L\le4n+q-2$. Multiply $h^{4n}$ up to $h^L$ and repeatedly use monomial multiples of $h^q-h$ to reach $h$. The square or bit equations now yield every coordinate square. Multiplying by the appropriate coordinate power and invoking $X^q-X$ derives each coordinate in degree at most $\max(L,q)$. Degrees are bounded here independently of the possible number of monomials in the proof lines.

For each degree-compatible order the solving degree is the largest minimum derivation degree among reduced basis elements. It equals the maximum of the last fall degree and the degree of that basis, which here is one. Applying these identities gives the uniform conclusion $\operatorname{sd}=d_{\mathcal F}=\Theta(N+q)$. In particular both invariants are linear in $N$ for each fixed field, and also uniformly for $q=O(N)$. See Caminata and Gorla~\cite[Theorem~3.1 and Corollary~3.3]{CG}.

\section{Four-term binary quadrics from cubic expanders}

\textbf{Theorem.} For infinitely many $N$, a deterministic polynomial-time construction produces $O(N)$ homogeneous quadratic equations over $\mathbb F_2$ in $N$ variables, each with at most four monomials. Their only common zero over $\overline{\mathbb F}_2$ is the origin. With all native field equations $X^2-X$ added, every polynomial-calculus derivation of a nonzero affine-linear polynomial has degree $\Omega(N)$. Each coordinate has a derivation of degree $O(N)$.

\textbf{Why the edge signs matter.} In the unsigned system on $K_4$, assign $z_{12}=\omega$ and every other edge spin $1$, where $\omega$ has order three. Give vertices 1 and 2 charge 1 and the other two charge 0. All four unsigned equations $\prod_{e\ni v}z_e=\omega^{c_v}$ hold, although $\sum_v c_v=2\pmod3$. Multiplying their left sides gives $\prod_e z_e^2=\omega^2$. Even with every charge equal to one, giving the two edges of a perfect matching spin $\omega$ and all other edges spin one solves the unsigned equations on $K_4$. With opposite signs at the ends of each edge, the global product is one.

\textbf{Graph and equations.} Take a simple three-edge-connected cubic graph $G$ on $n\equiv4\pmod6$ vertices, with a fixed nontrivial absolute adjacency eigenvalue bound $\lambda<3$. Adjoin a temporary vertex adjacent to all original vertices, orient an Euler tour, and remove the temporary vertex. Every original vertex has one incoming and two outgoing edges or the reverse.

Write $\omega^2+\omega+1=0$ in $\mathbb F_4$. For each edge use binary variables $A_e,B_e$ and denote the conjugate linear forms by $Z_e=A_e+\omega B_e$, $W_e=A_e+\omega^2B_e$. Include the common scale $h$, so $N=1+2|E|=3n+1$. Impose

\[
A_e^2=hA_e,\qquad B_e^2=hB_e,\qquad A_e^2+A_eB_e+B_e^2=h^2.
\]

The last equation is $Z_eW_e=h^2$. At a vertex let $a,b$ be its two edges on the same side and $c$ the third edge. Impose both binary components of $Z_aZ_b=\gamma hZ_c$, with $\gamma=\omega$ when $a,b$ are outgoing and $\gamma=\omega^2$ when they are incoming. More precisely, use the constant coefficient and the sum of the two coefficients in the basis $(1,\omega)$. For $Z_a=p+\omega q$, $Z_b=r+\omega s$, $Z_c=u+\omega v$, the left sides are $pr+qs$ and $pr+ps+qr$. The corresponding right sides are $hv,hu$ for $\gamma=\omega$ and $h(u+v),hv$ for $\gamma=\omega^2$. This gives the four-term bound.

At $h=0$ all coordinates vanish. Otherwise put $z_e=Z_e/h$. The norm equations give nonzero spins, and the two orientations both impose $\prod_{\rm out}z_e/\prod_{\rm in}z_e=\omega$. Multiplying over the vertices gives $1=\omega^n$, impossible since $n\equiv1\pmod3$.

\textbf{Linear degree for every linear consequence.} In the directed mod-three Tseitin system over $\mathbb F_4$, let $x_e,x'_e$ be reciprocal variables for the two orientations, with $x_e^3=(x'_e)^3=x_ex'_e=1$ and $\prod_{\rm out} x_e\prod_{\rm in}x'_e=\omega$ at each vertex. Specialize

\[
h=1,\qquad B_e=x_e+x'_e,\qquad A_e=\omega^2x_e+\omega x'_e.
\]

Then $Z_e=x_e$ and $W_e=x'_e$. Subtracting $x_e^2(x_ex'_e-1)$ from $x'_e(x_e^3-1)$ derives $x_e^2=x'_e$ in degree four; interchanging the two gives $(x'_e)^2=x_e$. These identities derive the specialized bit and native field equations. The norm specializes to the reciprocal axiom. Multiplying the vertex equation by $\prod_{\rm in}x_e$ and cancelling reciprocal pairs derives the forward ratio equation. Multiplying by $\prod_{\rm out}x'_e$ gives its conjugate. The maximum degree is five. Their linear combinations give the two specialized binary equations. Thus a degree-$D$ derivation of $h$ would give a degree-$\max(D,5)$ Tseitin refutation. The graph satisfies the neighborhood-expansion hypothesis: Cauchy--Schwarz and the spectral bound give $|N_G(S)|/|S|\ge18/(9+\lambda^2)>1$ for $0<|S|\le n/2$. The expander lower bound now gives $D=\Omega(n)$. See Buss, Grigoriev, Impagliazzo and Pitassi~\cite[Theorem~15]{BGIP}.

For a mod-three circulation $t$, replace $Z_e$ by $\omega^{t_e}Z_e$ and $W_e$ by $\omega^{-t_e}W_e$, fixing $h$. These binary-linear changes preserve the spans of the axiom families. The edge norm is fixed, the bit and field equations transform linearly in characteristic two, and the two vertex components mix by multiplication by a common scalar. The characters indexed by $0$ and by $\pm e$ for individual edges are pairwise distinct. Otherwise a nonzero gradient would be supported on at most two edges, whose deletion leaves $G$ connected. The circulation group has odd order. Averaging a derivation with the appropriate character over $\mathbb F_4$ extracts a nonzero multiple of $h,Z_e$ or $W_e$ from any derived nonzero affine-linear polynomial, preserving degree. Its constant term vanishes at the origin. Multiplying an extracted edge spin by its conjugate gives $h^2$ by the norm equation; $h^2-h$ then gives $h$. The Tseitin bound applies over $\mathbb F_4$, hence also to the original binary derivation.

\textbf{An explicit degree upper bound.} For an out-two vertex, multiply $Z_aZ_b=\omega hZ_c$ by $W_c$. For an in-two vertex, multiply its conjugate $W_aW_b=\omega hW_c$ by $Z_c$. The norm equation gives, in both cases,

\[
M_v=\prod_{e\ {\rm outgoing\ at}\ v} Z_e\prod_{e\ {\rm incoming\ at}\ v} W_e=\omega h^3 .
\]

Replace one factor at a time in $\prod_v M_v$ using these vertex identities. The resulting telescope derives $\prod_vM_v=\omega^nh^{3n}$. A second telescope replaces each $Z_eW_e$ by $h^2$ to derive $\prod_vM_v=h^{2|E|}=h^{3n}$. Each identity has degree at most $3n$. Subtract and divide by $1-\omega^n$ to obtain $h^{3n}=0$. The field equation $h^2-h$ now yields $h=0$. For $U=A_e$ or $B_e$, the relations $hU=0$, $U^2=hU$, and $U^2=U$ yield $U=0$. Successive multiplications by linear forms use ordinary variable multiplications and linear combinations. Taking the two binary components of each $\mathbb F_4$ line gives a binary proof of the same degree. These telescopes use polynomially many lines when a line may be arbitrarily long. Expanding products of the $Z_e,W_e$ can require exponentially many binary monomials.

\textbf{Explicit graph family.} Start with the explicit simple four-edge-connected 4-regular edge-expander family of order $m\equiv1\pmod6$ obtained by inserting a vertex on two disjoint edges of the Cayley graphs of $\mathrm{SL}_2(\mathbb F_p)$ with the elementary upper and lower unipotent generators and their inverses. The insertion replaces each chosen edge by a two-edge path through the same new vertex. The original graphs have uniform expansion by Bourgain--Gamburd. For four-edge-connectivity, each of the upper and lower generators partitions the graph into cycles of length $p$. A cut of size two would partially occupy one cycle of exactly one partition, and wholly occupy cycles of the other, which is incompatible with its side size modulo $p$. The insertion preserves four-edge-connectivity and changes the smaller-side cardinality by at most one. See Bourgain and Gamburd~\cite[Theorem~1 and p.~626]{BourgainGamburd}.

Replace every vertex of this graph by a triangular prism. Subdivide the three matching edges and one edge on its lower triangle; attach the four old incident edges to the four distinct subdivision vertices. The graph is cubic, has $n=10m\equiv4\pmod6$ vertices, and every block retains its upper triangle. Removing at most two edges leaves each prism core connected, since the unsubdivided prism is three-edge-connected. A port cut off from its core costs two internal deletions and remains connected to its external neighbor. At most two original adjacencies between cores are lost, so the whole graph stays connected. For edge expansion, let a smaller cut side contain $a$ entire blocks and partially occupy $b$. Its size is at most $10(a+b)$ and $a\le m/2$. Its edge boundary has size at least $b$, and also at least $\eta a-4b$ by old edge expansion $\eta$. Together these give uniform expansion. Finally the fixed connected nonbipartite gadget has a positive least signless Laplacian eigenvalue. Summing its quadratic form on the disjoint blocks bounds the full adjacency spectrum away from $-3$, while edge expansion bounds the second eigenvalue away from $3$. All gadgets and the Euler orientation can be generated deterministically in time polynomial in $N$.

\section{Exponential monomial size in binary coordinates}

\textbf{Theorem.} For the four-regular characteristic-two family in the finite-field section, use the coordinates $h,A_e,B_e$ in the displayed input equations. Over every fixed finite field $F$ of characteristic two, every nonzero affine-linear consequence requires $2^{\Omega(N)}$ distinct monomials in ordinary polynomial calculus. Each such consequence has a derivation with $O_F(N^2)$ lines and $2^{O_F(N)}$ total monomial occurrences. Thus the minimum total monomial count is $2^{\Theta_F(N)}$. Over $\mathbb F_4$, an invertible linear change on each pair of edge coordinates gives polynomial total monomial count, with the same linear lower bound on proof degree.

\textbf{Binary size lower bound.} First work over $\mathbb F_2$. Let $P$ be the input, including the field equations, and let $L=\sum_{i\in I}X_i$ be a nonzero consequence. The constant coefficient vanishes because the origin is a solution. Adjoin the false equation $L-1=0$. Any degree-$d$ ordinary PC refutation of this augmented system gives a degree-at-most-$\max(d+1,2)$ derivation of $L$ from $P$. Multiply each line of the refutation by $L$. On the original axioms this multiplication is a linear combination of variable multiplications. For the extra axiom use the degree-two identity

\[
L(L-1)=\sum_{i\in I}(X_i^2-X_i).
\]

The other inference steps commute with multiplication by $L$. The final line is $L$. The preceding affine-consequence theorem therefore gives refutation degree $\Omega(N)$ for the augmented quadratic system.

Now take any proof of $L$ from $P$ containing $S$ distinct monomials across its lines. Append the extra axiom and subtract it from $L$ to refute the augmented system. This introduces at most the constant monomial. Multilinearizing modulo $X_i^2=X_i$ gives a Boolean PC refutation with at most $M=S+1$ distinct multilinear monomials. Impagliazzo, Pudlák and Sgall's size--degree theorem supplies a multilinear refutation of degree $O(\sqrt{N\log M})+O(1)$ for these quadratic inputs. Each multilinear multiplication step lifts to ordinary PC by first multiplying by the variable and then reducing the resulting squares using the field axioms, with at most one extra degree. The linear ordinary-degree lower bound forces $S=2^{\Omega(N)}$. This argument counts distinct monomials even across different proof lines. See Impagliazzo, Pudlák and Sgall~\cite{IPS}; the statement used is \cite[Theorem~5.1]{IPSpre}.

\textbf{Extension fields.} Suppose $F=\mathbb F_{2^k}$. Multilinearize an $F$-proof using $X_i^2=X_i$ and take coefficients of every line in an $\mathbb F_2$-basis of $F$ containing $1$. The quadrics have binary coefficients and the native equations $X_i^{2^k}-X_i$ reduce to zero. Each scalar inference becomes a binary combination of coefficient components. Variable multiplication in the Boolean quotient commutes with taking components. Intermediate binary sums use only supports of the participating lines. The resulting Boolean proof derives a nonzero binary component of $L$ and introduces no distinct monomials beyond the multilinear images of the original monomials, apart from a possible constant. The same lower bound follows directly from the preceding multilinear argument.

\textbf{Matching upper bound.} In the degree upper bound, each telescoping summand is a vertex or edge equation multiplied by $O(N)$ spin linear forms, and there are $O(N)$ summands. Multiplication by a spin uses at most two variable multiplications and one linear combination. Summing the summands gives $O(N^2)$ ordinary PC lines. Tracking both coefficient components when $\omega\notin F$ costs a constant factor. The remaining one-variable reductions to $h$, the reductions to each coordinate, and the formation of $L$ use $O_F(N^2)$ lines in total. Their degree is $O_F(N)$. A polynomial of this degree has at most $\binom{N+O_F(N)}{N}=2^{O_F(N)}$ monomials. In particular the polynomial line bound and the exponential total-size bound hold simultaneously.

The same binary size lower bound and matching upper bound apply to the cubic construction, using its displayed telescope.

\textbf{Dependence on coordinates.} Over $\mathbb F_4$ change variables on each edge to $Z_e=A_e+\omega B_e$ and $W_e=A_e+\omega^2B_e$. In the new variables the two bit equations span $Z_e^2-hW_e$ and $W_e^2-hZ_e$. The norm equation is $Z_eW_e-h^2$. The two vertex equations span the binomials $Z_aZ_b-\omega Z_cZ_d$ and $W_aW_b-\omega^2W_cW_d$. These changes of equation basis are invertible and use bounded-size linear combinations. The transformed field equations likewise span the native equations in $Z_e,W_e$. Now the same telescope uses monomial multiples of binomials. Accumulate each product identity in order, so each partial sum is the difference of the two current products and remains a binomial. Multiplying by the remaining monomial factors, descending powers of $h$, and deriving each coordinate from its square also use only monomials and binomials. The resulting proofs of the individual coordinates use $O(N^2)$ total monomial occurrences and can share the derivation of $h$. Forming an arbitrary linear combination adds at most $O(N^2)$ occurrences. The change of coordinates and its inverse preserve PC degree because each replaces a variable by a linear form.

\appendix
\section{Local dimension at a marked rational point}

Let $F$ be a finite list of division-free arithmetic circuits over $\mathbb Q$, with explicit binary rational constants, total encoding length $L$, and $n$ explicitly represented input variables. Assume $0\in V=Z_\mathbb C(F)$. Write $B\ge1$ for a known upper bound on the sum of the geometric degrees of \textbf{all} irreducible components of the reduced zero set. The point may be translated to zero if it is supplied in binary rational coordinates. With $B$ polynomially bounded in $L$, the predicate $\dim_0 V\ge k$ is in promise-AM, unconditionally. A randomized polynomial-time machine with an NP oracle computes $\dim_0 V$ exactly. Equivalently the time bounds below are polynomial in $L+B$ when $B$ is supplied in unary.

\subsection{Slicing through the marked point}

Choose $n$ independent homogeneous linear forms in the original coordinates, with coefficients uniform on an integer grid of size $S$. At each step each positive-dimensional geometric component of the current intersection has some nonzero point, and the linear forms containing that component lie in a proper linear subspace of coefficient space. Conditional on earlier choices, the chance of containing any such component is at most $B/S$. The sum of the component degrees stays at most $B$ under linear sections by geometric Bézout, including improper intersections. On the simultaneous good event, a hyperplane decreases the dimension of each positive-dimensional component through zero by exactly one locally, by the principal ideal theorem and properness. A component missing zero contributes nothing at the germ. Once zero is isolated, it stays isolated. Thus for every $1\le k\le n$, the first $k-1$ cuts give a variety $X$ containing a nonconstant curve through zero if and only if $\dim_0 V\ge k$. The combined exceptional probability is at most $nB/S$. In the YES direction dimension cannot drop by more than one per cut even for a poor choice. Taking a power-of-two grid gives any requested exponentially small failure rate with polynomial coefficient bits.

For any such rational $X$ of degree sum at most $B$ and positive local dimension, further rational linear cuts through zero may be chosen from a grid of size $2B+2$ until the local dimension is one. An irreducible component through zero is then a geometrically irreducible affine curve $C$, an actual irreducible component of this final full section. It has degree $e\le B$. Its Galois orbit has size at most $B$, since every conjugate is another component of that rationally defined section. The field $K$ generated by the coefficient ratios of its projective Chow form has precisely this orbit size as its degree. Indeed a field automorphism fixes those ratios exactly when it fixes the curve. This also shows that the curve and its Chow form normalized by any nonzero coefficient are defined over $K$.

\subsection{A certificate valid at a singular marked point}

The following assertion uses any algebraically closed ground field $E$. A certificate consists of an integer $1\le e\le B$, a homogeneous linear form $\ell$, a polynomial $P(t,u)$ monic of $u$-degree $e$, a nonzero univariate $D(t)$, coordinate numerators $N_i(t,u)$ of $u$-degree less than $e$, and monic $q_i(t,Y)$ of positive $Y$-degree at most $B$. The $t$-degrees of $P,q_i$ are at most $B$, and $D,N_i$ have $t$-degree at most $M=10(B+1)^3$. In the algebra $A=E(t)[u]/(P)$ put $z_i=N_i/D$. Require

\begin{enumerate}

\item Every original and added equation vanishes at $z$ in $A$, and $\ell(z)=t$.

\item $q_i(t,z_i)=0$ in $A$ for each $i$.

\item If $b=\operatorname{ord}_{t=0}D$, require

\[
t^{eb+1}\mid \operatorname{Res}_u\left(P(t,u),\ \sum_{i=1}^{n}\lambda_iN_i(t,u)\right)
   \quad\text{in }E[\lambda_1,\ldots,\lambda_n,t].
\]

\end{enumerate}

Such a certificate implies that $X$ contains a curve through zero. In a finite splitting field of $P$ over $E(t)$, extend the $t$-adic valuation. Count all $e$ roots with multiplicity, including in inseparable cases. At each root, all coordinates $z_i$ are integral at this valuation by their monic equations, so they specialize to elements $a_i$ of $E$ (the residue field is algebraic over the algebraically closed $E$). The resultant divided by $D^e$ is the product of the $e$ linear forms $\sum_i\lambda_i z_i$, and its specialization is the product of the corresponding $\sum_i\lambda_i a_i$. Condition 3 says this latter polynomial is zero. Since $E[\lambda]$ is an integral domain, one of the $e$ branches has \textbf{all} coordinates specializing to zero. The coordinates on that branch generate a field of transcendence degree one over $E$, because they lie in a finite extension of $E(t)$ and their linear combination is $t$. Their polynomial relations define an irreducible curve contained in $X$, and the residue evaluation shows that this curve contains zero. This proof permits repeated factors of an alleged $P$ and permits $D(0)=0$.

Conversely, the curve $C/K$ constructed above provides such a certificate in characteristic zero. Choose a rational linear function $t=\ell(x)$ whose homogenization does not vanish at any point at infinity of $\overline C$. Avoiding at most $e$ proper linear conditions suffices. The resulting finite map to the affine $t$-line has degree $e$. Choose a second rational linear form $u=m(x)$ separating a single reduced geometric fiber of that map, of cardinality $e$. Such a fiber exists by generic separability in characteristic zero. Avoid at most $\binom e2$ proper linear conditions to choose $m$. Both forms can be chosen with coefficients in $[0,2(B+1)^2]$. The element $u$ generates $K(C)/K(t)$.

For a third homogeneous linear form $v$, let $Q_v(t,Y)$ be the normalized two-block specialization of the Chow form of $\overline C$ at the hyperplanes $\ell-tX_0,v-YX_0$. With the sign chosen to make it monic, it is the product of $Y-v(x)$ over the $e$ geometric points of a general fiber, counted with multiplicity. The leading coefficient before normalization is nonzero and constant in $t$: it is the Chow form at $\ell-tX_0,X_0$, which is nonzero for every $t$. It is independent of $v$. Each polynomial has degrees at most $e$ in $t,Y$ separately. Take $P=Q_m$, $q_i=Q_{x_i}$, and form $Q_{m+s x_i}(t,Y)$ with a new variable $s$, also of degree at most $e$ in $s$. Differentiating the identity $Q_{m+s x_i}(t,u+s x_i)=0$ at $s=0$ gives

\[
P_u(t,u)x_i=-\left.\partial_s Q_{m+s x_i}(t,u)\right|_{s=0}.
\]

Take $D(t)=\operatorname{Res}_u(P,P_u)\ne0$. The Sylvester adjugate supplies a polynomial multiplier $V(t,u)$ of $u$-degree less than $e$ such that $VP_u=D\bmod P$. Its coefficients and $D$ have $t$-degree at most $2e^2$. Multiply the displayed numerator by $V$ and reduce modulo monic $P$ to obtain $N_i$. Reduction of a polynomial of $u$-degree at most $2e$ uses at most $e+1$ steps that each raise $t$-degree by at most $e$. Thus the stipulated bound $M$ suffices. The finite projection has a point of the normalization above the affine point zero on $C$, and the coordinate values on that branch specialize to zero. The product formula gives condition 3. This construction works even if every branch above zero is ramified.

\subsection{The sizes required for reduction modulo a prime}

Put $s=L+B+\lceil\log S\rceil+2$. Each occurrence of $2^{\mathrm{poly}(s)}$ below admits a single universal polynomial independent of the particular system and flag. An expanded input polynomial or an added rational flag equation has degree and logarithmic coefficient height at most $2^{\mathrm{poly}(s)}$. This follows by bounding the coefficient $\ell_1$-norm at each sum and product gate, clearing rational denominators along the same circuit. Arithmetic Bézout applied to the final section bounds the height of each irreducible component $C$ by $2^{\mathrm{poly}(s)}$: there are at most $O(s)$ original coordinates and the product of the largest $O(s)$ input degrees is still singly exponential. The relevant variety height is additive across components and nonnegative. Its comparison with the ordinary projective coefficient height of a Chow form changes the bound by at most $O((n+1)^2(e+1))$ in the curve case, by the standard comparisons of Chow-form Mahler measures with coefficient norms. Normalization by a coefficient and by the nonzero leading coefficient used above preserves a singly exponential bound on all coefficient heights. Substitution of small linear forms, differentiation, the Sylvester determinants of size at most $2B$, and at most $B+1$ monic division steps preserve the same bound. In particular all certificate coefficients for the true curve lie in one $K$ of degree at most $B$ and each has logarithmic height $2^{\mathrm{poly}(s)}$. There are only $\mathrm{poly}(s)$ of them.

For completeness exclude rational primes dividing the norm of a denominator ideal of any certificate coefficient, the numerator ideal of the first nonzero coefficient of $D$, and denominators of input constants. For a nonzero $\alpha\in K$, logarithms of the positive numerator and denominator ideal norms are each at most $[K:\mathbb Q]h(\alpha)$, by the product formula. The log of the product of the excluded positive rational integers is $2^{\mathrm{poly}(s)}$. For every other prime choose any prime ideal above it. The specialized coefficients form a certificate over a residue field $\mathbb F_{p^f}$ with $f\le B$. Monic equations and resultant divisibilities specialize as polynomial identities. The order $b$ of $D$ is preserved.

\textbf{Prime-field simplification.} One can require every certificate coefficient to lie in $\mathbb F_p$. Replace $C$ in the construction by the reduced union of all its conjugate curves. These curves are distinct components of the same rational section of degree sum at most $B$, so their total degree $e$ is at most $B$. The union is a pure curve over $\mathbb Q$ through zero. Choose the finite linear projection on all components and separate the whole reduced general fiber with one linear form $u$. The generic fiber algebra is finite étale of rank $e$, its separating element $u$ generates it, and its characteristic polynomial $P$ is squarefree. The product Chow form of the components has rational coefficient ratios. The same differentiation, resultant and residue arguments apply componentwise with rational coefficients, and the height of the union is the sum of the component heights. Completeness now only excludes numerator or denominator primes of rational coefficients. In the verifier below one may fix $f=1$ and omit the field presentation.

For soundness fix the rational flag on an instance where the cut has no curve through zero. Fix the shapes $e,b,\deg_Y q_i$, which range over at most $(M+1)B^{n+1}$ choices. For each shape take as algebraic unknowns the coefficients of the certificate, with leading monic coefficients fixed, and one inverse of the $t^b$ coefficient of $D$. Impose that every earlier coefficient of $D$ is zero and its $t^b$ coefficient times the inverse equals one. For conditions 1 and 2, clear powers of $D$ according to formal degrees in the coordinates, clear rational constants, take the monic-in-$u$ remainder modulo $P$, and set every coefficient of $t,u$ to zero. For condition 3 set every coefficient of $t^j\lambda^\alpha$, $j\le eb$, in the indicated resultant to zero. This defines an ordinary, possibly implicit finite system with $\mathrm{poly}(s)$ unknowns and no complex solution. No cross-multiplication by a possibly zero polynomial occurs except by powers of $D$, whose nonzero coefficient is enforced.

Here are bounds for this implicit system. Circuit formal degrees are at most $2^{O(L)}$. After the substitution and clearing, the total degree in $t,u$ and coefficient unknowns, and the logarithm of the coefficient $\ell_1$-norm, are singly exponential in $\mathrm{poly}(s)$. For reduction of $u^j\bmod P$, use the companion matrix of the monic $P$: coefficients of its $j$-th power have degree $O(j(B+1))$ with $t$ included and logarithmic $\ell_1$-norm $O(j\log((B+1)^2))$. Here $j\le 2^{\mathrm{poly}(s)}$. Multiplication by each coefficient of a dividend and summation over the $u$-powers retain singly exponential bounds. The separate resultant is a determinant of order at most $2B$ and degree in $\lambda$ at most $e$. Thus the numbers of coefficient equations, their maximum total degree in the unknowns, and their logarithmic coefficient heights are all at most $2^{\mathrm{poly}(s)}$. The arithmetic Nullstellensatz gives a nonzero integer $A$ of logarithmic absolute value at most $2^{\mathrm{poly}(s)}$ in the ideal generated over $\mathbb Z$ by these equations. Its bound is polynomial in the input height and logarithm of the number of equations, and singly exponential in the number of unknowns times the logarithm of the degree. Multiplying the exceptional integers over all shapes preserves the same singly exponential logarithmic bound. Outside their prime divisors there is no exact certificate even over $\overline{\mathbb F}_p$.

\subsection{Polynomial verifier and the oracle queries}

Arthur samples a prime $p$ of sufficiently many $\mathrm{poly}(s)$ bits. The dyadic prime density and the preceding bounds allow the exceptional-prime probability to be below any desired $2^{-\mathrm{poly}(s)}$ by increasing the bit length. Sampling with primality testing and a polynomial rejection cap adds a negligible error. A proposed certificate specifies $f\le B$, an irreducible monic degree-$f$ polynomial over $\mathbb F_p$, and coefficient arrays with canonical entries in its residue algebra. Irreducibility is checked deterministically by Frobenius powers and gcds, using the prime divisors of the small integer $f$. The certificate arrays have polynomial bit length $w=\mathrm{poly}(s,\log p)$.

For the first two conditions sample $a\in\mathbb F_p$. If $D(a)=0$, skip that evaluation. Otherwise evaluate the input gates, $\ell$, and $q_i$ in the algebra $\mathbb F_{p^f}[u]/P(a,u)$ using $z_i=N_i(a,u)/D(a)$. A false formal identity has at least one nonzero remainder coefficient of $t$-degree at most $2^{\mathrm{poly}(s)}$, uniformly over characteristic and certificate choices. For the remaining condition choose $\lambda\in\mathbb F_p^n$ uniformly, form the resultant in the small polynomial ring in $t$, and test divisibility by $t^{eb+1}$. This is deterministic polynomial arithmetic after specializing $\lambda$; symbolic determinant over a polynomial ring or sufficiently many interpolation points suffice. A false divisibility identity misses detection with probability at most $e/p$. If any required identity is false, a round passes with probability at most $(2^{\mathrm{poly}(s)}+M+e)/p$, including skipped denominator roots. Choose the prime bit length so this fraction is at most $1/4$. The sampling sets can be a power-of-two initial segment of size between $p/2$ and $p$, at the cost of a factor two, so the number of random bits is bounded.

Arthur makes $w+h+2$ independent repetitions with a common public tape before Merlin replies. The union bound over at most $2^w$ possible certificates gives probability below $2^{-h}$ that any false certificate passes all tests. True certificates always pass their formal-identity tests. Computational work per repetition is polynomial in $s,\log p$. Thus a fixed-threshold randomized NP predicate yields the claimed public-coin protocol. To recover all thresholds use one flag, amplify the prime and evaluation bounds for each of at most $n$ prefix systems, and union bound over them; independently sampled primes or checking tapes per prefix are both permitted. One may ask all $n$ NP questions nonadaptively. Binary search uses $O(\log(n+1))$ NP questions, with random tapes presampled for all possible prefixes to obtain a joint good event.

\subsection{Scope and references}

\textbf{One incident component suffices.} For a fixed threshold $k$, the same verifier separates the following larger promise. In a YES instance there exists a geometric irreducible component $W$ through zero of dimension at least $k$, for which the union $Y$ of its conjugates over $\mathbb Q$ has degree at most $B$. In a NO instance $\dim_0 V<k$. There is no degree restriction on any other component or on a NO instance. In the flag calculation, replace the degree sum of $V$ by the unconditional $2^{O(L)}$ bound from quadratic gate lifting, geometric Bézout and linear projection back to the original coordinates. This increases the logarithm of the grid size by only $O(L)$. The cut of $Y$ by the $k-1$ chosen forms still has a positive-dimensional germ at zero by the dimension inequality. Make the additional rational cuts on this variety of degree sum at most $B$ until its local dimension is one. The chosen curve $C$ is a component of a rational section of $Y$, and its Galois orbit size and degree are bounded by $B$. Arithmetic Bézout for the original equations and nonnegativity bound $h(Y)$ by the sum of all component heights of $V$; applying arithmetic Bézout again to $Y$ and the linear flag bounds $h(C)$ by $2^{\mathrm{poly}(s)}$. The curve need not be a component of the full cut of $V$. Hence the exact dimension algorithm also works under the promise that one component of maximal \textbf{local} dimension at zero has rational orbit degree at most $B$. A bound on the sum of the degrees of all components through zero is a sufficient special case.

The sum-over-all-components promise suffices because a rational curve section of controlled degree must survive at the marked point. A promise on the top-dimensional degree alone can always be enforced by disjoint padding. For an arbitrary $V=Z(F)\subseteq\mathbb A^n$ containing zero add $s$ and $n+1$ coordinates $y$, with equations $s(s-1)=0,\ (1-s)F(x)=0,\ (1-s)y=0,\ sx=0$. The $s=0$ component of this disjoint union is a copy of $V$ and the $s=1$ piece is an $(n+1)$-flat. Its top-dimensional degree is one, whereas the local germ at $(0,0,0)$ is the original germ. This is an equivalence of the top-degree-one and unrestricted marked-local-dimension problems under this padding, without asserting a general affine-to-projective Hilbert Nullstellensatz reduction.

The verifier uses the following results. Koiran~\cite{Koiran00} gives the homogeneous-cone NP-hardness reduction (Theorem~6) and treats fixed codimension in the BSS model (Theorems~9 and~10). Jeronimo, Krick, Sabia and Sombra~\cite[Section~3.1 and Lemma~3.1]{JKSS} cover characteristic polynomials, differentiation and geometric resolution. Krick, Pardo and Sombra~\cite[Theorem~1, Corollary~2.11 and Sections~1--2]{KPS} bound heights of Chow forms and coefficient norms. D'Andrea, Ostafe, Shparlinski and Sombra~\cite[Sections~2.3--2.4 and Lemma~2.8]{DOSS} give the arithmetic B\'ezout inequality.

\section{Tropical-linear dimension and the exact cost of cutting a cube}

Use the min convention. A tropical hypersurface is the locus where at least two distinct indexed monomials attain the minimum. Total degree is the maximum sum of exponents of a monomial.

\textbf{Theorem.} On the standard cube $[0,1]^n$, cuts by tropical hypersurfaces of degrees $d_1,\ldots,d_k$ can isolate a point if and only if $2\sum_r d_r\ge n$, where the $d_r$ are upper bounds and unused cuts can be omitted. More precisely, if their common intersection with the cube has an isolated point with $\ell$ lower-endpoint, $u$ upper-endpoint, and $i$ interior coordinates, then

\[
\sum_r d_r\ \ge\ i+\max(\ell,u).
\]

These claims also hold on an explicitly presented compact tropical \textbf{linear} prevariety isomorphic to the cube. Use $2n+1$ ambient coordinates $(x,y,z)$ and impose the bend conditions $\min(0,z)$, $\min(x_j,y_j)$, $\min(0,z,x_j)$, and $\min(1,x_j,y_j)$. Their common support is exactly $\{(x,x,0):x\in[0,1]^n\}$. The intrinsic parameter $n$ appears in the bound.

\textbf{Proof.} Restrict each ambient term to the cube. Its slope $\alpha$ is a nonnegative integer vector with $\|\alpha\|_1\le d_r$. Preserve original term indices, including when two restricted terms coincide. Fix an isolated point $x^*$. For each coordinate choose an inward sign $\sigma_j$: positive at zero, negative at one, and arbitrary in the interior. Parameterize directions by $s$ in the simplex $\Delta^{n-1}$, with displacement $v_j=\sigma_js_j$.

For each row $r$, retain its set $A_r$ of indexed terms minimal at $x^*$. There are at least two. At every $s$ some row has a unique minimizing directional derivative among its active terms. Otherwise all rows would still have a tied minimum at $x^*+\varepsilon v$ for sufficiently small positive $\varepsilon$. Inactive terms have strictly positive slack and there are finitely many terms. This contradicts isolation.

The open sets $U_{r,a}$ where $a\in A_r$ uniquely wins therefore cover the simplex, and those belonging to a single row are disjoint. Fix a distinct competitor $b\in A_r$ for each $a$. Set

\[
B_{r,a}=\{j:\sigma_j(\alpha_{a,j}-\alpha_{b,j})<0\}.
\]

Every $s\in U_{r,a}$ assigns positive mass to $B_{r,a}$, because the derivative of $a$ is strictly smaller than that of $b$. The set $B_{r,a}$ contains at most $d_r$ positive-sign indices (each charged to a positive exponent of $b$) and at most $d_r$ negative-sign indices (charged to $a$).

Choose continuous weights $\phi_{r,a}$ summing to one, positive only on $U_{r,a}$: normalize the positive part of each winning margin over all rows and terms. Replace $s$ on $U_{r,a}$ by its restriction to $B_{r,a}$, normalized to sum to one, and average these vectors using $\phi_{r,a}$. The resulting map $F:\Delta\to\Delta$ is continuous: the normalized vector stays bounded and its weight vanishes at the boundary. It preserves each face because every summand is supported on $\operatorname{supp}(s)$. A face-preserving map is onto: for an interior target $y$, the closed sets $\{s:F_j(s)\ge y_j\}$ satisfy the KKM face-cover condition, so some $s$ satisfies all the inequalities and hence $F(s)=y$. For the KKM lemma see \cite[Theorem~2.23]{DeLoera}.

Some image vector thus has full support. At most one weight per row is positive, so each sign class has size at most $\sum_r d_r$. Assign all interior coordinates to the larger endpoint class to get the stated lower bound. For sharpness under arbitrary budgets, partition the coordinates into blocks of size at most $2d_r$, then split each block into $L_r,U_r$, each of size at most $d_r$. The single binomial with terms $|U_r|+\sum_{j\in L_r}x_j$ and $\sum_{j\in U_r}x_j$ pins exactly the coordinates in that block to zero and one, respectively. Thus the minimum number of degree-one cuts is $\lceil n/2\rceil$. The degree sum for a prescribed rational target is sharp when the number of cuts is unrestricted: pin each interior coordinate separately and use one binomial for the remaining corner. In particular the least vertex requires degree sum $n$.

The degree bound concerns these two specified presentations. An arbitrary affine embedding can add a coordinate equal to $\sum_jx_j$, in which case one ambient degree-one binomial pins the least vertex. The lower bound allows any number of terms and arbitrary real coefficients and does not assume a computational hardness conjecture.

\subsection{Weak prediction on compact unions of cubes}

Degree one suffices for weak dimension hardness on \textbf{unions} of cubes. Encode a Boolean source as a CNF with a common padded clause count $m$. Its clause-literal graph has clique number at most $m$, attaining $m$ exactly for satisfiable sources. Adjoin a disjoint $K_{m-1}$ and complement to obtain $G$ with $\alpha(G)=m-1+\mathbf1_{\rm SAT}$. In the linear cube presentation above, impose $\min(0,x_a,x_b)$ for every edge $ab$. The support is the union of coordinate cubes indexed by independent sets. It is compact, contracts to the supplied origin, and has dimension $\alpha(G)$. Its origin can always be isolated by the one binomial $\min(0,\sum_jx_j)$.

For $t$ equally padded independent blocks, draw the first $J$ from unique sources and the rest from empty sources, with $J$ uniform on $\{0,\ldots,t\}$. Test whether the predicted list contains $t(m-1)+J$. In the mixed experiment that is the true dimension. After replacing empty sources by independent unique ones, the public input is independent of $J$; a list of $O(N^\beta)$ integers hits with probability at most $O(N^\beta)/(t+1)$. At input arity $N=O(\ell t)$, choose $t=\lceil\ell^B\rceil$ with $B>0$ and $B>(\beta+\delta)/(1-\beta-\delta)$. A success guarantee $\Omega(N^{-\delta})$ then yields an inverse-polynomial advantage whenever $\beta+\delta<1$. The witness-isolation paper's finite minimax and hybrid lemmas gives a polynomial-size unique-versus-empty separator, and Boolean hashing yields $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$. Grigoriev--Podolskii proved NP-completeness of exact threshold dimension for unrestricted tropical linear systems; their projective graph construction also uses zero-one entries. See Grigoriev--Podolskii~\cite[Theorem~19]{GP}.

\textbf{Uniform version of the weak-prediction theorem.} There is also a constructive proof which gives $\mathrm{NP}=\mathrm{RP}$ from a uniform polynomial-time predictor. For a uniquely accepting Boolean circuit $C$ with witness $w$, choose a uniform binary matrix $H$ with $a$ rows and $t=2^a$. For each bit $j$ construct the union-of-cubes block for $C(x)\wedge[(Hx)_j=1]$. Take $2^j$ copies, for $0\le j<a$, padding every formula to the same clause count $m$. The dimension is the public offset $(t-1)(m-1)$ plus the integer represented by $Hw$. Here $N\le t\,\mathrm{poly}(|C|,\log t)$. Pad layouts so $N$ is independent of $H$. If success is $p$ and the list size is at most $k$, extracting a uniform valid list entry after subtracting the offset gives an $a$-bit $Y$ with $\Pr[Y=Hw]\ge p/k$; use an arbitrary fallback for an empty list. Choose $t$ a sufficiently large polynomial in $|C|$. The exponent condition makes $p/k>2/t$ uniformly.

For a nonzero uniform binary vector $\lambda$ independent of $H,Y$, orthogonality gives $\mathbb E(-1)^{\lambda\cdot(Y-Hw)}=(t\Pr[Y=Hw]-1)/(t-1)$, an inverse-polynomial correlation. To answer a random inner-product query $r$, draw $\lambda\ne0$ and draw $H$ uniformly subject to $H^\top\lambda=r$, one column at a time. For a uniform $r$ this restores the product law. Goldreich--Levin decoding of the resulting randomized inner-product predictor gives $w$ with inverse-polynomial probability. One may fix its internal coins during a decoding run: with inverse-polynomial probability the deterministic oracle retains half the correlation. Verify all candidates and apply Valiant--Vazirani hashing and repetition. This proves the uniform lower implication with one-sided error. Conversely tropical dimension thresholds here have NP witnesses: guess a tied pair in each row and verify the polyhedral cell has the claimed dimension by rational linear programming. This gives the matching bounded-error uniform or deterministic nonuniform upper bound under the respective Boolean collapses. See Goldreich--Levin~\cite{GL} and Valiant--Vazirani~\cite{VV}.

The feasibility comparison alone cannot yield the isolation theorem. Grigoriev--Podolskii~\cite{GP} reduce tropical-linear feasibility to mean-payoff games and conversely. The cut lower bound above is unconditional even for an algorithm with unlimited resources.

\section{A single cube presented by tropical quadrics}

Write $T(f)$ for the locus where at least two distinct terms of a sparse tropical polynomial attain the minimum. Suppose the common bend locus $P$ of rational tropical quadrics in $N$ coordinates is an injective ordinary affine image of $[0,1]^j$. The parameterization and $j$ are unknown.

\textbf{Theorem.} Either of the following randomized polynomial-size circuit families implies $\mathrm{NP}\subseteq\mathrm P/\mathrm{poly}$. The guarantee is pointwise for every promised input of sufficiently large arity, at every description length.

\begin{itemize}

\item A list of $O(N^\beta)$ integers includes $j$ with probability at least $cN^{-\delta}$, for fixed $\beta,\delta\ge0$ with $\beta+\delta<1$ and $c>0$.

\item For fixed $k\ge1$, $c>0$ and $0\le\delta<1$, the procedure outputs at most $k$ sparse tropical polynomials whose common bend locus meets $P$ in one point with probability at least $cN^{-\delta}$. Degrees are unrestricted and exponents have binary encodings. The same implication holds for an output polyhedron given by rational linear inequalities.

\end{itemize}

Conversely, the circuit containment gives exact dimension and deterministic isolation by one tropical binomial.

\textbf{Segment construction.} Convert a Boolean circuit to width-three gate clauses with unique wire extensions and an acceptance clause. Remove tautologies and repeated literals, and encode any empty clause by contradictory unit clauses on a fresh wire. Use the bends of $\min(0,Z)$ and $\min(2Z,h,Z)$ to impose $Z=0$ and $h\ge0$. For each wire use the bends of $\min(2X,h,X)$ and $\min(X+X',h)$, forcing $X\in\{0,h\}$ and $X'=h-X$. A clause imposes $\min(0,c_1,\ldots,c_b)$, with costs $X'$ for positive literals and $X$ for negative literals. At positive scale its bend expresses satisfaction. At zero scale every wire vanishes and every nonempty clause bends. Pair two sources and impose $\min(h_0+h_1,1)$. Two unique sources give the segment joining their tagged traces. With one unique and one empty source only the unique endpoint remains. Pad with pinned zeros to common width $O(\ell)$ at source cap $\ell$.

\textbf{Cutoff test.} Fix arbitrary distributions on unique and empty sources. In each of $t$ independent pairs draw a unique base and randomize its side. Up to a private uniform cutoff $J\in\{0,\ldots,t\}$ draw unique partners, and thereafter draw empty partners. The product has dimension $J$ and arity $N=O(\ell t)$. In the reference experiment all partners are independent unique sources. Its public description is independent of both $J$ and the base designations. A dimension list hits $J$ with reference probability at most $O(N^\beta)/(t+1)$.

For isolation, test the output on the private face with all segments through position $J$ free and the remaining factors pinned to their base endpoints. This face is the whole mixed input. To test it, substitute its rational parameterization into each output term, keeping distinct indices even when restrictions coincide. Guessing a tied pair in each cut gives linear equalities and inequalities expressing simultaneous minimality. Enumerate all pair choices in polynomial time since $k$ is fixed. This extends the fixed-number feasibility test of Theobald to singleton detection on a supplied face. The binary coefficients remain of polynomial length after substitution. Use rational linear programming on the resulting bounded polyhedra. Their union is a singleton precisely when nonempty and each free coordinate has the same global minimum and maximum. A polyhedral output needs one such test. See Theobald~\cite{Theobald}.

In the reference experiment fix the ordered source pairs and output tape. Starting with the full cube, pin successive coordinates from the last to the first to independent fair endpoints. Once the intersection first becomes a singleton, each additional pin retains it with conditional probability at most $1/2$. An empty intersection stays empty. Consequently the expected number of singleton stages is at most $\sum_{r\ge0}2^{-r}=2$, and the uniform cutoff succeeds with probability at most $2/(t+1)$.

Take $t=\lceil\ell^B\rceil$ with $B>0$ and $B>\sigma/(1-\sigma)$, where $\sigma=\beta+\delta$ for lists and $\sigma=\delta$ for isolation. The mixed acceptance exceeds reference acceptance by $\Omega(N^{-\delta})$. Replacing empty partners individually costs a factor of at most $t$ in the hybrid gap. In each replaced position the face uses only its fixed opposite endpoint. All required traces can therefore be hardwired independently of the varying source. The signed minimax and sampling argument for linear-space dimension gives a polynomial-size unique-versus-empty separator. Valiant--Vazirani isolation~\cite{VV} gives SAT circuits.

\textbf{Converse.} Guessing a tied pair per input row describes a rational polyhedral cell. Its nonemptiness and dimension are computable by linear programming, so dimension thresholds are in NP. Compactness bounds every cell. Determinant bounds give a common polynomial bit bound $b$ for vertex coordinates. With $K=2^{4b+4}$, the vector $w=(1,K,\ldots,K^{N-1})$ orders vertices by their highest differing coordinate, yielding a unique minimizing vertex. The minimum $v$ has polynomial bit length. Its rational thresholds are in NP by the same cell test. Under the containment, binary search and rational reconstruction give $v$ exactly. The bend of $\min(\langle w,x\rangle,v)$ isolates that vertex.

\section{Models and preliminaries for witness isolation}\label{sec:prelim}

All logarithms in the isolation arguments are base $2$. In probability guarantees at exponent zero the constant lower bound lies in $(0,1]$.
For a field $K$ and a finite system $H=(f_1,\dots,f_m)$ on $n$ ordered variables $x=(x_1,\dots,x_n)$, write $\Zero_K(H)=\{x\in K^n:f_1(x)=\dots=f_m(x)=0\}$.
An \emph{affine subspace} of $K^n$ is a translate of a $K$-linear subspace.

\paragraph{Models and encodings.}
Fix standard binary encodings of descriptions of length $L$:
\begin{enumerate}[label=(\alph*),nosep]
\item \textbf{Division-free arithmetic circuits} over $K\in\{\F_q,\Q,\R,\C\}$: DAGs with inputs $x_1,\dots,x_n$, constants from $\F_q$ (in $O(\log q)$ bits relative to a fixed prime $p$ and irreducible polynomial of degree $r$ for $q=p^r$) or binary rationals $a/b\in\Q$ ($b\ge 1$), and fan-in-$2$ gates $+,-,\times$, with designated output gates interpreted as common zeros.
\item \textbf{Bounded-formal-degree circuits}: division-free circuits with $\deg_{\mathrm f}(c)=0$, $\deg_{\mathrm f}(x_i)=1$, $\deg_{\mathrm f}(u\pm v)=\max\{\deg_{\mathrm f}(u),\deg_{\mathrm f}(v)\}$, $\deg_{\mathrm f}(u\cdot v)=\deg_{\mathrm f}(u)+\deg_{\mathrm f}(v)$, bounded by $L^{c_0}$ for a fixed $c_0$.
\item \textbf{Explicit degree-$\le d$ (quadratic when $d=2$) systems}: lists of sparse or dense polynomials of total degree at most $d$ with coefficients from $\F_q$ or binary $\Q$. In the appended model the list gives equations $D$ for the intersection $\Zero_K(H)\cap\Zero_K(D)$.
\item \textbf{Explicit rational affine filters}: output a binary rational matrix and vector $(A,b)$ representing $\Zero_K(H)\cap\{x\in K^n:Ax=b\}$.
\item \textbf{Boolean $k$-CNFs}: conjunctions of clauses of width at most $k$ on $n$ Boolean variables.
\end{enumerate}

\begin{definition}[Pruner and $k$-bounded guarantee]\label{def:pruner}
A \emph{pruner} $\I$ is a nonuniform family of polynomial-size randomized Boolean circuits mapping an input description $H$ of length $L$ on $n$ variables and tape $\rho$ to an output $D=\I(H;\rho)$ on the same variables. Its size, randomness and output length are bounded by fixed polynomials in $L$. In the standalone model the surviving set is $S=\Zero_K(D)$ and $\Zero_K(D)\subseteq\Zero_K(H)$ must hold on every tape. In the appended-filter model the surviving set is $S=\Zero_K(H)\cap\Zero_K(D)$. We use the appended model for complex circuit inputs in Theorem~\ref{thm:complex-main} and for affine filters. When \(H\) is explicit of degree at most \(d\) and the output admits an unrestricted number of equations, copying \(H\) converts an appended degree-\(\le d\) filter into a standalone system. A fixed equation budget can preclude this conversion. A standalone output can always be appended to \(H\).
For an ambiguity bound $k\ge 1$, it has \emph{$k$-bounded affine witness-length guarantee} $p(n)$ if $\Pr_\rho[1\le|S|\le k]\ge p(n)$ for all large $n$ and every $H\in\mathcal M_{\mathrm{in}}$ on $n$ variables (of any length) with nonempty affine $\Zero_K(H)$; it has \emph{$k$-bounded affine description-length guarantee} $p(L)$ if $\Pr_\rho[1\le|S|\le k]\ge p(L)$ for all large $L$ and every length-$L$ input $H\in\mathcal M_{\mathrm{in}}$ with nonempty affine $\Zero_K(H)$.
When $k=1$ we speak simply of \emph{affine isolation}. A constant success guarantee is always understood to lie in $(0,1]$.
\end{definition}

Let $\CS(s,v)$ be the minimum deterministic Boolean circuit size deciding satisfiability of Boolean circuits of length at most $s$ on at most $v$ variables, let $\CS(s)=\CS(s,s)$, and for $c\ge 1$ let $\CS_c(s,v)$ be the same restricted to Boolean circuits of depth at most $c\log_2(s+2)$.

\paragraph{Minimax, hybrid, and $k$-bounded flag primitives.}

\begin{geolemma}[Two-distribution minimax~{\cite[Lemma 3.1]{BD}}]\label{lem:minimax}
Let $Y,N\subseteq\{0,1\}^\ell$ be disjoint and nonempty, $S\ge 1$, and $0<\epsilon\le 1$.
Either there exist distributions $\mu_Y$ on $Y$ and $\mu_N$ on $N$ such that every deterministic Boolean circuit $C$ of size at most $S$ satisfies $|\Pr_{\mu_Y}[C=1]-\Pr_{\mu_N}[C=1]|\le\epsilon$, or there is a deterministic circuit of size $O(M(S+\log(M+2)+1))$ with $M=\ceil{32(\ell+2)\epsilon^{-2}}$ accepting $Y$ and rejecting $N$.
\end{geolemma}

\begin{geolemma}[Hybrid lemma~{\cite[Lemma 3.2]{BD}}]\label{lem:hybrid}
Let $\mu_Y,\mu_N$ fool size-$S$ circuits to advantage $\epsilon$ on unique-witness vs.\ witnessless sources, and write $w(E)$ for the unique witness of $E\in Y$.
\begin{enumerate}[label=(\alph*),nosep]
\item If $S$ exceeds the cost of evaluating a source at a fixed point, then $\Pr_{\mu_Y}[w(E)=x]\le\epsilon$ for every $x$, and $m$ independent draws from $\mu_Y$ have pairwise distinct witnesses with probability at least $1-\binom m2\epsilon$.
\item Suppose an experiment draws private data $\pi$ determining inactive indices $I(\pi)\subseteq[m]$, draws $E_i\sim\mu_N$ ($i\in I(\pi)$) and $E_i\sim\mu_Y$ ($i\notin I(\pi)$) independently, draws an independent tape $\rho$, and outputs $Z=f(\pi,\rho,E_1,\dots,E_m)\in\{0,1\}$.
Let $Z'$ be the same with all $E_i\sim\mu_Y$.
If for every $\pi,\rho$, every $i\in I(\pi)$, and every fixing of $\{E_r:r\ne i\}$, the map $E_i\mapsto f$ is computed by a circuit of size at most $S$, then $|\E Z-\E Z'|\le\epsilon\cdot\max_\pi|I(\pi)|$.
\end{enumerate}
\end{geolemma}

\begin{geolemma}[Depth-preserving and near-linear Toeplitz Valiant--Vazirani transfer]\label{lem:vv-toeplitz}
\leavevmode
\begin{enumerate}[label=(\alph*),nosep]
\item \textbf{Depth-preserving ($\NCone$).}
  There is a polynomial $P_0$ and a constant $c_{\mathrm{vv}}\ge 2$ such that if a circuit of size $T$ separates uniquely satisfiable from unsatisfiable Boolean circuits of length at most $\ell=P_0(s+v+2)$, arity at most $v$, and depth at most $\max\{c,c_{\mathrm{vv}}\}\log_2(\ell+2)$, then $\CS_c(s,v)\le\poly(s,v)(T+1)$.
\item \textbf{Near-linear description length (Toeplitz hashing).}
  There is a constant $C_{\mathrm{vv}}\ge 1$ such that if a circuit of size $T$ separates uniquely satisfiable from unsatisfiable Boolean circuits of length at most $\ell=C_{\mathrm{vv}}\,s\log_2^3(s+2)$, then $\CS(s)\le\poly(s)(T+1)$.
\end{enumerate}
\end{geolemma}
\begin{proof}
Part (a) is~\cite[Lemma 3.3]{BD}: each parity constraint $\bigoplus_{r\in S}x_r=b$ has a balanced XOR tree of depth $\ceil{\log_2 v}+1$, and conjoining $\le v+1$ parity checks adds $O(\log v)$ depth.

For part (b), let $E$ have length $s$ and $v\le s$ variables (indexed $0,\dots,v-1$).
Draw $2v$ uniform bits $r_{-(v-1)},\dots,r_v\in\F_2$ defining a $(v+1)\times v$ Toeplitz matrix $T_{i,j}=r_{i-j}$ and an independent uniform shift $b\in\F_2^{v+1}$. Write $h_k(x)=(Tx+b)_{0,\ldots,k-1}$.
For distinct $x\ne x'\in\F_2^v$, let $j^*=\min\{j:x_j\ne x'_j\}$.
For all $0\le i'<i<k$ and $j\ge j^*$ we have $i'-j<i-j^*$, and for $j>j^*$ we have $i-j<i-j^*$; thus in row $i$, the bit $r_{i-j^*}$ appears with coefficient $1$ and never appeared in rows $0,\dots,i-1$ or in any other term of row $i$.
Hence $(T(x-x'))_{0\dots k-1}$ is uniform in $\F_2^k$, and adding the independent shift $b$ makes $(h_k(x),h_k(x'))$ uniform in $\F_2^k\times\F_2^k$.
For a source with $w\ge1$ witnesses, take $k=\lceil\log_2 w\rceil+1\le v+1$. If $Z$ counts the surviving witnesses, then $\mu=\E[Z]=w2^{-k}\in(1/4,1/2]$ and pairwise independence gives $\Pr[Z=1]\ge\mu-\mu^2\ge3/16$. Using $O(s+1)$ independent pairs $(T,b)$ and all prefixes $0\le k\le v+1$, a union bound fixes a list of $\poly(s)$ restrictions that hits all satisfiable length-$s$ descriptions.
Since $(Tx)_i$ is the coefficient of $Z^{i+v-1}$ in $R(Z)X(Z)\in\F_2[Z]$ where $R(Z)=\sum_{m=0}^{2v-1}r_{m-(v-1)}Z^m$ and $X(Z)=\sum_{j=0}^{v-1}x_j Z^j$, Sch\"onhage's algorithm in $\F_2[Z]$~\cite{Schonhage} computes $Tx+b$ in Boolean circuit size $O(v\log v\log\log v)$, which uses at most a logarithmic number of bits per gate in an explicit binary gate list, giving length at most $C_{\mathrm{vv}}\,s\log_2^3(s+2)$.
\end{proof}

\section{Affine line encodings and restriction to a private face}\label{sec:gadgets}

\subsection{Affine-line homogenization blocks}

\begin{geolemma}[Zero-wire $\NCone$ squaring homogenization]\label{lem:hom-nc1}
Let $K$ be any field, and let $E_0,E_1$ be $\{\wedge,\neg\}$ Boolean circuits on $v$ variables of size at most $\ell$ and depth at most $D\le\ell$, each having $0$ or $1$ satisfying assignment.
There is a system $B(E_0,E_1)$ of $2v+2$ division-free arithmetic circuits in $1+2v$ variables $(\lambda,y_0,y_1)\in K^{1+2v}$, using only constants $\{0,1,-1\}$, of total size $O(\ell D+v)$ and formal degree at most $\max\{2,2^D\}$, such that:
\begin{enumerate}[label=(\roman*),nosep]
\item if $E_0,E_1$ have unique witnesses $b,c\in\{0,1\}^v$, then $\Zero_K(B(E_0,E_1))=\{(\lambda,(1-\lambda)b,\lambda c):\lambda\in K\}$;
\item if only $E_0$ has a unique witness $b$ (resp.\ only $E_1$ has a unique witness $c$), then $\Zero_K(B(E_0,E_1))=\{(0,b,0)\}$ (resp.\ $\{(1,0,c)\}$).
\end{enumerate}
\end{geolemma}
\begin{proof}
Levelize a depth-$D$ circuit $E$ into $D$ layers (size $O(\ell D)$) so each gate at layer $r\in\{1,\dots,D\}$ reads only layer $r-1$.
For a scale variable $h$ and $y=(y_1,\dots,y_v)$, compute $h_0=h$ and $h_r=h_{r-1}^2=h^{2^r}$ ($1\le r\le D$).
From layer $0$ (inputs $y_k$, degree $1=2^0$) to layer $D$, map buffers to $A^2$, NOT gates to $(h_{r-1}-A)^2$, AND gates to $AB$, and constants $0,1$ at layer $r$ to $0,h_r$, producing output gate $\widetilde E^{\mathrm{hom}}(h,y)$ of formal degree $2^D$.
Impose $y_k(y_k-h)=0$ ($1\le k\le v$) and $\widetilde E^{\mathrm{hom}}(h,y)-h_D=0$.
If $h=0$, then $y_k^2=0\implies y_k=0$ (as $K$ is a field), and every layer and $h_r$ evaluate to $0$, leaving the unique point $y=0$.
If $h\ne 0$, then $x_k:=y_k/h\in\{0,1\}$, and since $a^2=a$ and $(1-a)^2=1-a$ on $\{0,1\}$ in every characteristic, layer $r$ evaluates to $h^{2^r}g(x)$, so $\widetilde E^{\mathrm{hom}}(h,y)=h^{2^D}\iff E(x)=1$.
Applying this to $E_0$ at scale $1-\lambda$ and $E_1$ at scale $\lambda$ gives (i) and (ii).
\end{proof}

\begin{geolemma}[Pure quadratic Boolean line block over every field]\label{lem:quad-bool}
Given $\{\wedge,\neg\}$ Boolean circuits $E_0,E_1$ of size at most $\ell$ (with repeated-input AND gates removed), introducing one variable per wire and imposing at scale $h$ the quadratic equations $W(W-h)=0$, $hZ=XY$ (AND), $Z=h-X$ (NOT), and $W_{\mathrm{out}}=h$ (padded to width $m=O(\ell)$) at scales $1-\lambda$ and $\lambda$ gives a pure quadratic system with coefficients in $\{0,1,-1\}$, arity $1+2m=O(\ell)$, and description length $O(\ell\log(\ell+2))$ whose $K$-zero set over every field $K$ is $\{(\lambda,(1-\lambda)\hat b,\lambda\hat c):\lambda\in K\}$ when both sources are unique (where $\hat b,\hat c\in\{0,1\}^m$ are the wire traces), and the single endpoint when only one is unique.
\end{geolemma}

\begin{geolemma}[Logarithmic-overhead quadratic line block over $\F_q$]\label{lem:quad-fq-log}
Let $q=p^r$ be any prime power, and let $E_0,E_1$ be arbitrary quadratic systems in $v$ variables over $\F_q$, each with $0$ or $1$ root in $\F_q^v$.
There is a quadratic system over $\F_q$ in $m_q(v)=1+O(v\log q)$ variables of size $\poly(|E_0|,|E_1|,v,\log q)$ whose $\F_q$-zero set is $\{(\lambda,(1-\lambda)\eta(b),\lambda\eta(c)):\lambda\in\F_q\}$ when $E_0,E_1$ have unique roots $b,c\in\F_q^v$, and the single endpoint when only one is feasible.
\end{geolemma}
\begin{proof}
Fix an $\F_p$-basis $\beta_1,\dots,\beta_r$ of $\F_q$ so each $x_k=\sum_{j=1}^r\beta_j c_{k,j}$ with $c_{k,j}\in\{0,\dots,p-1\}$.
For $p=2$, use one scaled bit $B_{k,j}(B_{k,j}-h)=0$.
For $p\ge 3$, put $w=\ceil{\log_2 p}$, represent $c_{k,j}$ by $w$ bits satisfying $\sum_{t=0}^{w-1}2^t b_t<p$ via an $O(w)$-gate MSB-to-LSB comparator circuit $\mathrm{LT}_p$, homogenize all $O(w)$ wires at scale $h$ via Lemma~\ref{lem:quad-bool}, and set $X_k=\sum_{j=1}^r\beta_j\sum_{t=0}^{w-1}(2^t\bmod p)B_{k,j,t}$.
At $h=0$ every wire satisfies $W^2=0\implies W=0$; at $h\ne 0$ every $x_k\in\F_q$ determines a unique wire trace $h\cdot\eta(x_k)$ with $X_k=hx_k$.
Substitute $X$ into $ch^2+hL(X)+Q(X)=0$ at scales $1-\lambda$ and $\lambda$.
\end{proof}

\begin{geolemma}[Pure $3$-CNF Boolean affine block]\label{lem:3cnf-block}
Given $\{\wedge,\neg\}$ Boolean circuits $E_0,E_1$ of size at most $\ell$, each with $0$ or $1$ satisfying assignment, there is a $3$-CNF $B_{\mathrm{3cnf}}(E_0,E_1)$ on $1+2m=O(\ell)$ variables $(\lambda,Y_0,Y_1)$ of description length $O(\ell\log(\ell+2))$ whose solution set in $\F_2^{1+2m}$ is $\{(0,\hat b,0),(1,0,\hat c)\}$ (a $1$-dimensional $\F_2$-affine subspace) when both sources are unique, and the single endpoint when only one is unique.
\end{geolemma}
\begin{proof}
For a circuit $E$ with $m=O(\ell)$ wires and a selector literal $h\in\{\neg\lambda,\lambda\}$, introduce one Boolean variable $W$ per wire and impose width-$\le 3$ clauses:
\begin{itemize}[nosep]
\item each input wire $X_r$: $(h\vee\neg X_r)$;
\item each NOT gate $z=\neg x$: $Z\leftrightarrow(h\wedge\neg X)$, i.e., $(\neg Z\vee h)\wedge(\neg Z\vee\neg X)\wedge(Z\vee\neg h\vee X)$;
\item each AND gate $z=x\wedge y$: $Z\leftrightarrow(X\wedge Y)$, i.e., $(\neg Z\vee X)\wedge(\neg Z\vee Y)\wedge(Z\vee\neg X\vee\neg Y)$;
\item output wire: $W_{\mathrm{out}}\leftrightarrow h$, i.e., $(\neg W_{\mathrm{out}}\vee h)\wedge(W_{\mathrm{out}}\vee\neg h)$.
\end{itemize}
If $h=0$, induction from inputs forces every wire $W=0$ and all clauses hold.
If $h=1$, the clauses enforce the exact gate semantics and $W_{\mathrm{out}}=1$, uniquely extending each satisfying input to its wire trace $\hat b\in\{0,1\}^m$.
Applying this to $E_0$ with $h=\neg\lambda$ on $Y_0$ and to $E_1$ with $h=\lambda$ on $Y_1$ gives the claim.
\end{proof}

\subsection{Rabinowitsch test, Gaussian compression, and clause deduplication}

\begin{geolemma}[Field-independent $2$-copy Rabinowitsch test]\label{lem:rabinowitsch}
Let $K$ be any field, $D$ a polynomial system on $N$ variables over $K$, and $\Phi:K^j\to K_j\subseteq K^N$ an injective affine parameterization.
Put $R(u)=D(\Phi(u))$.
Then $|\Zero_K(D)\cap K_j|=1$ iff $R(u)=0$ is feasible in $K^j$ and, for every $i\in[j]$, the system $S_i(u,v,z)=\{R(u)=0,\ R(v)=0,\ z(u_i-v_i)-1=0\}$ is infeasible in $K^{2j+1}$.
Over $\F_q$ in the division-free circuit model, the latter collapses to a single feasibility query on $2j$ variables: $R(u)=0,\ R(v)=0,\ \prod_{i=1}^j(1-(u_i-v_i)^{q-1})=0$.
\end{geolemma}
\begin{proof}
Distinct roots $u,v\in\Zero_K(R)$ satisfy $u_i-v_i\ne 0$ for some $i\in[j]$, iff $\exists z\in K$ with $z(u_i-v_i)=1$.
Over $\F_q$, $1-(u_i-v_i)^{q-1}$ equals $1$ if $u_i=v_i$ and $0$ otherwise.
\end{proof}

\begin{geolemma}[Gaussian dimension compression over $\F_q$ and $\F_{p^L}$]\label{lem:gauss}
Fix an integer $d\ge 2$.
Let $q=p^r$ be any prime power (with canonical bit-width $b_q=r\ceil{\log_2 p}\le 2\ceil{\log_2 q}$), let $K_0\subseteq\F_q$ be a subfield (typically $K_0=\F_q$ or $K_0=\F_p$ inside $\F_{p^L}$), and let $R=(r_1,\dots,r_m)\subset K_0[u_1,\dots,u_j]$ ($0\le j\le t$) be an explicit system of degree at most $d$ with description length $s_R$.
Put $M_d=\binom{j+d}{d}\le(t+d)^d$. Set $G_d(t,b)=(t+2)^{2d}(b+2)^2\log_2^4((t+2)(b+2))$.
\begin{enumerate}[label=(\roman*),nosep]
\item In deterministic Boolean circuit size $\poly(s_R,M_d,b_q)$, one can compute an equivalent system $R'=(r'_1,\dots,r'_{m'})\subset K_0[u_1,\dots,u_j]$ of degree at most $d$ with $m'\le M_d$ and $\Zero_{\F_q}(R')=\Zero_{\F_q}(R)$.
\item There are constants $C_g=C_g(d)$ and $c_2=c_2(d)$ such that the Boolean predicate on $V=j b_q$ input bits deciding whether $u\in\F_q^j$ is canonically encoded and $R'(u)=0$ in $\F_q$ is computed by a Boolean circuit $F$ of binary description length at most
\[
  s_F\ \le\ C_g G_d(t,b_q)
\]
and depth at most $c_2\log_2(s_F+2)$ (completely independent of $m$ and $s_R$).
\end{enumerate}
\end{geolemma}
\begin{proof}
(i)~Write the $m\times M_d$ coefficient matrix of $R$ over $K_0$ and compute its reduced row echelon form (RREF) over $K_0$ in $O(m M_d^2)$ field operations, keeping the $m'\le M_d$ nonzero rows as $R'$.
Because $R$ and $R'$ have the same $K_0$-linear span, they have the exact same common zeros over every extension field $\F_q\supseteq K_0$.

(ii)~For $q=p$ prime, represent all coefficients of $R'$ as canonical nonnegative integers in $\{0,\dots,p-1\}$ ($b_p=\ceil{\log_2 p}$ bits).
Checking $u_k<p$ takes depth $O(\log b_p)$.
For each of the $\le M_d$ equations and each of its $\le M_d$ monomials, multiplying $d+1$ nonnegative $b_p$-bit integers via Wallace carry-save trees and carry-lookahead adders takes size $O(b_p^2)$ and depth $O(\log(db_p))$, and summing all $\le M_d$ monomials gives a nonnegative integer $Y_a\ge 0$ of bit-length $M=O(b_p+\log(t+2))$ in depth $O(\log(M_d b_p))$.
Hardwiring $w_b=2^b\bmod p\in[0,p-1]$ ($0\le b<M$), computing $Z_a=\sum_{b=0}^{M-1}\operatorname{bit}_b(Y_a)w_b\in[0,Mp)$, and testing $\bigvee_{\nu=0}^{M-1}[Z_a=\nu p]$ in parallel decides $Y_a\equiv 0\pmod p$ in size $O(Mb_p)$ and depth $O(\log(Mb_p))$.
Summing over all $m'\le M_d$ equations yields size $O(M_d^2 b_p^2)\le C_g(t+2)^{2d}(b_q+2)^2$ and depth $\le c_2(d)\log_2(s_F+2)$.
For $q=p^r$, multiply the at most $d+1$ representative integer polynomials of each monomial by ordinary convolution. There are $O_d(r^2)$ coefficient products at each of $O_d(1)$ successive multiplications, and intermediate coefficients have $O_d(\lceil\log_2p\rceil+\log(r+2))$ bits. Use carry-save trees and carry-lookahead addition within a convolution coefficient. Apply the hardwired matrix reducing powers of the defining indeterminate modulo the monic irreducible $\Pi$ in $\F_p[T]$, sum all terms coordinatewise using carry-save trees, and test divisibility by $p$ as above. This has logarithmic depth. The binary gate lists, including addresses, have length at most $C_g G_d(t,b_q)$.
\end{proof}

\begin{geolemma}[Clause-deduplication compression for $k$-CNFs]\label{lem:kcnf-compress}
Fix an integer $k\ge 2$.
Let $D$ be a $k$-CNF on $N$ variables of description length $s_D$, and let $K_j=\prod_{i\le j}\{b_i,c_i\}\times\prod_{i>j}\{b_i\}\subseteq\F_2^N$ be an explicitly known product of $j\le t$ pairs and $t-j$ singletons, parameterized by $\Phi_j:\F_2^j\to K_j$.
In deterministic Boolean circuit size $\poly(s_D,t^k)$, one can compute an equivalent $k$-CNF $R'_j(u_1,\dots,u_j)$ with $\Sol(R'_j)=\{u\in\F_2^j:\Phi_j(u)\in\Sol(D)\}$ having at most $(2t+1)^k$ clauses and description length at most $C_k(t+2)^k\log_2(t+2)$ (completely independent of $s_D$).
\end{geolemma}
\begin{proof}
In block $i\le j$, every coordinate $x_{i,r}$ substitutes under $\Phi_j$ to a constant ($0$ or $1$ if $b_{i,r}=c_{i,r}$) or a single literal ($u_i$ or $\neg u_i$); in block $i>j$, every coordinate substitutes to a constant.
Thus substituting $\Phi_j$ into any $k$-clause of $D$ produces either constant $1$ (drop), the empty clause $0$ (output the single empty clause), or a clause of width $\le k$ in $u_1,\dots,u_j$.
Indexing all $\le\sum_{w=0}^k 2^w\binom{j}{w}\le(2t+1)^k$ canonical non-tautological clauses of width $\le k$ by a bit-vector of length $(2t+1)^k$ deduplicates $D(\Phi_j(u))$ in deterministic size $\poly(s_D,t^k)$, leaving length at most $C_k(t+2)^k\log_2(t+2)$.
\end{proof}

\subsection{Solving the size recurrence}

We record the geometric-series collapse once in abstract form; Theorems~\ref{thm:complex-main}, \ref{thm:growing-fq}(i)--(iii), and~\ref{thm:kcnf} are all direct instantiations.

\begin{geotheorem}[Geometric-series collapse from restriction compression]\label{thm:meta}
Let $\Phi(s,v)\ge 1$ be a complexity function (such as $\CS_{c_*}(s,v)$, $\CS(s,v)$, or $S_q(s,v)$), and let $A,M\ge 1$ be fixed constants.
\begin{enumerate}[label=(\roman*),nosep]
\item \textbf{Polynomial shrinkage $\implies$ polynomial size.}
  Suppose there exist constants $\theta\in(0,1)$ and $V_0\ge 2$ such that for all $v\ge V_0$ and all $s\le v^M$, there exist $v'\le v^\theta$ and $s'\le(v')^M$ satisfying $\Phi(s,v)\le v^{AM+1}\Phi(s',v')$.
  Then for all $v_0\ge 1$ and $s_0\le v_0^M$,
  \[
    \Phi(s_0,v_0)\ \le\ \max_{v<V_0,\,s\le v^M}\Phi(s,v)\cdot v_0^{\frac{AM+1}{1-\theta}}\ =\ \poly(v_0).
  \]
\item \textbf{Constant-factor shrinkage $\implies$ $2^{O(\log^2 v)}$ size.}
  If instead $v'\le\theta v$ (for a fixed $\theta\in(0,1)$) and $s'\le(v')^M$ hold for all $v\ge V_0$, $s\le v^M$, then $\Phi(s_0,v_0)\le 2^{O(\log^2 v_0)}$ for all $s_0\le v_0^M$.
  If $\theta>0$ can be taken arbitrarily small above a $\theta$-dependent threshold $V_0(\theta)$, then $\Phi(s_0,v_0)\le 2^{o(\log^2 v_0)}$.
\end{enumerate}
\end{geotheorem}
\begin{proof}
(i)~Starting from $(s_0,v_0)$, iterate $(s_i,v_i)\mapsto(s_{i+1},v_{i+1})$ until the first index $h$ with $v_h<V_0$.
By induction $s_i\le v_i^M$ for all $i\le h$ and $v_i\le v_0^{\theta^i}$ for all $i<h$, so
\[
  \Phi(s_0,v_0)\ \le\ \Phi(s_h,v_h)\cdot\prod_{i=0}^{h-1}v_i^{AM+1}\ \le\ \Phi(s_h,v_h)\cdot v_0^{(AM+1)\sum_{i=0}^\infty\theta^i}\ =\ \Phi(s_h,v_h)\cdot v_0^{\frac{AM+1}{1-\theta}}.
\]
(ii)~With $v_{i+1}\le\theta v_i$, reaching $v_h<V_0$ takes $h\le\log_{1/\theta}(v_0)+1$ steps, giving $\Phi(s_0,v_0)\le O(1)\cdot v_0^{(AM+1)h}=2^{O(\log^2 v_0/\log(1/\theta))}$.
When $\theta$ can be chosen arbitrarily small above $V_0(\theta)$, the constant $1/\log(1/\theta)$ tends to $0$, yielding $2^{o(\log^2 v_0)}$.
\end{proof}

\section{Nonlinear filters over the complex numbers}\label{sec:complex}

\begin{geotheorem}[Arbitrary polynomial-degree circuit outputs over $\C$]\label{thm:complex-vp}
Fix $c_0\ge 1$, and consider pruners taking quadratic systems $H$ (coefficients in $\{0,1,-1\}$) with nonempty affine complex zero sets and outputting arbitrary division-free arithmetic circuits $D=\I(H;\rho)$ with rational constants and formal degree at most $|D|^{c_0}$.
\begin{enumerate}[label=(\roman*),nosep]
\item For any fixed $\epsilon>0$, success $p(n)\ge\epsilon$ exists \emph{if and only if} $\NP\subseteq\Ppoly$.
\item For any fixed $a,c>0$, success $p(n)\ge c/(\log(n+2))^a$ implies $\NP\subseteq\QPpoly$.
\item If outputs have polylogarithmic formal degree $(\log|D|)^{O(1)}$, then subconstant success $p(n)\ge C/\sqrt{\log n/\log\log n}$ (for sufficiently large $C$) implies $\NP\subseteq\Ppoly$.
\end{enumerate}
\end{geotheorem}

\begin{geolemma}[Modular reduction of $k$-bounded complex zero sets into $\F_{p^L}$]\label{lem:prime-compress}
Fix integers $d\ge 2$ and $k\ge 1$, and put $L=\operatorname{lcm}(1,2,\dots,k)$.
There is a constant $C_1=C_1(d,k)\ge 1$ such that the following holds.
Let $R=(r_1,\dots,r_m)\subset\Z[u_1,\dots,u_j]$ ($1\le j\le t$) have total degree at most $d$ and logarithmic height at most $h_1\ge 2$, with $m\le 2^{h_1}$.
If $1\le|\Zero_\C(R)|\le k$, then:
\begin{enumerate}[label=(\roman*),nosep]
\item There exists $W\in\Z_{>0}$ with $\log_2 W\le 2^{C_1 t}h_1$ such that for every prime $p\nmid W$,
\[
  1\ \le\ \bigl|\Zero_{\F_{p^L}}(R\bmod p)\bigr|\ \le\ \bigl|\Zero_{\overline\F_p}(R\bmod p)\bigr|\ \le\ k.
\]
\item Consequently, for $L_p=\ceil{(C_1+4)t+2\log_2(h_1+4)}$, a uniformly random prime $p\in[2^{L_p-1},2^{L_p}]$ satisfies
\[
  \Pr_p\Bigl[1\le\bigl|\Zero_{\F_{p^L}}(R\bmod p)\bigr|\le k\Bigr]\ \ge\ 1-2^{-t}.
\]
\end{enumerate}
\end{geolemma}
\begin{proof}
Let $T=|\Zero_\C(R)|$. Theorem~2.1 of D'Andrea, Ostafe, Shparlinski and Sombra~\cite{DOSS} gives an integer $W\ge1$ such that for every $p\nmid W$ there are exactly $T$ distinct points over $\overline{\F}_p$. Up to the constant converting logarithm bases, its bound is
\[
 \log W\le (11j+4)d^{3j+1}h_1+(55j+99)\log((2j+5)m)d^{3j+2}.
\]
Since $d$ is fixed, $j\le t$, $h_1\ge2$ and $\log_2m\le h_1$, this is at most $2^{C_1t}h_1$ after enlarging $C_1$. Frobenius permutes these $T\le k$ points. Its orbit lengths divide $L$, so all $T$ are already defined over $\F_{p^L}$. This proves (i). The estimate concerns the reduced support and allows multiple roots in the input equations.

(ii)~Follows from (i) and Chebyshev's prime count $\pi(2^{L_p})-\pi(2^{L_p-1})\ge 2^{L_p}/(4L_p)$ ($L_p\ge 8$).
\end{proof}

\subsection{Linear-bit primes can be necessary for bounded ambiguity}
\label{sec:linear-prime-bits}

The binary value principle of Alekseev, Grigoriev, Hirsch, and Tzameret
asserts the infeasibility over characteristic zero of
$1+\sum_{i=0}^{j-1}2^i x_i=0$ on the Boolean cube~\cite{AGHTbinary}.
Setting the target to zero gives a feasible system whose reductions can
be counted exactly in every characteristic.

\begin{geotheorem}\label{thm:linear-prime-bits}
For each $j\ge1$ there is an explicit system $R_j$ in $j$ variables of
degree at most two with a single complex zero, the origin. Every
geometric fiber over a prime field is finite, split and reduced. For
every prime $p$ and every $e\ge1$,
\[
  |\Zero_{\mathbb F_{p^e}}(R_j)|
  =1+\left\lfloor\frac{2^j-1}{p}\right\rfloor .
\]
Consequently the count lies in $[1,k]$ exactly for
$p>(2^j-1)/k$. There is also a presentation in $2j+1$ variables with
$O(j)$ equations, coefficients of absolute value at most two, and at most
three monomials per equation, with the same point counts and reduced fibers.
\end{geotheorem}
\begin{proof}
Take $R_j=\{x_i^2-x_i:0\le i<j\}\cup\{S\}$, where
$S=\sum_{i=0}^{j-1}2^i x_i$. Over every field each point is Boolean.
The integer values of $S$ at these points run through $0,\ldots,2^j-1$,
each once. Reduction selects exactly the multiples of $p$, all already
defined over $\mathbb F_p$. More precisely, evaluation on the cube gives
an integral algebra isomorphism
\[
  \mathbb Z[x_0,\ldots,x_{j-1}]/(R_j)
  \ \simeq\ \mathbb Z\times\prod_{m=1}^{2^j-1}\mathbb Z/m\mathbb Z .
\]
Indeed the Boolean quotient is the product of one copy of $\mathbb Z$
per vertex, with integral idempotents given by the products of the
appropriate $x_i$ and $1-x_i$. In the factor indexed by $m$ the last
equation has value $m$. Tensoring with any field proves reducedness of
every fiber. For the sparse presentation, retain the Boolean equations
and replace $S=0$ by $y_0=0$, $y_{i+1}=2y_i+x_{j-1-i}$ for
$0\le i<j$, and $y_j=0$. Each choice of $x$ determines $y$ by polynomial
substitution over $\mathbb Z$, so the coordinate algebra is unchanged.
\end{proof}

\begin{geocorollary}\label{cor:binary-denominator}
Write $I_j=(R_j)$ and $M=2^j-1$. For an integer $a$,
\[
 a x_0\in I_j
 \quad\Longleftrightarrow\quad
 \operatorname{lcm}_{1\le m\le M,\ m\ {\rm odd}}m\ \mid a .
\]
The least positive integer $a$ for which $a x_i\in I_j$ holds
simultaneously for all $i$ is $\operatorname{lcm}(1,\ldots,M)$.
\end{geocorollary}
\begin{proof}
In the factor indexed by $m>0$, $x_i$ equals its $i$th binary digit.
Thus $a x_0$ vanishes there exactly when this digit is zero or $m\mid a$.
The zeroth digit is one precisely for odd $m$, and every $m>0$ has
at least one nonzero digit. All coordinates vanish in the factor indexed
by zero.
\end{proof}

For fixed $k$, a sampler supported on primes of $o(j)$ bits therefore
has success probability zero on $R_j$, even for the full affine test
region. The unique characteristic-zero point survives every prime.
The excess points come from the integral torsion summand, whose order
is $M!$. The factorial appears here as a product over all Boolean
vertices. The presentation requires no arithmetic circuit computing
that integer. This obstruction concerns transferring the unmodified
system to a single small characteristic and counting its points there.
The argument gives no lower bound against other tests for isolation.

\paragraph{A homogeneous complete intersection.}
A related presentation has $j$ split homogeneous quadrics in $j$ variables.
First use variables $x_0,\ldots,x_{j-1},h$, and impose $x_i(x_i-h)=0$ and
$h+S(x)=0$. Eliminate $h$ to obtain $x_i(x_i+S(x))=0$.
The only solution with $h=0$ is the origin. If $h\ne0$, the vector $x/h$ is Boolean,
and its binary value $m$ must satisfy $1+m=0$. Over $\mathbb C$ this is
impossible. The $j$ quadrics are a homogeneous system of parameters in a
polynomial ring and hence form a regular sequence. In characteristic $p$,
exactly $\lfloor 2^j/p\rfloor$ words satisfy the equation, and each gives one
line whose nonzero points are disjoint from those of the other words. The count over
$\mathbb F_{p^e}$ is therefore $1+(p^e-1)\lfloor 2^j/p\rfloor$. Here
the complex scheme at the origin can be nonreduced. Theorem~\ref{thm:linear-prime-bits}
gives simple points in every fiber.

\paragraph{Where a straight-line program enters.}
If a constant-free straight-line program computes a nonzero integer $a$, its
gate equations together with $ay=1$ give a system with one complex point.
Its reduction has one point exactly at the primes not dividing $a$. On this
subclass prime survival measures the small prime divisors of an integer
computed by the program. In the Boolean example the offending word depends
on the prime. Thus the large set of bad primes is compatible with a short
presentation independently of the straight-line complexity of factorial
multiples~\cite{ChengUltimate}.

\subsection{The Gaussian-compressed modular transfer over $\C$}

\begin{geotheorem}[Gaussian-compressed $k$-bounded transfer over $\C$]\label{thm:complex-step}
Fix integers $d\ge 2$ and $k\ge 1$, put $L=\operatorname{lcm}(1,\dots,k)$, and let $c_*=2c_2(d)+c_{\mathrm{vv}}+10$ from Lemmas~\ref{lem:vv-toeplitz} and~\ref{lem:gauss}.
Let $\I$ output an explicit list of rational degree-$\le d$ filters, with the appended semantics of Definition~\ref{def:pruner}.
\begin{enumerate}[label=(\roman*),nosep]
\item \textbf{Witness-length transfer (poly-degree circuit inputs).}
  Suppose $\I$ takes division-free circuits (formal degree $\le|H|^{c_1}$, $c_1\ge c_*$) with $k$-bounded affine witness-length guarantee $p(N)$.
  There exist constants $A,C_3,C_4\ge 2$ (depending on $\I,d,k$, and the encodings) such that for all large $v$, all $s\ge v$, and all $t\ge 4$ satisfying $p(t(1+2v))\ge 2(\floor{\log_2 k}+3)/(t+1)$, putting $L_p=\ceil{C_3(t+\log_2(s+t+2))}$, $v'=tLL_p$, and $s'=\ceil{C_4G_d(t,LL_p)}$,
  \begin{equation}\label{eq:c-gauss-wl}
    \CS_{c_*}(s,v)\ \le\ (s+t+2)^A\Bigl[1+\CS_{c_*}(s',v')\Bigr].
  \end{equation}
\item \textbf{Pure description-length transfer (pure quadratic inputs).}
  Suppose $\I$ takes pure quadratic systems ($\{0,1,-1\}$ coefficients) with $k$-bounded affine description-length guarantee $p(L)$.
  There exist constants $A,C_3,C_4,C_H\ge 2$ such that for all large $s$ and all $t\ge 4$ satisfying $L_H=\ceil{C_H t s\log_2^4(t+s+2)}$ and $p(L_H)\ge 2(\floor{\log_2 k}+3)/(t+1)$, putting $L_p=\ceil{C_3(t+\log_2(s+t+2))}$ and $s'=\ceil{C_4G_d(t,LL_p)}$,
  \begin{equation}\label{eq:c-gauss-dl}
    \CS(s)\ \le\ (s+t+2)^A\Bigl[1+\CS(s')\Bigr].
  \end{equation}
\end{enumerate}
\end{geotheorem}
\begin{proof}
Build the parent $H$ from $t$ randomized pairs of Boolean sources exactly as in Section~\ref{sec:gadgets}: using Lemma~\ref{lem:vv-toeplitz}(a) and Lemma~\ref{lem:hom-nc1} (arity $N=t(1+2v)$, formal degree $\le L_H^{c_1}$) for (i), and using Lemma~\ref{lem:vv-toeplitz}(b) and Lemma~\ref{lem:quad-bool} (description length $L_H=\ceil{C_H t s\log_2^4(t+s+2)}$) for (ii). Use ordered pairs. Choose $j$ uniformly from $\{0,\ldots,t\}$ and $z\in\{0,1\}^t$ uniformly. In the mixed experiment draw both members of each pair $i\le j$ from $\mu_Y$. For $i>j$, draw member $z_i$ from $\mu_Y$ and its partner from $\mu_N$, independently. The first $j$ pairs give lines and the others give their designated endpoints. Write $\Phi_j$ for the product parametrization of this private region $K_j$. It is injective because each tag $\lambda_i$ is an explicit coordinate. The parent equations vanish identically on $K_j$. In the reference experiment replace every empty partner by a fresh $\mu_Y$ source. The full product is then parametrized by $\Phi$, and $K_j=\Phi(F_j(z))$ still lies in the parent. Hence testing the appended list alone on each private region gives exactly the surviving points there, without expanding the parent circuits.
Put $\epsilon=1/(8t(t+1))$ and assume $\mu_Y,\mu_N$ fool size-$S_*$ circuits to advantage $\epsilon$.

Run $D=\I(H;\rho)$ (length $\le s_D\le(s+t+2)^{e_0}$), clear denominators of $D$ \emph{before} restricting to $K_j$ to obtain $\widetilde D\subset\Z[x_1,\dots,x_N]$ (height $O(s_D^2)$), and let $\widetilde R_j(u)=\widetilde D(\Phi_j(u))\subset\Z[u_1,\dots,u_j]$ (degree $\le d$, height $h_1=O(s_D^2)\le(s+t+2)^{e_1}$).
Choose $C_3$ so $L_p=\ceil{C_3(t+\log_2(s+t+2))}\ge\ceil{(C_1+4)t+2\log_2(h_1+4)}$, draw an independent uniform prime $p\in[2^{L_p-1},2^{L_p}]$, and let $\Pi_p(T)\in\F_p[T]$ be a fixed canonical monic irreducible polynomial of degree $L$ defining $\F_{p^L}=\F_p[T]/(\Pi_p(T))$.
Output $Z=1$ iff $1\le|\Zero_{\F_{p^L}}(\widetilde R_j\bmod p)|\le k$ (for $j=0$, all entries of $\widetilde D(\Phi_0)$ vanish mod $p$).

\emph{Mixed acceptance.}
With probability $\ge p(N)$ (resp.\ $p(L_H)$) over $\rho$, $1\le|\Zero_\C(\widetilde R_j)|\le k$; conditioned on this event, $Z=1$ with probability $1$ if $j=0$ and $\ge 1-2^{-t}$ if $j\ge 1$ by Lemma~\ref{lem:prime-compress}(ii).
Thus $\E[Z]\ge\frac{2(\floor{\log_2 k}+3)}{t+1}-2^{-t}$.

\emph{Distinguisher cost (Gaussian compression + adaptive prefix witness-finding).}
Fix $(j,z,p)$, $\rho$, and all sources except one inactive $C_i$ ($i>j$); both $p$ and $\Pi_p$ are hardwired.
Compute $\widetilde R_j\bmod p$, apply Lemma~\ref{lem:gauss}(i) over $K_0=\F_p$ inside the distinguisher to obtain an equivalent system $\widetilde R'_j$ of $\le\binom{j+d}{d}$ equations with $\Zero_{\F_{p^L}}(\widetilde R'_j)=\Zero_{\F_{p^L}}(\widetilde R_j\bmod p)$, and apply Lemma~\ref{lem:gauss}(ii) over $\F_{p^L}$ to build an $\NCone$ circuit $F$ on $jLL_p\le v'=tLL_p$ variables (pinning unused bits to $0$) of size $s_F\le C_gG_d(t,LL_p)$ and depth $\le c_2(d)\log_2(s_F+2)$.

To decide $1\le|\Sol(F)|\le k$ using a hardwired $\NCone$-SAT circuit $S_{\mathrm{SAT}}$ for length $s'=\ceil{C_4G_d(t,LL_p)}$ (absorbing $O(kv')$ into $C_4$), $v'$ variables, and depth $\le c_*\log_2(s'+2)$, execute $k+1$ sequential stages wired into a single combinational circuit:
\begin{itemize}[nosep]
\item Stage $1$: query $S_{\mathrm{SAT}}(F)$; if $0$, reject. Otherwise recover the lexicographically first witness $w^{(1)}\in\{0,1\}^{v'}$ bit by bit in $v'$ sequential calls $S_{\mathrm{SAT}}(F\wedge\bigwedge_{r<q}[x_r=w^{(1)}_r]\wedge[x_q=0])$.
\item Stage $\nu$ ($2\le\nu\le k$): query $S_{\mathrm{SAT}}(F\wedge\bigwedge_{a<\nu}[x\ne w^{(a)}])$; if $0$, accept ($|\Sol(F)|=\nu-1\le k$). Otherwise recover $w^{(\nu)}$ in $v'$ sequential calls.
\item Stage $k+1$: accept iff $S_{\mathrm{SAT}}(F\wedge\bigwedge_{a=1}^k[x\ne w^{(a)}])=0$.
\end{itemize}
Each exclusion $\bigwedge_{a\le k}\bigvee_{r=1}^{v'}[x_r\ne w^{(a)}_r]$ adds size $O(kv'\log(2+kv'))$ and depth $\ceil{\log_2 v'}+\ceil{\log_2(k+1)}+2$, staying within length $s'$ and depth $c_*\log_2(s'+2)$.
Total calls to $S_{\mathrm{SAT}}$ are $k(v'+1)+1=O_k(v')$, so $S_*=\poly(s,t)[1+\CS_{c_*}(s',v')]$ (resp.\ $\poly(s,t)[1+\CS(s')]$).
By Lemma~\ref{lem:hybrid}(b), $\E[Z']\ge\E[Z]-t\epsilon$.

\emph{Reference acceptance (prime-fixed $k$-bounded flag bound).}
Condition on all ordered pairs in the reference experiment and on $\rho,p$. Their joint law is independent of $j,z$. Thus $T_p=\{\lambda\in\F_{p^L}^t:\widetilde D(\Phi(\lambda))=0\bmod p\}$ is fixed independently of $j,z$, including when two paired sources have the same trace.
By Lemma~\ref{lem:finite-private-flag} applied to $T_p$, $\E[Z']<(\log_2 k+2)/(t+1)$.
Combining bounds contradicts $t\ge 4$ and $\epsilon=1/(8t(t+1))$, and Lemmas~\ref{lem:minimax} and~\ref{lem:vv-toeplitz} give~\eqref{eq:c-gauss-wl} and~\eqref{eq:c-gauss-dl}.
\end{proof}

\subsection{Iterating the modular reduction}

\begin{proof}[Proof of Theorem~\ref{thm:complex-main}]
The converse direction is Theorem~\ref{thm:converse-c} below. It returns an appended filter on circuit inputs. For explicit quadratic inputs the standalone output consists of the original equations followed by this filter.
Put $\gamma_k=2(\floor{\log_2 k}+3)$.
For (i), a constant success bound implies every lower bound $c n^{-\delta'}$ with $0<\delta'<1/3$, so take $\delta>0$. Start from $3$-SAT ($s_0=O(v_0^3\log(v_0+2))\le v_0^4$ for large $v_0$), set $M=\max\{d+2,3\}$, $\beta=\frac{\delta}{1-\delta}<\frac{1}{2}$, and $\theta=\frac{2\beta+1}{2}\in(2\beta,1)$.
For $v\ge V_0$ and $s\le v^M$, set $t=\ceil{K v^\beta}$ with $c\cdot 3^{-\delta}K^{1-\delta}\ge\gamma_k$; then $t\ge\log_2(v^M+t+2)$, $C_3 t\le L_p\le 2C_3 t$, $v'=tLL_p\le 2C_3 L t^2\le v^\theta$, and $s'=\ceil{C_4G_d(t,LL_p)}\le(C_3 L t^2)^{d+2}\le(v')^M$.
Theorem~\ref{thm:complex-step}(i) gives $\CS_{c_*}(s,v)\le v^{AM+1}\CS_{c_*}(s',v')$, and Theorem~\ref{thm:meta}(i) yields $\CS_{c_*}(s_0,v_0)=\poly(v_0)$, so $\NP\subseteq\Ppoly$.

For (ii), if $p(N)\ge C_0 N^{-1/3}$ with $C_0>\gamma_k(6C_3 L)^{1/3}$, pick $\theta\in(0,1)$ with $C_0(\theta/(6C_3 L))^{1/3}\ge\gamma_k$ and set $t=\floor{\sqrt{\theta v/(2C_3 L)}}$, giving $v'\le\theta v$ and $s'\le(v')^M$; Theorem~\ref{thm:meta}(ii) gives $2^{O(\log^2 v_0)}$ (and $2^{o(\log^2 v_0)}$ when $p(N)=\omega(N^{-1/3})$).

For (iii), assume $0<\delta<\frac{1}{2d+3}$ (reducing $\delta=0$ to positive $\delta$) and pick $\varepsilon>0$, $\theta\in(0,1)$ with $\frac{(2d+2)(1+\varepsilon)\delta}{1-\delta}<\theta<1$.
For $s\ge S_0$, put $t=\ceil{K s^{(1+\varepsilon)\delta/(1-\delta)}}$; then $L_H\le t s^{1+\varepsilon}$, $(t+1)p(L_H)\ge\gamma_k$, $L_p\le 2C_3 t$, and $s'=\ceil{C_4G_d(t,LL_p)}\le s^\theta$.
Applying Theorem~\ref{thm:meta}(i) with $v=s$ and $M=1$ to Theorem~\ref{thm:complex-step}(ii) gives $\CS(s_0)=\poly(s_0)$.

For (iv), every mixed or reference parent in the reduction contains a Boolean endpoint in every block. For any parent $H$ satisfying the stated promise, appending the Boolean equations leaves $\Zero_\C(H)\cap\{0,1\}^n$, a set of cardinality between one and $2^n$.
\end{proof}

\subsection{A tradeoff for the number of independent nonlinear equations}
\label{sec:nonlinear-span}

Fix \(d\ge2\). For a list \(D\) of rational polynomials of degree at
most \(d\), let \(\nu(D)\) be the rank over \(\mathbb Q\) of the matrix
whose rows are their coefficient vectors in the columns of degrees
\(2,\ldots,d\). Thus row operations express the system as affine
equations together with \(\nu(D)\) possibly nonlinear equations.
Affine substitution cannot increase \(\nu(D)\), since it acts linearly on
polynomials modulo affine polynomials. Both assertions apply to
inhomogeneous filters. For a nonempty rational affine space \(A\), define
\(\nu_A(D)\) as the dimension of the span of the restrictions in
\(\mathbb Q[A]_{\le d}/\mathbb Q[A]_{\le1}\). An invertible affine
change of parameters induces an isomorphism on this quotient, so any
rational affine parametrization of \(A\) gives the same rank, and
\(\nu_A(D)\le\nu(D)\). A rationally presented complex affine space
admits such parameters by Galois descent of its linear equations.

\begin{geotheorem}[Isolation with a bound on the nonlinear equations]
\label{thm:nonlinear-span}
Fix integers \(d\ge2\), \(k\ge1\) and real numbers \(\alpha,\delta\ge0\)
satisfying
\[
                    \delta<\max\{1/3,\,1-2\alpha\}.
\]
The following are equivalent.
\begin{enumerate}[label=(\roman*),nosep]
\item \(\mathrm{NP}\subseteq\mathrm{P/poly}\).
\item There is a nonuniform randomized polynomial-size procedure on
division-free rational circuits \(H\) in \(N\) original variables
which appends an explicit rational degree-\(\le d\) filter \(D\).
On every input with nonempty complex affine-space support \(A\) it achieves
\[
 \Pr\!\left[\,1\le |Z_{\mathbb C}(H)\cap Z_{\mathbb C}(D)|\le k
             \ \text{and}\ \nu_A(D)\le C N^\alpha\,\right]
       \ \ge\ cN^{-\delta}
\]
for some fixed \(C,c>0\) and all sufficiently large \(N\), at every
input length. The input circuits may have unrestricted formal degree.
\end{enumerate}
In particular \(\alpha=1/4\) gives every \(\delta<1/2\). If the rank
condition is instead \(\nu_A(D)\le C\log(2+|H|)\), the equivalence
holds for every \(0\le\delta<1\).
\end{geotheorem}

\begin{proof}
The coordinate filter from Theorem~\ref{thm:converse-c} succeeds with
probability one and has \(\nu(D)=0\). We prove the converse using the
ordered pairs and private faces of Theorem~\ref{thm:complex-step}.
For source length \(s\), source arity \(v\), and \(t\) ordered pairs,
the hard parent has \(N=t(1+2v)\) variables. Fix
\[
 U=\max\{1,\min(t,\lceil C N^\alpha\rceil)\},\qquad
 e=\operatorname{lcm}(1,\ldots,k).
\]
Let \(b=\lceil C_1 U+C_2\log_2(s+t+2)\rceil\), where the constants are
chosen below. Draw one prime of \(b\) bits independently of the private
face, the public circuits, and the filter's random tape. On face \(j\)
use the usual injective affine parametrization in \(j\le t\) variables.

\emph{Eliminating linear equations.}
Clear the denominators of the output list before restricting to the
face. Write \(R\) for the resulting restricted integer list and
\(h=\nu(R)\). Retain \(h\) independent nonlinear rows. By subtracting
their rational linear combinations from the remaining rows, obtain an
equivalent list of \(h\) nonlinear rows and affine equations. Reject
if the affine equations are inconsistent over \(\mathbb Q\).
Otherwise solve them by rational elimination to parametrize their
solution space by \(r\) free coordinates. Reject if \(r>U\).
After substitution and clearing denominators let \(G\) be the remaining
system in \(r\) variables.

Record the nonzero pivots in this computation. There is a nonzero
integer \(\Delta\), with \(\log(2+|\Delta|)\le(s+t+2)^{O(1)}\),
such that for \(p\nmid\Delta\) the parameter map induces a bijection
between the zeros of \(G\bmod p\) and \(R\bmod p\) over every
extension of \(\mathbb F_p\). Indeed a nonzero maximum-rank minor in
the nonlinear columns furnishes the first row operations by Cramer's
rule. A nonzero maximum-rank minor for the affine pivot columns then
furnishes the parametrization. Invert these minors and the denominators
used in clearing the substituted equations. All row identities and
the inverse projection to the free coordinates hold over this
localization. Empty minors have value one. The input lists have
polynomially many entries of polynomial bit length as functions of
\(s+t\). Determinant bounds give polynomial bit length for the minors
and all entries after both eliminations. Substitution into degree-\(d\)
equations preserves these polynomial bounds. In particular the
coefficient bit heights of \(G\) and its total description length are
at most \((s+t+2)^{O(1)}\). Reject if \(p\mid\Delta\).

\emph{Mixed completeness and the reference bound.}
On a successful mixed face, \(R\) has between one and \(k\) complex
zeros. The privately parametrized face is the entire support \(A\) in this experiment, so \(h=\nu_A(D)\le C N^\alpha\). Its affine equations are consistent.
A nonempty finite zero set in \(r\) variables cut out by \(h\)
polynomials has \(r\le h\) by the affine dimension theorem. Thus
\(r\le U\). For \(r>0\), quantitative good reduction for \(G\)
gives a nonzero integer \(W\) with
\(\log(2+|W|)\le 2^{O_d(U)}(s+t+2)^{O(1)}\)
by D'Andrea--Ostafe--Shparlinski--Sombra~\cite[Theorem~2.1]{DOSS}.
For \(p\nmid W\) its geometric point count is preserved, and all these
points are defined over \(\mathbb F_{p^e}\). For \(r=0\) a successful
specialization consists of a single empty tuple and all the
substituted constant equations vanish identically. Take \(W=1\) in
that case. The elementary prime count in the proof of
Theorem~\ref{thm:complex-step} permits choices of \(C_1,C_2\) for which
\(\Pr[p\mid\Delta W]\le 1/(16(t+1)^2)\), uniformly over successful
mixed faces. On a surviving computation accept exactly when \(G\bmod p\)
has between one and \(k\) points over \(\mathbb F_{p^e}\).

In the all-unique reference experiment, fix the public input, the tape
and \(p\). The original cleared filter on the full product then defines
one set \(T_p\subseteq\mathbb F_{p^e}^t\), independently of the chosen
private face \(F_j(z)\). Any preprocessing rejection contributes zero.
Every acceptance implies \(1\le|T_p\cap F_j(z)|\le k\) by the
finite-field bijection. Hence Lemma~\ref{lem:finite-private-flag}
bounds reference acceptance by \((\log_2 k+2)/(t+1)\). This implication
requires neither good reduction nor a rank promise on the reference
output. For sufficiently large fixed \(\Gamma_k\), the gap in the
single-step hybrid therefore holds whenever
\(c(t(1+2v))^{-\delta}\ge \Gamma_k/(t+1)\).

\emph{Size of the successor.}
Reduce the rows of \(G\bmod p\) to at most \(\binom{r+d}{d}\)
independent rows. Apply the Boolean circuit construction and the
bounded-ambiguity witness search of
Theorem~\ref{thm:complex-step}. The new circuit uses at most
\(v'=Ueb\) Boolean witness variables, with any unused positions
pinned to zero, and has binary description length
\[
 s'=O_{d,k}\!\left((U+2)^{2d}(eb+2)^2
                \log\big((U+2)(eb+2)\big)\right).
\]
The field modulus and extension presentation are hardwired in the
hybrid test. Rational row operations used to form \(G\) enter only
the polynomial-size outer test. They do not enter the successor
circuit. Its depth, including the prefix and exclusion predicates,
is at most \(c_*\log_2(s'+2)\) for the same sufficiently large
constant \(c_*\) as in the original transfer. We obtain
\[
 \CS_{c_*}(s,v)\le(s+t+2)^{O(1)}
                         \big(1+\CS_{c_*}(s',v')\big).
\]

Take \(M\) fixed large enough that \(s'\le(v')^M\) for all large
\(v\) and that \(s_0\le v_0^M\) for the initial 3-SAT instances.
For \(0<\delta<1\) and \(s\le v^M\), choose
\(t=\lceil K v^{\delta/(1-\delta)}\rceil\) with \(K\) sufficiently
large for the hybrid gap. Put \(\gamma=\min(\delta,\alpha)/(1-\delta)\).
Then
\[
      U=O(1+v^\gamma),\qquad
      v'=O\big(U(U+\log(v+2))\big)\le v^{2\gamma+o(1)}.
\]
The stated parameter condition is equivalent to \(2\gamma<1\). Fix
\(2\gamma<\theta<1\), so that \(v'\le v^\theta\) eventually.
Theorem~\ref{thm:meta} iterates the recurrence in polynomial size.
For the logarithmic rank bound use
\(U=\max(1,\min(t,\lceil C'\log_2(s+t+2)\rceil))\),
since every hard parent has length polynomial in \(s+t\). This gives
\(v'=O(\log^2(v+2))\) throughout the induction for each fixed
\(\delta<1\). The arity-based success guarantee continues to apply
at every input length. The restriction \(s\le v^M\) is used only to
iterate from 3-SAT. Finally a positive constant success bound implies
the same guarantee at any smaller positive power \(cN^{-\delta'}\)
with \(\delta'>0\) in the indicated range.
\end{proof}

\subsection{Isolation with a rational survivor of bounded height}

For an integer $b\ge1$ let
\[
 \Gamma_b=\{a/q:\ a,q\in\mathbb Z,\ |a|<2^b,\ 1\le q<2^b\}.
\]
This bounds the binary length of each numerator and denominator. In particular $\{0,1\}\subseteq\Gamma_b$.

\begin{geotheorem}[Isolation with a short rational survivor]\label{thm:short-rational-witness}
Fix $d\ge2$, $k\ge1$, $0\le\delta<1$, and a positive integer-valued function $b$. The input consists of division-free rational circuits in $N$ variables defining a nonempty complex affine space $A$ with $A\cap\Gamma_{b(N)}^N\ne\varnothing$. The input contains no point of $A$. A successful output appends explicit rational equations of degree at most $d$, leaves between one and $k$ complex points, and leaves at least one point in $\Gamma_{b(N)}^N$. Under either of the following bounds, a nonuniform polynomial-size procedure achieving success $\Omega(N^{-\delta})$ on every promised input exists if and only if $\NP\subseteq\Ppoly$.
\begin{enumerate}[nosep]
\item $b(N)=O(N^\eta)$ for some $\eta\ge0$ with $2\delta+\eta<1$.
\item $b(N)=(\log(N+2))^{O(1)}$ and $\delta<1/2$.
\end{enumerate}
\end{geotheorem}
\begin{proof}
Use the paired circuit construction in the proof of Theorem~\ref{thm:complex-step}. A Boolean source has $v$ witness bits and description length at most $s$. The parent on $t$ pairs has $N=t(1+2v)$ variables. All mixed parents contain a Boolean vertex, so they satisfy the input promise even at $b(N)=1$. Each free parameter $u_i$ appears verbatim as a selector coordinate of the affine parametrization $\Phi_j$. Thus $\Phi_j(u)\in\Gamma_b^N$ implies $u\in\Gamma_b^j$. The converse can fail because a trace coordinate $1-a/q$ may need one extra numerator bit. The test uses the grid on the parameters. In the mixed experiment the privately known face is the entire parent support. On a successful output, at least one and at most $k$ parameter tuples on that face belong to the rational grid and satisfy all appended equations. For the lower bound one may enlarge $b$ to the ceiling of a polynomial or polylogarithmic upper envelope from the statement. The upper bound $k$ on the total number of complex survivors ensures that this enlargement preserves the preceding inference. Write $b$ for the resulting bound at this parent arity.

On a face with $j\le t$ free parameters, pull back the appended equations and take a basis of their coefficient rows over $\mathbb Q$. There are at most $M=\binom{j+d}{d}$ basis rows with $M$ entries apiece. For a tuple $u_i=a_i/q_i\in\Gamma_b$, write $Q=\prod_i q_i^d$. The vector
\[
                 z(u)=\bigl(Q u^\alpha\bigr)_{|\alpha|\le d}
\]
has integer entries and $\|z(u)\|_1\le M2^{djb}$. Positive denominators make $w\cdot z(u)=0$ equivalent to vanishing of the polynomial represented by the row $w$. The Frank--Tardos algorithm~\cite{FTweights} transforms $w$ in polynomial time into an integer row of the same dimension preserving the sign of $w\cdot z$ for every integer $z$ with $\|z\|_1<U$, where $U=1+M2^{djb}$. Its output has maximum entry in absolute value at most $2^{4M^3}U^{M(M+2)}$. Thus every compressed coefficient has $\operatorname{poly}_d(t,b)$ bits, independently of the original description length. The test at $j=0$ is direct.

A tuple is witnessed by $O(jb)$ sign, numerator and denominator bits. Range checks exclude zero denominators. Testing each compressed row uses integer products and sums of polynomial bit length, so it has polynomial-size Boolean circuits of logarithmic depth by iterated multiplication and addition in $\mathsf{TC}^0$~\cite{HABarithmetic}. Distinct encodings of the same tuple represent just one point. To count up to $k$, find one encoding by prefix queries, then exclude all equivalent encodings by cross multiplication in each coordinate. Repeat for up to $k+1$ distinct tuples. The successor SAT queries use $v'=O(t(b+1))$ bits and have descriptions of length $\operatorname{poly}_{d,k}(t,b)$. The polynomial cost of row selection and weight compression belongs to the outer test. All size bounds for the successor are independent of the parent's number of equations and coefficient lengths.

In the all-unique reference experiment fix the public parent and filtering tape. Under the full affine parametrization $\Phi$, the set
\[
 T=\{u\in\Gamma_b^t : \text{all the output equations vanish at }\Phi(u)\}
\]
is independent of the private stage and endpoints. Each fixed endpoint is $0$ or $1$, so the regional grid test counts exactly the appropriate private section of $T$. Lemma~\ref{lem:finite-private-flag} bounds reference acceptance by $(\log_2 k+2)/(t+1)$. Mixed acceptance is at least $cN^{-\delta}$ for a constant $c>0$. The minimax, hybrid and unique-source transfer in Theorem~\ref{thm:complex-step} now apply with the grid SAT test in place of the modular test.

For $0<\delta<1$ choose $t=\lceil K v^{\delta/(1-\delta)}\rceil$, with the constant $K$ large enough that $(t+1)cN^{-\delta}>2(\log_2 k+3)$. In case (1) the new variable budget is $O(v^{(\delta+\eta)/(1-\delta)})$. In case (2) it is $O(v^{\delta/(1-\delta)}(\log(v+2))^{O(1)})$. In each case $v'\le v^\theta$ for some fixed $\theta<1$ at large $v$. Pad to the stated variable budget, choose a fixed power bound on successor description length, and apply Theorem~\ref{thm:meta} to obtain polynomial-size SAT circuits. A constant success guarantee implies the hypothesis for a sufficiently small positive $\delta$ in either strict regime.

Conversely, given a candidate encoded tuple $w=(a_i/q_i)_i$ in the grid, append the equations $q_i x_i=a_i$ to $H$. This system is either empty or the rational singleton $w$. Under $\NP\subseteq\Ppoly$, Corollary~\ref{cor:one-prime-point} and the coin fixing in Theorem~\ref{thm:converse-c} give polynomial-size deterministic circuits for this verification on all inputs of the relevant lengths. The grid coordinates have polynomially many bits under both bounds. A Boolean satisfiability query on the verifier circuit tests extension of any prefix of a candidate encoding. Hardwire $b(N)$ at each arity (or a table for the polynomially many possible arities at a fixed input length) and apply SAT prefix search. The promised grid point can thus be found in nonuniform polynomial size. Appending its coordinate equations leaves exactly that point.
\end{proof}

\subsection{Coordinate filters under the circuit containment}

\begin{geotheorem}[Deterministic coordinate isolation]\label{thm:converse-c}
Assume $\NP\subseteq\Ppoly$. Given division-free rational circuits of bit-length $L$ in $n$ variables whose complex zero set is a nonempty affine space, a deterministic polynomial-size circuit outputs a subset $S\subseteq[n]$ such that appending $x_i=0$ for $i\in S$ leaves exactly one point. The input circuits may have unrestricted formal degree.
\end{geotheorem}
\begin{proof}
For each $S$, the system $H_S$ formed by adjoining the selected coordinate equations has empty support or an affine space. In the latter case its sole geometric component is Galois invariant. Corollary~\ref{cor:one-prime-point} with $B=1$ therefore decides feasibility on this entire promise. For any fixed public coins the existence of Merlin's reply is an NP predicate. Under the circuit containment, hardwire polynomial-size circuits for that predicate at all relevant message lengths. Amplifying the resulting randomized feasibility test to error below $2^{-m-1}$ on each promised $m$-bit description and fixing the coins gives a single polynomial-size deterministic test correct on all promised descriptions of that length. The descriptions of all $H_S$ have length polynomial in $L$.

Start with $S=\varnothing$. At step $i$ keep the equation $x_i=0$ if $H_{S\cup\{i\}}$ is feasible. The current space stays nonempty. Any coordinate whose equation is rejected is already constant on the current space, since a nonconstant affine function on a complex affine space takes every complex value. Every subsequent restriction preserves this constancy. In the final nonempty intersection every coordinate is fixed, so the intersection is a singleton. The successive tests and the output list have polynomial circuit size.
\end{proof}

\subsection{Testing circuit outputs of polynomial formal degree}

\begin{proof}[Proof of Theorem~\ref{thm:complex-vp}]
The converse in (i) is Theorem~\ref{thm:converse-c}.
For (i)--(iii), run one step of the minimax-hybrid transfer on length-$\ell$ Boolean sources using Lemma~\ref{lem:quad-bool} (arity $N=O(t\ell)\le v^{D_0}$).
By Lemma~\ref{lem:rabinowitsch}, testing $|\Zero_\C(D)\cap K_j|=1$ reduces to $j+1$ emptiness queries for systems $G=(g_1,\dots,g_M)$ of division-free circuits in $k\le 2t+1$ variables, size $s'=\poly(s)$, and formal degree $d'$.
Convert $G$ to paired integer numerators/denominators $(N_{g_r},D_{g_r})$: each $N_{g_r}$ has formal degree $\le d'$, size $O(s')$, and $\ell_1$-norm $\le 2^{2^{c_1 s'}}$.
By the Effective Hilbert Nullstellensatz~\cite{Kollar,Jelonek}, $\Zero_\C(G)=\emptyset$ iff there exist $q_1,\dots,q_M\in\Q[w_1,\dots,w_k]$ of degree $\le D_{\mathrm{NS}}=\max\{3,d'\}^k$ with $\sum q_r N_{g_r}=1$, i.e., a linear system $\mathcal M c=e_1$ with $R=\binom{D_{\mathrm{NS}}+d'+k}{k}\le(2\max\{3,d'\})^{k^2}$ rows and $C\le M R$ columns.
Every minor $\Delta$ of $[\mathcal M\mid e_1]$ has $|\Delta|\le 2^{R\log R+R\cdot 2^{c_1 s'}}$ by Hadamard's inequality, hence at most $2^{O(s'+k^2\log(d'+2))}$ prime divisors.
For each description it suffices to preserve one nonzero minor of maximal rank of $\mathcal M$ and one of $[\mathcal M\mid e_1]$, taking the empty minor for rank zero. All larger minors already vanish identically over $\Z$. Union-bounding over these two chosen minors for each of at most $2^{s'+1}$ descriptions fixes a prime $p$ of bit-length $O(s'+k^2\log(d'+2))$ preserving rank consistency throughout.
Evaluating each gate of $N_{g_r}$ as a dense polynomial in $\F_p[w_1,\dots,w_k]$ (at most $\binom{d'+k}{k}\le R$ monomials, since formal degree is monotone) and solving $\mathcal M c\equiv e_1\pmod p$ by Gaussian elimination takes deterministic size $\poly(s')\cdot(2\max\{3,d'\})^{O(t^2)}$.
Taking $t=\ceil{4/\epsilon}=O(1)$ for (i), $t=O((\log v)^a)$ for (ii), and $t=O(\sqrt{\log v/\log\log v})$ for (iii) gives the three claims.
\end{proof}

\subsection{Packing Boolean witnesses into integer coordinates}
\label{sec:packed-witness}

The witness arity of a complex parent can be reduced at the cost of a
longer circuit description. The following consequences concern the
unrestricted output class of Theorem~\ref{thm:complex-main}. Here the
input promise includes every nonempty complex affine space, and the
success probability is measured in the ambient arity at every
description length. Write $s$ for Boolean source description length
and $v$ for the number of Boolean witness bits. All circuit-size
conclusions are nonuniform.

\begin{geotheorem}[SAT circuits from isolation with packed coordinates]
\label{thm:packed-complex}
Fix $d\ge2$ and $k\ge1$. Suppose a polynomial-size procedure appends
explicit rational equations of degree at most $d$ and leaves between
one and $k$ complex points on every nonempty complex affine parent in $N$
variables with probability at least $p(N)$, uniformly in the length of the division-free input circuits of unrestricted formal degree. Then the following hold.
\begin{enumerate}[label=(\roman*),nosep]
\item For any positive success profile, Boolean circuit satisfiability
has circuits of size $(s+v+2)^{O(1)}2^{O(1/p(v))}$.
In particular, $p(N)=\omega(1/N)$ yields $2^{o(v)}$ circuits for
$3$-SAT on $v$ variables with polynomial-size descriptions.
\item If $p(N)\ge cN^{-\delta}$ for fixed $c>0$ and
$1/3<\delta<1/2$, $3$-SAT on $v$ variables with polynomial-size
descriptions has circuits of size $2^{O(v^\rho)}$, where
\[
                   \rho=\frac{3\delta-1}{2\delta}.
\]
\item If $p(N)\ge cN^{-1/3}(\log(N+2))^{-\lambda}$ for fixed
$c>0$ and $\lambda\ge0$, the same problem has quasipolynomial-size
circuits. For $0\le\lambda<1/3$ their size is
$2^{O((\log v)^2/\log\log v)}$. For $\lambda\ge 1/3$ the size bound
is $2^{O((\log v)^{3\lambda+1})}$, for $v$ sufficiently large.
\end{enumerate}
\end{geotheorem}

\begin{proof}
For an integer $1\le B\le v$, split the $v$ bits into
$w=\lceil v/B\rceil$ blocks. A block of $b\le B$ bits is represented by
its binary value in $\{0,\ldots,Q-1\}$, with $Q=2^b$. Use matching arities
and zero-pinned unused source bits throughout. Introduce just one
coordinate $Y$ per block. At scale $h$ impose
\[
                         \prod_{a=0}^{Q-1}(Y-ah)=0 .
\]
At $h=0$ this forces $Y=0$. At $h\ne0$ the value $Y/h$ belongs to the
grid. Each bit of a grid value is a rational Lagrange interpolation
polynomial of degree at most $Q-1$. Homogenize each such polynomial
to the common degree $2^B$ in $(Y,h)$, including the last, shorter
block. Its value on the grid is $h^{2^B}$ times the required bit.
These polynomials have arithmetic circuits of total binary length
$(v+2)^{O(1)}2^{O(B)}$: the Lagrange basis uses at most $Q$ linear
factors per term and the nonzero integer denominator of each term has
$O(Q\log(Q+1))$ bits. Powers of $h$ can be computed by squaring.

Feed the recovered scaled bits into the source verifier, using the
layer-by-layer squaring homogenization of Lemma~\ref{lem:hom-nc1} with
initial scale $h^{2^B}$. At nonzero scale this enforces acceptance of
the decoded witness, and at scale zero every recovered bit and the
final homogeneous equality vanish. The circuit has polynomial size in
the Boolean source length times $2^{O(B)}$ even for arbitrary source
depth, since all scale powers are shared. All internal gate values are
circuit gates, outside the ambient coordinates. At scales $1-\lambda$
and $\lambda$ the ordered pair therefore defines precisely the line
$(\lambda,(1-\lambda)a,\lambda b)$ when both sources are unique and the
appropriate endpoint when one is empty. Here $a$ and $b$ are integer
vectors of packed witness values. Their entries need not be Boolean.
For $t$ pairs the parent arity and binary length satisfy
\[
               N=t(1+2w),\qquad
               |H|\le (s+t+v+2)^{O(1)}2^{O(B)} .
\]
The coefficients in the private affine parametrization have $O(B+1)$
bits. The ordered-pair hybrid and Lemma~\ref{lem:finite-private-flag}
apply verbatim because the selectors are still explicit coordinates
with binary endpoint choices. When varying one source in the hybrid,
only the source descriptions are needed to construct the new parent.
The packed traces used by the regional test come from the fixed
sources. The Toeplitz promise transfer of Lemma~\ref{lem:vv-toeplitz}
preserves witness arity; the polynomial cost of generating the hashed
source descriptions is included in the displayed bound. More generally
the same transfer follows by hashing the original $v$ Boolean bits
before packing them. Choose a fixed $\Gamma_k$ sufficiently larger
than $\log_2 k+2$. A face test accurate on every successful mixed
section and dominated on the reference by the private-flag event
gives a SAT circuit by the minimax and hybrid proof of
Theorem~\ref{thm:complex-step} whenever $(t+1)p(N)\ge\Gamma_k$.

For (i), take $t=\max(4,\lceil 2\Gamma_k/p(v)\rceil)$.
If $t>v/8$, exhaustive search costs $2^{O(t)}\operatorname{poly}(s+v)$.
Otherwise put $B=4t$. The unpadded parent has
$N\le v/2+3t\le v$. Add pinned zero coordinates to bring its arity to
exactly $v$ in every experiment. To test a face with $j\le t$ free
parameters, check existence of one solution and of $k+1$ distinct
solutions of the restricted output over $\mathbb C$. For $a\in\{1,k+1\}$,
give real and imaginary parts for each of the $a$ tuples. After clearing
denominators, combine the real and imaginary parts of the equations
into one sum of squares. For each pair of tuples require that the sum
of squared coordinate differences $r$ be positive. Equivalently, introduce
one real variable $u$ for this pair and add $(ur-1)^2$ to the sum of
squares: the real polynomial $r$ is nonnegative everywhere. The resulting
single equation has $O_k(t)$ real variables, bounded degree, and polynomial
bit heights in the packed description length. Forming
these polynomials takes polynomial time in that length for fixed $d,k$.
The single-block existential real feasibility bound
of \cite{BPR,Renegar} therefore gives an exact face test of size
$(s+v+2)^{O(1)}2^{O_{d,k}(t+B)}$. Fixing the tape and input in the
reference experiment defines a single subset of $\mathbb C^t$, so the
private-flag estimate applies to this exact test. The hybrid,
minimax amplification and simultaneous hardwiring add only polynomial
factors in the packed length. This gives (i).

For (ii) and (iii) we use the modular face test, allowing the smaller
SAT query to be solved recursively. In the induction restrict to
$s\le v^M$, for a sufficiently large fixed $M$. The packed reduction
uses the logarithmic-depth source variant, with fixed allowed depth
constant $c_*$ as in Theorem~\ref{thm:complex-step}. Substitution of
integers having $B$ bits into a degree-$d$ filter gives coefficients of
bit height at most $(s+t+v+2)^{O(1)}2^{O(B)}$. Consequently
Lemma~\ref{lem:prime-compress} permits prime bit length
\[
             L_p=\lceil C(t+B+\log(s+t+v+2))\rceil .
\]
The parent, its filter, modular row reduction and the prefix-search
wrapper have sizes bounded by $(s+t+v+2)^{O(1)}2^{O(B)}$ times the
size of the successor SAT circuit. With $L=\operatorname{lcm}(1,\ldots,k)$
and $v'=tLL_p$, the successor has length $s'\le(v')^M$ as before,
increasing $M$ if necessary. The primality and field choices are
hardwired after the mixed and reference estimates. Thus,
for the depth-bounded Boolean SAT size function of
Theorem~\ref{thm:complex-step},
\[
 \CS_{c_*}(s,v)\le (s+t+v+2)^{O(1)}2^{O(B)}
                         \bigl(1+\CS_{c_*}(s',v')\bigr)
\]
whenever $(t+1)p\bigl(t(1+2\lceil v/B\rceil)\bigr)\ge\Gamma_k$.
The constants in the packed description and prime length bounds are
independent of $B,t$. Initial $3$-CNF instances can be balanced to logarithmic
depth and duplicate clauses can be removed.

In (ii), $0<\rho<1/2$. Choose $t=\lfloor a\sqrt v\rfloor$ with
$a>0$ sufficiently small, then $B=\lceil K v^\rho\rceil$ with $K$
sufficiently large. Since $B=o(t)$, the prime bound gives $v'\le v/2$
eventually by the choice of $a$. Since $1-\rho=(1-\delta)/(2\delta)$,
the power of $v$ in $t^{1-\delta}(B/v)^\delta$ is zero.
Increasing $K$ makes $(t+1)p(N)\ge\Gamma_k$. Each iteration adds
$O(v^\rho)$ to the logarithm of circuit size. The resulting geometric
sum is $O(v^\rho)$.

For (iii) first let $\lambda<1/3$ and put $b=\log(v+2)$.
Choose $B=\lceil Kb\rceil$ and
$t=\lceil a\sqrt v\,b^{(3\lambda-1)/2}\rceil$, with $a>0$ fixed.
The hybrid gap follows on taking $K$ large, since
$t N^{-1/3}(\log(N+2))^{-\lambda}$ is bounded below by a positive
constant times $a^{2/3}K^{1/3}$. The successor arity is
$O(v/b^{1-3\lambda})$, and the logarithmic cost of a step is $O(b)$.
As long as $b$ is large, its decrease at a step is
$\Omega_\lambda(\log b)$. There are $O_\lambda(b/\log b)$ steps before
$b$ is halved. Summing these costs over successive halving scales gives
$O_\lambda(b^2/\log b)$. For $\lambda\ge1/3$ instead choose
$t=\lfloor a\sqrt v\rfloor$ and $B=\lceil Kb^{3\lambda}\rceil$.
Choose $a$ small for $v'\le v/2$ and then $K$ large for the hybrid
gap. The logarithmic cost per step is $O(b^{3\lambda})$, and at most
$O(b)$ steps are needed. This proves (iii).
\end{proof}

\paragraph{The inverse-linear benchmark.}
For every nonempty complex affine space in \(N\) variables, a polynomial-size randomized affine filter leaves a singleton with probability \((1-o(1))/(N+1)\).
Guess its dimension \(r\) nearly uniformly in \(\{0,\ldots,N\}\) and append \(r\) homogeneous linear equations whose coefficients are chosen independently from an integer grid of at least \(N^3\) elements. On the correct guess, restriction to a basis of the direction space gives a square matrix. Its determinant is a nonzero polynomial of degree \(r\) in the sampled coefficients because some \(r\) coordinate functionals form a basis on the direction space. Schwartz--Zippel gives failure probability at most \(r/N^3\). Invertibility gives a unique point on the affine translate. Rounding a uniform \(O(\log(N+2))\)-bit integer to one of \(N+1\) choices gives each choice probability \((1+o(1))/(N+1)\) with sufficiently many bits. Under the assumption that \(v\)-variable \(3\)-SAT lacks \(2^{o(v)}\)-size circuits, no polynomial-size procedure in this model can improve the inverse-linear success rate by a factor tending to infinity on every input.

\paragraph{Cost of the integer alphabet.}
The explicit interpolation costs \(2^{O(B)}\). Even a polynomial-size division-free exact decoder for the least significant bit on the same integer grid, with rational constants of polynomial binary length in \(B\), would contradict the Shub--Smale \(\tau\)-conjecture~\cite{ShubSmaleTau}. Its output vanishes on \(2^{B-1}\) even integers and takes the value one at odd integers. Representing every gate by its integer polynomial numerator and constant integer denominator gives a constant-free circuit of size \(\operatorname{poly}(B)\) for a nonzero integer polynomial with all those roots. Binary expansion constructs the input constants within the same budget. This observation concerns the explicit integer alphabet and division-free scalar decoding.

\subsection{The finite-ring obstruction on a successful output}

\begin{geocorollary}[Finite rings and shifted successful filters]\label{cor:ring-selector}
Let $R$ be a nonzero finite unital ring, $n=\operatorname{char} R$, and
$M_j=2^j-1$. The system of Theorem~\ref{thm:linear-prime-bits} has at
least $1+\lfloor M_j/n\rfloor$ solutions in $R^j$. Equality holds if
$R$ has only the idempotents $0$ and $1$, in particular for a finite
local ring. More generally, if a commutative $R$ decomposes into factors
with only trivial idempotents, of characteristics $n_1,\ldots,n_s$, the
exact count is $\prod_{\ell=1}^s(1+\lfloor M_j/n_\ell\rfloor)$.

On the product of paired circuit blocks, fix a Boolean point $P$ of the
parent and let $P_i$ denote its $i$th selector bit. Write the selector
coordinates as $\lambda_0,\ldots,\lambda_{t-1}$. The appended quadratic
filter
\[
 x_r(x_r-1)=0\quad\hbox{for every ambient coordinate }r,\qquad
 \sum_{i=0}^{t-1}2^i(\lambda_i-P_i)=0
\]
retains exactly $P$ on the complex parent. On every private prefix face
containing $P$ with $j$ free selectors, its restriction over $R$ has
at least $\lfloor 2^j/n\rfloor$ solutions. Thus this single successful
output fails the bounded-count test at every characteristic
$n\le 2^j/(k+1)$, irrespective of how the nonzero finite ring of that
characteristic was chosen.
\end{geocorollary}
\begin{proof}
The Boolean words give distinct ring tuples. For a word of integer value
$m$, the last equation of the unshifted system reads $m1_R=0$, which
is equivalent to $n\mid m$. If all idempotents are trivial this accounts
for every solution. In a local ring at least one of $e,1-e$ is a unit
for each idempotent $e$, forcing $e=1$ or $e=0$. Counts for product rings
multiply. In a finite commutative ring one obtains the indicated
factorization by repeatedly splitting at a nontrivial idempotent via
$R\simeq eR\times(1-e)R$.

Each selector word on the complex paired parent determines its full
trace point, so binary uniqueness proves the isolation claim. On the
private face each varying trace coordinate is $0$, $\lambda_i$ or
$1-\lambda_i$; all remaining coordinates are Boolean constants. The
identity $(1-u)^2-(1-u)=u^2-u$ shows that the restricted quadratic
equations are equivalent to idempotence of the free selectors over
every $R$. The fixed tail agrees with that of $P$. Put
$a=\sum_{i=0}^{j-1}2^iP_i$. Every Boolean word $m$ in $[0,M_j]$
congruent to $a$ modulo $n$ survives. There are exactly
\[
  1+\lfloor a/n\rfloor+\lfloor(M_j-a)/n\rfloor
  \ \ge\ \lfloor 2^j/n\rfloor
\]
such words. For rings with only trivial idempotents this also gives the
exact shifted count.
\end{proof}

For $R=\mathbb Z/p^a\mathbb Z$, the unshifted count depends on $p^a$,
so the total precision $a\log_2p$ must grow linearly with $j$ at fixed $k$.
In general $\lvert R\rvert\ge n$ because the additive order of $1_R$
is $n$. A fixed-width encoding of an arbitrary element of a ring on which
the shifted test succeeds consequently needs at least
$j-\log_2(k+1)$ bits. Encoding the $j$ free coordinates independently in
this format consumes $\Omega(j^2)$ witness bits. When $j$ is of order $t$,
the arity recurrence of Theorem~\ref{thm:complex-step} thus meets its
cubic-root boundary for this implementation of the count test. Variable
encodings and preprocessing can exploit the presentation; for example,
the embedded Boolean words in this example themselves admit $j$-bit
encodings. Constructing the displayed filter requires the selector word of
$P$. Its role is to exhibit a legitimate successful output on the mixed
parents, where a test whose completeness relies only on the bounded
complex count must apply.

\paragraph{Repeated squaring and \(p\)-adic precision.}
There is also a quadratic presentation in which spurious field points
persist through exponentially many lifts. Use \(m\) Boolean variables,
put \(S=\sum_{i=0}^{m-1}2^ix_i\), and adjoin
\[
 y_0=S,\qquad y_{i+1}=y_i^2\quad(0\le i<r),\qquad y_r=0.
\]
The only complex point is the origin. Over \(\mathbb Z/p^a\mathbb Z\)
the Boolean word determines every \(y_i\), and the last equation holds
exactly when \(p^{\lceil a/2^r\rceil}\) divides the integer \(S\).
The total point count is therefore
\[
 1+\left\lfloor(2^m-1)/p^{\lceil a/2^r\rceil}\right\rfloor.
\]
In particular it is identical to the count over \(\mathbb F_p\) for
every \(1\le a\le 2^r\). In every prime characteristic the geometric
fiber is reduced: after eliminating the wires its coordinate algebra
is a quotient of the split Boolean algebra, a finite product of fields.
Taking \(m=r\) and \(p\) fixed makes a precision exponential in the
number of variables necessary just to lower the count below its first
modular value. This example concerns lifting the presented equations.

\subsection{Recovering large coordinates from a Boolean seed}\label{sec:seed-recovery}

Let \(A\) be a nonempty complex affine space defined over \(\mathbb Q\), and
write \(y_i=x_i|_A\) for its ambient coordinate functions. For an appended
degree-\(d\) list \(D\), put \(W=\operatorname{span}_{\mathbb Q}(D|_A)\)
in the coordinate ring \(\mathbb Q[A]\). Start with the \(y_i\) for which
\(y_i^2-y_i\in W\). Given a set \(E\) of coordinates reached so far,
adjoin every \(y_i\) belonging to
\[
 W+\operatorname{span}_{\mathbb Q}
 \{1,\ y_{a_1}\cdots y_{a_l}:1\le l\le d,\ y_{a_1},\ldots,y_{a_l}\in E\}.
\]
Call \(D\) recoverable from its Boolean coordinates on \(A\) if this
process reaches every ambient coordinate. This condition is independent of
the affine parametrization of \(A\). It allows intermediate non-Boolean
values of unrestricted height.

\begin{geotheorem}\label{thm:boolean-recovery}
Fix \(d\ge2\), \(k\ge1\), and \(0\le\delta<1/2\). Consider division-free
rational circuit inputs of unrestricted formal degree whose complex
support \(A\subseteq\mathbb C^N\) is an affine space.
A randomized nonuniform polynomial-size procedure which, with probability
\(\Omega(N^{-\delta})\) on every nonempty promised input, appends an
explicit degree-\(d\) or lower list \(D\) recoverable from its Boolean
coordinates on \(A\) and leaves between one and \(k\) points exists
if and only if \(\NP\subseteq\Ppoly\). The procedure need not identify the
coordinates or supply their order of recovery.
\end{geotheorem}
\begin{proof}
Under the circuit containment, append the coordinate equations from
Theorem~\ref{thm:converse-c}. Since their intersection on \(A\) is one
point, their affine restrictions span its affine-linear vanishing equations
inside \(A\). In particular each \(y_i\) is a rational constant modulo
\(W\), so every coordinate is reached in the first step.

For hardness, use the private face in Theorem~\ref{thm:complex-step}.
Use Boolean SAT on arbitrary-depth circuits throughout. Valiant--Vazirani
restriction preserves witness arity and costs polynomial size. The paired
construction of Lemma~\ref{lem:hom-nc1} uses \(1+2v\) variables for two
sources on \(v\) inputs and polynomially many gates for arbitrary source
depth (at most the source size). Its formal degree can be exponential,
which the present input model allows.

On the \(j\)-dimensional private face in a product of \(t\) pairs, the
restricted ambient coordinates are \(0,1,u_i,1-u_i\) with \(1\le i\le j\),
and each \(u_i\) occurs. Compute a rational row basis of \(W\) in the
monomials of degree at most \(d\) in the parameters. Mark a parameter
\(u_i\) as a Boolean seed when \(u_i^2-u_i\in W\).
This test is identical for a complemented coordinate, since
\((1-u_i)^2-(1-u_i)=u_i^2-u_i\).
Repeatedly test by linear algebra whether an unreached \(u_i\) can be
written as \(P_i(u_E)\) modulo \(W\), for a polynomial of degree at most
\(d\) in the reached parameters. Complemented coordinates generate the
same span with the constant one. Thus this computation implements precisely
the closure above on the private parametrization. Reject if it stops before
all parameters are reached. Otherwise retain one recovery polynomial for
each newly reached parameter. In evaluating the resulting program the seed
parameters are Boolean and each remaining parameter is computed once in
the order of recovery.

For each Boolean seed word, this program gives a single rational parameter
tuple. Accept it as a survivor precisely if every restricted basis row
vanishes there. Distinct seed words give distinct points because the seed
parameters occur in the tuple. Conversely every complex solution has Boolean
seed and obeys all recovery equations. Consequently the regional test
counts exactly the complex points whenever recovery succeeds. In
particular, in the reference experiment every accepting recoverable face
satisfies the private-flag predicate for the same fixed set
\(T=Z_{\mathbb C}(D\circ\Phi)\), irrespective of which coordinates and
order were found on that face.

We implement the seed test with a successor circuit of length independent
of the original coefficients up to a logarithm. Write \(s\) for the Boolean
source length. All basis and recovery rows are computed in the original
parameter coordinates, before composing the recovery polynomials.
The linear systems have \(\operatorname{poly}_d(t)\) monomial columns,
and the restricted explicit coefficients have polynomial bit length in
\(s+t\). Determinant bounds therefore give bit length \((s+t)^{O(1)}\)
for every coefficient retained. There are \(\operatorname{poly}_d(t)\)
coefficient occurrences and arithmetic gates in the composed circuit
evaluating all restricted basis rows: reuse each recovered parameter by
fanout. For each of at most \(2^t\) seed words, the nonzero numerators and
the denominators of these rational evaluations have bit length at most
\(2^{\operatorname{poly}_d(t)}(s+t)^{O(1)}\). This follows by computing
numerator-denominator pairs gate by gate, with at most a constant-factor
increase in maximum bit length at each gate. The product of the input
coefficient denominators and one nonzero evaluation numerator for each
failing seed still has logarithm at most
\(2^{\operatorname{poly}_d(t)}(s+t)^{O(1)}\).

A uniform prime of \(b=\operatorname{poly}_d(t)+O(\log(s+t+2))\) bits
therefore preserves the status of every seed simultaneously with probability
at least \(1-1/(16(t+1)^2)\), by the prime interval count used in
Lemma~\ref{lem:prime-compress}. The polynomial and the constant in this
choice may be fixed for the procedure, and \(p\) is sampled independently
of the face and tape. Reject on a bad coefficient denominator. This
uniform estimate applies on every successfully recognized face, including
reference faces with any number of complex solutions, because their
solutions have the finite seed parametrization. Conditional on the
reference parent and filter tape, average the error over faces and primes.
Reference acceptance is at most
\((\log_2 k+2)/(t+1)+1/(16(t+1)^2)\) by
Lemma~\ref{lem:finite-private-flag}, and mixed acceptance is at least
the hypothesized success probability minus the same error term.

On a fixed prime, the successor circuit evaluates the composed program
over \(\mathbb F_p\) on at most \(t\) Boolean witness bits. Each rational
coefficient is reduced in the outer test. With unused bits pinned,
the successor has \(v'=t\) witness variables and description length
\(\operatorname{poly}_d(t,\log(s+t+2))\).
Use the \(k+1\) stage search and exclusion test from
Theorem~\ref{thm:complex-step}, with unrestricted-depth SAT in place of
logarithmic-depth SAT. The hybrid test can hardwire the complete private
configuration and all sources except the switched partner, and performs
the face calculations in polynomial size. For
\(N=t(1+2v)\) and \(t=\lceil K v^{\delta/(1-\delta)}\rceil\),
a sufficiently large \(K\) yields the hybrid gap for \(0<\delta<1/2\).
On \(s\le v^M\), \(v'=t\le v^\theta\) for some fixed \(\theta<1\);
taking \(M\) sufficiently large absorbs the successor description.
The minimax transfer and Theorem~\ref{thm:meta} give polynomial-size SAT
circuits. A positive constant guarantee implies the needed guarantee for
any sufficiently small fixed positive exponent.
\end{proof}

For example, on a designated group of selector coordinates impose the
Boolean equations and set their binary value equal to that of one Boolean
word. On the remaining selectors impose \(u_{i_1}=3\) and
\(u_{i_{a+1}}=u_{i_a}^2\) in any order. On the full free selector space
this system has one point. Its Boolean selectors supply the seed set, the
first chain value is recovered from a constant, and closure recovers the
rest. Permuting the selectors does not affect the recognition algorithm.
With two linearly growing groups, the survivor can have exponential
coordinate bit length and the restricted nonlinear rank can grow linearly
in the face dimension. The verification uses a long prime to compare
arithmetic evaluations while a successor witness records only the
Boolean seed.

\begin{geocorollary}[Few independent Boolean seed coordinates]
\label{cor:boolean-seed-rank}
Write \(B_A=\operatorname{span}_{\mathbb Q}
\{y_i:y_i^2-y_i\in W\}\) and define
\[
 r_A(D)=\dim_{\mathbb Q}
 \big((B_A+\mathbb Q\cdot1+W)/(\mathbb Q\cdot1+W)\big).
\]
Fix \(C>0\) and \(\eta\ge0\). If a successful tape must also satisfy
\(r_A(D)\le C N^\eta\), the equivalence in
Theorem~\ref{thm:boolean-recovery} holds throughout
\[
                  0\le\delta<\max\{1/2,1-\eta\}.
\]
In particular, for bounded seed rank it holds for every \(\delta<1\).
\end{geocorollary}
\begin{proof}
On each private face, choose a basis of actual marked parameter
coordinates modulo \(\mathbb Q\cdot1+W\). The affine complements and
constants in the ambient chart add no dimensions to this quotient, so
its dimension is exactly \(h=r_A(D)\). Reject the face when
\(h> C N^\eta\). Gaussian elimination expresses every remaining
marked parameter as an affine polynomial of those \(h\) coordinates
modulo \(W\). Feed these affine recovery rules into the preceding
straight-line program before the nonlinear ones. Every complex
solution still arises, and testing all basis rows of \(W\) removes
every invalid assignment. The basis coordinates are present in the
computed tuple, so different accepted assignments give different points.
The coefficient, prime, reference, and circuit-length bounds from the
preceding theorem continue to hold.

For \(0<\delta<1\), take \(t=\lceil K
v^{\delta/(1-\delta)}\rceil\) as before. The number of bits needed
in a successful regional search is bounded uniformly by
\[
 h\le \min\{t,C(t(1+2v))^\eta\}
      =O\!\left(v^{\min\{\delta,\eta\}/(1-\delta)}\right).
\]
The exponent is below one exactly in the stated range. Choose a fixed
\(\theta\) strictly between this exponent and one and pad to
\(v'=\lceil v^\theta\rceil\) witness bits. The successor size is
\(\operatorname{poly}_d(t,v',\log(s+t+2))\), so a sufficiently large
constant \(M\) gives \(s'\le(v')^M\) when \(s\le v^M\).
Enlarging \(\theta\) slightly absorbs the ceiling in the shrinkage
bound. This proves the claim by Theorem~\ref{thm:meta}. The
coordinate-cut converse makes every ambient coordinate constant modulo
\(W\), hence has \(r_A(D)=0\). The case \(\delta=0\) follows from any
sufficiently small positive exponent.
\end{proof}

\subsection{Bounded algebraic height of a survivor}
\label{sec:short-algebraic-survivor}

Write $h(x)$ for the absolute logarithmic Weil height in base two.
For $x=(x_1,\ldots,x_m)$ use the coordinate bound $\max_i h(x_i)$.
If a rational system has $1,\ldots,k$ distinct complex zeros, then every
zero $x$ is algebraic and $[\mathbb Q(x_1,\ldots,x_m):\mathbb Q]\le k$:
all its Galois conjugates are again zeros.

\begin{geocorollary}[Algebraic survivors of bounded height]\label{thm:short-algebraic-witness}
Keep the input promise, parameters and two probability ranges of
Theorem~\ref{thm:short-rational-witness}. On a successful tape require
between one and $k$ complex survivors, at least one of which has
coordinate heights at most $b(N)$. This weaker requirement gives the
same equivalence with $\mathrm{NP}\subseteq\mathrm{P/poly}$.
\end{geocorollary}

\begin{proof}
A rational point of the input grid $\Gamma_{b(N)}^N$ already has the
required height, so the converse in Theorem~\ref{thm:short-rational-witness}
applies. For the lower implication take $e=k$ and write $b=b(N)\ge1$.
The selector coordinates of a successful survivor on a mixed face
have heights at most $b$ and together generate a field of degree at most $e$.

\emph{A finite set of encodings.}
For fixed $e$ there is a constant $C_e$ with the following property.
Every tuple of coordinate heights at most $b$ generating a field
$E$ of degree at most $e$ can be written, for one algebraic integer
$\theta$, in the form $P_i(\theta)/q_i$. Its monic minimal polynomial
$g$ has degree $r\le e$, the $P_i$ have integer coefficients and degree
less than $e$, and all coefficients and positive denominators take at
most $B=\lceil C_e(b+1)\rceil$ bits.
To see this, at most $\lfloor\log_2 e\rfloor$ coordinates generate $E$,
since any strict field enlargement at least doubles the degree.
Multiplying a coordinate by the leading coefficient of its primitive
integer minimal polynomial makes it integral. The height formula in
terms of the Mahler measure bounds the leading coefficient and each
conjugate of the coordinate by $2^{eb}$. A linear combination of the
scaled generators with weights in $\{0,\ldots,e^2\}$ separates all
embeddings of $E$: each pair excludes one proper hyperplane, and there
are at most $\binom e2$ pairs. This gives an integral primitive element
$\theta$ with all conjugates bounded by $2^{O_e(b+1)}$. For $E=\mathbb Q$
take $\theta=0$. The same bound holds for the coefficients of $g$.
To express the integral multiple of any coordinate in the power basis
of $\theta$, solve the trace equations with matrix
$(\operatorname{Tr}_{E/\mathbb Q}(\theta^{a+c}))_{0\le a,c<r}$.
Its determinant is nonzero by separability. Its entries and the
right-hand sides are integers of $O_e(b+1)$ bits. Cramer's rule,
followed by restoring the coordinate denominator, proves the assertion.

Allow certificates consisting of one monic integer polynomial $g$ of
degree $1\le r\le e$ and $j$ pairs $(P_i,q_i)$ with the preceding
degree and $B$-bit bounds. For $g$ allow the larger bit budget
$B_r=(3e)^{e-r}(B+2)$ per coefficient. These budgets are closed under
passing to a monic irreducible factor over $\mathbb Q$. Indeed such a
factor is integral and its coefficients are elementary symmetric functions
of a subset of the roots of $g$, all of modulus at most $1+2^{B_r}$.
The bit budget for any smaller degree absorbs this bound.
A certificate specifies the finite set of tuples
$(P_i(\theta)/q_i)_{i=1}^j$ as $\theta$ ranges over the complex roots
of $g$. Write $\mathcal G_j$ for the union of all such sets,
before imposing any filter.

\emph{A test for distinct geometric points.}
Pull the filter back to the private face and take a rational row basis
of its coefficient matrix as in Theorem~\ref{thm:short-rational-witness}.
Given a certificate put $Q=\prod_i q_i^d$. For each $|\alpha|\le d$
compute the residue of $Q\prod_i(P_i(T)/q_i)^{\alpha_i}$ modulo $g$.
It is an integer polynomial of degree $<r$. Its coefficients have
$O_{e,d}(jB+1)$ bits: the product of the $P_i$ used in a monomial has
degree at most $d(e-1)$, the powers of the denominators clear
integrally, and division by the monic polynomial $g$ uses only
$O_{e,d}(1)$ reduction steps. Apply Frank--Tardos compression to
each filter row with the integer-vector norm bound
$\binom{j+d}{d}2^{O_{e,d}(jB+1)}$. It preserves the zero test for
each of the $r$ coefficient positions, simultaneously for every
allowed certificate. Accepting a certificate requires all compressed
row residues to vanish. Every point it describes then satisfies the
filter. Conversely, if a point of $\mathcal G_j$ satisfies the
filter, replace its certificate's modulus by the minimal polynomial
of the particular root representing it. That modulus is allowed, and
all row residues now vanish identically.

To test whether there are at least $\ell$ distinct points, for
$1\le\ell\le k+1$, guess $\ell$ such certificates. Also guess a
linear form $a\cdot u$ with integer coefficients from
$\{0,\ldots,(k+1)^2\}$.
For each certificate build the multiplication matrix of
$\sum_i a_i P_i(T)/q_i$ on $\mathbb Q[T]/(g)$. Its characteristic
polynomial has as its roots exactly the projected values of the tuples
it represents, including when $g$ has repeated roots. Multiply the
$\ell$ characteristic polynomials and check whether the product has
at least $\ell$ distinct roots. This last test follows from the degree
of the gcd with its derivative, equivalently a Sylvester rank test.
Distinct projected values always certify distinct tuples. Given
$\ell$ distinct actual tuples, there exists a form in the prescribed
box separating them, by the same hyperplane counting argument as
above. This test therefore counts points independently of collisions
between encodings or between conjugates.
For the interval $[1,k]$ it suffices to test existence for $\ell=1$
and nonexistence for $\ell=k+1$.

The matrices, characteristic polynomials and Sylvester matrices have
bounded dimension in terms of $e,k$. Their integer arithmetic, after
clearing positive denominators, has polynomial bit length.
Iterated products and sums have polynomial-size, logarithmic-depth
Boolean circuits~\cite{HABarithmetic}. The same depth suffices for
constant-dimensional minors and their zero tests. Padding to a fixed
capacity gives $v'=O_{e,k}(t(B+1))$ witness bits and successor
description length $(t(B+1)+2)^{O_{e,d,k}(1)}$ independently of the
parent length. The row compression takes place in the outer test.

In the reference experiment use the fixed set of points in
$\mathcal G_t$ satisfying the full pulled-back filter.
Dropping coordinates preserves membership in the encoding grid, and
adjoining the fixed endpoints $0,1$ uses constant coordinate polynomials
in the same field representation. Consequently its section on any private
face is exactly the set counted by the regional test. On a successful
mixed tape the short surviving point gives at least one grid parameter
tuple, and the count is at most $k$ by the total complex survivor bound.
The private flag estimate and recurrence of
Theorem~\ref{thm:short-rational-witness} apply with $B=O_e(b+1)$.
\end{proof}

\subsection{Rational survivors with a common straight-line program}
\label{sec:common-slp}

A list of rational numbers has \emph{straight-line complexity at most
\(g\)} here if one program with at most \(g\) gates over
\(\{0,1,-1,+,-,\times\}\) produces integers from which each number can
be selected as a ratio with nonzero denominator. Repeated values and
output indices do not contribute gates. A program allowing divisions
at intermediate gates can be converted to this form with constant-factor
gate overhead by propagating numerator--denominator pairs. Specifying
\(t\) output values costs \(O(t\log(g+2))\) bits in addition to the
description of the program.

\begin{geotheorem}[A shared program for the surviving coordinates]
\label{thm:common-slp}
Fix the degree \(d\ge 2\), ambiguity \(k\ge 1\), and
\(\delta,\eta\ge0\) with
\[
                         \delta+\max\{\delta,\eta\}<1.
\]
Consider inputs \(H\) of division-free rational circuits in \(N\)
variables defining a nonempty complex affine space containing an
undisclosed Boolean vertex. Appended filters are explicit rational
systems of degree at most \(d\). A tape succeeds if it leaves between one
and \(k\) complex points, including a rational point whose coordinates
have straight-line complexity at most \(C N^\eta\). A randomized
nonuniform polynomial-size procedure attaining success
\(\Omega(N^{-\delta})\) on every promised input, for a fixed \(C\),
exists if and only if \(\NP\subseteq\Ppoly\).
In particular \(\eta=1/2\) gives every \(\delta<1/2\), allowing
coordinates of exponential bit length.
\end{geotheorem}

\begin{proof}
Suppose first that such a procedure exists. Use the ordered pairs of
Theorem~\ref{thm:complex-step}, with \(t\) pairs of Boolean sources of
length at most \(s\) and arity \(v\). Here we use \emph{general}
Boolean source circuits. The zero-wire homogenization in
Lemma~\ref{lem:hom-nc1} has size polynomial in source length and depth
and uses \(N=t(1+2v)\) variables regardless of depth. The parent
arithmetic circuits are allowed unrestricted formal degree. Ordinary
Valiant--Vazirani restrictions using an affine binary hash preserve
the witness arity and have polynomial description length.

Put \(g=\max(1,\lceil C N^\eta\rceil)\) and
\(w=(g+t)\lceil\log_2(g+2)\rceil\). A code of \(O(w)\) bits specifies
a \(g\)-gate program and a numerator and denominator address for each
of the \(t\) selectors. Padding or repeated codes are harmless. At a
prime \(p\), evaluate the program in \(\mathbb F_p\), discard codes with
a zero selected denominator, and let \(\mathcal P_{t,g,p}\subseteq
\mathbb F_p^t\) be the set of distinct tuples produced. The verifier on
face \(F_j(z)\) guesses a code for a \emph{full} \(t\)-tuple, verifies
the suffix \(u_i=z_i\) for \(i>j\), and tests the restricted filter on
the first \(j\) coordinates. The same set \(\mathcal P_{t,g,p}\) is
therefore used at every private stage and endpoint.

Clear the filter denominators before choosing a face as in
Theorem~\ref{thm:complex-step}. Fix a successful mixed output and its
private face, and write \(R_j\) for the restricted integer equations.
There is a positive integer \(W\) with
\[
                   \log(2W)\le 2^{O_{d,k}(w)}(s+t+2)^{O(1)}
\]
such that at every \(p\nmid W\) between one and \(k\) coded tuples pass.
To see this, inspect all \(2^{O(w)}\) possible codes over the integers.
A zero selected denominator stays zero in every characteristic.
For each other code include all its denominator values in \(W\) in
absolute value. Include also the nonzero numerators of the suffix
comparisons and of evaluations of the rows of \(R_j\), clearing
denominators by the product of their \(d\)th powers. Use their
absolute values, taking the empty product to be one.
Every register of a \(g\)-gate integer program has \(2^{O(g)}\) bits.
Each evaluation numerator consequently has bit length at most
\(O_d(t2^{O(g)})+(s+t+2)^{O(1)}\). The number of rows is polynomial
in \(s+t\). These bounds prove the display. The product is used only
to count exceptional primes.

Away from these primes, each accepted modular code comes from an
actual rational solution on the face. Equal rational tuples reduce
to equal modular tuples. There are at most \(k\) such rational
solutions by mixed success. Conversely, the successful rational
survivor gives at least one code: its selector coordinates occur
verbatim in the parent, and its fixed suffix consists of the designated
endpoints. Sample a prime of \(b=\lceil C_1 w+C_2\log_2(s+t+2)\rceil\)
bits. The prime count used in Lemma~\ref{lem:prime-compress} allows
fixed constants for which the exceptional probability is at most
\(1/(16(t+1)^2)\).

On any face the test accepts when there are between one and \(k\)
\emph{distinct} coded tuples passing its equations and suffix test.
In the reference experiment, fixing the public parent, the output
tape and the prime fixes
\[
 T_p=\{u\in\mathcal P_{t,g,p}:\ D(\Phi(u))=0\bmod p\},
\]
where the displayed equations denote the globally cleared list.
The test counts exactly \(T_p\cap F_j(z)\). No good-prime condition is
needed on reference inputs. Lemma~\ref{lem:finite-private-flag} bounds
reference acceptance by \((\log_2 k+2)/(t+1)\).

To implement the test, reduce the rows of \(R_j\bmod p\) to a basis of
at most \(\binom{t+d}{d}\) rows and hardwire the resulting coefficients
in the next Boolean query. Use one SAT query for existence and one for
existence of \(k+1\) codes with pairwise distinct decoded tuples.
The latter compares the coordinates by cross multiplication in
\(\mathbb F_p\); repeated programs or different descriptions of the same
tuple do not increase the count. Field arithmetic, register-address
selection, program evaluation, and the two predicates all have circuit
size polynomial in \(t,g,b\), since \(d,k\) are fixed.
Program evaluation may have polynomial depth. This is the reason
for using general SAT and unrestricted formal degree for the inputs.
Pad to \(v'=O_k(w+\log(s+t+2))\) witness bits, so both query
descriptions have length \(s'\le (v'+2)^{O_{d,k}(1)}\), independently
of the original filter length. Only the outer hybrid test performs
the row reduction. As in Theorem~\ref{thm:complex-step}, this gives
\[
      \CS(s,v)\le (s+t+2)^{O(1)}(1+\CS(s',v'))
      \quad\text{if}\quad
      (t+1)cN^{-\delta}\ge 2(\log_2 k+3).
\]
For \(0<\delta<1\) choose \(t=\lceil K v^{\delta/(1-\delta)}\rceil\).
With \(s\le v^M\) for fixed sufficiently large \(M\), this yields
\[
                  v'\le v^{\max(\delta,\eta)/(1-\delta)+o(1)}.
\]
The exponent is strictly below one, so Theorem~\ref{thm:meta} gives
polynomial-size circuits for SAT. The case of positive constant success
follows by taking a sufficiently small positive \(\delta\).
For the reverse implication, under \(\NP\subseteq\Ppoly\) the Boolean
prefix search used for Theorem~\ref{thm:finite-witness} selects a
vertex. A fully specified Boolean tuple can be tested by pinning all its coordinates and using Corollary~\ref{cor:one-prime-point} on the resulting empty or singleton system. Coin fixing as in Theorem~\ref{thm:converse-c} gives a circuit for this predicate, and SAT prefix search on that circuit finds a Boolean vertex.
Pinning the vertex uses only the constants zero and one.
\end{proof}

For example, partition the free selectors into two unknown sets. Impose
Boolean binary-value isolation on one set and the chain
\(y_1=3,\ y_{i+1}=y_i^2\) on the other. A single program of \(O(t)\)
operations generates the entire rational survivor on the private
product, including its trace coordinates, which are zeros, ones,
selectors, or their complements. The address list specifies which
coordinates take which values. For each fixed \(\delta<1/2\), the
transfer uses \(t=O(\sqrt N)\). The test therefore covers this joint
survivor under an \(O(\sqrt N)\) gate budget despite its exponential
bit height. It pays one private-flag bound across all coordinate
partitions.

\begin{geocorollary}[Common programs for bounded-degree algebraic charts]
\label{cor:shared-algebraic-chart}
Fix an integer $e\ge1$. The conclusion of
Theorem~\ref{thm:common-slp} also holds when a successful survivor
has the form $(f_1(\theta),\ldots,f_N(\theta))$. Here $\theta$ is a
root of a monic rational polynomial $P$ of degree between one and $e$,
each $f_i\in\mathbb Q[T]$ has degree less than $e$, and the entire
list of coefficients of $P,f_1,\ldots,f_N$ has straight-line
complexity at most $CN^\eta$ in the sense of that theorem.
\end{geocorollary}

\begin{proof}
Write $\ell=\operatorname{lcm}(1,\ldots,e)$. At a prime $p$, a full
selector chart consists of one program, rational coefficient addresses
for $P,f_1,\ldots,f_t$, and one $\theta\in\mathbb F_{p^\ell}$ with
$P(\theta)=0$. Reject zero denominators. All full $t$-tuples obtained
in this way form a single set independent of the flag. The test counts
distinct tuples in the current face that pass its filter. A fixed
irreducible modulus of degree $\ell$ can be hardwired with $p$.

Fix a successful mixed face and a chart. Its equations in one variable
are $P(T)=0$, the selected suffix constraints $f_i(T)=z_i$, and the
restricted filter rows evaluated at the other $f_i(T)$. Clear rational
denominators. The degrees are bounded in terms of $e,d$ and the bit
heights by $2^{O_e(g)}(s+t+2)^{O(1)}$. The latter bound follows by
clearing the product of all coefficient denominators to power $d$;
only fixed-degree products of polynomials of fixed degree occur.
For the chart of a true survivor this system has between one and $e$
distinct complex roots. The good-reduction theorem of
D'Andrea--Ostafe--Shparlinski--Sombra preserves their number outside
primes dividing an integer whose logarithm is at most
$2^{O_{e,d}(g)}(s+t+2)^{O(1)}$. Include the nonzero denominators in
that integer. At every good prime a root belongs to
$\mathbb F_{p^\ell}$ because its Frobenius orbit has length at most $e$.

For soundness on this mixed face fix $k+1$ admissible program and
address lists. For each pair $a<b$ choose a selector $i(a,b)$.
Combine their chart equations in the variables $T_1,\ldots,T_{k+1}$,
adjoining for each pair one variable $Z_{ab}$ and the equation
\[
 Z_{ab}\bigl(f_{a,i(a,b)}(T_a)-f_{b,i(a,b)}(T_b)\bigr)=1.
\]
The system is empty over $\mathbb C$ since the mixed face contains at
most $k$ points. It uses $O_k(1)$ variables, has bounded degree, and
has the preceding height bound. The same good-reduction theorem in its
zero-point case therefore guarantees emptiness over
$\overline{\mathbb F}_p$ outside primes dividing an integer of the
same logarithmic size, with constants now also depending on $k$.
Chart lists with an identically zero selected denominator never pass.
The remaining lists and choices number at most $2^{O_{e,k}(w)}$.
Taking a product of the exceptional integers gives the prime budget
of Theorem~\ref{thm:common-slp}. This handles all coincidences
between different roots or different chart descriptions by comparing
points in the common field. An existential query guesses $O_{e,k}(w)$
description bits and $O_{e,k}(\log p)$ root bits. The reference flag
and the arity recurrence are unchanged. The Boolean vertex uses a
degree-one chart.
\end{proof}

\paragraph{Combining success conditions.}
Fix a constant number \(a\) of the regional tests above. Suppose on the common promised inputs the probability of a bounded successful output satisfying at least one of their conditions is \(p(N)\). Use the same parent, filter tape and private face for every test, and accept their disjunction. On a mixed parent, a successful tape meeting any condition is accepted except with the largest of the relevant conditional error bounds. In the reference experiment each test has acceptance at most \((\log_2 k+2)/(t+1)+O((t+1)^{-2})\). The union bound multiplies this quantity by at most \(a\), even if the tests use different candidate sets. Taking the constant in the choice of \(t\) sufficiently large restores the hybrid gap. Pad the finitely many SAT predicates to the largest witness budget and use general Boolean circuit SAT on unrestricted-formal-degree parents. If each successor has witness arity at most \(v^\theta\) for a common \(\theta<1\) and polynomial description in that padded arity, the polynomial-size conclusion follows as before. In particular, on affine parents with an undisclosed Boolean vertex, success \(\Omega(N^{-\delta})\) under the union of the intrinsic \(O(N^{1/4})\) rank condition and the polylogarithmic rational-height condition gives \(\mathrm{NP}\subseteq\mathrm{P/poly}\) for every fixed \(\delta<1/2\).

\subsection{Searching for hidden affine Boolean forms one at a time}
\label{sec:hidden-short-seeds}

Let \(A\subseteq\mathbb C^N\) be a nonempty rational affine space,
\(y_i=x_i|_A\), and \(W=\operatorname{span}_{\mathbb Q}(D|_A)\).
For \(b\ge1\), a hidden seed is the restriction to \(A\) of a form
\[
       \ell=\frac{a_0+\sum_{i=1}^N a_i x_i}{q},
       \qquad |a_i|<2^b,\quad 1\le q<2^b,
       \qquad \ell^2-\ell\in W .
\]
Here \(a_i,q\) are integers. Each form has one denominator; different forms may use different
denominators. Write \(\mathcal A=\mathbb Q[A]_{\le1}\) and start with
the subspace \(E_0\) spanned by these seed forms and the constant one.
Put \(E_{n+1}=\mathcal A\cap(W+E_n^{\le d})\), where \(E_n^{\le d}\)
denotes the linear span of products of at most \(d\) members of \(E_n\),
including the empty product. These subspaces increase. Call the output
recoverable from \(b\)-bit affine seeds if their union is \(\mathcal A\).
Intermediate affine forms may be hidden and have unrestricted height.
The bound on a seed asks for one short
representative in the given ambient coordinates. No seed, basis change
or order of recovery is supplied.

\begin{geotheorem}[Hidden affine seeds with short coefficients]
\label{thm:hidden-short-seeds}
Fix \(d\ge2\), \(k\ge1\), and \(0\le\delta<1\). A nonuniform randomized
polynomial-size procedure on division-free rational circuits defining
nonempty complex affine spaces, with unrestricted formal degree,
appends explicit degree-\(\le d\) rational equations. Count a tape as
successful if it leaves between one and \(k\) complex points and its
output is recoverable from \(b(N)\)-bit affine seeds.
If \(b(N)=O(N^\eta)\) and \(2\delta+\eta<1\), or if
\(b(N)=(\log(N+2))^{O(1)}\) and \(\delta<1/2\), existence of such a
procedure with success \(\Omega(N^{-\delta})\) on every promised input
is equivalent to \(\mathrm{NP}\subseteq\mathrm{P/poly}\).
The result allows arbitrary additional filter equations that preserve a
successful tape's point-count and recovery conditions.
\end{geotheorem}

\begin{proof}
In the forward reduction use the paired product of
Theorem~\ref{thm:complex-step} with arbitrary-depth Boolean sources
as in Theorem~\ref{thm:boolean-recovery}. On a \(j\)-dimensional private
face the ambient coordinates are \(0,1,u_i,1-u_i\), and each \(u_i\)
occurs. The pullback of a promised seed has a positive denominator
and coefficients of absolute value less than \(2^B\) in the affine
parameters, with \(B=b(N)+\lceil\log_2(N+1)\rceil+2\). Use an integer
upper envelope for \(b\) if necessary. On each face the search may use
every affordable parameter form, including ones without a short
ambient representative. Its output will subsequently be checked on
this face. Let \(W_j\) be the row span of the restricted filter in
the \(M=\binom{j+d}{d}\) coefficient columns.

Suppose \(\ell_1,\ldots,\ell_h\) have been selected. Query SAT for one
additional form \(\ell=A(u)/q\) satisfying the \(B\)-bit bounds,
\[
   \ell^2-\ell\in W_j,\qquad
   \ell\notin\operatorname{span}_{\mathbb Q}(1,\ell_1,\ldots,\ell_h).
\]
Write \(\mathbf c(A)\) for the affine coefficient list of \(A\). The
first condition tests the integer coefficient vector of \(A^2-qA\)
against a rational basis of \(W_j^\perp\). The second tests whether
some row of the annihilator of the preceding affine span has nonzero
product with \(\mathbf c(A)\); division by nonzero \(q\) preserves
membership in that span. Both annihilator bases are computed by outer
rational linear algebra. The integer vectors tested against their
rows have \(\ell_1\)-norm at most
\((j+2)^2 2^{2B+2}\), by the multiplicative bound on coefficient
\(\ell_1\)-norm. Compress each dual row by Frank--Tardos
\cite{FTweights} at this bound plus one. Thus on all allowed
assignments the zero and nonzero tests are exact, and the compressed
coefficients have \(\operatorname{poly}_d(t,B)\) bits, independent of
the original source length \(s\). The SAT predicate has
\(O((t+1)(B+1))\) witness bits and length \(\operatorname{poly}_d(t,B)\).
A positive answer yields all numerator and denominator bits by prefix
search. No reduction to lowest terms is needed, since alternate
representations of a previously selected form fail the independence
test. Stop at a negative answer or after \(j\) additions.

Put \(E=\operatorname{span}(1,\ell_1,\ldots,\ell_h)\). Every affordable
seed belongs to this span as a polynomial function, before passing modulo
\(W_j\). Thus its bounded-degree products contain those of all promised
seeds pulled back to the face. Over \(\mathbb Q\) iterate the subspace
intersection above using the native affine parameter space
\(\operatorname{span}(1,u_1,\ldots,u_j)\). Extend the current basis at
each strict increase; there are at most \(j\) such steps. For each
added affine form use linear algebra to record an equality with a
polynomial of degree at most \(d\) in the preceding basis, modulo
\(W_j\). Monomial coefficients in the original chart suffice for
computing these intersections and representations, even when the
corresponding composed functions have large degree in the seeds. Reject
if the sequence stabilizes below the full affine parameter space.
Otherwise express each \(u_i\) in the final basis. On a successful
mixed tape, the private chart describes the whole parent, its pullback
preserves the spaces of affine functions, and the promised seed forms
are included in the starting span. Monotonicity gives full recovery.

On any recognized face, evaluating the stored polynomials at a word
\(w\in\{0,1\}^h\) gives a single rational tuple \(u(w)\). Test every
restricted filter basis row at \(u(w)\), together with
\(\ell_i(u(w))=w_i\) for all \(i\le h\). These last checks ensure
different accepted words give different points. Conversely, any complex
zero has Boolean values at the selected forms, and the recovery rules
then reconstruct all its coordinates from that word. Thus the exact
accepted-word count is the complex point count on every recognized
face. This test needs no height bound on the reconstructed coordinates.

The verifier implements both the subspace iteration and the final
evaluation modulo a prime. First select a rational basis of \(W_j\) in
the outer polynomial-size computation, with entries of bit length
\((s+t+B+2)^{O_d(1)}\). After this step every linear system in the
subspace iteration has polynomially many rows and columns in \(t\) for
fixed \(d\): a basis has at most \(j+1\) affine forms, and its products
use at most \(\binom{j+1+d}{d}\) columns. Fix a deterministic pivot
order for all row operations. The rational path, including recovery of
the polynomial coefficients, uses \(\operatorname{poly}_d(t)\)
arithmetic operations and zero tests. Its potentially large rational
intermediates are used only to analyze bad primes. Record every
nonzero tested numerator and every nonzero denominator on the path.
Their bit lengths are at most
\(2^{\operatorname{poly}_d(t)}(s+t+B+2)^{O_d(1)}\), by propagating
numerator--denominator pairs along that path. Away from primes dividing
these integers every zero test and pivot agrees with its rational
counterpart. This includes unsuccessful closures on reference faces.
The computed basis and all recovery expressions are then the
reductions of the rational ones. Sharing intermediate values uses
\(\operatorname{poly}_d(t)\) operations for each word. For each of at most
\(2^t\) Boolean words the logarithms of the absolute denominators and
nonzero residual numerators are bounded by
\(2^{\operatorname{poly}_d(t)}(s+t+B+2)^{O_d(1)}\).
Choose an independent prime of
\(\operatorname{poly}_d(t)+O(\log(s+t+B+2))\) bits, with constants as
in Theorem~\ref{thm:boolean-recovery}. All the seed-evaluation predicates agree with their
rational versions simultaneously with probability at least
\(1-1/(16(t+1)^2)\) on the current face. Include the denominators of
the selected forms, the pivot-path exceptions, and the residuals
for the checks \(\ell_i(u(w))=w_i\). Seed selection is exact and
independent of the sampled prime. The final \(1\)- and \((k+1)\)-point queries
compare distinct Boolean words and use \(O_k(t+1)\) witness bits.

Conditional on the reference parent and filter tape, write
\(T=Z_{\mathbb C}(D\circ\Phi)\). On each recognized face the exact
test counts its section of this same set; all other faces reject.
Lemma~\ref{lem:finite-private-flag} therefore bounds reference
acceptance, up to the displayed modular error. Mixed acceptance is
at least the success probability less that same error. There are
at most \(j+1\) basis-extension searches, each making
\(O((t+1)(B+1))\) adaptive queries to retrieve one coefficient list.
They unroll into a polynomial-size multiple of the cost of the same
smaller SAT circuit. The recovery and modular-evaluation queries fit
that bound after padding to
\(v'=O_{d,k}((t+1)(B+1)+\log(s+t+2))\) variables, of polynomial
description in \(v'\). In particular the budget charges one affine
form per query, even when the complete basis has quadratically many
entries. Set \(N=t(1+2v)\) and
\(t=\lceil K v^{\delta/(1-\delta)}\rceil\) for \(0<\delta<1\). Taking
\(K\) sufficiently large gives the hybrid gap. For \(s\le v^M\)
the stated bounds on \(b\) give \(v'\le v^\theta\) for some fixed
\(\theta<1\). Theorem~\ref{thm:meta} yields polynomial-size SAT
circuits as in Theorem~\ref{thm:boolean-recovery}; a constant success
guarantee permits any sufficiently small positive exponent.

Conversely, under the circuit containment the coordinate cuts of
Theorem~\ref{thm:converse-c} leave one point and express every ambient
coordinate as a constant modulo the restricted affine row span. Thus
all coordinates are reached even with an empty initial list of seeds.
\end{proof}

For an example with every possible quadratic part, take invertible integer
\(B\), set \(y=Bx\), and append \(y_i^2-y_i=0\), all \(y_i y_j=0\)
for \(i<j\), and \(\sum_{i=1}^n i y_i=1\). There is precisely one
complex survivor, \(B^{-1}e_1\). The quadratic parts span the entire
space of homogeneous quadrics, so every affine direction has its square
in that space. The actual Boolean forms \(y_i\) nevertheless supply
all affine parameters as soon as the budget covers the entries of \(B\).

\subsection{Recovering hidden Boolean linear forms by prolongation}
\label{sec:hidden-prolongation}

Let \(A\) be a rational affine space, \(V\) its translation space and
\(W=\operatorname{span}_{\mathbb Q}(D|_A)\). The degree-two homogeneous
parts of \(W\cap\mathbb Q[A]_{\le2}\) form a subspace
\(S\subseteq\operatorname{Sym}^2 V^*\). For a space of quadrics \(S\),
its first prolongation, in the terminology of Sidman and Sullivant
\cite{SidmanSullivant}, is
\[
 P(S)=\{f\in\operatorname{Sym}^3 V^*: \partial_v f\in S
                  \text{ for all }v\in V\}.
\]
Put \(K(S)=\operatorname{span}\{\partial_v f:f\in P(S),\ v\in V\}\).
Both spaces are computed by rational linear algebra using homogeneous
monomials of degrees two and three. Since \(K(S)\subseteq S\) and
\(m^2\in S\) implies \(m^3\in P(S)\), \(K(S)\) contains exactly the
same square directions as \(S\), also after extension of scalars.

\begin{geolemma}[Extracting rational square directions]
\label{lem:prolong-detection}
There is a deterministic polynomial-time test for whether \(K(S)\) is
spanned by squares of linearly independent rational linear forms.
If this holds, the algorithm returns precisely the directions
\(\mathbb Qm\) with \(m\ne0\) and \(m^2\in S\).
\end{geolemma}
\begin{proof}
The zero space gives the empty list. Otherwise write symmetric matrices
for a rational basis \(A_1,\ldots,A_h\) of \(K(S)\). Using the joint
row span of these matrices reduces to \(r\) essential variables. A
space spanned by squares of independent forms must have \(h=r\).
Reject if these differ. Write \(A(z)=\sum_{i=1}^r z^{i-1}A_i\) in
the essential variables. In the desired basis \(A(z)\) is diagonal by
congruence and its diagonal entries are \(r\) linearly independent
univariate polynomials of degree at most \(r-1\). Some integer
\(a\in[0,r(r-1)]\) therefore gives an invertible \(A(a)\). Scan this
interval and reject if no such integer exists. In that basis the ratios
of the diagonal polynomials to their respective values at \(a\) are
pairwise different polynomials. Thus for some integer
\(b\in[0,\binom r2(r-1)]\), the rational operator \(A(a)^{-1}A(b)\)
has \(r\) distinct rational eigenvalues. Scan these integers, factoring
the characteristic polynomials over \(\mathbb Q\) by the polynomial-time
algorithm of Lenstra, Lenstra and Lov\'asz~\cite{LLLfactor}. From a successful pencil take
the left eigenvectors and pull them back to \(V^*\). Check by row
reduction that their squares span \(K(S)\). If the space has the stated
form, these eigenvectors are precisely the hidden directions: writing
\(A(z)=M^{\mathsf T}D(z)M\), the rows of \(M\) are the left
eigenvectors. In their coordinates a diagonal rank-one matrix has just
one nonzero diagonal entry. Conversely the span check certifies the
required decomposition on any input. All matrices, tested integers and
polynomial coefficients have polynomial binary length.
\end{proof}

Here is a sufficient condition for recovery of all coordinates. Suppose
the test of Lemma~\ref{lem:prolong-detection} succeeds and \(1\notin W\).
For each returned direction choose a rational affine representative \(m\)
with that linear part. If \(m-c\in W\) for a constant \(c\), record its
forced value. Otherwise seek \(s,t\in\mathbb Q\) satisfying
\[
                             m^2+s m+t\in W.
\]
There is at most one such pair: subtracting two distinct equations would
give a nonzero constant or force \(m\) to a constant. There is a rational
Boolean seed on this direction precisely when this equation has a solution
and \(s^2-4t\) is a nonzero rational square. Indeed if the two roots are
\(a,b\in\mathbb Q\), then \(\ell=(m-a)/(b-a)\) satisfies
\(\ell^2-\ell\in W\); conversely any rational affine Boolean normalization
gives two distinct rational roots. These are rational linear systems and
integer square tests. The two choices of normalization differ by
complementation.

Begin with the normalized seeds, the forced forms, and the constant
one. Repeatedly adjoin any \emph{ambient coordinate restriction}
\(x_i|_A\) lying in \(W\) plus the span of all products of at most
\(d\) forms already available. Require that this procedure reach all
ambient coordinates. These conditions on \(A,D\) are invariant under
affine reparametrization of \(A\), rescaling of each direction and choice
of complement. Define \(h_A\) as the dimension of the seed span modulo
\(\mathbb Q\cdot1+(W\cap\mathbb Q[A]_{\le1})\), i.e. the dimension of
its image in that vector-space quotient.

\begin{geotheorem}[Isolation with recoverable Boolean linear forms]
\label{thm:prolong-isolation}
In the model of Theorem~\ref{thm:boolean-recovery}, suppose success on
the nonempty affine parent \(A\) requires \(1,\ldots,k\) complex survivors
and the recovery conditions above. A polynomial-size procedure with
success \(\Omega(N^{-\delta})\) on every such parent exists if and only
if \(\mathrm{NP}\subseteq\mathrm{P/poly}\), for every fixed
\(0\le\delta<1/2\). With the further success requirement
\(h_A\le C N^\eta\), the range is
\(\delta<\max\{1/2,1-\eta\}\).
\end{geotheorem}
\begin{proof}
On each private face compute \(W,S,K(S)\) in the rational affine
parameters and apply the detection and closure tests, rejecting on
failure. Take a basis of actual seed forms modulo constants and the affine
part of \(W\). Guess one bit per basis form, recover the other seed
values by affine identities modulo \(W\), and insert the forced constants.
Evaluate the selected coordinate recovery rules in their order and
check all restricted equations. Also evaluate the basis seed forms on
the recovered tuple and compare with the guessed bits. This last check
ensures that distinct accepted assignments describe different points.
Every complex solution supplies one such assignment and obeys every
recovery identity. Hence over characteristic zero the procedure counts
the exact complex solutions on a recognized face. Products in the
recognition algorithm are computed in \(\mathbb Q[A]\) before testing
membership modulo the \emph{linear space} \(W\).

For the size bound the only new forms used in such products are the
fixed rational seeds, the fixed forced forms and the original ambient
coordinate restrictions. Their explicit coefficients have polynomial
bit length by Lemma~\ref{lem:prolong-detection} and rational elimination.
The closure stores each newly reached coordinate in the original face
parameters. It composes recovery rules only when building the verifier
circuit. The factorization, linear algebra and outer preprocessing thus
have polynomial cost, including for an arbitrary reference face.
On the hard faces every ambient coordinate is \(0,1,u_i\) or
\(1-u_i\); complements and repeated coordinates require only affine
identities, so at most \(O(t)\) distinct coordinate functions are needed
in the composed verifier for \(t\) paired blocks.
As in Theorem~\ref{thm:boolean-recovery}, a prime of
\(\operatorname{poly}_d(t)+O(\log(s+t+2))\) bits suffices to preserve
simultaneously all verification outcomes on at most \(2^t\) Boolean
assignments with error \(O((t+1)^{-2})\). The number of witnesses here
is controlled by the seed bits alone. On the reference, acceptance on a
recognized face is bounded by the flag event for the original fixed
complex zero set, up to this error. On a successful mixed face the
conditions hold on the whole parent. The arity recurrences of
Theorem~\ref{thm:boolean-recovery} and Corollary~\ref{cor:boolean-seed-rank}
give the two ranges. In the converse direction the coordinate-zeroing
filter has \(W\) affine-linear, \(K(S)=0\), and every coordinate is a
constant modulo \(W\). Its seed rank is zero.
\end{proof}

The test tolerates quadratically many independent additional quadratic
parts, even when a rational change of variables makes them dense.
In \(2m\) variables \(x_0,\ldots,x_{m-1},y_0,\ldots,y_{m-1}\), take
\[
 S=\operatorname{span}\{x_i^2,y_i^2:0\le i<m\}
       +\{x^{\mathsf T}M y:\ \sum_{i+j=h}M_{ij}=0\ \text{for all }h\}.
\]
The mixed matrix space has dimension \((m-1)^2\) and contains no nonzero
rank-one matrix over \(\mathbb C\): for \(M=a b^{\mathsf T}\) the
antidiagonal sums are precisely the coefficients of the product of the
two univariate polynomials with coefficient vectors \(a,b\).
A cubic in \(P(S)\) can have only pure cubes and mixed terms \(x_i^2y_j\)
or \(x_i y_j^2\). Any other monomial has a derivative with a forbidden
pure off-diagonal term. In its derivative with respect to \(x_i\), the
mixed matrix of the \(x_i^2y_j\) terms is supported in row \(i\), so
vanishes. The derivatives with respect to \(y_j\) similarly remove all
\(x_i y_j^2\). Thus \(K(S)\) is exactly the span of the individual
squares. For \(m\ge2\) the dimension of \(S\) exceeds \(2m\), excluding
simultaneous diagonalization of \(S\) itself. Taking the Boolean
equations for the \(2m\) coordinates, appending a basis for the mixed
quadrics and fixing the binary value to zero gives a legitimate singleton
output with all these quadratic parts. Any invertible rational linear
change of variables preserves the calculation.

Johnston, Lovitz and Vijayaraghavan~\cite{JLVsections} give polynomial-time
algorithms for generic linear sections of varieties, including the
recovery of planted rank-one elements. The criterion above can be checked
on the supplied row space. The next result treats a bounded number of
arbitrary additional quadratic directions, including nongeneric cases.

\subsection{A hidden Boolean basis with adversarial extra quadrics}
\label{sec:hidden-pencil}

Let \(W\) be the rational span of the supplied quadratic equations
restricted to a rational affine space \(A\). Homogenize every row to
degree two on the \(n=\dim A+1\) dimensional homogenized parameter
space, with homogenizing coordinate \(h\), and set
\[
                     S=W^{\rm hom}+\mathbb Q h^2 .
\]
Suppose \(S\) contains the squares of \(n\) independent rational linear
forms and \(\dim S\le n+r\). This includes a full affine basis of
Boolean forms \(\ell_i\), since the squares of \(h\) and the centered
forms \(2\ell_i^{\rm hom}-h\) then belong to \(S\). The extra \(r\)
directions are arbitrary, and neither the forms nor the extra directions
are supplied.

\begin{geolemma}[Isolated directions in a contaminated space of squares]
\label{lem:isolated-square-directions}
At least \(n-2r\) members of any such rational basis are simple
isolated projective points of
\(\{[a]\in\mathbb P^{n-1}:aa^{\mathsf T}\in S\}\).
If an integral row presentation of \(S\) has coefficient bit length at
most \(H\), each isolated rational direction has a primitive integer
representative of coefficient bit length
\(2^{O(n)}(H+1)^{O(1)}\).
\end{geolemma}
\begin{proof}
In the hidden basis the symmetric matrices in \(S\) are the full
diagonal subspace plus a space of off-diagonal directions \(E\) of
dimension \(r'\le r\). Select \(r'\) off-diagonal entries giving an
injective coordinate projection of \(E\). Their indexing pairs meet
at most \(2r'\) vertices. For an index \(i\) outside this set, a
matrix in \(E\) supported on the \(i\)th row and column must vanish.
At \([e_i]\) the derivative of \(aa^{\mathsf T}\) along \(b\) is
\(e_i b^{\mathsf T}+b e_i^{\mathsf T}\). Its off-diagonal part is
supported on this row and column. If the derivative belongs to \(S\),
then \(b\) is proportional to \(e_i\). The projective tangent space
is zero, so the point is isolated and reduced.

For the height bound return to the supplied coordinates. Compute the
annihilator of \(S\) by integer linear algebra in \(\binom{n+1}{2}\)
columns; the entries of an integral basis have bit length
\(n^{O(1)}(H+1)\) by determinant bounds. Its evaluation on
\(aa^{\mathsf T}\) gives homogeneous quadrics defining exactly the
stated locus. Work in a chart \(a_i=1\) containing a given isolated
point. The arithmetic B\'ezout bound for the zero-dimensional
components of an affine intersection of quadrics
\cite[Lemma~2.8]{DOSS} bounds their total height by
\(2^{O(n)}(H+1)^{O(1)}\), including in the presence of
positive-dimensional components. Equivalently one can use generic
integer linear combinations to cut successively through the isolated
point before applying arithmetic B\'ezout. For a rational projective
point its logarithmic height bounds the lengths of its primitive
integer coordinates. The case \(n=1\) is immediate.
\end{proof}

The loss of \(2r\) is attained. Start from the diagonal space in \(n\ge2r\)
variables and adjoin the \(r\) products \(x_1x_2,x_3x_4,\ldots,
x_{2r-1}x_{2r}\). Each two-coordinate block now contains the square
of every form on that block. A rank-one matrix has no entries between
distinct blocks only when its defining vector is supported on a single
block. The projective locus is the disjoint union of \(r\) projective
lines and the \(n-2r\) remaining coordinate points.

\begin{geotheorem}[A hidden square basis with arbitrary contamination]
\label{thm:hidden-pencil}
Fix the ambiguity \(k\), and fix \(C>0,\ \eta\ge0\) with a budget
\(r(N)\le C N^\eta\). Consider unrestricted-formal-degree rational
circuit parents whose support is a nonempty complex affine space.
If a polynomial-size randomized procedure appends explicit quadrics
and, with probability \(\Omega(N^{-\delta})\), leaves one to \(k\)
points with \(S\) as above and excess dimension at most \(r(N)\), then
\(\mathrm{NP}\subseteq\mathrm{P/poly}\) whenever \(2\delta+\eta<1\).
In particular any constant number of arbitrary extra quadratic
directions permits every \(\delta<1/2\). The implication continues
to hold if success requires genuine Boolean forms generating the
hidden square basis. Under the circuit containment such filters exist
with certainty, even with genuine Boolean forms and at most one
additional quadratic direction.
\end{geotheorem}
\begin{proof}
Use a product of \(t\) paired sources of description length at most
\(s\) and witness arity \(v\), so \(N=t(1+2v)\). On the private
\(j\)-dimensional face write \(n=j+1\). The row presentation of \(S\)
obtained by restriction has polynomial bit length in \(s+t\).
Take a prime \(p\) with \(b=O_k(t+\log(s+t+2))\) bits as in
Theorem~\ref{thm:complex-step}, increasing its constants below, and
take \(K=\mathbb F_{p^L}\) with \(L=\operatorname{lcm}(2,1,\ldots,k)\).
The integer rows of the filter are cleared before the private face is
chosen. All certifications in the regional test take place over
\(\mathbb F_p\); let \(S_p\) be the span of the reduced homogeneous
rows and \(h^2\), and let \(W_p\) denote the span before adding \(h^2\).
Reject if \(h^2\in W_p\).

On a successful mixed face choose from Lemma~\ref{lem:isolated-square-directions}
\(m\ge\max(0,n-2r(N))\) independent rational directions having the
height bound there. Outside primes dividing an integer of logarithm at
most \(2^{O(t)}(s+t+2)^{O(1)}\), they remain independent after
reduction and their squares belong to \(S_p\). Indeed keep a nonzero
minor of their primitive coefficient matrix and a maximal-rank minor
of the supplied basis of \(S\); for the latter, membership of each square
is preserved because every augmented minor above the original rank
vanishes integrally. Include also a maximal-rank minor for \(W^{\rm hom}\)
and for \(S\), ensuring \(h^2\notin W_p\) on nonempty successful
faces. The same prime budget as in Theorem~\ref{thm:complex-step}
therefore preserves the marked directions and the desired geometric
point count with probability \(1-O((t+1)^{-2})\). Their squares span
a subspace \(D\subset S_p\) of codimension at most \(3r(N)\).
This subspace is used only to establish completeness.

Sample \(3r_0\) matrices \(T_i\) and two matrices \(A_0,B_0\)
independently and uniformly from \(S_p\), where \(r_0\) is a known
integer upper bound for \(r(N)\), for instance \(\lceil CN^\eta\rceil\).
The images of the \(T_i\) span \(S_p/D\) except with probability
\(O((p-1)^{-1})\), by the usual full-rank probability of a random
rectangular matrix. Conditioned on this event, fix a section of this
quotient into their span. Subtracting suitable linear combinations of
the \(T_i\) from \(A_0,B_0\) gives independent uniform matrices in \(D\).
Their diagonal coefficients in the marked basis are independent
uniform field elements. Except with probability \(O((n+1)^2/p)\)
the first matrix has rank \(m\), and the \(m\) ratios of the second
coefficient to the corresponding first coefficient are distinct.
For \(m=0\) there are no such conditions.

A chart description guesses the two correction vectors in
\(\mathbb F_p^{3r_0}\). For the resulting \(A',B'\), check that the
column space of \(B'\) lies in \(U=\operatorname{im}A'\). Select
pivot coordinate rows giving an isomorphism \(P:U\to\mathbb F_p^{\dim U}\).
Require \(P A'P^{\mathsf T}\) nonsingular and
\((P B'P^{\mathsf T})(P A'P^{\mathsf T})^{-1}\) to have simple
split spectrum; allow \(U=0\) with an empty list. Pull the eigenlines
back by \(P|_U^{-1}\). For the preceding successful corrections,
writing \(A'=V\operatorname{diag}(a)V^{\mathsf T}\) and
\(B'=V\operatorname{diag}(b')V^{\mathsf T}\) shows that these are
exactly the column lines of the marked coefficient matrix \(V\).
For every claimed linear form \(H_i\) on a returned line check by
linear algebra that \(H_i^2-c_i h^2\in W_p\) for some \(c_i\in\mathbb F_p\). Normalize each eigenline at its first nonzero coordinate.
Select a maximal independent sublist modulo the constant form \(h\).
Require that its linear parts on \(h=1\) leave at most \(2r_0\)
unassigned parameter dimensions. The marked chart satisfies this
requirement since it has \(m\ge n-2r_0\) independent homogeneous forms.

Every passing chart encodes the whole regional \(K\)-point set.
Each selected form takes one of the two values \(\pm\sqrt{c_i}\)
in \(K\). Use one sign bit, and a single choice when \(c_i=0\).
Give ordinary \(K\)-coordinates on the remaining at most \(2r_0\)
free parameters and solve the affine coordinate transformation.
Check the original compressed rows on the resulting tuple.
All constraints have been tested in the field being used, so this
claim holds on arbitrary reference faces. In particular bad guesses
that pass the checks also cover every actual point. Test existence of
one and of \(k+1\) distinct decoded tuples, allowing separate chart
descriptions and comparing actual tuples. In the absence of any passing
chart the first test rejects. Otherwise the resulting decision is the
exact bounded-count test in \(K\). Reference acceptance is therefore
dominated by the private-flag event for the fixed full modular point
set, irrespective of the random sampled pencils or private faces.

All field subroutines have polynomial-size Boolean circuits.
For a fixed prime hardwire a quadratic nonresidue \(q\) and a root
of \(q\) in \(K\). A square in the base field has a root by
Tonelli--Shanks using \(q\), and a nonsquare \(c\) uses this algorithm
on \(c/q\). The split eigenvalues can be computed by finite-field
polynomial factorization in randomized polynomial time (for example
the Cantor--Zassenhaus algorithm~\cite{CantorZassenhaus}); amplification
and coin fixing yield deterministic polynomial-size circuits correct on
every query of each bounded length. The outer test reduces the rows
and hardwires the sampled matrices and field constants into the
successor query. Up to constants depending on \(k\), the witness
budget is \(O(t+(r_0+1)(t+\log(s+t+2)))\), and the description is
polynomial in it. Use unrestricted-depth Boolean SAT as in
Theorem~\ref{thm:boolean-recovery}. For
\(t=\lceil K_0 v^{\delta/(1-\delta)}\rceil\) with a sufficiently
large constant \(K_0\) and \(s\le v^M\), the successor witness
exponent is at most \((\delta+\eta)/(1-\delta)+o(1)<1\).
The private flag, hybrid, and iteration give the polynomial-size
conclusion. Constant success follows using any sufficiently small
positive exponent.

For the converse choose \(j=\dim A\) independent ambient coordinates
\(y_i\) whose simultaneous zero cut is a singleton. Under
\(\mathrm{NP}\subseteq\mathrm{P/poly}\) use
Theorem~\ref{thm:converse-c}, discarding redundant cuts by the
affine-dimension test. The \(j\) Boolean equations \(y_i^2-y_i=0\)
and \(\sum_i2^{i-1}y_i=0\) then leave precisely that singleton.
The centered forms \(2y_i^{\rm hom}-h\) together with \(h\) are
independent, and their squares lie in \(S\), with at most one extra
direction. For the unnormalized square condition, the equations
\(y_i^2=0\) alone suffice with zero extra directions.
\end{proof}

The same proof permits a partial rational square basis. If \(m\)
independent directions are planted among \(n\) homogenized coordinates
and their squares have codimension at most \(r\) in \(S\), extend the
normals to a basis in the tangent-space calculation. The off-diagonal
projection still has dimension at most \(r\). At least \(m-2r\)
planted directions are isolated, their squares have codimension at most
\(3r\) in \(S\), and at most \(n-m+2r\) free field coordinates remain.
Thus a bounded number of missing basis directions as well as a bounded
number of extra rows preserves the full range \(\delta<1/2\).

\subsection{The coefficient field determines the complexity of hidden-seed recovery}
\label{sec:seed-universality}

Let \(\mathcal A_K=K[x_1,\ldots,x_n]_{\le1}\), where
\(K\in\{\mathbb Q,\mathbb R,\mathbb C\}\), and let \(W_K\) be the
\(K\)-span of the supplied rational quadrics. A seed is a nonconstant
\(\ell\in\mathcal A_K\) with \(\ell^2-\ell\in W_K\).
Without a coefficient bound, put \(E_0=\operatorname{span}_K(1,\text{all seeds})\)
and \(E_{i+1}=\mathcal A_K\cap(W_K+E_i^{\le2})\), using the product
span of Section~\ref{sec:hidden-short-seeds}.

\begin{geotheorem}[Universality of hidden Boolean seed recognition and recovery]
\label{thm:universal-recovery}
Each of the following questions is polynomial-time many-one equivalent
to feasibility of rational polynomial equations over \(K\):
\begin{enumerate}[label=(\roman*),nosep]
\item Does a seed exist?
\item Is \(E_1=\mathcal A_K\)?
\item Does iteration reach \(\mathcal A_K\)?
\end{enumerate}
All hardness reductions produce explicit rational quadrics generating
the maximal ideal of the origin, with Jacobian of full column rank
there and \(W_K\cap\mathcal A_K=0\).
For (i) the directions whose squares occur among the homogeneous
quadratic parts are precisely all directions in a specified coordinate
subspace. For (ii) and (iii) the reduction supplies a list of known
Boolean coordinates. In YES instances one round gives every coordinate;
in NO instances the known coordinates and the constant one already span
the final, proper space.
\end{geotheorem}
\begin{proof}
For (i), equate coefficients of \(\ell^2-\ell\) and a linear
combination of the input rows, introducing variables for the multipliers.
If \(a\) is the vector of linear coefficients of \(\ell\), impose
\(\sum h_i a_i=1\) with fresh \(h_i\). For (ii) guess at most \(n\)
seeds spanning the needed initial directions modulo constants, and
express every coordinate as a row combination plus a polynomial of
degree at most two in the guessed seeds. Repetitions and zero padding
are allowed by letting a slot hold the constant zero. For (iii)
one may additionally guess at most \(n\) successive affine forms,
each with an identity of this same kind using previously guessed forms.
Require every coordinate to lie in the affine span at the end.
For completeness, take a basis of the initial seed space modulo constants
and extend it in the order in which the successive spaces grow.
The identities are polynomially many coefficient equalities of
bounded degree in the unknowns, and any satisfied list certifies
recovery.

For hardness, write the source equations as a quadratic gate system
\(f_r(b)=0\); every source solution extends uniquely to its gate values.
Homogenize to degree two to obtain \(Q_r(a_0,a')\), so
\(Q_r(1,b)=f_r(b)\). There is a rational linear functional \(g_r\)
on symmetric matrices with \(g_r(aa^{\mathsf T})=Q_r(a)\).
Introduce variables \(u=(u_0,\ldots,u_m)\) and two fresh variables
\(y_{r,0},y_{r,1}\) for each equation. Use the following rows for a
rational coordinate basis of symmetric matrices \(M\):
\[
 u^{\mathsf T}M u-\sum_{i=0}^m M_{0i}u_i
       +\sum_r g_r(M)(y_{r,0}+y_{r,1}).
\]
Adjoin four variables \(z_1,\ldots,z_4\), with subscripts cyclic, and rows
\[
 z_i(z_{i+1}-1)\quad(1\le i\le4),\qquad z_1z_3,\qquad
 (z_1-1)x\quad(x\text{ any }u\text{ or }y\text{ coordinate}).
\]
In the quotient \(z_1=z_1z_2=z_1z_2z_3=0\). The cycle then forces
\(z_4,z_3,z_2\) to vanish in that order, and the final rows force all
other coordinates to vanish. The ideal is the maximal ideal, and the
linear parts of the last display have full rank at zero. The homogeneous
quadratic parts of all these basis rows are independent: the first
group projects isomorphically onto the \(u\)-quadrics, and the new
rows have distinct monomials involving a \(z\). Thus the row span
contains no nonzero affine polynomial.

Every row vanishes at zero, so a seed or its complement has constant
coefficient zero. No \(y^2\) or \(z^2\) monomial occurs, hence every
such normalized seed has the form \(a\cdot u\). Conversely, the square
of every \(u\)-direction belongs to the space of quadratic parts.
For \((a\cdot u)^2-a\cdot u\) to belong to the full row span, the
matrix must be \(M=aa^{\mathsf T}\), and the coefficients of the
additional rows must vanish. Matching the linear terms gives
\[
                     a_0 a=a,\qquad Q_r(a)=0\quad\text{for every }r.
\]
For \(a\ne0\) this says \(a_0=1\) and \(f_r(a')=0\).
This proves (i), with a bijection between source solutions and seeds
vanishing at the origin.

To prove (ii) and (iii), write \(X=(u,y,z)\) for all the coordinates
so far. For each coordinate \(X_j\) add a variable \(t_j\) and the rows
\[
 t_j^2-t_j,\qquad (z_1-1)t_j,\qquad
 t_j u_i-\mathbf1_{\{i=0\}}X_j\quad(0\le i\le m).
\]
The new pins force \(t_j=0\) in the quotient and supply the remaining
Jacobian columns. The new quadratic monomials are distinct, so the
affine intersection is still zero. The \(t_j\) are known seeds.
If the source is feasible, its normalized seed \(L=\sum a_i u_i\)
has \(a_0=1\), and \(t_jL-X_j\in W_K\) for every \(j\). Thus
\(E_1=\mathcal A_K\).

Conversely, a normalized seed has the form \(a\cdot u+\sum_j d_jt_j\).
The missing \(t_jt_l\) terms for \(j\ne l\) imply at most one
\(d_j\) is nonzero. The \(u\)-quadrics still fix \(M=aa^{\mathsf T}\).
The \(t_ju_i\) coefficients fix the multipliers of their rows to
\(2d_ja_i\). The rows involving \(z\) have zero multipliers because
the seed has no \(z\) component. Consequently the new cross terms
alter at most one linear coordinate in \(X\), by
\(-2a_0 d_j X_j\). For each \(r\), at least one of its two \(y\)
coordinates is untouched. Its coefficient gives \(g_r(aa^{\mathsf T})=0\).
If \(a_0=0\), the comparison of the \(u\)-linear coefficients gives
\(a=0\). Otherwise \(a'/a_0\) is a solution of the source.
In a NO instance every seed therefore belongs to the span of \(1,t_j\).
This span is stable: in any row combination that has only terms in the
\(t_j\) and affine terms, comparison of the \(u\)-quadrics, the
\(z\)-monomials and all the \(t_ju_i\) forces the corresponding
multipliers to vanish. Only combinations of \(t_j^2-t_j\) remain.
Hence \(E_1=E_0=\operatorname{span}_K(1,t_j)\subsetneq\mathcal A_K\).
All displayed lists have polynomial bit length.
\end{proof}

Over \(\mathbb C\) this is a reduction from Hilbert's Nullstellensatz
even on presentations of a known smooth point. Over \(\mathbb Q\) it is
an equivalence with Hilbert's tenth problem over the rationals. In
particular the Diophantine definition of \(\mathbb Z\) in \(\mathbb Q\)
in the preprint of Bhargava and Burungale~\cite{BhargavaBurungale}
gives undecidability of both rational recognition problems: append their
fixed defining equation with fresh witnesses for every variable of an
integer Diophantine equation and apply the reduction. The
field-by-field equivalences above are independent of this arithmetic input.
For integer coefficients of the seed, the bijection in (i) takes
integer source solutions to integer normalized seeds and conversely.
Integer-seed recognition is therefore undecidable already by the
Davis--Putnam--Robinson--Matiyasevich theorem~\cite{Matiyasevich}.

The gap in coefficient size already occurs in a simple decidable family.
Apply the reduction for (i) to \(b_0=2,\ b_{i+1}=b_i^2\)
for \(0\le i<s\). There is just one normalized seed, and one of its
coefficients is \(2^{2^s}\), of bit length \(2^s+1\). The origin is
still the only survivor. More generally, a computable upper bound in
the input length on the size of a smallest rational seed for every
YES instance would decide rational recognition by bounded search.
These statements concern identities in the supplied row span. On the
very same instances the ideal itself has the known generators \(X_i\)
(and \(t_j\) in the marked construction).

The same construction gives a local obstruction to a rational recovery
test. Take as source
\((T^2-13)(T^2-17)(T^2-221)=0\). None of the three integers is a rational
square. The equation has a real root and a root in every \(\mathbb Q_p\).
For odd \(p\nmid13\cdot17\), at least one of the three units is a
quadratic residue and a root lifts by Hensel's lemma. At \(13\) use
\(17\equiv4\), at \(17\) use \(13\equiv8^2\), and at \(2\) use
\(17\equiv1\bmod 8\). The displayed coefficient identities work over
every characteristic-zero field. Thus even agreement of all completions
on the existence of a seed, or on full recovery, does not imply
the corresponding rational statement.

\begin{geocorollary}[Every quadratic direction available]
\label{cor:all-hessian-directions}
For \(K=\mathbb Q,\mathbb R,\mathbb C\), Boolean-form recognition is
as hard as polynomial feasibility over \(K\) even when homogeneous
quadratic-part projection maps \(W\) \emph{isomorphically onto the
entire space of quadrics in the ambient variables}. The input ideal is
again the maximal ideal of the origin with full Jacobian rank there.
\end{geocorollary}
\begin{proof}
Use the quadratic gate equations \(Q_s(h,u)\) of
Theorem~\ref{thm:universal-recovery}, homogenized with anchor \(h\).
For \(b=(h,u,(y_s)_s)\) define the homogeneous quadratic map
\[
 F^0(b)=(h^2,\ (h u_i)_i,\ (h y_s+Q_s(h,u))_s).
\]
If \(F^0(b)=b\) then either \(b=0\) or \(h=1\) and all \(Q_s(1,u)=0\).
Conversely every solution gives such a fixed point by taking \(y=0\).

Let \(M\) be the \(3\)-by-\(3\) upper Jordan block with eigenvalue one,
let \(L(z)=z_2\), and put \(G(z)=L(z)Mz\).
Its only fixed point is zero: a nonzero fixed point would lie on the
unique eigenline \(K(1,0,0)\), where \(L=0\). There is no nonzero
linear functional \(c\) with \(c(G(z))=c(z)^2\) identically. Such a
functional would be proportional to \(L\) by unique factorization,
whereas \(LM\) is not proportional to \(L\).
The three coordinate polynomials of \(G\) are linearly independent
since \(M\) is invertible.

Take \(F(b,z)=(F^0(b)+2z_1 b,G(z))\). There is a rational linear
map \(f\) on symmetric matrices characterized by \(f(aa^{\mathsf T})=F(a)\).
For every member \(A\) of the coordinate basis of symmetric matrices
list \(x^{\mathsf T}Ax-f(A)\cdot x\).
An origin-vanishing nonconstant Boolean form \(a\cdot x\) exists
exactly when \(F(a)=a\) for some \(a\ne0\). This forces \(z=0\) by the
fixed point property of \(G\), leaving precisely the feasibility test
for \(F^0\). Distinct choices of residual coordinates \(y\) may give
different forms when the input is feasible.

A primal common zero is a linear functional \(c=(c_b,c_z)\) such that
\(c(F(a))=c(a)^2\) identically; this follows by evaluating the rank-one
matrices \(aa^{\mathsf T}\), which span all symmetric matrices.
Restrict to \(b=0\) to obtain \(c_z=0\). Comparing cross terms
in \(z_1b\) then gives \(c_b=0\). This holds even over \(\mathbb C\).
The linear coefficient map of the rows has full rank: the monomials
\(z_1 b_i\) isolate each coordinate in the first block, and the
coordinates of \(G\) are linearly independent. The radical is
the maximal ideal of the origin, and its zero-dimensional local quotient
has zero cotangent space by the Jacobian computation. Nakayama's lemma
therefore gives the maximal ideal itself. Faithful scalar extension
gives the same ideal over \(\mathbb Q\).
\end{proof}

\begin{geocorollary}[One given seed and the full space of quadrics]
\label{cor:full-space-marker}
For \(K=\mathbb Q,\mathbb R,\mathbb C\), recognition of full affine
recovery remains polynomial-time equivalent to feasibility over \(K\)
with all of the following promises simultaneously. Quadratic-part
projection is an isomorphism from \(W_K\) onto all homogeneous quadrics
in the ambient variables. The rows generate the maximal ideal of the
origin, with full Jacobian rank there. One Boolean form \(t\) is
supplied. In a YES instance \(t\) and one further Boolean form suffice
for full recovery. In a NO instance the only nonconstant Boolean forms
are \(t,1-t\), with recovery space \(\operatorname{span}_K(1,t)\).
\end{geocorollary}
\begin{proof}
Write \(u=(h,u_*,u_1,\ldots,u_m)\) for homogeneous coefficient variables
and use the homogenized quadratic gate equations \(Q_s(u)\) from
Theorem~\ref{thm:universal-recovery}. Add \(Q_*(u)=hu_*\), so in the
chart \(h=1\) the coordinate \(u_*\) equals zero. Take \(m\ge1\) by
adding a zero-pinned variable if needed. Set \(b=(u,(y_s)_s)\) and define
\[
 F^0(b)=\big(hu,\ (h y_s+Q_s(u))_s\big).
\]
Its nonzero fixed points have \(h=1\), \(Q_s(u)=0\), and arbitrary
\(y\); all such points are fixed. The only nonzero linear functional
\(c\) satisfying \(c(F^0(b))=c(b)^2\) identically is
\(\lambda(b)=h\). Indeed taking \(u=0\) forces \(c_y=0\), and then
taking \(h=0\) forces the remaining coefficients except \(c_h\) to
vanish. Finally \(c_h=c_h^2\).

Use the ordered coefficient basis
\[
 e_h,\ e_*-e_h,\ e_1,\ldots,e_m,\ (e_{y_s})_s .
\]
Let \(S\) send each basis vector to the next and the last to zero.
Adjoin a coefficient \(d\) dual to the designated variable \(t\), and set
\[
 F(b,d)=\big(F^0(b)+2dSb,\ d^2+2d\lambda(b)\big).
\]
Write \(f\) for the linear map on symmetric matrices satisfying
\(f(aa^{\mathsf T})=F(a)\). In the primal variables \(x\) list the
rows \(x^{\mathsf T}Mx-f(M)\cdot x\) for a coordinate basis of all
symmetric matrices \(M\). The coefficients and representation length are
polynomial in the input size. Projection onto quadratic parts is the
claimed isomorphism. A linear form with coefficient vector \(a\) is
Boolean exactly when \(F(a)=a\), and \(t\) satisfies this condition.
Every nonconstant affine Boolean form or its complement vanishes at zero.

Suppose \(F(b,d)=(b,d)\) with \(d\ne0\). On the \(u\) block this gives
\((1-h)u=2d S_u u\), where \(S_u\) is the forward shift truncated at
the end of that block. If \(u\ne0\), nilpotence gives \(h=1\), and
then \(u\) belongs to \(\ker S_u=K e_m\), where \(h=0\). Thus \(u=0\).
Now \(Q_s(0)=0\) and the \(y\)-block shift is nilpotent, so
\(y=2d S_y y\) gives \(y=0\). Hence \(d=1\).
For \(d=0\) the nonzero fixed points are precisely those of \(F^0\).
In a NO instance only \(t\) and its complement remain and \(t^2-t\in W_K\)
keeps their span with the constant stable. In a YES instance choose a
fixed vector \(b\) of \(F^0\) with \(y=0\). Its first coefficient in
the displayed basis is \(h+u_*=1\), so the successive shifts of \(b\)
span the entire old coefficient space by triangularity. For the old
form \(P\) with vector \(b'\), polarization of
the row relations gives
\[
       tP\ \equiv\ P_{Sb'}+\lambda(b')t\pmod {W_K},
\]
where \(P_v\) is the linear form with coefficient vector \(v\).
Thus \(t\) and \(P_b\) recover the whole affine space by iteration.

It remains to check the promised primal geometry. A primal zero is
exactly a linear functional \((c,r)\) with
\((c,r)(F(a))=((c,r)(a))^2\) identically: rank-one matrices span all
symmetric matrices. Setting \(b=0\) gives \(r^2=r\); setting \(d=0\)
gives \(c=0\) or \(c=\lambda\). The mixed terms give
\[
                       cS+r\lambda=rc .
\]
When \(c=0\) this forces \(r=0\). When \(c=\lambda\) it forces
\(\lambda S=0\), whereas \(\lambda(S e_h)=-1\).
This proves that even the complex zero set consists only of the origin.
The coordinate polynomials of \(F^0\) are linearly independent, by the
distinct \(hy_s\) terms and then the independent entries of \(hu\).
Restricting to \(d=0\) and then using the coefficient of \(d^2\)
shows the coordinate polynomials of \(F\) are independent as well.
Thus the row linear parts have full rank and the Jacobian has full
column rank at zero. The Artinian local quotient has zero cotangent
space, so Nakayama's lemma gives the maximal ideal itself. Faithful
scalar extension gives the same conclusion over \(\mathbb Q\).
The existential upper reduction is the one in
Theorem~\ref{thm:universal-recovery}.
\end{proof}

\section{Nonlinear filters over the reals}\label{sec:real}

\begin{geotheorem}[Real and complex nonlinear quadratic isolation]\label{thm:real-quad}
Let $K\in\{\R,\C\}$, and fix $c>0$ and an integer $d\ge 2$.
Consider a pruner taking pure quadratic systems $H$ (coefficients in $\{0,1,-1\}$) with nonempty affine $K$-zero sets and outputting arbitrary explicitly encoded rational degree-$\le d$ systems $D$ with $\Zero_K(D)\subseteq\Zero_K(H)$.
\begin{enumerate}[label=(\roman*),nosep]
\item If $\Pr_\rho[|\Zero_K(D)|=1]\ge c/\log(n+2)$ (or $c/\log(|H|+2)$), then $\NP\subseteq\Ppoly$ (equivalent to $\NP\subseteq\Ppoly$ over $\C$).
\item If $\Pr_\rho[|\Zero_K(D)|=1]\ge c/(\log(n+2))^a$ for fixed $a>0$, then $\NP\subseteq\QPpoly$.
\item Over $K\in\{\Q,\R,\C\}$, explicit rational affine filters $Ax=b$ with success $c n^{-\delta}$ ($0\le\delta<1$) imply $\NP\subseteq\Ppoly$ (equivalent to $\NP\subseteq\Ppoly$ over $\C$).
\end{enumerate}
Over $\R$, $\ETR\subseteq\Ppoly$ implies deterministic coordinate-zeroing isolation on all nonempty real affine zero sets.
\end{geotheorem}

\begin{geolemma}[Real and complex elimination in $k$ variables~{\cite{Renegar,BPR}}]\label{lem:renegar}
Let $K\in\{\R,\C\}$, and let $f_1,\dots,f_m\in\Z[u_1,\dots,u_k]$ have degree $\le d$ ($d\ge 2$) and coefficient bit-length $\le\tau$.
Deciding $\Zero_K(f_1,\dots,f_m)\ne\emptyset$ takes deterministic time $\poly(m,\tau,(k+2d)^{2d})\cdot(2d)^{O(k)}$.
\end{geolemma}
\begin{proof}
Over $\R$, $\Zero_\R(f_1,\dots,f_m)=\Zero_\R(\sum_{r=1}^m f_r^2)$; over $\C$, split $u_r=a_r+ib_r$ and $f_r=g_r+ih_r$ and take $F(a,b)=\sum_{r=1}^m(g_r^2+h_r^2)$ in $2k$ real variables.
Renegar~\cite{Renegar} (or Basu--Pollack--Roy~\cite[Theorem 13.13]{BPR}) decides $\Zero_\R(F)\ne\emptyset$ in deterministic bit-complexity $\poly(\tau+\log m+d\log(k+d))\cdot(2d)^{O(k)}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:real-quad}]
Build the pure quadratic parent $H$ on $t$ pairs of length-$\ell$ Boolean sources via Lemma~\ref{lem:quad-bool} (arity $N=O(t\ell)\le v^{D_0}$, coefficients $\{0,1,-1\}$).
Clearing denominators and substituting $\Phi_j$ into $D=\I(H;\rho)$ gives $\widetilde R_j\subset\Z[u_1,\dots,u_j]$ of degree $\le d$ and bit-length $\poly(\ell,t)$.
Lemmas~\ref{lem:rabinowitsch} and~\ref{lem:renegar} decide $|\Zero_K(\widetilde R_j)|=1$ deterministically in size $\poly(\ell,t)\cdot(2d)^{O(t)}$.
Taking $t=\ceil{(8D_1/c)\log_2(v+2)}$ for (i) makes $(2d)^{O(t)}=\poly(v)$ and yields $\NP\subseteq\Ppoly$; taking $t=\ceil{(8D_1^a/c)(\log_2(v+2))^a}$ for (ii) yields $\NP\subseteq\QPpoly$.
For (iii), explicit rational affine filters $(A,b)$ are tested via exact rational linear algebra ($\operatorname{rank}(AM)=j$ and consistency of $AMu=b-Ax_0$, identical across $\Q,\R,\C$) in size $\poly(\ell,t)$; taking $t=\ceil{\ell^B}$ with $B>\delta/(1-\delta)$ yields $\NP\subseteq\Ppoly$.
The converse over $\C$ is Theorem~\ref{thm:converse-c}; over $\R$, $\ETR\subseteq\Ppoly$ gives deterministic coordinate-zeroing isolation.
\end{proof}

\begin{proposition}[Algebraic-closure and Frobenius density obstructions over $\R$]\label{prop:real-obstruction}
\leavevmode
\begin{enumerate}[label=(\roman*),nosep]
\item The pure quadratic system $u_1^2-u_2=0,\ u_1u_2-2=0$ has a \emph{unique} real root $(2^{1/3},2^{2/3})\notin\Q^2$ alongside non-real complex conjugates, so real uniqueness fails to imply rationality or complex infeasibility of the $2$-copy Rabinowitsch system.
\item Even if one attempts probabilistic mod-$p$ compression over $\R$ by accepting when $|\Zero_{\F_p}(R\bmod p)|=1$ (exploiting that complex conjugation $\tau\in G\le S_D$ fixes the unique real root and pairs all $D-1$ non-real roots), for every $r\ge 1$ there exists a transitive permutation group $G=A_5^r\le S_{5^r}$ containing an involution with exactly $1$ fixed point in which the fraction of elements with exactly $1$ fixed point is $4^{-r}=D^{-\log_5 4}\approx D^{-0.861}$ (exponentially small in $t$ when $D=d^t$).
\end{enumerate}
\end{proposition}
\begin{proof}
Part (i) follows by eliminating $u_2$, which gives $u_1^3=2$. Part (ii) is a permutation-group statement and makes no arithmetic realization or prime-density assertion.
For (ii), in the alternating group $A_5$ (order $60$) acting on $\{1,2,3,4,5\}$, the $1$ identity has $5$ fixed points, the $20$ $3$-cycles have $2$ fixed points, the $24$ $5$-cycles have $0$ fixed points, and only the $15$ double transpositions have exactly $1$ fixed point (fraction $15/60=1/4$).
In the direct product $G=A_5^r$ acting componentwise and transitively on $\Omega=\{1,2,3,4,5\}^r$ ($D=5^r$), the involution $((12)(34),\dots,(12)(34))$ fixes exactly $1$ point, while an element $(g_1,\dots,g_r)\in A_5^r$ has $\prod_{i=1}^r|\operatorname{Fix}(g_i)|=1$ iff every $g_i$ has $1$ fixed point, which holds for a $(1/4)^r=D^{-\log_5 4}$ fraction of $G$.
\end{proof}

\subsection{Finite real sections of cubics and of few quadrics}\label{sec:real-face-tests}

In Theorem~\ref{thm:finite-witness}, a private face has an injective
rational affine parametrization. Substituting that parametrization for
the visible variables does not increase the degree of any equation and
leaves the auxiliary variables free. We give the
resulting tests and the point bounds needed by Lemma~\ref{lem:finite-private-flag}.

\paragraph{One equation without auxiliary variables.}
On a face of dimension \(j\ge2\), a polynomial of true degree three has
infinitely many zeros. Choose \(v\) where its leading cubic is nonzero.
The restriction to every line parallel to \(v\) takes both signs.
For degree at most two write \(f(u)=u^{\mathsf T}Qu+\ell^{\mathsf T}u+c\)
with \(Q\) symmetric, and treat constants directly.
If \(\ell\notin\operatorname{im}Q\), translation along a suitable kernel
direction gives a zero on every parallel line. Otherwise translate to
a solution of \(2Qu_*=-\ell\). The stationary value is
\(c+\ell^{\mathsf T}u_*/2\). The inertia of \(Q\) and the sign of that
value decide feasibility. An indefinite form attains every level in
infinitely many points. A feasible singular form has a free kernel
direction. A definite form has one zero at stationary level zero and
infinitely many points at each other feasible level. Only definiteness and
semidefiniteness of \(Q\) matter here. A zero diagonal entry with a
nonzero entry elsewhere in its row gives a negative \(2\times2\)
principal minor, which certifies indefiniteness. Zero rows can be
dropped. Otherwise fraction-free symmetric elimination with
\(1\times1\) diagonal pivots decides the remaining cases. Its
intermediate entries are minors of \(Q\), so Hadamard's inequality
bounds their bit length polynomially. A univariate nonzero polynomial of degree at
most three has at most three distinct real roots, which can be listed
by real-root isolation. At \(j=0\) only evaluation is needed.

\begin{geolemma}[Finite projected intersections of few quadrics]\label{realfin-quadrics}
For fixed \(m\), let \(X=\{(u,y)\in\R^{j+a}:q_1=\cdots=q_m=0\}\)
with explicit rational quadrics. In deterministic polynomial bit time one
can decide whether \(\pi(X)\), its projection onto the \(u\)-coordinates, is empty,
finite nonempty, or infinite. In the finite case the distinct projected
points can be listed by real algebraic representations, and their number
is at most \((2+j+a)^{O(m)}\).
\end{geolemma}
\begin{proof}
Clear denominators. Apply Grigoriev--Pasechnik \cite[Theorem~1.2]{GrPa05}
with the quadratic map \((q_1,\ldots,q_m)\) and outer polynomial
\(\sum_iY_i^2\). The algorithm returns a list of points of \(X\) meeting
every connected component, in real univariate representations of
polynomial degree and coefficient bit length. Theorem~1.2 of
\cite{GrPa05} counts \((dn)^{O(k)}\) arithmetic operations for a
quadratic map with \(k\) components in \(n\) variables and an outer
polynomial of degree \(d\). For \(D=\mathbb Z\) it also bounds the
coefficients of the output representations and of all intermediate
data by \((dn)^{O(k)}\) times the bit size of the input. The operation
count therefore gives polynomial bit time for fixed \(k\). An empty
list means \(X\) is empty. If the projected set is finite, each connected component
projects to a point, so the list projects onto the whole image.
Its cardinality bound follows from the sample bound.

To \emph{decide} finiteness, for each visible coordinate \(i\) form a
nonzero integer polynomial \(P_i(T)\) whose real zeros include every
sampled value of that coordinate. For a representation with parameter
root of \(f\) and coordinate \(g_i/g_0\), use
\(\operatorname{Res}_Z(f(Z),Tg_0(Z)-g_i(Z))\). It is nonzero because
\(f\) and \(g_0\) are coprime in a real univariate representation
\cite{BPR}. If an implementation returns a common factor, first divide
\(f\) by \(\gcd(f,g_0)\); roots of that factor represent no point. Multiply these factors over the sample list.
Degrees and bit lengths remain polynomial for fixed \(m\).
Check for an escaping point with \(P_i(u_i)\ne0\). This is another
Grigoriev--Pasechnik feasibility query, now on the \(m+2\) quadratic
features \(q_1,\ldots,q_m,u_i,w\) with outer polynomial
\[
       \sum_{h=1}^mY_h^2+
          \big(Y_{m+2}P_i(Y_{m+1})-1\big)^2 .
\]
Its degree is polynomial and the number of features stays fixed.
If no coordinate escapes, the image lies in a finite grid. If an
escape exists, finiteness would contradict coverage by the sampled
projections. The case \(j=0\) needs only feasibility. On a finite image
the sampled projections can be deduplicated by coordinatewise comparison
of real algebraic numbers, using univariate root isolation and gcds.
\end{proof}

\begin{remark}[Dependence on the number of quadrics]\label{rem:realfin-quadrics-m}
The proof gives explicit bounds when \(m\) is not fixed. Put \(n=j+a\).
The sampling step has \(d=2\) and \(k=m\). It returns \((2+n)^{O(m)}\)
points, and this also bounds the number of distinct points of a finite
image. Each escape polynomial \(P_i\) has degree \((2+n)^{O(m)}\). Its
coefficient bit length is \((2+n)^{O(m)}\) times a polynomial in the
input bit length. The escape queries have \(k=m+2\) features and an
outer polynomial of that degree. The whole classification, including
deduplication of a finite image, therefore uses \((2+n)^{O(m^2)}\) bit
operations times a polynomial in the input bit length.
\end{remark}

\begin{geolemma}[Projection of a single cubic]\label{realfin-cubic}
The projection \(P\) of \(f(u,y)=0\), for one rational polynomial of
degree at most three, can be classified as empty, finite nonempty or infinite in deterministic
polynomial bit time. In the finite case the algorithm lists all the
projected points. There are at most three,
and at most one if the visible dimension is at least two.
\end{geolemma}
\begin{proof}
For a genuine cubic choose a direction where its top form is nonzero.
Every parallel line contains a zero. If the direction projects to zero,
every fiber contains such a line, so \(P=\mathbb R^j\). Otherwise \(P\)
meets every line of \(\mathbb R^j\) parallel to the projected direction,
and these lines form a family of dimension \(j-1\ge1\) when \(j\ge2\).
Either way \(P\) is infinite for \(j\ge2\). In degree at most two, if \(P\) is finite and
\(j\ge2\), the complement of its fibers is path-connected and dense.
There \(f\) has constant sign, hence \(f\) has one weak sign everywhere.
Two zeros with distinct projections would give a one-signed polynomial
of degree at most two on their joining line with two distinct roots.
It must vanish on that line, contradicting finiteness. Lemma~\ref{realfin-quadrics}
decides the quadratic cases and enumerates their finite images.

For \(j=1\) treat the zero polynomial separately and take the gcd \(g(u)\)
of all coefficients of \(f\) as a polynomial in \(y\).
A nonconstant \(g\) contributes its distinct real roots, and leaves the
projection of \(f/g=0\), of degree at most \(3-\deg g\).
For a residual polynomial with constant gcd, suppose its projection
is finite. If its sign differs on two consecutive open slabs between
projected values, continuity forces it to vanish on the entire
intervening fiber. That would give a common root of all the coefficient
polynomials, impossible by the univariate B\'ezout identity.
Each slab is connected, so the residual polynomial has one weak sign
everywhere. A genuine cubic cannot have one weak sign. A quadratic
has at most one projected point in this case by the joining-line
argument, and a nonzero affine residual with constant gcd is either a
constant or has a nonzero auxiliary coefficient. Its projection is then
empty or all of the real line, respectively. These bounds, including the roots of
\(g\), give at most three in total (at most two in degree two).
Compute the gcd and its real roots in polynomial time, use
Lemma~\ref{realfin-quadrics} if the residual degree is at most two, and report
an infinite image for a genuine residual cubic. For \(j=0\) only
feasibility is needed, and every genuine cubic has a real zero.
\end{proof}

For one piece defined by \(m\) quadrics, a fixed ambiguity bound \(k\)
also has a direct two-query test. Check feasibility and then check
feasibility of \(k+1\) copies with pairwise distinct visible tuples.
For a pair \(a,b\), use two equations
\(s_{ab}=\sum_i(u^{(a)}_i-u^{(b)}_i)^2\) and \(w_{ab}s_{ab}=1\).
The latter query has \((k+1)m+2\binom{k+1}{2}\) quadratic equations.
The finite enumeration in Lemma~\ref{realfin-quadrics} additionally
allows comparison of visible points across different pieces of a union.

\begin{geolemma}[Two equations without auxiliary variables]\label{realfin-two}
A finite common real zero set of two polynomials of degree at most two
in \(j\) variables has size at most four, and at most two for \(j\ge3\).
\end{geolemma}
\begin{proof}
The case \(j\le1\) is immediate. In the plane, coprime polynomials
of degree at most two have at most four isolated complex intersections
by B\'ezout. A common real affine linear factor gives an entire
real line. Any remaining common factor for two quadratics must take
up degree two over the reals (a nonreal common line also contributes
its conjugate), so the polynomials are proportional and the
single-quadric bound applies. Constant and zero polynomials give
the same bound directly.

For \(j\ge3\), homogenize the two quadratics using symmetric matrices
\(A,B\). At an isolated zero \(z=(u,1)\) the two affine gradients are
dependent, since independent gradients give a local manifold of
dimension \(j-2>0\). Euler's identity supplies the last coordinate,
so \((sA+tB)z=0\) for some \([s:t]\).
Suppose some zero \(z\) satisfies \(Az=Bz=0\) and \(w\) is a second
zero. Then \(z^{\mathsf T}Aw=z^{\mathsf T}Bw=0\) directly, and the line
through them consists of common zeros, as in the next step. So in a
finite zero set with at least two points, every zero has a unique pencil
parameter \([s:t]\).
If two distinct points had distinct such parameters, symmetry would
give two independent linear equations on \(z^{\mathsf T}Aw,z^{\mathsf T}Bw\).
Both values would vanish, and the affine line through the points
would consist of common zeros. Thus if there are at least two
points they share one pencil parameter, and the entire zero set
lies in its affine kernel slice. On that slice only one quadratic
equation remains. Its finite zero set has at most two points.
\end{proof}

\begin{geocorollary}[Near-inverse success on real circuit inputs]\label{cor:realfin-near}
Suppose a randomized nonuniform polynomial-size pruner appends a real
filter in the class of Theorem~\ref{thm:finite-witness} to division-free
rational circuit inputs defining an affine space with an undisclosed
Boolean point. Measure its success \(p(N)\) in the number \(N\) of
visible variables, uniformly over description lengths. It suffices to
assume the guarantee on logarithmic-depth parents of polynomial formal
degree. Each of the following hypotheses implies \(2^{o(v)}\)-size
circuits for \(3\)-SAT on \(v\) variables.
\begin{enumerate}[label=(\roman*),nosep]
\item \(p(N)=\omega(\log N/N)\) and success requires between one and a
fixed \(k\) distinct points in the total section. The same rate suffices
for unbounded finite isolation by one projected cubic or one unprojected
intersection of two quadrics.
\item \(p(N)=\omega((\log N)^2/N)\) and success requires only a finite
nonempty section of the union.
\end{enumerate}
\end{geocorollary}
\begin{proof}
Use the zero-wire construction of Lemma~\ref{lem:hom-nc1} on
logarithmic-depth \(3\)-SAT verifiers and their affine hashes from
Lemma~\ref{lem:vv-toeplitz}(a). Their descriptions have length
polynomial in \(v\) using the usual encoding with repeated clauses
removed. With \(t\) pairs the parent has \(N=t(1+2v)\) variables,
polynomial formal degree in its description length and description
length \(\poly(t,v)\). Each mixed parent contains a Boolean vertex.
The face test in the proof of Theorem~\ref{thm:finite-witness} applies
verbatim to these parents. In (i) the flag numerator
\(\log_2 K_*+2\) is constant, by the ambiguity bound or by
Lemmas~\ref{realfin-cubic} and~\ref{realfin-two}. In (ii) it is
\(O(\log N)\), since the polynomial output budget, the number of
pieces and their numbers of variables are all bounded by
\(\poly(t,v)\). Lemma~\ref{realfin-quadrics} bounds the number of
points per finite quadratic piece. The hybrid of
Lemma~\ref{lem:hybrid}, the minimax argument in
Theorem~\ref{thm:finite-witness} and the hash transfer have total
size \(\poly(t,v)\) once \((t+1)p(N)\ge2(\log_2 K_*+3)\).
Indeed the distinguishing gap is then at least an inverse polynomial
in \(t,v\), so sampling and amplification cost polynomial size.

Write \(p(N)=g(N)(\log_2 N)^a/N\) with \(g(N)\to\infty\) and
\(a=1,2\), respectively. For all sufficiently large \(v\) set
\[
 G(v)=\min\{\sqrt{v},\inf_{n\ge v}g(n)\},\qquad
 t=\big\lceil 2^{Cv/G(v)}\big\rceil .
\]
Here \(G(v)\to\infty\), so \(\poly(t,v)=2^{o(v)}\). Since \(N\ge v\),
\[
  \frac{t\,p(N)}{(\log_2 N)^{a-1}}
  =\frac{g(N)\log_2 N}{2v+1}\ \ge\ \frac{Cv}{2v+1}.
\]
Choose the fixed constant \(C\) to absorb the flag bound in the
corresponding case. The choices of \(G\) and \(t\) are nonuniform,
as allowed in the conclusion.
\end{proof}

\begin{geocorollary}[Packed real parents]\label{cor:realfin-packed}
Fix \(k,m\ge1\). Consider division-free rational circuit inputs of
unrestricted formal degree whose real zero set is a nonempty affine
space. A randomized nonuniform polynomial-size pruner appends a real
filter in the class of Theorem~\ref{thm:finite-witness}(iii), with at
most \(m\) quadrics in each quadratic piece. Measure its success \(p(N)\)
in the number \(N\) of visible variables, uniformly over description
lengths. Suppose a successful tape satisfies one of the following.
\begin{enumerate}[label=(\alph*),nosep]
\item The total section has between one and \(k\) distinct points.
\item The section is finite and nonempty, and the output is a single
projected equation of degree at most three, or two unprojected
equations of degree at most two.
\end{enumerate}
Then Boolean circuit satisfiability for descriptions of length \(s\)
on \(v\) variables has circuits of size
\((s+v+2)^{O(1)}2^{O(1/p(v))}\). In particular \(p(N)=\omega(1/N)\)
gives \(2^{o(v)}\)-size circuits for \(3\)-SAT on \(v\) variables with
polynomial-size descriptions.
\end{geocorollary}
\begin{proof}
Follow the proof of Theorem~\ref{thm:packed-complex}(i). Take
\(t=\max(4,\lceil 2\Gamma/p(v)\rceil)\) for a constant \(\Gamma\) fixed
below. If \(t>v/8\), exhaustive search has size
\(2^{O(t)}(s+v+2)^{O(1)}\). Otherwise put \(B=4t\). Pack the witness
bits of each source into \(\lceil v/B\rceil\) integer coordinates, using
the grid equation and the Lagrange decoders. The packed parent is
defined over \(\mathbb Q\). Its complex zeros take integer grid values
in the packed coordinates, so its complex and real zero sets coincide.
Each mixed parent is therefore a real product of lines and endpoints.
Its selectors are explicit coordinates with binary endpoint choices.
After padding it has exactly \(v\) visible variables. Its description
length is \((s+t+v+2)^{O(1)}2^{O(t)}\), and the private parametrization
has rational coefficients of \(O(B+1)\) bits.

On a face with \(j\le t\) free selectors, substitute the parametrization
into each piece and keep its auxiliary variables. Classify each piece by
rational linear programming, by Lemma~\ref{realfin-cubic} or by
Lemma~\ref{realfin-quadrics}, as in the proof of
Theorem~\ref{thm:finite-witness}. For fixed \(m\) the cost is polynomial
in the face description, that is \((s+v+2)^{O(1)}2^{O_m(t)}\).
\begin{itemize}[nosep]
\item In case (a), reject if some piece is infinite. Otherwise enumerate
and deduplicate the visible points of all pieces, and accept when there
are between one and \(k\) of them.
\item In case (b), accept a finite nonempty image. It has at most four
points by Lemmas~\ref{realfin-cubic} and~\ref{realfin-two}.
\end{itemize}
Put \(K=k\) in case (a) and \(K=4\) in case (b). Fix the reference
parent and the tape. Let \(T\subseteq\mathbb R^t\) be the preimage of
the filter's visible set under the full parametrization. Every
acceptance then satisfies \(1\le|T\cap F_j(z)|\le K\). The bound \(K\)
does not depend on the parent length. Hence
Lemma~\ref{lem:finite-private-flag} bounds reference acceptance by
\((\log_2K+2)/(t+1)\). Choose \(\Gamma\) so that \((t+1)p(v)\ge\Gamma\)
gives the hybrid gap.

The hybrid, minimax and Valiant--Vazirani transfer of
Theorem~\ref{thm:packed-complex}(i) add only polynomial factors in the
packed length. Only source descriptions vary in the hybrid, and the
packed traces used by the face test come from the fixed sources.
Valiant--Vazirani hashing of the original bits preserves the witness
arity.
\end{proof}

The inverse-linear benchmark carries over to the reals. The single
quadric \(\sum_i(Mx)_i^2=0\) describes the random homogeneous cut of
Theorem~\ref{thm:finite-witness} and leaves a singleton with probability
\((1-o(1))/(N+1)\). Assume that \(v\)-variable \(3\)-SAT lacks
\(2^{o(v)}\)-size circuits. Then no polynomial-size pruner in case (a)
of Corollary~\ref{cor:realfin-packed} improves this rate by a factor
tending to infinity on every real affine parent. The same holds in
case (b) for a single projected cubic or a pair of unprojected
quadrics.

Packing loses the Boolean vertex, because packed endpoints have integer
coordinates. The corollary therefore needs the guarantee on all real
affine parents. Part (ii) of Corollary~\ref{cor:realfin-near} does not
improve in the same way. For a general union the point bound \(K_*\) is
polynomial in the packed description length, which is \(2^{O(t)}\).
Thus \(\log K_*\) can be of order \(t\).

\paragraph{Why the flag can cost a logarithm.}
With \(h=\lfloor\log_2 t\rfloor\), the set
\(\{0\}^{t-h}\times\{0,1\}^{h}\) has a representation by \(2^h\)
singleton quadrics. For every endpoint string it meets all the last
\(h+1\) faces \(F_j\), \(t-h\le j\le t\), in finite nonempty sets.
In fact one projected system of four quadrics can represent any list
of \(n\) rational points \(b_1,\ldots,b_n\). The three equations
\[
 \sum_{i=1}^n x_i^2=1,\qquad
 \sum_{i=1}^n i x_i^2=\lambda,\qquad
 \sum_{i=1}^n i^2x_i^2=\lambda^2
\]
give \(\sum_i(i-\lambda)^2x_i^2=0\). Their zero set consists of
the \(2n\) points \((\pm e_i,i)\), so even three unprojected quadrics
can have arbitrarily large finite intersection. Add the fourth quadric
\[
   \Big(1-\sum_i x_i\Big)^2+\Big\|u-\sum_i b_i x_i\Big\|^2=0 .
\]
It selects the positive sign of \(e_i\) and projects to exactly the
listed points. Hence a constant reference numerator cannot hold for
these filter classes under the private-flag test.

\begin{geocorollary}[Standalone finite outputs]\label{realfin-standalone}
On the sparse-quadratic Boolean-vertex promise, suppose a successful
output in a real filter class of Theorem~\ref{thm:finite-witness} is
itself finite, nonempty and contained in the parent. Inverse-polynomial
success already implies \(\NP\subseteq\Ppoly\).
\end{geocorollary}
\begin{proof}
Hash a SAT instance by Valiant--Vazirani and impose the Boolean gate
equations, with the output pinned to one. When the hash has a unique
witness, the parent consists of one Boolean point including its unique
gate trace. A successful standalone set equals that point. Run the
global finite enumeration routine for the output and verify extracted
Boolean assignments against the original source. Unsatisfiable sources
can never pass verification. On satisfiable sources the joint
probability of unique hashing and success is inverse polynomial.
Amplification and coin fixing give polynomial-size SAT circuits.
\end{proof}

\begin{proposition}[The Boolean cube from one cubic and one quadric]
\label{realfin-cubic-ellipsoid}
For \(n\ge2\) the Boolean cube is the real projection of an explicit
system consisting of one ellipsoid and one cubic hypersurface.
Each Boolean point has exactly one real lift. More generally, counting
the real intersection points of one rational quadratic equation and
one rational equation of degree at most three is \(\#\mathrm P\)-hard
under parsimonious polynomial-time reductions, even when every input
produced has finite intersection and the quadratic part is positive
definite.
\end{proposition}
\begin{proof}
Use the complete-graph case of the Nesterov graph cubic as given in
Lim \cite[Eq.~(4)]{Lim17}. Write \(X_i=2x_i-1\), introduce \(Y_{ij}\) for \(i<j\), and put
\(C=n(n-1)/2\). Impose
\[
 \sum_iX_i^2+\frac1{n-1}\sum_{i<j}Y_{ij}^2=\frac{3n}{2},
 \qquad \sum_{i<j}Y_{ij}X_iX_j=C.
\]
For \(A=\sum_iX_i^2\) and \(B=\sum_{i<j}Y_{ij}^2\),
Cauchy--Schwarz and \(\sum_iX_i^4\ge A^2/n\) give
\[
  \sum_{i<j}Y_{ij}X_iX_j
       \le \sqrt{B}\sqrt{(A^2-\sum_i X_i^4)/2}
       \le A\sqrt{(n-1)B/(2n)} .
\]
Substituting \(B=(n-1)(3n/2-A)\), the last expression has unique
maximum \(C\) at \(A=n\). This follows by maximizing
\(A^2(3n/2-A)\) on \([0,3n/2]\). Equality forces
\(X_i^2=1\) for every \(i\). It also gives \(B=C\) and
\(Y_{ij}=X_iX_j\), since the two vectors in the first Cauchy--Schwarz
inequality are positively proportional and have the same norm.
Conversely, every sign vector with these \(Y_{ij}\) gives equality.

For the counting claim assign one sign coordinate to each input and
gate wire of a Boolean circuit over AND and NOT. On these real lifts
the gate identities are linear. A NOT gate from \(i\) to \(k\) gives
\(X_k=-X_i\). An AND gate with distinct input wires \(i,j\) and
output \(k\) gives \(2X_k=Y_{ij}+X_i+X_j-1\). An AND gate repeating
its input is a copy. Pin the output sign to one. Every satisfying
assignment has a unique gate trace and a unique lift, and every
solution gives a satisfying trace. Eliminate all these affine
equations by rational linear algebra and pull the ellipsoid and the
cubic back along an injective parametrization of their solution
space. The parameterization has polynomial bit length and preserves
point counts. The quadratic part on its parameter directions is
positive definite. If the affine restrictions are inconsistent, output the fixed empty
pair \(z^2+1=0\), \(z^3=0\). A zero-dimensional affine slice can
be evaluated and replaced by a fixed empty or singleton pair.
\end{proof}

Appending the projected pair to a real parent with an undisclosed
Boolean vertex therefore gives unbounded finite isolation with
probability one. Each Boolean point of the parent has a unique lift.

\subsection{A growing number of quadrics per piece}\label{sec:realfin-many}

\begin{geotheorem}[Pieces with a growing number of quadrics]\label{thm:realfin-many-quadrics}
Fix \(0<\varepsilon\le1\), \(C>0\) and \(0\le\gamma<\varepsilon\). Work
in the setting of Theorem~\ref{thm:finite-witness}(iii), but allow each
quadratic piece to be the projection of at most \(m(N)\le CN^\gamma\)
explicit rational quadrics. Suppose a randomized nonuniform
polynomial-size procedure leaves a finite nonempty section with
probability at least \(cN^{-1+\varepsilon}\) on every promised input.
Then there is a constant \(\beta=\beta(\varepsilon,\gamma)\) such that
SAT on descriptions of length \(s\) has circuits of size
\[
           s^{O(1)}\,2^{O(m(s^\beta)^2\log(s+2))}.
\]
For bounded \(m\) this recovers Theorem~\ref{thm:finite-witness}(iii).
Polylogarithmic \(m(N)\) gives quasipolynomial size.

In the other direction, consider a union of \(R\) pieces, each the
projection of at most \(m\) quadrics in \(N+a\) real variables, whose
visible set is finite and contains \(\{0,1\}^N\). Then
\[
             R\,(2(N+a))^{O(m)}\ \ge\ 2^N .
\]
Thus an input-independent filter of this kind with polynomially bounded
\(R\) and \(a\) needs \(m=\Omega(N/\log N)\). The \(N\) Boolean
equations achieve \(m=N\).
\end{geotheorem}
\begin{proof}
Use the parents and private faces of Theorem~\ref{thm:finite-witness}.
The Boolean sources have padded length \(\ell\), and there are
\(t=\lceil\ell^{b}\rceil\) pairs, so \(N=\ell^{1+b+o(1)}\). A face has
\(j\le t\) free selectors. Every piece has at most
\(\operatorname{poly}(\ell)\) auxiliary variables, since the output
length is polynomial. Remark~\ref{rem:realfin-quadrics-m} classifies a
quadratic piece and lists its finite image using
\((2+\operatorname{poly}(\ell))^{O(m^2)}\) bit operations. It bounds that
image by \((2+\operatorname{poly}(\ell))^{O(m)}\) points. The cubic and
polyhedral pieces keep their polynomial bounds. Hence on every
accepting face the union has at most \(K_*\) points, with
\(\log_2K_*=O(m(N)\log\ell)\).

Mixed acceptance is at least \(cN^{-1+\varepsilon}\).
Lemma~\ref{lem:finite-private-flag} bounds reference acceptance by
\((\log_2K_*+2)/(t+1)\). The gap is positive and inverse polynomial when
\[
 t\,N^{-1+\varepsilon}=\ell^{(1+b)\varepsilon-1-o(1)}
 \quad\text{dominates}\quad m(N)\log\ell\le C\ell^{\gamma(1+b)+o(1)},
\]
that is, when \((1+b)(\varepsilon-\gamma)>1\). Fix such a \(b\). The
hybrid distinguisher has size
\(\operatorname{poly}(\ell)\,2^{O(m(N)^2\log\ell)}\). The minimax
separator, the Valiant--Vazirani restrictions and simultaneous
hardwiring add only polynomial factors, as in
Theorem~\ref{thm:finite-witness}. Here \(N\le s^\beta\) for a fixed
\(\beta\) determined by \(b\) and the source padding.

For the lower bound, a finite projection sends each connected component
of a piece's real zero set to a single point. The visible image of one
piece therefore has at most as many points as the zero set has
components. By the component bound of~\cite{GrPa05} with outer
polynomial \(\sum_iY_i^2\), that is at most \((2(N+a))^{O(m)}\). Summing
over the pieces gives the displayed inequality.
\end{proof}

\begin{proposition}[No unprojected quadric and cubic cover the cube]\label{prop:quadric-cubic-cube}
Let \(n\ge3\). There are no real polynomials \(g,f\) in \(x_1,\ldots,x_n\)
with \(\deg g\le2\) and \(\deg f\le3\) whose common real zero set
\(Z\) is finite and contains \(\{0,1\}^n\). The bound on \(n\) is sharp:
for \(n=2\) the quadrics \((2x_1-1)^2+(2x_2-1)^2=2\) and
\((2x_1-1)^2-(2x_2-1)^2=0\) cut out exactly \(\{0,1\}^2\).
\end{proposition}
\begin{proof}
Reduce \(g\) modulo the Boolean equations. The multilinear remainder
has degree at most two and vanishes on the cube, so it is zero. Since
\(x_i^2=(x_i^2-x_i)+x_i\) and products of distinct variables are
already multilinear, \(g=\sum_ia_i(x_i^2-x_i)\). Put \(X=2x-\mathbf 1\),
so the cube becomes \(\{\pm1\}^n\) and \(4g=\sum_ia_iX_i^2-\alpha\) with
\(\alpha=\sum_ia_i\). Let \(Q\) be the real zero set of \(g\) and
\(Q_{\mathrm{reg}}\) its subset where \(\nabla g\ne0\).

If all \(a_i\) vanish, then \(Z\) is the zero set of \(f\) alone. By
Lemma~\ref{realfin-cubic} a finite such set has at most one point, but
\(|Z|\ge2^n\). So some \(a_{i_0}\ne0\). Then the \(i_0\)th component of
\(\nabla(4g)\) is \(\pm2a_{i_0}\) at every sign vector, and the sign
vectors lie in \(Q_{\mathrm{reg}}\). We use repeatedly that a connected
manifold of dimension at least two stays connected after removing
finitely many points. So \(f\) has one weak sign on every connected
subset of \(Q_{\mathrm{reg}}\) of dimension \(n-1\ge2\).

\emph{Some \(a_k=0\).} Let \(v=(1,\ldots,1)\) and
\(L=\{v+se_k:s\in\mathbb R\}\). Since \(g\) does not involve \(X_k\),
\(L\subseteq Q\). Along \(L\) the coordinate \(X_{i_0}\) equals one, so
\(L\subseteq Q_{\mathrm{reg}}\) and \(L\) lies in one component \(M\). On
\(M\) the cubic has one weak sign, say \(f\ge0\). Then \(h(s)=f(v+se_k)\)
is a nonnegative polynomial of degree at most three, hence of degree at
most two. It vanishes at \(s=0\) and \(s=-2\), since both points are sign
vectors. So \(h\equiv0\) and \(L\subseteq Z\), contradicting finiteness.

\emph{All \(a_i\ne0\).} Let \(r_\pm\) be the numbers of positive and
negative \(a_i\). Replacing \(g\) by \(-g\), assume \(\alpha\ge0\), and
\(r_+\le r_-\) when \(\alpha=0\). Then \(r_+\ge1\).

Suppose first that \(Q_{\mathrm{reg}}\) is connected. This holds if
\(r_-=0\), where \(Q\) is an ellipsoid. It holds if \(r_+\ge2\),
\(r_-\ge1\) and \(\alpha>0\), where
\(Q\cong S^{r_+-1}\times\mathbb R^{r_-}\). It holds if \(r_+,r_-\ge2\)
and \(\alpha=0\), where
\(Q_{\mathrm{reg}}=Q\setminus\{0\}\cong S^{r_+-1}\times S^{r_--1}
\times\mathbb R_{>0}\). The cubic then has one weak sign on \(Q\), say
\(f\ge0\). With \(\sigma(X)=-X\), which preserves \(Q\) and the sign
vectors, the even and odd parts \(E=(f+f\circ\sigma)/2\) and
\(O=(f-f\circ\sigma)/2\) satisfy \(E\ge|O|\) on \(Q\) and vanish at
every sign vector. Write \(E=e_0+X^{\mathsf T}MX\) and
\(D_a=\operatorname{diag}(a_1,\ldots,a_n)\). Each sign vector \(v\) is a
local minimum of \(E\) on \(Q_{\mathrm{reg}}\). Lagrange multipliers give
\(Mv=\lambda_vD_av\), so \(Tv=\lambda_vv\) for \(T=D_a^{-1}M\).

For distinct indices \(i,j\), let \(v^{(i)}\), \(v^{(j)}\) and
\(v^{(ij)}\) flip the indicated coordinates of \(v\). Choose a third
index \(k\), using \(n\ge3\). On the coordinates \(i,j,k\) the vectors
\(v,v^{(i)},v^{(j)}\) have determinant \(\pm4\), so they are linearly
independent. Moreover \(v^{(ij)}=v^{(i)}+v^{(j)}-v\). Applying \(T\) to
this identity forces
\(\lambda_v=\lambda_{v^{(i)}}=\lambda_{v^{(j)}}=\lambda_{v^{(ij)}}\).
Single flips connect all sign vectors, so the multiplier is a constant
\(\lambda\). The sign vectors span \(\mathbb R^n\), hence
\(M=\lambda D_a\). Then \(E=e_0+\lambda\alpha\) is constant on \(Q\) and
therefore zero. This forces \(O=0\) and \(f=0\) on \(Q\), contradicting
finiteness.

In the remaining case \(r_+=1\) and \(r_-=n-1\ge2\). Order the
coordinates so that \(a_1>0\), and write \(b_i=-a_i>0\) for \(i\ge2\)
and \(X=(X_1,Y)\). The upper sheet \(H_+=\{X\in Q:X_1>0\}\) lies in
\(Q_{\mathrm{reg}}\). It projects diffeomorphically onto
\(\mathbb R^{n-1}\) if \(\alpha>0\), or onto
\(\mathbb R^{n-1}\setminus\{0\}\) if \(\alpha=0\). Either way it is
connected of dimension \(n-1\ge2\), so \(f\ge0\) on \(H_+\), say. The
reflection \(\tau(X_1,Y)=(X_1,-Y)\) preserves \(H_+\), so the
\(\tau\)-even part \(f_{\mathrm{ev}}\) of \(f\) satisfies
\(f_{\mathrm{ev}}\ge|f_{\mathrm{odd}}|\) there. The slice
\(S_1=\{(1,Y):\sum_{i\ge2}b_iY_i^2=\sum_{i\ge2}b_i\}\) lies in \(H_+\).
It is an ellipsoid of dimension \(n-2\ge1\) containing
\(\{1\}\times\{\pm1\}^{n-1}\subseteq Z\). Since \(\deg f\le3\), the
restriction \(f_{\mathrm{ev}}(1,Y)=c_0+Y^{\mathsf T}MY\) is a quadratic
function. It attains its minimum value zero on \(S_1\) at every sign
vector \(Y\). On an ellipsoid the minimum of \(Y^{\mathsf T}MY\) is
attained exactly on the least generalized eigenspace of
\((M,\operatorname{diag}(b))\). The sign vectors span
\(\mathbb R^{n-1}\), so that eigenspace is everything and
\(f_{\mathrm{ev}}(1,\cdot)\) vanishes on \(S_1\). Then
\(f_{\mathrm{odd}}(1,\cdot)\) and \(f(1,\cdot)\) vanish on \(S_1\) as
well, contradicting finiteness.
\end{proof}

\begin{geocorollary}[Unprojected cubic--quadric pairs]\label{cor:unproj-32-obstruction}
Consider pairs \((g,f)\) of one rational quadric and one rational cubic
in \(j\) real variables, with no auxiliary variables.
\begin{enumerate}[label=(\roman*),nosep]
\item For every \(m\ge2\) there is an explicit pair in
\(j=m+\binom m2\) variables whose real zero set is finite, lies in
\(\{\pm1\}^j\), and has exactly \(2^m\) points.
\item Deciding nonemptiness of the real zero set is \(\NP\)-hard, and
counting its points is \(\#\mathrm P\)-hard under parsimonious
reductions. Both hold even on inputs promised to have a finite real
zero set.
\item Deciding finiteness of the real zero set is \(\mathsf{coNP}\)-hard.
This holds even for homogeneous pairs whose real zero set is promised to
be either \(\{0\}\) or a nonempty finite union of lines through the
origin.
\end{enumerate}
\end{geocorollary}
\begin{proof}
For (i), take the pair of Proposition~\ref{realfin-cubic-ellipsoid} for
\(n=m\) in the variables \(X_i\) and \(Y_{ij}\), without projecting. Its
real zeros are the sign vectors \(X\) with \(Y_{ij}=X_iX_j\). Part (ii)
is the counting reduction of the same proposition, read without
projection.

For (iii), let \((g_C,f_C)\) be the pair produced by that reduction from
a Boolean circuit \(C\). In the two degenerate branches use
\(z^2+1=0,\ z^3=0\) for the empty case and \(z^2-1=0,\ z-1=0\) for the
singleton case. Then in every branch the quadratic part \(q_2\) of
\(g_C\) is positive definite. Put \(G(z,t)=t^2g_C(z/t)\) and
\(F(z,t)=t^3f_C(z/t)\). At \(t=0\) the equation \(G=0\) reads
\(q_2(z)=0\), which forces \(z=0\). At \(t\ne0\) the pair vanishes
exactly when \(z/t\) is a zero of \((g_C,f_C)\). Hence the real zero set
of \((G,F)\) is \(\{0\}\) when \(C\) is unsatisfiable. When \(C\) is
satisfiable, it is the union of \(|\Sol(C)|\) lines through the origin.
\end{proof}

These facts limit the route of Theorem~\ref{thm:finite-witness}(iii)
for one unprojected cubic and one unprojected quadric. Three points of
scope apply.

\begin{itemize}[nosep]
\item \textbf{The point count alone does not block the flag estimate.}
Part (i) gives \(\log_2K_*=\Theta(\sqrt t)\) on a \(t\)-dimensional
face. Lemma~\ref{lem:finite-private-flag} absorbs this at the cost of a
\(\sqrt t\) factor. The general upper bound is exponential. A finite
common zero set is the zero set of \(g^2+f^2\), of degree six, so
Milnor's bound gives at most \(6\cdot11^{j-1}\) points~\cite{Milnor64}.
Whether cubic--quadric pairs approach this bound is open.
\item \textbf{The finiteness test is what blocks the route.} An exact
polynomial-time face test would decide the \(\mathsf{coNP}\)-hard
problem of (iii), so it exists only if \(\mathrm P=\NP\). This is a
question about real zeros. The Boolean SAT recursion used for complex
filters therefore does not absorb it.
\item \textbf{The obstruction concerns unbounded finite isolation.} For
singleton success, Theorem~\ref{thm:real-quad} already covers explicit
bounded-degree real systems at success \(c/\log N\). Its exponential
real test in \(O(t)\) variables, with \(k+1\) copies, also handles any
fixed ambiguity \(k\), with flag numerator \(\log_2k+2\).
\end{itemize}

Proposition~\ref{prop:quadric-cubic-cube} concerns filters that ignore
the input. Under \(\NP\subseteq\Ppoly\), an input-dependent single
quadric \(\sum_i(x_i-b_i)^2=0\) isolates a Boolean point with certainty.
For unprojected cubic--quadric pairs, the case left open is therefore
hardness at success \(\Omega(N^{-1+\varepsilon})\) by a method other
than an exact polynomial-time face test.

\paragraph{Boolean points of a finite pair.}
Proposition~\ref{prop:quadric-cubic-cube} at \(n=3\) also bounds how much
of the cube a finite pair can contain in any dimension. The reduction
goes through a density lemma for Boolean parallelepipeds. For
\(X\in\{0,1\}^N\) and nonzero \(V_1,\ldots,V_d\in\{-1,0,1\}^N\) with
pairwise disjoint supports, call
\(\{X+\sum_j\varepsilon_jV_j:\varepsilon\in\{0,1\}^d\}\) a
\emph{Boolean \(d\)-parallelepiped} if all its points lie in
\(\{0,1\}^N\). Disjoint supports make \(V_1,\ldots,V_d\) linearly
independent, so the map \(\varepsilon\mapsto X+\sum_j\varepsilon_jV_j\)
from \(\mathbb R^d\) is affine and injective.

\begin{geolemma}[Dense Boolean sets contain parallelepipeds]\label{lem:bool-parallelepiped}
Let \(d\ge1\), and let \(S\subseteq\{0,1\}^N\) contain no Boolean
\(d\)-parallelepiped. Then
\[
  \frac{|S|}{2^N}\ \le\ \Bigl(\sum_{e=1}^{d}\bigl(1-2^{-e}\bigr)^N\Bigr)^{1/2^d}
  \ \le\ d^{1/2^d}\bigl(1-2^{-d}\bigr)^{N/2^d}.
\]
\end{geolemma}
\begin{proof}
Put \(\rho=|S|/2^N\). For a tuple \(v=(v_1,\ldots,v_e)\) of vectors in
\(\{-1,0,1\}^N\) with pairwise disjoint supports, let \(C(v)\) be the set
of \(a\in\{0,1\}^N\) with \(a+\sum_j\varepsilon_jv_j\in\{0,1\}^N\) for
all \(\varepsilon\in\{0,1\}^e\). A coordinate \(i\) in the support of
\(v_j\) forces \(a_i=(1-v_{j,i})/2\). The other coordinates are free, so
\(C(v)\) is a subcube. Let \(p(v)\) be the probability, for \(a\)
uniform in \(C(v)\), that \(a+\sum_j\varepsilon_jv_j\in S\) for all
\(\varepsilon\). For the empty tuple, \(C=\{0,1\}^N\) and \(p=\rho\).

Draw \(V_1,\ldots,V_d\) in turn. Given \(V_1,\ldots,V_e=v\), draw \(A,B\)
independently and uniformly from \(C(v)\) and set \(V_{e+1}=B-A\). The
vector \(V_{e+1}\) vanishes on the fixed coordinates of \(C(v)\), so
supports stay disjoint. Given \(V_{e+1}\), the point \(A\) is determined
where \(V_{e+1}\) is nonzero and uniform elsewhere. So \(A\) is uniform on
\(C(v,V_{e+1})\). Since \(B=A+V_{e+1}\), the parallelepiped at \(A\) with
directions \(v,V_{e+1}\) lies in \(S\) exactly when the parallelepipeds
at \(A\) and at \(B\) with directions \(v\) both do. These events are
independent given \(v\), each with probability \(p(v)\). Hence
\[
  \E\bigl[p(V_1,\ldots,V_{e+1})\bigr]=\E\bigl[p(V_1,\ldots,V_e)^2\bigr]
  \ \ge\ \E\bigl[p(V_1,\ldots,V_e)\bigr]^2 ,
\]
and induction gives \(\E[p(V_1,\ldots,V_d)]\ge\rho^{2^d}\).

The process is a product over coordinates. A coordinate stays free after
\(e-1\) steps with probability \(2^{-(e-1)}\), and then \(V_{e,i}\ne0\)
with probability \(1/2\). So \(\Pr[V_e=0]=(1-2^{-e})^N\). When all
\(V_e\) are nonzero, a parallelepiped contained in \(S\) would be a
Boolean \(d\)-parallelepiped, which \(S\) does not contain. Therefore
\(\rho^{2^d}\le\sum_{e=1}^d\Pr[V_e=0]\), which is the bound.
\end{proof}

The proof uses only that \(S\) has no Boolean \(d\)-parallelepiped.
Take any family of finite real zero sets that is closed under preimages
by injective affine maps \(\mathbb R^{d}\to\mathbb R^N\) and in which no
member contains \(\{0,1\}^{d}\). Then the lemma bounds the Boolean points
of every member. For pairs of quadrics this requires \(d\ge3\), because
of the example for \(n=2\) in Proposition~\ref{prop:quadric-cubic-cube}.

\begin{geotheorem}[Boolean points of a finite quadric--cubic pair]\label{thm:unproj-32-exp}
Let \(N\ge3\), and let \(g,f\in\mathbb R[x_1,\ldots,x_N]\) with
\(\deg g\le2\), \(\deg f\le3\) and \(Z=Z_{\mathbb R}(g,f)\) finite. Then
\[
  \frac{|Z\cap\{0,1\}^N|}{2^N}
  \ \le\ \Bigl(\Bigl(\frac12\Bigr)^N+\Bigl(\frac34\Bigr)^N+\Bigl(\frac78\Bigr)^N\Bigr)^{1/8}
  \ \le\ 3^{1/8}\Bigl(\frac78\Bigr)^{N/8}
  \ <\ 1.15\cdot2^{-0.024N}.
\]
In particular:
\begin{enumerate}[label=(\roman*),nosep]
\item Let \(U\) be a random union of at most \(R\) sets, each the finite
real zero set of an unprojected quadric--cubic pair, drawn independently
of the input. Then
\(\min_{b\in\{0,1\}^N}\Pr[b\in U]\le R\cdot3^{1/8}(7/8)^{N/8}\). On
inputs with a single witness \(b\), such a filter keeps the witness with
at most this probability for the worst \(b\).
\item A finite union of \(R\) such sets that contains \(\{0,1\}^N\) has
\(R\ge3^{-1/8}(8/7)^{N/8}\).
\end{enumerate}
\end{geotheorem}
\begin{proof}
Let \(S=Z\cap\{0,1\}^N\). Suppose \(S\) contained a Boolean
\(3\)-parallelepiped with map \(\Phi(t)=X+\sum_jt_jV_j\). Then
\(g\circ\Phi\) and \(f\circ\Phi\) have degrees at most two and three.
Their common real zero set \(\Phi^{-1}(Z)\) is finite because \(\Phi\)
is injective, and it contains \(\{0,1\}^3\). This contradicts
Proposition~\ref{prop:quadric-cubic-cube} for \(n=3\).
Lemma~\ref{lem:bool-parallelepiped} with \(d=3\) gives the bound. Also
\(3^{1/8}<1.148\) and \(\log_2(8/7)/8>0.0240\).

For (i), the minimum over \(b\) is at most the average, which is
\(\E|U\cap\{0,1\}^N|/2^N\). For (ii), compare \(2^N\) with \(R\) times
the bound.
\end{proof}

The theorem applies only to filters drawn independently of the input.
Under \(\NP\subseteq\Ppoly\) the input-dependent quadric
\(\sum_i(x_i-b_i)^2=0\) keeps a single witness with certainty. The
theorem also counts only Boolean points. For the total number of real
points of a finite pair, Milnor's bound \(6\cdot11^{N-1}\) is still all
we have.

In the other direction, the substitution \(X=2x-\mathbf 1\) does not
change degrees. For \(N=m(m+1)/2\), Corollary~\ref{cor:unproj-32-obstruction}(i)
therefore gives a finite pair containing \(2^m\) Boolean points. So the
largest number of Boolean points in a finite pair lies between
\(2^{\Omega(\sqrt N)}\) and \(2^{0.976N}\).

\section{Finite fields and bounded-width Boolean filters}\label{sec:finite}

\begin{geotheorem}[Universal finite-field Valiant--Vazirani isolation]\label{thm:univ-vv}
For every prime power $q$ and every nonempty subset $U\subseteq\F_q^n$:
\begin{enumerate}[label=(\roman*),nosep]
\item There is an explicit distribution on $O(n\log q)$ division-free arithmetic circuit equations over $\F_q$ of total size $\poly(n,\log q)$---quadratic characters $L_j(x)^{(q-1)/2}=1$ for odd $q$, and field traces $\Tr_{\F_q/\F_2}(L_j(x))=0$ for even $q$---whose uniform random prefix isolates a unique point of $U$ with probability $\Omega(1/(n\log q))$ (the usual uniformly chosen affine prefix over $\F_q$ has worst-case success $\Theta(1/(qn))$).
\item At the scale prefix $k^*(|U|)$, isolation succeeds with probability $\ge 5/36$ independently of $q$, giving witness-preserving promise transfer in size $\poly(s,v,\log q)$ uniformly for all prime powers $q\le 2^{\poly(s)}$.
\end{enumerate}
\end{geotheorem}

\begin{geotheorem}[Finite fields across all growth regimes and exponential ambiguity]\label{thm:growing-fq}
Let $\{q(n)\}_{n\ge 1}$ be any sequence of prime powers with $\log q(n)\le\poly(n)$, and fix an integer $d\ge 2$.
\begin{enumerate}[label=(\roman*),nosep]
\item \textbf{The range $2\delta+\eta<1$.}
  If $q(n)\le 2^{n^\eta}$ ($0\le\eta<1$) and $0\le\delta<1/2$ satisfy $2\delta+\eta<1$, then affine isolation with witness-length guarantee $c n^{-\delta}$ (polynomial-formal-degree circuit inputs, arbitrary degree-$\le d$ outputs over $\F_{q(n)}$) exists \emph{if and only if} $\NP\subseteq\Ppoly$.
\item \textbf{Fixed $\F_q$: pure quadratics, square-root boundary, and exponential ambiguity.}
  Over any fixed field $\F_q$:
  \begin{itemize}[nosep,leftmargin=1.3em]
  \item Even when \emph{both} inputs and outputs are pure quadratic systems ($d=2$), witness-length affine isolation at $c n^{-\delta}$ for \emph{every} $0\le\delta<1/2$ exists \emph{if and only if} $\NP\subseteq\Ppoly$.
  \item For degree-$\le d$ outputs (and pure quadratics when $d=2$), success $C_0/\sqrt{n}$ (sufficiently large $C_0$) gives $\NP$ circuits of size $2^{O(\log^2 m)}$, and $\omega(n^{-1/2})$ gives size $2^{o(\log^2 m)}$.
  \item \textbf{(Exponential ambiguity.)} For any $\delta_1,\delta_2\ge 0$ with $\delta_1+\delta_2<1/2$, a degree-$\le d$ pruner (or pure quadratic pruner when $d=2$) leaving $1\le|\Zero_q(D)|\le 2^{n^{\delta_2}}$ solutions with probability $c n^{-\delta_1}$ already implies $\NP\subseteq\Ppoly$.
  \end{itemize}
\item \textbf{Pure quadratic description-length equivalence ($\delta<1/(2d+1)$).}
  Over any fixed $\F_q$ (or an arity-indexed sequence with $\log q(n)\le n^{o(1)}$) and any $0\le\delta<\frac{1}{2d+1}$ ($\delta<1/5$ for pure quadratics $d=2$), pure quadratic inputs with degree-$\le d$ outputs achieving description-length guarantee $c|H|^{-\delta}$ exist \emph{if and only if} $\NP\subseteq\Ppoly$.
\item \textbf{Unbounded-degree division-free circuits over growing fields.}
  Fix $a,C>0$.
  For division-free circuits (inputs and outputs) over $\F_{q(n)}$, affine isolation at $2^{-C(\log\log(n+4))^a}$ is equivalent to $\NP\subseteq\Ppoly$ whenever $q(n)\le 2^{(\log n)^b}$ (any fixed $b\ge 0$), and implies $\NP\subseteq\QPpoly$ whenever $q(n)\le 2^{n^\eta}$ ($0<\eta<1$).
\item \textbf{Arbitrary exponential fields $q(n)\le 2^{\poly(n)}$.}
  For quadratic inputs ($\{0,1,-1\}$ coefficients) and arbitrary degree-$\le d$ outputs over $\F_{q(n)}$, constant affine isolation $\epsilon>0$ exists \emph{if and only if} $\NP\subseteq\Ppoly$.
\end{enumerate}
\end{geotheorem}

\begin{geotheorem}[Boolean $k$-CNF isolation via clause-deduplication compression]\label{thm:kcnf}
Fix integers $k\ge 3$ and $k_{\mathrm{amb}}\ge 1$.
Consider nonuniform polynomial-size Boolean pruners outputting arbitrary $k$-CNFs $D=\I(H;\rho)$ with $\Sol(D)\subseteq\Sol(H)$.
\begin{enumerate}[label=(\roman*),nosep]
\item \textbf{Witness-length equivalence ($\delta<1/2$).}
  For every $c>0$ and $0\le\delta<1/2$, affine isolation (or $k_{\mathrm{amb}}$-bounded pruning $\Pr_\rho[1\le|\Sol(D)|\le k_{\mathrm{amb}}]\ge c n^{-\delta}$) on circuit inputs exists \emph{if and only if} $\NP\subseteq\Ppoly$.
\item \textbf{Square-root boundary.}
  For \emph{every} constant $C>2$, affine $k$-CNF isolation at $C/\sqrt{n}$ gives $\NP$ circuits of size $2^{O(\log^2 m)}$, and $\omega(n^{-1/2})$ gives size $2^{o(\log^2 m)}$.
\item \textbf{Pure description-length equivalence ($\delta<1/(k+1)$).}
  For every $c>0$ and $0\le\delta<\frac{1}{k+1}$ (in particular, $\delta<1/4$ for $3$-CNFs), a pruner taking $3$-CNF inputs $H$ with nonempty affine solution sets and outputting $k$-CNFs with $\Pr_\rho[1\le|\Sol(D)|\le k_{\mathrm{amb}}]\ge c|H|^{-\delta}$ as a function of \emph{description length} $|H|$ alone exists \emph{if and only if} $\NP\subseteq\Ppoly$.
\end{enumerate}
\end{geotheorem}

\begin{proof}[Proof of Theorem~\ref{thm:univ-vv}]
Let $q=p^r$ be any prime power and $U\subseteq\F_q^n$ nonempty.
For independent uniform $a\in\F_q^n$, $b\in\F_q$, put $L(x)=\langle a,x\rangle+b$ and define $C_{a,b}(x)=0$ by $L(x)^{(q-1)/2}-1=0$ when $q$ is odd ($\alpha=\frac{q-1}{2q}\in[1/3,1/2)$, size $O(n+\log q)$ by repeated squaring), and $\Tr_{\F_q/\F_2}(L(x))=\sum_{j=0}^{r-1}L(x)^{2^j}=0$ when $q=2^r$ is even ($\alpha=1/2$, size $O(n+\log q)$).
For distinct $x\ne x'$, $(L(x),L(x'))$ is uniform in $\F_q^2$, giving pairwise independence of $C_{a,b}(x)=0$ and $C_{a,b}(x')=0$.
Drawing $M=\ceil{\log_{1/\alpha}(2q^n)}=O(n\log q)$ independent constraints, the prefix $k^*=\ceil{\log_{1/\alpha}(2|U|)}$ ($0$ if $|U|=1$) has mean $\mu_{k^*}\in(\alpha/2,1/2]\subseteq(1/6,1/2]$ and $\Pr[Z_{k^*}=1]\ge\mu_{k^*}-\mu_{k^*}^2\ge 5/36$ (or $1$ if $|U|=1$).
Sampling $k\in\{0,\dots,M\}$ uniformly yields (i); taking $O(s+1)$ independent $M$-tuples and all prefixes yields (ii) by a union bound over $\le 2^{s+1}$ descriptions. A standard polynomial-basis presentation of the finite field is supplied. Uniform field elements can be sampled by rejection in expected polynomial bit time. A bounded-bit implementation may truncate the sampling with exponentially small total variation error, which preserves the asserted asymptotic success and the simultaneous hardwiring conclusion. The constant $5/36$ is for the stated uniform field-element distribution.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growing-fq}]
For the converse, if $\NP\subseteq\Ppoly$ then feasibility with any given prefix of the canonical binary encoding of a point is decidable by polynomial-size circuits. These circuits first test feasibility and return the inconsistent equation $1=0$ if the input has no point. Otherwise they find a point $w$ and output the standalone affine system $x_i=w_i$ for all $i$. One can hardwire the field presentation for each relevant arity or description length.

\paragraph{Parts (i), (ii), and (iii): Gaussian compression over $\F_{q(N)}$.}
Replacing the random prime $p$ in Theorem~\ref{thm:complex-step} with the ambient field $\F_{q(N)}$ (canonical bit-width $b_N=r_N\ceil{\log_2 p_N}\le 2\ceil{\log_2 q(N)}$), Lemma~\ref{lem:gauss} gives two single-step recurrences for degree-$\le d$ outputs:
\begin{align}
  \CS_{c_*}(s,v)&\ \le\ (s+t+2)^A\Bigl[1+\CS_{c_*}\bigl(\ceil{C_4G_d(t,b_N)},\ tb_N\bigr)\Bigr] && \text{when }p(t(1+2v))\ge\tfrac{4}{t+1},\label{eq:fq-wl}\\
  \CS(s)&\ \le\ (s+t+2)^A\Bigl[1+\CS\bigl(\ceil{C_4G_d(t,b_{L_H})}\bigr)\Bigr] && \text{when }p(L_H)\ge\tfrac{4}{t+1},\label{eq:fq-dl}
\end{align}
where $L_H=\ceil{C_H t s\log_2^4(t+s+2)}$.

For \textbf{(i)}, reduce constant success to an arbitrarily small positive $\delta$ and put $\beta=\frac{\delta}{1-\delta}$, fix $\theta\in(\frac{\delta+\eta}{1-\delta},1)$ (possible since $2\delta+\eta<1$), and set $M=\max\{2d+1,3\}$.
For $v\ge V_0$ and $s\le v^M$, set $t=\ceil{K v^\beta}$; then $N=t(1+2v)$, $b_N=O(v^{\eta/(1-\delta)})$, $v'=tb_N=O(v^{(\delta+\eta)/(1-\delta)})\le v^\theta$, and $s'=\ceil{C_4G_d(t,b_N)}\le(v')^M$.
Theorem~\ref{thm:meta}(i) applied to~\eqref{eq:fq-wl} gives $\CS_{c_*}(s_0,v_0)=\poly(v_0)$ and $\NP\subseteq\Ppoly$.

For \textbf{(ii)}, over fixed $\F_q$:
\begin{itemize}[nosep]
\item \emph{Pure quadratics ($d=2$):} write $S_q(s,v)$ for $\F_q$-feasibility of length-$s$, $v$-variable quadratic systems.
  For fixed $q$, random affine hashing preserves quadraticity and arity. Use up to $v+1$ rows. For a set of $M>0$ solutions, the prefix of length $\lceil\log_q(2M)\rceil$ has mean in $(1/(2q),1/2]$, and pairwise independence gives isolation probability at least $1/(4q)$. Hardwire $O(q(s+1))$ matrices with shifts and try all prefixes to cover every feasible description of length at most $s$.
  Building the parent $H$ from $t$ pairs via Lemma~\ref{lem:quad-fq-log} gives a pure quadratic system of arity $N=tm_q(v)=O(tv\log q)$.
  Compressing $R_j$ via Lemma~\ref{lem:gauss}(i) to $\le\binom{t+2}{2}=O(t^2)$ quadratic equations of length $O(t^4\log q)$ and applying the $2$-copy Rabinowitsch test (Lemma~\ref{lem:rabinowitsch}) produces $j+1$ pure quadratic queries on $v'=2t+1$ variables of length $s'=O(t^4\log(t+2)\log q)\le(v')^5$, giving $S_q(s,v)\le(s+t+2)^A[1+S_q((2t+1)^5,2t+1)]$.
  For any $0\le\delta<1/2$, $\beta=\delta/(1-\delta)<1$, $t=\ceil{K v^\beta}$, and $M=5$ shrink $v'=2t+1\le v^\theta$ ($\theta\in(\beta,1)$), so Theorem~\ref{thm:meta}(i) gives $\NP\subseteq\Ppoly$.
\item \emph{Square-root boundary:} at $p(N)\ge C_0/\sqrt{N}$ ($C_0$ large), taking $t=\floor{\theta v/2}$ (or $t=\floor{\theta v/b_q}$ in~\eqref{eq:fq-wl}) shrinks $v'\le\theta v$ with $s'\le(v')^M$, so Theorem~\ref{thm:meta}(ii) gives $2^{O(\log^2 v_0)}$ (and $2^{o(\log^2 v_0)}$ for $\omega(N^{-1/2})$).
\item \emph{Exponential ambiguity:} suppose a degree-$\le d$ (or pure quadratic) pruner $\I$ over fixed $\F_q$ leaves $1\le|\Zero_q(D)|\le k(N)\le 2^{N^{\delta_2}}$ solutions with probability $p(N)\ge c N^{-\delta_1}$, where $\delta_1+\delta_2<1/2$.
  Put $m=\ceil{\log_q(2k(N))}=O_q(N^{\delta_2})$, choose $r\in\{0,\dots,m\}$ uniformly, and append $r$ uniform random $\F_q$-affine equations $Ax=b$ to $D$.
  This preserves degree $\le d$ (and quadraticity) and isolates a unique root with probability at least $p(N)/(4q(m+1))=\Omega_q(N^{-(\delta_1+\delta_2)})$ (since at $r^*=\ceil{\log_q(2|\Zero_q(D)|)}$ pairwise independence gives $\mu\in(1/(2q),1/2]$ and $\Pr[Z=1]\ge\mu-\mu^2\ge 1/(4q)$).
  Since $\delta_1+\delta_2<1/2$, the preceding parts immediately yield $\NP\subseteq\Ppoly$.
\end{itemize}

For \textbf{(iii)}, fix $0<\delta<\frac{1}{2d+1}$ and pick $\varepsilon>0,\theta\in(0,1)$ with $\frac{2d(1+\varepsilon)\delta}{1-\delta}<\theta<1$.
For $s\ge S_0$, set $t=\ceil{K s^{(1+\varepsilon)\delta/(1-\delta)}}$; then $L_H\le t s^{1+\varepsilon}$, $b_{L_H}=s^{o(1)}$, and $s'=\ceil{C_4G_d(t,b_{L_H})}\le s^\theta$.
Applying Theorem~\ref{thm:meta}(i) ($v=s,M=1$) to~\eqref{eq:fq-dl} gives $\CS(s_0)=\poly(s_0)$.

\paragraph{Parts (iv) and (v): Unbounded-degree circuits and arbitrary exponential fields.}
For (iv), Boolean-bit encoding without Gaussian compression gives $\CS(s,v)\le(s+2)^A[1+\CS((s+2)^B,2t\ceil{\log_2 q(N)})]$ and $\CS(s,v)\le(s+2)^A q(N)^t$ whenever $p(N)\ge 4/(t+1)$ at $N=t(1+2v)$.
When $q(N)\le 2^{(\log_2 N)^b}$ and $p(N)\ge 2^{-C(\log\log(N+4))^a}$ ($a\ge 1$ WLOG): Step~1 ($t_1=\ceil{2^{K(\log\log v)^a}}$) shrinks to $V_1\le 4t_1(2\log v)^b$, $s_1=(s+2)^B=\poly(v)$; Step~2 ($t_2=\ceil{2^{K_2(\log\log\log v)^a}}$) has $N_2\le 2^{O((\log\log v)^a)}$ and $t_2\log_2 q(N_2)\le 2^{K_2(\log\log\log v)^a}O((\log\log v)^{ab})=o(\log v)$, so exhaustive search costs $q(N_2)^{t_2}=2^{o(\log v)}=v^{o(1)}$, giving $\NP\subseteq\Ppoly$.
When $q(N)\le 2^{N^\eta}$ ($0<\eta<1$), iterating $v_{i+1}\le v_i^{\eta'}$ ($\eta'\in(\eta,1)$) reaches $O(1)$ in $h=O(\log\log v)$ steps, giving $\CS(s,v)\le(s+2)^{O(B^h)}=2^{(\log v)^{O(1)}}$.

For (v), take $t=\ceil{4/\epsilon}=O(1)$, build the pure quadratic parent $H$ via Lemma~\ref{lem:quad-bool}, apply Lemma~\ref{lem:rabinowitsch} ($j+1=O(1)$ degree-$\le d$ queries in $k\le 2t+1=O(1)$ variables over $\F_{q(N)}$), and decide each query in deterministic time polynomial in its dense length and $\log q(N)$ by Kayal's finite-field solvability algorithm for a fixed number of variables~\cite[Chapter 6]{KayalFixed}. Both quantities are polynomial in $s$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:kcnf}]
The converse in all parts uses $\NP\subseteq\Ppoly$ and prefix self-reduction to output the $1$-CNF $\bigwedge_{i=1}^n[x_i=w_i]$.
Put $\gamma=2(\floor{\log_2 k_{\mathrm{amb}}}+3)$ (or $\gamma=2+\zeta$ when $k_{\mathrm{amb}}=1$).

For (i) and (ii), form the Boolean product parent $H(x_1,\dots,x_t)=\bigwedge_{i=1}^t(B_i(x_i)\vee C_i(x_i))$ on $N=tv$ variables from $t$ pairs of Boolean sources~\cite[Section 5]{BD}.
Restricting the $k$-CNF output $D=\I(H;\rho)$ to $K_j$ and running clause deduplication (Lemma~\ref{lem:kcnf-compress}) inside the distinguisher produces an equivalent $k$-CNF $R'_j(u_1,\dots,u_j)$ on $j\le t$ variables of length $s_R\le C_k(t+2)^k\log_2(t+2)$.
Deciding $1\le|\Sol(R'_j)|\le k_{\mathrm{amb}}$ via $k_{\mathrm{amb}}(t+1)+1$ adaptive prefix SAT queries (adding $\bigwedge_{a\le k_{\mathrm{amb}}}[u\ne w^{(a)}]$, total length $s'\le t^{k+1}$ for large $t$) and applying Lemma~\ref{lem:finite-private-flag} gives
\[
  \CS(s,v)\ \le\ (s+t+2)^A\Bigl[1+\CS(t^{k+1},t)\Bigr]\qquad\text{whenever }p(tv)\ge\frac{\gamma}{t+1}.
\]
Setting $M=\max\{k+1,3\}$, for any $0\le\delta<1/2$, $\beta=\delta/(1-\delta)<1$, and $t=\ceil{K v^\beta}$, Theorem~\ref{thm:meta}(i) yields $\CS(s_0,v_0)=\poly(v_0)$ and $\NP\subseteq\Ppoly$.
For (ii) choose the minimax indistinguishability error small enough that the total hybrid and collision error is at most $\zeta/(2(t+1))$, which costs only a polynomial factor for fixed $\zeta>0$. When $k_{\mathrm{amb}}=1$ and $p(N)\ge C/\sqrt{N}$ with $C>2$, pick $\theta\in((2/C)^2,1)$ and $\zeta>0$ so $C\sqrt{\theta}>2+\zeta$, and set $t=\floor{\theta v}$; then $(t+1)p(tv)>2+\zeta$ and Theorem~\ref{thm:meta}(ii) gives $2^{O(\log^2 v_0)}$ (and $2^{o(\log^2 v_0)}$ for $\omega(N^{-1/2})$).

For (iii), build the pure $3$-CNF parent $H$ from $t$ pairs of length-$\ell$ sources ($\ell=C_{\mathrm{vv}}s\log_2^3(s+2)$, Lemma~\ref{lem:vv-toeplitz}(b)) using Lemma~\ref{lem:3cnf-block}: its description length is $L_H=\ceil{C_H t s\log_2^4(t+s+2)}$.
Clause deduplication (Lemma~\ref{lem:kcnf-compress}) compresses $D(\Phi_j(u))$ to length $s'=O(t^k\log t)$ (including $O(k_{\mathrm{amb}}t)$ for prefix exclusions), giving $\CS(s)\le(s+t+2)^A[1+\CS(s')]$ whenever $p(L_H)\ge\gamma/(t+1)$.
For any $0<\delta<\frac{1}{k+1}$, choose $\varepsilon>0,\theta\in(0,1)$ with $\frac{k(1+\varepsilon)\delta}{1-\delta}<\theta<1$ and set $t=\ceil{K s^{(1+\varepsilon)\delta/(1-\delta)}}$; then $L_H\le t s^{1+\varepsilon}$, $(t+1)p(L_H)\ge\gamma$, and $s'=O(t^k\log t)\le s^\theta$.
Theorem~\ref{thm:meta}(i) ($v=s,M=1$) gives $\CS(s_0)=\poly(s_0)$.
\end{proof}

\section{Isolation on finite supports and monomial isolation}\label{sec:landscape}

\begin{geotheorem}[Beyond affine zero sets and geometric obstructions]\label{thm:landscape}
Let $K$ be any finite field $\F_q$ ($\log q\le\poly(n)$) or any of $\Q,\R,\C$.
\begin{enumerate}[label=(\roman*),nosep]
\item \textbf{Unrestricted zero sets.}
  If a division-free arithmetic circuit pruner achieves success $p(n)$ on all nonempty (even finite $\{0,1\}^n$) zero sets over $K$, then $3$-SAT on $v$ variables has circuits of size $\poly(v)\,2^{O(1/p(v))}$.
  Any $p(n)=g(n)/n$ with $g\to\infty$ gives size $2^{o(v)}$, and $p(n)\ge c/\log n$ implies $\NP\subseteq\Ppoly$.
\item \textbf{The threshold on two Boolean witnesses.}
  A singleton guarantee of $1/2+n^{-c}$ on every input whose zero set consists of two Boolean points implies $\NP\subseteq\Ppoly$ for circuit inputs and any fixed $c>0$. For explicit quadratic inputs the same implication holds for $0<c<1$.
  One random Boolean parity filter achieves exactly $1/2$ on this promise over each field. On arbitrary pairs of finite-field points a trace filter achieves $1/2$ in characteristic two, and a quadratic-character filter achieves $1/2-1/(2q^2)$ for odd $q$.
\item \textbf{Galois and Krull geometric obstructions over $\C$.}
  Over $\C$ (and $\R$ with equation-only outputs), no rational pruner can isolate a unique root of $x^2-2=0$ with any positive probability, illustrating the obstruction from conjugate points on unrestricted inputs.
  Moreover, by Krull's height theorem, any pruner over $\C$ that reduces an $r$-dimensional affine space to a nonempty finite set ($1\le|\Zero_\C(D)|<\infty$) must output at least $r$ equations (and over $\F_q$ and $\R$ a given finite family of cuts can be combined into one equation).
\item \textbf{Formal monomial-support isolation.}
  Fix a finite field or take $K=\Q$, with rational constants in binary. Given a division-free circuit for a nonzero formal polynomial $f$ of known total degree $\le d$, there is a randomized nonuniform procedure of size polynomial in $|f|,n,d,m$ that outputs a circuit for one monomial with its original coefficient with probability $\ge1-2^{-m}$. On every tape the output support is contained in $\operatorname{supp}(f)$.
  Over every fixed finite field $\F_q$, a uniform deterministic polynomial-time monomial isolator for bounded-degree circuits implies $\PIT\in\mathsf P$.
\end{enumerate}
\end{geotheorem}

\begin{proof}[Proof of Theorem~\ref{thm:landscape}]
\par\smallskip\noindent\textbf{(i) Unrestricted zero sets via the harmonic polynomial product.}\quad 
Given $M$ Boolean sources $E_1,\dots,E_M$ on $v$ variables, arithmetize each $E_i$ ($\wedge\mapsto xy$, $\neg\mapsto 1-x$) into $\widetilde E_i(x)$ and form the system $H$ on the \emph{same} $v$ variables: $x_r(x_r-1)=0$ ($1\le r\le v$) and $\prod_{i=1}^M(1-\widetilde E_i(x))=0$ (sorted canonically).
Over every field $K$, $\Zero_K(H)=\bigcup_{i=1}^M\Sol(E_i)$ with zero extra variables.
Drawing the active set $A\subseteq[M]$ from the harmonic distribution ($\Pr[|A|=k]=1/(kH_M)$) and testing $D=\I(H;\rho)$ on the $\le M$ hardwired Boolean points $W_A$ (deterministic over $\F_q$; $\mathsf{EquSLP}\subseteq\coRP\subseteq\Ppoly$ over $\Q,\R,\C$~\cite{ABKM}) yields $\CS(s,v)\le(s+2)^{O(1)}2^{O(1/p(v))}$ via $\Pr_A[|A\cap T|=1]\le1/H_M$~\cite[Lemma 4.1]{BD}.

\par\smallskip\noindent\textbf{(ii) Sharp two-point threshold.}\quad 
Replacing the harmonic set $A$ by a uniform $2$-element subset of $[M]$ ($M=O(v^c)$) bounds reference acceptance by $1/2+1/(2(M-1))$ and yields $\NP\subseteq\Ppoly$ for every $c>0$ in the circuit model.
For pure quadratic inputs, introduce $M$ one-hot selectors $s_1,\dots,s_M$ ($\sum s_i=1,\ s_i(s_i-1)=0,\ s_is_j=0$) and homogenize each $E_i$ at scale $s_i$ via Lemma~\ref{lem:quad-bool}, giving arity $N=O(M\ell)$ and two tagged solutions when $|A|=2$; solving $M\ge 4N^c$ for $0\le c<1$ yields $M=\poly(\ell)$ and $\NP\subseteq\Ppoly$.
For the Boolean promise, choose independent fair bits $a_1,\dots,a_n,b$. Append the equation $\bigoplus_{i:a_i=1}x_i=b$, computed on Boolean inputs by the arithmetic gate $u+v-2uv$. The hash values at the two distinct witnesses are independent fair bits after adding the random shift, so exactly one survives with probability $1/2$. On arbitrary pairs in $\F_{2^m}^n$, use the trace of a uniform affine form. In odd characteristic, the quadratic-character test has one-point acceptance $\alpha=(q-1)/(2q)$, so exactly one point passes with probability $2\alpha(1-\alpha)=1/2-1/(2q^2)$.

\par\smallskip\noindent\textbf{(iii) Galois and Krull obstructions over $\C$.}\quad 
For $H:x^2-2=0$ and any $D\subset\Q[x]$, the Galois automorphism $\sqrt{2}\mapsto-\sqrt{2}$ fixes $D$, so $|\Zero_K(D)\cap\{\pm\sqrt{2}\}|\in\{0,2\}$, never $1$.
For Krull's lower bound, suppose $Z_\C(H)\subseteq\C^n$ is an $r$-dimensional affine subspace and $D=(f_1,\dots,f_m)$ satisfies $Z_\C(D)\subseteq Z_\C(H)$ with $1\le|Z_\C(D)|<\infty$.
Pulling $f_1,\dots,f_m$ back along an affine isomorphism $\C^r\xrightarrow{\sim}Z_\C(H)$ yields $g_1,\dots,g_m\in\C[u_1,\dots,u_r]$ whose common zero set $V\subseteq\C^r$ is nonempty and $0$-dimensional.
By Krull's height theorem (affine dimension theorem), every irreducible component of $V$ has dimension at least $r-m$; since $\dim V=0$, we must have $m\ge r$.
By contrast, $1-\prod(1-f_i^{q-1})=0$ over $\F_q$ and $\sum f_i^2=0$ over $\R$ collapse any system to $m=1$ equation.

\par\smallskip\noindent\textbf{(iv) Formal monomial-support isolation and $\PIT$.}\quad 
Given a nonzero circuit $f(x_1,\dots,x_n)$ of total degree $\le d$ over any field $K$, choose independent uniform weights $w_1,\dots,w_n\in[W]$ ($W\in[2nd,4nd)$ a power of two); Klivans--Spielman~\cite[Lemma 4]{KS} gives a unique minimum-weight monomial with probability $\ge 1/2$.
Truncating $f(x_1 z^{w_1},\dots,x_n z^{w_n})=\sum_{k=0}^{dW}f_k(x)z^k$ above $z^{dW}$ computes every $f_k$ exactly in size $\poly(|f|,n,d)$ (as all $w_i\ge 1$).
For one trial select the first layer $g=f_k$ satisfying $f_k(\mathbf 1)\ne0$, or zero if there is no such layer. Testing the value is exact over a fixed finite field. Over $\Q$, zero testing rational straight-line expressions reduces to $\mathsf{EquSLP}$ after computing numerator and denominator circuits, hence has polynomial-size nonuniform Boolean circuits~\cite{ABKM}. If the minimum-weight monomial is unique, its layer passes this test.
A nonzero polynomial $g(x)$ is a single monomial $c_\alpha x^\alpha$ \emph{if and only if}
\[
  g(\mathbf 1)\ne 0\qquad\text{and}\qquad g(x)g(y)-g(\mathbf 1)\,g(x_1y_1,\dots,x_ny_n)\ \equiv\ 0,
\]
since for distinct $\alpha\ne\beta\in\supp(g)$ the monomial $x^\alpha y^\beta$ has coefficient $c_\alpha c_\beta\ne 0$ on the left and $0$ on the right.
Run $m+2$ independent weight trials and test the displayed formal identity for each nonzero candidate by randomized polynomial identity testing. An actual monomial always passes. Over a fixed finite field one may use an extension field of size greater than four times the degree. Over $\Q$ one may evaluate at integer grid points and use the preceding exact nonuniform scalar tests. By repetition, make the probability of admitting any candidate with a false identity at most $2^{-m-1}$ across all trials. Return the first passing layer or zero. With probability at least $1-2^{-m}$ some trial has a unique minimum and no false identity passes. Every possible returned layer consists entirely of original monomials with their coefficients. A constant polynomial is already one monomial if nonzero.
Over a fixed finite field $\F_q$, a deterministic polynomial-time monomial isolator $\mathcal M$ decides $f\not\equiv0$ by evaluating $\mathcal M(f)(\mathbf1)$. Support preservation forces the zero output on zero inputs. A monomial with nonzero coefficient evaluates to that coefficient at $\mathbf1$.
\end{proof}

\section{Open questions on nonlinear isolation}\label{sec:open}

\begin{enumerate}[nosep]
\item \textbf{Real isolation with arbitrarily many quadratic equations.}
  For sparse quadratic parents containing an undisclosed Boolean point, Theorem~\ref{thm:finite-witness} covers any fixed number of real quadratic equations per projected piece at success \(\Omega(N^{-1+\varepsilon})\). When the number of equations can grow with the input, adjoining all Boolean equations makes unbounded finite isolation immediate. For \emph{singleton} isolation by such systems, can a success guarantee below \(c/\log N\), for example \(\Omega(N^{-\delta})\) for fixed \(0<\delta<1\), still imply \(\NP\subseteq\Ppoly\)? Theorem~\ref{thm:real-quad} gives the logarithmic bound, and Proposition~\ref{prop:real-obstruction} describes a difficulty with modular tests in the presence of irrational real roots.

  For unbounded finite isolation by the unions in Theorem~\ref{thm:finite-witness}(iii), does success \(\omega(\log N/N)\) on Boolean-vertex circuit parents give subexponential-size \(3\)-SAT circuits? Corollary~\ref{cor:realfin-near} proves this for fixed ambiguity and gives the sufficient rate \(\omega((\log N)^2/N)\) for the full union. On all real affine parents, packing gives the rate \(\omega(1/N)\) for fixed ambiguity (Corollary~\ref{cor:realfin-packed}). The full union stays at the logarithmic rate, because after packing \(\log K_*\) can be linear in \(t\).

  Theorem~\ref{thm:realfin-many-quadrics} allows \(O(N^\gamma)\) quadrics per piece for every \(\gamma<\varepsilon\), at circuit size \(2^{O(m^2\log N)}\). An input-independent finite union containing the cube needs \(\Omega(N/\log N)\) quadrics per piece. What happens between these two rates?

  For unbounded finite isolation by one unprojected cubic and one unprojected quadric, does success \(\Omega(N^{-1+\varepsilon})\) imply \(\NP\subseteq\Ppoly\)? Proposition~\ref{prop:quadric-cubic-cube} rules out input-independent certainty filters for \(N\ge3\). Corollary~\ref{cor:unproj-32-obstruction} shows that an exact polynomial-time face test cannot settle the question unless \(\mathrm P=\NP\). A related question: is the largest finite real intersection of such a pair in \(j\) variables \(2^{O(\sqrt j)}\), or exponential in \(j\)? The same question for Boolean points has bounds \(2^{\Omega(\sqrt N)}\) and \(2^{0.976N}\) (Theorem~\ref{thm:unproj-32-exp}).
\item \textbf{Bridging $\delta<1/3$ (over $\C$) and $\delta<1/2$ (over $\F_q$ / $k$-CNFs) toward $\delta<1$.}
  The unrestricted polynomial-size consequence over $\mathbb C$ reaches $\delta<1/3$. Theorem~\ref{thm:packed-complex} gives subexponential-size SAT circuits whenever $Np(N)\to\infty$. The prime-size obstruction in Theorem~\ref{thm:linear-prime-bits} is already attained by a singleton. The improvements in Theorems~\ref{thm:nonlinear-span} and~\ref{thm:short-rational-witness} exploit a bound on nonlinear rank or on the height of a surviving rational point. Theorem~\ref{thm:boolean-recovery} also handles mixtures of Boolean constraints and repeated squaring with an undisclosed coordinate partition. Theorem~\ref{thm:hidden-short-seeds} also allows hidden seed forms with short coefficients. Theorems~\ref{thm:prolong-isolation} and~\ref{thm:hidden-pencil} cover additional quadratic directions without a height bound. The universality of exact recognition in Theorem~\ref{thm:universal-recovery} concerns this particular test. Can the polynomial-size conclusion be obtained for all filters at a fixed exponent above $1/3$? For fixed finite fields and fixed-width Boolean outputs the current range is $\delta<1/2$.
  Can the finite-field or bounded-width Boolean range be pushed past $1/2$?
\item \textbf{Direct collapses of $\ETR$, $\mathrm{HN}$, or BSS classes.}
  Can a real algebraic pruner with real constants collapse $\ETR\subseteq\Ppoly$ or $\mathsf{NP}_\R\subseteq\mathsf{P}_\R/\mathsf{poly}$ directly?
\end{enumerate}


\begin{thebibliography}{99}

\bibitem{ABKM}
E.~Allender, P.~B\"urgisser, J.~Kjeldgaard-Pedersen, and P.~Bro Miltersen.
On the complexity of numerical analysis.
\emph{SIAM Journal on Computing} 38(5):1987--2006, 2009.

\bibitem{AGHTbinary} Y. Alekseev, D. Grigoriev, E. A. Hirsch, and I. Tzameret. Semi-algebraic proofs, IPS lower bounds, and the $\tau$-conjecture: can a natural number be negative? \emph{SIAM Journal on Computing}, 2024. \href{https://doi.org/10.1137/20M1374523}{Article}.

\bibitem{AGOS} R. Andrews, A. Garg, R. Mendes de Oliveira and É. Schost. Some algebraic and geometric computations in CH via Chow forms. ECCC TR26-294, 2026. \href{https://eccc.weizmann.ac.il/report/2026/294/}{Report}

\bibitem{AGS} R. Andrews, A. Garg and É. Schost. Hilbert's Nullstellensatz is in the Counting Hierarchy. \emph{FOCS}, 2026. \href{https://eccc.weizmann.ac.il/report/2026/024/}{Report}

\bibitem{BC} P. Bürgisser and F. Cucker. Counting complexity classes for numeric computations II. Algebraic and semialgebraic sets. \href{https://arxiv.org/abs/cs/0312007}{Preprint}

\bibitem{BD} S. Ben Daniel. \emph{Witness Isolation with Inverse-Polylogarithmic Success Implies $\mathrm{NP}\subseteq\mathrm{P/poly}$: A Self-Improving Minimax Transfer}. Manuscript, 2026.

\bibitem{BDaffine} S. Ben Daniel. \emph{Near-Inverse-Linear Barriers for Explicit Affine Witness Isolation}. \href{https://arxiv.org/abs/2610.11432}{arXiv:2610.11432}, 2026.

\bibitem{BGIP} S. Buss, D. Grigoriev, R. Impagliazzo and T. Pitassi. Linear gaps between degrees for the polynomial calculus modulo distinct primes. \emph{Journal of Computer and System Sciences} 62, 2001. \href{https://doi.org/10.1006/jcss.2000.1726}{Article}

\bibitem{BJ} P. B\"urgisser and G. Jindal. On the hardness of PosSLP. \emph{SODA}, 2024, 1872--1886. \href{https://doi.org/10.1137/1.9781611977912.75}{Article}

\bibitem{BPR}
S.~Basu, R.~Pollack, and M.-F.~Roy.
\emph{Algorithms in Real Algebraic Geometry}, 2nd edition.
Springer, 2006.

\bibitem{BScomp} P. B\"urgisser and P. Scheiblechner. On the complexity of counting components of algebraic varieties. \emph{Journal of Symbolic Computation} 44 (2009), 1114--1136. \href{https://doi.org/10.1016/j.jsc.2008.02.009}{Article}

\bibitem{CG} A. Caminata and E. Gorla. Solving degree, last fall degree, and related invariants. \href{https://arxiv.org/abs/2112.05579}{Preprint}

\bibitem{ChengUltimate} Q. Cheng. On the ultimate complexity of factorials. \emph{Theoretical Computer Science} 326 (2004), 419--429. \href{https://www.sciencedirect.com/science/article/pii/S0304397504004062}{Article}.

\bibitem{CM} A. Cafure and G. Matera. Improved explicit estimates on the number of solutions of equations over a finite field. \emph{Finite Fields and Their Applications} 12 (2006), 155--185. \href{https://doi.org/10.1016/j.ffa.2005.03.003}{Article}

\bibitem{DOSS} C. D'Andrea, A. Ostafe, I. E. Shparlinski and M. Sombra. Reductions modulo primes of systems of polynomial equations and algebraic dynamical systems. Theorem 2.1. \href{https://www.maia.ub.edu/~sombra/publications/PeriodsModP/ShortCycles_RatFct.pdf}{Paper}

\bibitem{ES} J. Elliott and \'E. Schost. Primes of bad reduction for systems of polynomial equations. 2026. \href{https://arxiv.org/abs/2603.02279}{Preprint}

\bibitem{FTweights} A. Frank and \'{E}. Tardos. An application of simultaneous Diophantine approximation in combinatorial optimization. \emph{Combinatorica} 7 (1987), 49--65. \href{https://doi.org/10.1007/BF02579200}{Article}.

\bibitem{GL} O. Goldreich and L. A. Levin. A hard-core predicate for all one-way functions. \emph{STOC}, 1989. \href{https://doi.org/10.1145/73007.73010}{Article}

\bibitem{GOS} A. Garg, R. Oliveira and N. Saxena. Primes via zeros: interactive proofs for testing primality of natural classes of ideals. \emph{STOC}, 2025. \href{https://arxiv.org/abs/2503.20071}{Preprint}

\bibitem{GP} D. Grigoriev and V. V. Podolskii. Complexity of tropical and min-plus linear prevarieties. \href{https://arxiv.org/abs/1204.4578}{Preprint}

\bibitem{GrPa05} D. Grigoriev and D. V. Pasechnik. Polynomial-time computing over quadratic maps I: sampling in real algebraic sets. \emph{Computational Complexity} 14 (2005), 20--52. \href{https://doi.org/10.1007/s00037-005-0189-7}{Article}

\bibitem{Grigoriev} D. Grigoriev. Linear lower bound on degrees of Positivstellensatz calculus proofs for the parity. \emph{Theoretical Computer Science} 259, 2001. \href{https://doi.org/10.1016/S0304-3975(00)00157-2}{Article}

\bibitem{HABarithmetic} W. Hesse, E. Allender, and D. A. Mix Barrington. Uniform constant-depth threshold circuits for division and iterated multiplication. \emph{Journal of Computer and System Sciences} 65 (2002), 695--716. \href{https://doi.org/10.1016/S0022-0000(02)00025-9}{Article}.

\bibitem{IPS} R. Impagliazzo, P. Pudlák and J. Sgall. Lower bounds for the polynomial calculus and the Gröbner basis algorithm. \emph{Computational Complexity} 8, 1999. \href{https://doi.org/10.1007/s000370050024}{Article}

\bibitem{Iversen} B. Iversen. \emph{Cohomology of Sheaves}. Springer, 1986, X.3, Theorem~3.4. \href{https://webhomes.maths.ed.ac.uk/~v1ranick/papers/iversensheaves.pdf}{Book}

\bibitem{Jelonek}
Z.~Jelonek.
On the effective Nullstellensatz.
\emph{Inventiones Mathematicae} 162(1):1--17, 2005.

\bibitem{JKSS} G. Jeronimo, T. Krick, J. Sabia and M. Sombra. The computational complexity of the Chow form. \href{https://arxiv.org/abs/math/0210009}{Preprint}

\bibitem{Kaltofen} E. Kaltofen. Factorization of polynomials given by straight-line programs. In \emph{Randomness and Computation}, Advances in Computing Research 5 (1989), 375--412. \href{https://users.cs.duke.edu/~elk27/bibliography/89/Ka89_slpfac.pdf}{Paper}

\bibitem{KayalFixed}
N.~Kayal.
\emph{Derandomizing Some Number-Theoretic and Algebraic Algorithms}.
Ph.D. thesis, Indian Institute of Technology Kanpur, 2006, Chapter~6.

\bibitem{Koiran} P. Koiran. Randomized and deterministic algorithms for the dimension of algebraic varieties. \emph{FOCS}, 1997. \href{https://doi.org/10.1109/SFCS.1997.646091}{Article}

\bibitem{Kollar}
J.~Koll\'ar.
Sharp effective Nullstellensatz.
\emph{Journal of the American Mathematical Society} 1(4):963--975, 1988.

\bibitem{KPS} T. Krick, L. M. Pardo and M. Sombra. Sharp estimates for the arithmetic Nullstellensatz. \emph{Duke Mathematical Journal} 109 (2001), 521--598. \href{https://doi.org/10.1215/S0012-7094-01-10934-4}{Article}

\bibitem{KS}
A.~R.~Klivans and D.~A.~Spielman.
Randomness efficient identity testing of multivariate polynomials.
In \emph{Proceedings of the 33rd Annual ACM Symposium on Theory of Computing (STOC)}, pp.~216--223, 2001.

\bibitem{Lim17} L.-H. Lim. Self-concordance is NP-hard. \emph{Journal of Global Optimization} 68 (2017), 357--366. \href{https://doi.org/10.1007/s10898-016-0469-6}{Article}

\bibitem{Liu} C. Liu. Control of the non-geometrically integral reductions. Proposition~4.1. \href{https://arxiv.org/abs/2005.06174}{Preprint}

\bibitem{Milnor64} J. Milnor. On the Betti numbers of real varieties. \emph{Proceedings of the American Mathematical Society} 15 (1964), 275--280. \href{https://doi.org/10.1090/S0002-9939-1964-0161339-9}{Article}

\bibitem{Plaisted} D. A. Plaisted. Sparse complex polynomials and polynomial reducibility. \emph{Journal of Computer and System Sciences} 14 (1977), 210--221. \href{https://doi.org/10.1016/S0022-0000(77)80013-5}{Article}

\bibitem{Renegar}
J.~Renegar.
On the computational complexity and geometry of the first-order theory of the reals. Parts I--III.
\emph{Journal of Symbolic Computation} 13(3):255--352, 1992.

\bibitem{ScheibThesis} P. Scheiblechner. \emph{On the Complexity of Counting Irreducible Components and Computing Betti Numbers of Algebraic Varieties}. PhD thesis, Universit\"at Paderborn, 2007, Chapter~8. \href{https://digital.ub.uni-paderborn.de/hsmig/download/pdf/4704}{Thesis}

\bibitem{Schonhage}
A.~Sch\"onhage.
Schnelle Multiplikation von Polynomen \"uber K\"orpern der Charakteristik $2$.
\emph{Acta Informatica} 7:395--398, 1977.

\bibitem{Schrijver} A. Schrijver. \emph{Theory of Linear and Integer Programming}. Wiley, 1986.

\bibitem{Stockmeyer} L. Stockmeyer. The complexity of approximate counting. \emph{STOC}, 1983, 118--126. \href{https://doi.org/10.1145/800061.808740}{Article}

\bibitem{VV} L. G. Valiant and V. V. Vazirani. NP is as easy as detecting unique solutions. \emph{Theoretical Computer Science} 47, 1986. \href{https://doi.org/10.1016/0304-3975(86)90135-0}{Article}

\bibitem{ShubSmaleTau} M. Shub and S. Smale. On the intractability of Hilbert's Nullstellensatz and an algebraic version of \emph{NP$\ne$P?}. \emph{Duke Mathematical Journal} 81 (1995), 47--54. \href{https://janos.cs.technion.ac.il/COURSES/238900-13/Papers-1/ShubSmale-pap97.pdf}{Author manuscript}.
\bibitem{BhargavaBurungale} M. Bhargava and A. Burungale. A Diophantine definition of \(\mathbb Z\) in \(\mathbb Q\). Preprint, version 2, November 2026. \href{https://arxiv.org/abs/2611.16130}{arXiv:2611.16130}.
\bibitem{Matiyasevich} Yu. V. Matiyasevich. Enumerable sets are Diophantine. \emph{Soviet Mathematics Doklady} 11 (1970), 354--358.
\bibitem{SidmanSullivant} J. Sidman and S. Sullivant. Prolongations and computational algebra. \emph{Canadian Journal of Mathematics} 61 (2009), 930--949. \href{https://doi.org/10.4153/CJM-2009-047-5}{doi:10.4153/CJM-2009-047-5}.
\bibitem{LLLfactor} A. K. Lenstra, H. W. Lenstra Jr., and L. Lov\'asz. Factoring polynomials with rational coefficients. \emph{Mathematische Annalen} 261 (1982), 515--534. \href{https://doi.org/10.1007/BF01457454}{doi:10.1007/BF01457454}.
\bibitem{JLVsections} N. Johnston, B. Lovitz, and A. Vijayaraghavan. Computing linear sections of varieties: quantum entanglement, tensor decompositions and beyond. \emph{FOCS}, 2023. \href{https://doi.org/10.1109/FOCS57990.2023.00079}{doi:10.1109/FOCS57990.2023.00079}.
\bibitem{CantorZassenhaus} D. G. Cantor and H. Zassenhaus. A new algorithm for factoring polynomials over finite fields. \emph{Mathematics of Computation} 36 (1981), 587--592. \href{https://doi.org/10.1090/S0025-5718-1981-0606517-5}{doi:10.1090/S0025-5718-1981-0606517-5}.
\bibitem{Koiran00} P. Koiran. The complexity of local dimensions for constructible sets. \emph{Journal of Complexity} 16(1) (2000), 311--323. \href{https://doi.org/10.1006/jcom.1999.0536}{Article}

\bibitem{CaiHem} J.-Y. Cai and L. A. Hemachandra. A note on enumerative counting. \emph{Information Processing Letters} 38(4) (1991), 215--219. \href{https://doi.org/10.1016/0020-0190(91)90103-O}{Article}

\bibitem{AGGut} M. Akian, S. Gaubert and A. Guterman. Tropical polyhedra are equivalent to mean payoff games. \emph{International Journal of Algebra and Computation} 22(1) (2012), 1250001. \href{https://arxiv.org/abs/0912.2462}{Preprint}

\bibitem{JoswigKulas} M. Joswig and K. Kulas. Tropical and ordinary convexity combined. \emph{Advances in Geometry} 10 (2010), 333--352. \href{https://arxiv.org/abs/0801.4835}{Preprint}

\bibitem{AGGou} X. Allamigeon, S. Gaubert and \'E. Goubault. Computing the vertices of tropical polyhedra using directed hypergraphs. \emph{Discrete \& Computational Geometry} 49 (2013), 247--279. \href{https://doi.org/10.1007/s00454-012-9469-6}{Article}

\bibitem{AhmadiParrilo} A. A. Ahmadi and P. A. Parrilo. Stability of polynomial differential equations: complexity and converse Lyapunov questions. Preprint, 2013. \href{https://arxiv.org/abs/1308.6833}{arXiv:1308.6833}

\bibitem{GrochowRusek} J. A. Grochow and K. Rusek. Report on ``Mathematical Aspects of P vs.\ NP and its Variants'', ICERM workshop, 2011. Preprint, 2012. \href{https://arxiv.org/abs/1203.2888}{arXiv:1203.2888}

\bibitem{LLR} J. B. Lasserre, M. Laurent and P. Rostalski. Semidefinite characterization and computation of zero-dimensional real radical ideals. \emph{Foundations of Computational Mathematics} 8(5) (2008), 607--647. \href{https://ir.cwi.nl/pub/12809}{Preprint}

\bibitem{BilleySwanson} S. C. Billey and J. P. Swanson. Cyclotomic generating functions. \emph{Electronic Journal of Combinatorics} 31(4) (2024). Numbering as in the preprint version of April 2023. \href{https://sites.math.washington.edu/~billey/papers/CGFs/cgf.pdf}{Preprint}

\bibitem{BourgainGamburd} J. Bourgain and A. Gamburd. Uniform expansion bounds for Cayley graphs of \(\mathrm{SL}_2(\mathbb F_p)\). \emph{Annals of Mathematics} 167(2) (2008), 625--642. \href{https://annals.math.princeton.edu/wp-content/uploads/annals-v167-n2-p07.pdf}{Article}

\bibitem{IPSpre} R. Impagliazzo, P. Pudl\'ak and J. Sgall. Lower bounds for the polynomial calculus and the Gr\"obner basis algorithm. ECCC TR97-042, 1997. \href{https://eccc.weizmann.ac.il/report/1997/042/}{Report}

\bibitem{DeLoera} J. A. De Loera. Geometric and topological combinatorics in economics, game theory and optimization. Lecture notes, University of California, Davis, 2016. \href{https://www.math.ucdavis.edu/~deloera/TEACHING/MATH280/GEOTOPO_for_GAMES\%2BOPTIMA/280notes.pdf}{Notes}

\bibitem{Theobald} T. Theobald. On the frontiers of polynomial computations in tropical geometry. \emph{Journal of Symbolic Computation} 41(12) (2006), 1360--1375. \href{https://doi.org/10.1016/j.jsc.2005.11.006}{Article}

\end{thebibliography}
\end{document}